\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=24mm,bottom=22mm,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{multicol}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{devasource}
\input{style}% The page of this book (29 December 2026): the English in one column, without footnotes; the Sanskrit whole, after it; notes and formulas at the back.
\makeatletter
\Bothfalse\newif\ifWithSa\newif\ifSan
\renewcommand{\ENset}{\normalfont\fontsize{11.4}{16.4}\selectfont\parindent=0pt\parskip=0pt\tolerance=900\emergencystretch=1.8em\relax}
\renewcommand{\SAset}{\normalfont\fontsize{12}{18.8}\selectfont\parindent=0pt\parskip=0pt\tolerance=3000\emergencystretch=1.6em\hyphenpenalty=20\exhyphenpenalty=5000\spaceskip=.31em plus .2em minus .09em\relax}
\newcommand{\WideText}{\newgeometry{left=27mm,right=27mm,top=25mm,bottom=25mm,headheight=16pt,headsep=14pt,footskip=28pt}}
\renewcommand{\RowC}[2]{\ifSan#2\else#1\fi\vskip\RowGap}
\newcommand{\InBar}[1]{\vskip 6pt{\color{Ochre}\Barred{#1}}\vskip 13pt}
\newcommand{\VerseSa}[3]{{\SAset\fontsize{#1}{#2}\selectfont\color{Ink}\raggedright\hyphenpenalty=5000\interlinepenalty=10000\noindent\strut#3\strut\par}}
\renewcommand{\VerseA}[2]{\needspace{6\baselineskip}\ifSan\InBar{\VerseSa{13.6}{21}{#2}}\else\InBar{{\let\PrSa\@gobbletwo\VerseSa{13.4}{20.6}{#2}}\nobreak\vskip 4pt{\ENset\fontsize{13}{18}\selectfont\color{Ink}\interlinepenalty=10000\noindent\strut#1\strut\par}}\fi}

\renewcommand{\HeadGap}[2]{\vskip #1pt\needspace{#2\baselineskip}}

\renewcommand{\HeadC}[6]{\HeadGap{20}{10}\ifSan\SAhead{\Drop{s-#1}{2}{#2}{\fontsize{11}{15}\selectfont\color{Ochre}#5}\\\fontsize{15}{22}\selectfont\color{Ink}#6}\else\ENhead{\Drop{#1}{1}{#2}{\sffamily\fontsize{9.4}{12}\selectfont\color{Ochre}#3}\\*[1pt]\fontsize{14}{18}\selectfont\bfseries\color{Ink}#4}\fi\nobreak\vskip\RowGap}

\newcommand{\Beside}[1]{\vadjust{\vbox to 0pt{\vss\hbox to\hsize{#1}\kern\dp\strutbox}}}

\renewcommand{\PrSa}[2]{\leavevmode\AtKey{sa#1}\Beside{\llap{\normalfont\fontsize{9}{10}\selectfont\hyperlink{en#1}{\color{Ochre}\SN{#2}}\hskip 3mm\hskip\PrOut}\hfil}}
\newcommand{\Label}[2]{\hyperlink{#1}{\color{Faint}#2}}
\newcommand{\Mk}[5]{\leavevmode\AtKey{#1}\Beside{\hfil\rlap{\hskip 3.5mm\normalfont\sffamily\fontsize{7.4}{9}\selectfont\ifnum#2>0 \Label{nt#2}{\ifnum#2=#3 note #2\else notes #2--#3\fi}\ifnum#4>0 \enspace\fi\fi\ifnum#4>0 \Label{ft#4}{\ifnum#4=#5 formula #4\else formulas #4--#5\fi}\fi}}}
\newcommand{\NtHead}[3]{\par\addvspace{14pt}\needspace{6\baselineskip}\ENhead{{\sffamily\fontsize{9.4}{12}\selectfont\Go{#1}{#2}}\enspace\bfseries\color{Ink}#3}\nobreak\vskip 5pt}
\newcommand{\AtNum}[2]{\noindent\llap{\AtKey{#1}\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 3mm}}
\newcommand{\OnPage}[1]{\unskip\nobreak\hskip .5em plus .1em{\sffamily\fontsize{8}{10}\selectfont\hyperlink{#1}{\color{Faint}p.\,\PageFor{#1}}}}
\newcommand{\Nt}[4]{\par{\ENset\fontsize{10.4}{14.4}\selectfont\AtNum{nt#1}{#1}\ifx\relax#3\relax\else{\bfseries\color{Ink}#3}\hskip .5em plus .3em\relax\fi\emergencystretch=4em\relax#4\OnPage{#2}\par}\vskip 4pt}

\renewcommand{\RdP}[1]{\par\noindent\llap{\hbox to 6mm{\normalfont\sffamily\scriptsize\color{Ochre}#1\hss}}}

\makeatother
\input{own}\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{Ṣ}{\Uni{1E62}{\DotB{S}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{Ṭ}{\Uni{1E6C}{\DotB{T}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{ʿ}{\Uni{02BF}{\textquoteleft}}
\newunicodechar{ʾ}{\Uni{02BE}{\textquoteright}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{½}{\Uni{00BD}{\Vulg{1}{2}}}
\newunicodechar{π}{\Uni{03C0}{\ensuremath{\pi}}}
\newunicodechar{š}{\Uni{0161}{\v{s}}}
\newunicodechar{Ǧ}{\Uni{01E6}{\v{G}}}

\GlyphSourceBegin{AR}{0}{KGFDTY+Amiri-Regular}{-334 -651 1198 1232}{1124}{-634}{1 [458] 2 [458] 3 [361] 4 [361] 5 [369] 6 [369] 7 [413] 8 [381] 9 [217] 10 [234] 11 [400] 12 [217] 13 [217] 14 [926] 15 [369] 16 [926] 17 [926] 18 [661] 19 [661] 20 [450] 21 [450] 22 [399] 23 [399] 24 [992] 25 [1212] 26 [792] 27 [540] 28 [983] 29 [687] 30 [657] 31 [603] 32 [452] 33 [572] 34 [369] 35 [400] 36 [764] 37 [764] 38 [0] 39 [0] 40 [0] 41 [0] 42 [0] 43 [0] 45 [0] 48 [585] 49 [585] 50 [585] 51 [585] 52 [585] 53 [585] 54 [585] 55 [585] 56 [585] 57 [585] 178 [155] 180 [352] 270 [229] 271 [229] 272 [289] 273 [493] 274 [493] 275 [477] 276 [477] 277 [366] 278 [366] 279 [883] 280 [883] 281 [883] 282 [190] 283 [190] 284 [190] 285 [190] 286 [190] 287 [190] 288 [244] 289 [244] 290 [244] 291 [244] 292 [244] 293 [244] 294 [471] 295 [471] 296 [1005] 297 [295] 298 [295] 299 [378] 300 [378] 301 [639] 302 [639] 303 [655] 304 [655] 305 [655] 306 [610] 307 [610] 308 [610] 309 [379] 310 [379] 311 [452] 312 [390] 313 [822] 314 [659] 315 [588] 316 [644] 317 [175] 318 [197] 319 [522] 320 [389] 321 [463] 322 [615] 323 [607] 324 [343] 325 [343] 326 [1181] 327 [1181] 328 [698] 329 [698] 330 [722] 331 [722] 332 [1079] 333 [1079] 334 [568] 335 [568] 336 [568] 337 [568] 338 [751] 339 [751] 340 [567] 341 [567] 342 [551] 343 [551] 344 [345] 345 [345] 346 [585] 347 [254] 348 [229] 349 [290] 350 [176] 351 [176] 352 [245] 353 [310] 354 [299] 355 [299] 356 [253] 357 [320] 358 [559] 359 [426] 360 [426] 361 [476] 362 [476] 363 [202] 364 [360] 365 [66] 366 [66] 367 [66] 368 [337] 369 [337] 370 [223] 371 [849] 372 [190] 373 [140] 374 [140] 375 [173] 376 [170] 377 [170] 378 [170] 379 [170] 380 [481] 381 [481] 382 [203] 383 [203] 384 [357] 385 [357] 386 [357] 387 [457] 388 [195] 389 [469] 390 [349] 391 [219] 392 [219] 393 [208] 394 [147] 395 [302] 396 [340] 397 [340] 398 [340] 399 [340] 400 [471] 401 [30] 402 [30] 403 [30] 404 [147] 405 [168] 406 [168] 407 [168] 408 [168] 409 [168] 410 [410] 411 [410] 412 [346] 413 [473] 414 [473] 415 [584] 416 [72] 417 [72] 418 [72] 419 [278] 420 [607] 421 [671] 422 [550] 423 [145] 424 [185] 425 [562] 426 [467] 427 [225] 428 [219] 429 [219] 430 [219] 431 [219] 432 [492] 433 [492] 434 [258] 435 [258] 436 [258] 437 [258] 438 [258] 439 [291] 440 [291] 441 [386] 442 [275] 443 [225] 444 [240] 445 [319] 446 [195] 447 [195] 448 [265] 449 [265] 450 [265] 451 [265] 452 [265] 453 [265] 454 [173] 455 [644] 456 [573] 457 [270] 458 [270] 459 [471] 460 [279] 461 [297] 462 [57] 463 [57] 464 [57] 465 [245] 466 [446] 467 [446] 468 [232] 469 [236] 470 [161] 471 [451] 472 [66] 473 [217] 474 [173] 475 [302] 476 [295] 477 [293] 478 [247] 479 [274] 480 [319] 481 [315] 482 [772] 483 [772] 484 [162] 485 [182] 486 [173] 487 [411] 488 [179] 489 [218] 490 [218] 491 [542] 492 [579] 493 [579] 494 [299] 495 [299] 496 [216] 497 [292] 498 [292] 499 [808] 500 [55] 501 [55] 502 [55] 503 [307] 504 [307] 505 [307] 506 [421] 507 [421] 508 [219] 509 [219] 510 [219] 511 [291] 512 [291] 513 [553] 514 [553] 515 [730] 516 [543] 517 [543] 518 [587] 519 [587] 520 [587] 521 [587] 522 [354] 523 [354] 524 [209] 525 [209] 526 [104] 527 [104] 528 [104] 529 [390] 530 [390] 531 [606] 532 [606] 533 [606] 534 [534] 535 [534] 536 [344] 537 [344] 538 [380] 539 [380] 540 [533] 541 [533] 542 [510] 543 [510] 544 [314] 545 [233] 546 [172] 547 [249] 548 [245] 549 [244] 550 [244] 551 [244] 552 [244] 553 [244] 554 [565] 555 [285] 556 [285] 557 [138] 558 [138] 559 [560] 560 [673] 561 [587] 562 [191] 563 [529] 564 [150] 565 [216] 566 [602] 567 [187] 568 [585] 569 [37] 570 [172] 571 [674] 572 [463] 573 [336] 574 [403] 575 [403] 576 [141] 577 [187] 578 [404] 579 [404] 580 [488] 581 [488] 582 [490] 583 [175] 584 [514] 585 [514] 586 [514] 587 [451] 588 [216] 589 [525] 590 [525] 591 [280] 592 [173] 593 [258] 594 [258] 595 [237] 596 [237] 597 [242] 598 [552] 599 [476] 600 [476] 601 [238] 602 [391] 603 [391] 604 [203] 605 [384] 606 [384] 607 [384] 608 [384] 609 [311] 610 [311] 611 [311] 612 [311] 613 [311] 614 [147] 615 [460] 616 [158] 617 [221] 618 [221] 619 [845] 620 [199] 621 [813] 622 [285] 623 [172] 624 [217] 626 [380] 627 [0] 628 [185] 629 [568] 631 [438] 633 [233] 634 [92] 635 [230]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
100 beginbfchar
<0001> <0029>
<0002> <0028>
<0003> <005D>
<0004> <005B>
<0005> <060C>
<0006> <061B>
<0007> <061F>
<0008> <0621>
<0009> <0622>
<000A> <0623>
<000B> <0624>
<000C> <0625>
<000D> <0627>
<000E> <0628>
<000F> <0629>
<0010> <062A>
<0011> <062B>
<0012> <062C>
<0013> <062D>
<0014> <062F>
<0015> <0630>
<0016> <0631>
<0017> <0632>
<0018> <0633>
<0019> <0636>
<001A> <0637>
<001B> <0639>
<001C> <0641>
<001D> <0642>
<001E> <0643>
<001F> <0644>
<0020> <0645>
<0021> <0646>
<0022> <0647>
<0023> <0648>
<0024> <0649>
<0025> <064A>
<0026> <062C064B>
<0027> <0632064C>
<0028> <0631064D>
<0029> <0646064E>
<002A> <0642064F>
<002B> <06460650>
<002D> <062B0652>
<0030> <0660>
<0031> <0661>
<0032> <0662>
<0033> <0663>
<0034> <0664>
<0035> <0665>
<0036> <0666>
<0037> <0667>
<0038> <0668>
<0039> <0669>
<00B2> <0644>
<00B4> <0647>
<010E> <0625>
<010F> <0627>
<0110> <0623>
<0111> <063A>
<0112> <0639>
<0113> <063A>
<0114> <0639>
<0115> <063A>
<0116> <0639>
<0117> <062A>
<0118> <062B>
<0119> <0628>
<011A> <0626>
<011B> <064A>
<011C> <0628>
<011D> <0646>
<011E> <062A>
<011F> <062B>
<0120> <0626>
<0121> <064A>
<0122> <0628>
<0123> <0646>
<0124> <062A>
<0125> <062B>
<0126> <0630>
<0127> <062F>
<0128> <0641>
<0129> <0642>
<012A> <0641>
<012B> <0642>
<012C> <0641>
<012D> <062D>
<012E> <062C>
<012F> <062E>
<0130> <062D>
<0131> <062C>
<0132> <062E>
<0133> <062D>
<0134> <062C>
<0135> <0647>
<0136> <0629>
<0137> <0647>
<0138> <0647>
<0139> <0643>
endbfchar
100 beginbfchar
<013A> <0643>
<013B> <0643>
<013C> <0644>
<013D> <0644>
<013E> <0644>
<013F> <0645>
<0140> <0645>
<0141> <0645>
<0142> <0646>
<0143> <0642>
<0144> <0632>
<0145> <0631>
<0146> <0636>
<0147> <0635>
<0148> <0636>
<0149> <0635>
<014A> <0636>
<014B> <0635>
<014C> <0633>
<014E> <0633>
<014F> <0634>
<0150> <0633>
<0151> <0634>
<0152> <0638>
<0153> <0637>
<0154> <0638>
<0155> <0637>
<0156> <0638>
<0157> <0637>
<0158> <0624>
<0159> <0648>
<015A> <064A>
<015B> <0644>
<015C> <0645>
<015D> <0626>
<015E> <064A>
<015F> <0628>
<0160> <0646>
<0161> <062A>
<0162> <0632>
<0163> <0631>
<0164> <0644>
<0165> <0648>
<0166> <0644>
<0167> <0642>
<0168> <0641>
<0169> <0649>
<016A> <064A>
<016B> <0644>
<016C> <0644>
<016D> <062E>
<016E> <062D>
<016F> <062C>
<0170> <064A>
<0171> <062A>
<0172> <0645>
<0173> <0635>
<0174> <0644>
<0175> <064A>
<0176> <062B>
<0177> <0645>
<0178> <0626>
<0179> <064A>
<017A> <0628>
<017B> <0646>
<017C> <0630>
<017D> <062F>
<017E> <064A>
<017F> <062B>
<0180> <0628>
<0181> <0646>
<0182> <062A>
<0183> <064A>
<0184> <0644>
<0185> <0649>
<0186> <0643>
<0187> <0646>
<0188> <062A>
<0189> <0644>
<018A> <0645>
<018B> <0644>
<018C> <0625>
<018D> <0627>
<018E> <0623>
<018F> <0622>
<0190> <0644>
<0191> <062E>
<0192> <062D>
<0193> <062C>
<0194> <0645>
<0195> <064A>
<0196> <0628>
<0197> <0646>
<0198> <062A>
<0199> <062B>
<019A> <063A>
<019B> <0639>
<019C> <0645>
<019D> <0632>
<019E> <0631>
endbfchar
100 beginbfchar
<019F> <0641>
<01A0> <062E>
<01A1> <062D>
<01A2> <062C>
<01A3> <0644>
<01A4> <0642>
<01A5> <0633>
<01A6> <0645>
<01A7> <064A>
<01A8> <0628>
<01A9> <0646>
<01AA> <0643>
<01AB> <0645>
<01AC> <064A>
<01AD> <0628>
<01AE> <0646>
<01AF> <062A>
<01B0> <0633>
<01B1> <0634>
<01B2> <064A>
<01B3> <0628>
<01B4> <0646>
<01B5> <062A>
<01B6> <062B>
<01B7> <0632>
<01B8> <0631>
<01B9> <0643>
<01BA> <0631>
<01BB> <0644>
<01BC> <0647>
<01BD> <0645>
<01BE> <062D>
<01BF> <062C>
<01C0> <0626>
<01C1> <064A>
<01C2> <0628>
<01C3> <0646>
<01C4> <062A>
<01C5> <062B>
<01C6> <0645>
<01C7> <0633>
<01C8> <0643>
<01C9> <0632>
<01CA> <0631>
<01CB> <064A>
<01CC> <0644>
<01CD> <0645>
<01CE> <062E>
<01CF> <062D>
<01D0> <062C>
<01D1> <0644>
<01D2> <0627>
<01D3> <0623>
<01D4> <0644>
<01D5> <0645>
<01D6> <0628>
<01D7> <062A>
<01D8> <062D>
<01D9> <062A>
<01DA> <0645>
<01DB> <0626>
<01DC> <064A>
<01DE> <0628>
<01DF> <0646>
<01E0> <062A>
<01E1> <062B>
<01E2> <062A>
<01E3> <0628>
<01E4> <0628>
<01E5> <062B>
<01E6> <0645>
<01E7> <0643>
<01E8> <062A>
<01E9> <064A>
<01EA> <064A>
<01EB> <0646>
<01EC> <062E>
<01ED> <062C>
<01EE> <0632>
<01EF> <0631>
<01F0> <0644>
<01F1> <0632>
<01F2> <0631>
<01F3> <0635>
<01F4> <062E>
<01F5> <062D>
<01F6> <062C>
<01F7> <0646>
<01F8> <062A>
<01F9> <062B>
<01FA> <0649>
<01FB> <064A>
<01FC> <064A>
<01FD> <0628>
<01FE> <0646>
<01FF> <0633>
<0200> <0634>
<0202> <0631>
<0203> <064A>
<0204> <064A>
endbfchar
100 beginbfchar
<0205> <0646>
<0206> <064A>
<0207> <0628>
<0208> <0646>
<0209> <062A>
<020A> <0628>
<020B> <0646>
<020C> <062E>
<020D> <062C>
<020E> <062E>
<020F> <062D>
<0210> <062C>
<0211> <063A>
<0212> <0639>
<0213> <062E>
<0214> <062D>
<0215> <062C>
<0216> <062D>
<0218> <0633>
<0219> <0634>
<021A> <0633>
<021B> <0634>
<021C> <0636>
<021E> <0636>
<021F> <0635>
<0220> <064A>
<0221> <0628>
<0222> <0646>
<0223> <062A>
<0224> <062B>
<0225> <0626>
<0226> <064A>
<0227> <0628>
<0228> <0646>
<0229> <062A>
<022A> <0645>
<022B> <0628>
<022D> <062D>
<022E> <062C>
<022F> <0645>
<0230> <0643>
<0231> <0643>
<0232> <0644>
<0233> <0643>
<0234> <0644>
<0235> <0644>
<0236> <0644>
<0237> <0627>
<0238> <0643>
<0239> <0645>
<023A> <0627>
<023B> <0643>
<023C> <0643>
<023D> <0647>
<023E> <0630>
<023F> <062F>
<0240> <0644>
<0241> <0644>
<0242> <0647>
<0243> <0629>
<0244> <0630>
<0245> <062F>
<0246> <0639>
<0247> <0641>
<0248> <062E>
<0249> <062D>
<024A> <062C>
<024B> <0647>
<024C> <0645>
<024D> <0633>
<024E> <0634>
<024F> <0645>
<0250> <0645>
<0251> <0628>
<0252> <0646>
<0253> <0642>
<0254> <0641>
<0255> <0644>
<0256> <0647>
<0257> <0649>
<0258> <064A>
<0259> <0644>
<025A> <062A>
<025B> <062B>
<025C> <0645>
<025D> <064A>
<025E> <0628>
<025F> <0646>
<0260> <062A>
<0261> <064A>
<0262> <0628>
<0263> <0646>
<0264> <062A>
<0265> <062B>
<0266> <0647>
<0267> <0647>
<0268> <0644>
<0269> <0644>
<026A> <0644>
<026B> <0643>
endbfchar
13 beginbfchar
<026C> <0644>
<026D> <0643>
<026E> <0644>
<026F> <0644>
<0270> <0625>
<0272> <0645>
<0273> <0623064E>
<0274> <0644>
<0275> <0633>
<0277> <0647>
<0279> <062A>
<027A> <062C>
<027B> <0644>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{43540}
\GA{0028}{458}{0028}{[<0002>]TJ}
\GA{0029}{458}{0029}{[<0001>]TJ}
\GA{005B}{361}{005B}{[<0004>]TJ}
\GA{005D}{361}{005D}{[<0003>]TJ}
\GA{060C}{369}{060C}{[<0005>]TJ}
\GA{061B}{369}{061B}{[<0006>]TJ}
\GA{061F}{413}{061F}{[<0007>]TJ}
\GA{0622}{217}{0622}{[<0009>]TJ}
\GA{0622062D0627062F}{1502}{0622062D0627062F}{[<0014010F02140009>]TJ}
\GA{0622062E0631}{1095}{0622062E0631}{[<01EF01EC0009>]TJ}
\GA{0622062E06310647}{1464}{0622062E06310647}{[<002201EF01EC0009>]TJ}
\GA{0622064406270641}{1842}{0622064406270641}{[<001C018D018B0009>]TJ}
\GA{062206440647}{762}{062206440647}{[<024202400009>]TJ}
\GA{0623}{234}{0623}{[<000A>]TJ}
\GA{062306280648}{769}{062306280648}{[<0159011C000A>]TJ}
\GA{06230628064A}{968}{06230628064A}{[<02580251000A>]TJ}
\GA{0623062B0628062A}{1606}{0623062B0628062A}{[<011702270224000A>]TJ}
\GA{0623062C06320627}{1329}{0623062C06320627}{[<000D01EE01ED000A>]TJ}
\GA{0623062C063206270621}{1710}{0623062C063206270621}{[<0008000D01EE01ED000A>]TJ}
\GA{0623062D062F}{1311}{0623062D062F}{[<01270214000A>]TJ}
\GA{0623062D062F064706450627}{2207}{0623062D062F064706450627}{[<010F024C024B01270214000A>]TJ}
\GA{0623062D06330646}{2072}{0623062D06330646}{[<014201500130000A>]TJ}
\GA{0623062D0648062706440647}{1996}{0623062D0648062706440647}{[<02420240000D01590130000A>]TJ}
\GA{0623062D0648062C}{1895}{0623062D0648062C}{[<001201590130000A>]TJ}
\GA{0623062E06300627}{1528}{0623062E06300627}{[<000D01260213000A>]TJ}
\GA{0623062E063006460627}{1730}{0623062E063006460627}{[<010F011D01260213000A>]TJ}
\GA{0623062E0630064606270647}{2099}{0623062E0630064606270647}{[<0022010F011D01260213000A>]TJ}
\GA{0623062E06300646062706470627}{2411}{0623062E06300646062706470627}{[<010F0137010F011D01260213000A>]TJ}
\GA{0623062E06300647}{1680}{0623062E06300647}{[<002201260213000A>]TJ}
\GA{0623062E063006480627}{1928}{0623062E063006480627}{[<000D002301260213000A>]TJ}
\GA{0623062E06310649}{1876}{0623062E06310649}{[<002401EF01EC000A>]TJ}
\GA{0623062E064506270633}{2185}{0623062E064506270633}{[<0018010F024C0248000A>]TJ}
\GA{0623063006310639}{1623}{0623063006310639}{[<001B00160015000A>]TJ}
\GA{062306310627062F}{1300}{062306310627062F}{[<0014000D0016000A>]TJ}
\GA{06230631062806270639}{1675}{06230631062806270639}{[<001B010F011C>-83 <0016000A>]TJ}
\GA{0623063106280639}{1399}{0623063106280639}{[<0112011C>-83 <0016000A>]TJ}
\GA{06230631062806390629}{1651}{06230631062806390629}{[<01360116011C>-83 <0016000A>]TJ}
\GA{06230631062806390645062706260629}{2533}{06230631062806390645062706260629}{[<0136011A010F01410116011C>-83 <0016000A>]TJ}
\GA{06230631062F06460627}{1502}{06230631062F06460627}{[<010F011D00140016000A>]TJ}
\GA{06230631062F064606270647}{1871}{06230631062F064606270647}{[<0022010F011D00140016000A>]TJ}
\GA{0623063106340645064A062F0633}{3038}{0623063106340645064A062F0633}{[<0018012701210250024E0016000A>]TJ}
\GA{06230631064206270645}{1609}{06230631064206270645}{[<0020010F01290016000A>]TJ}
\GA{062306310642062706450647}{1925}{062306310642062706450647}{[<01350140010F01290016000A>]TJ}
\GA{06230632064A062F}{1367}{06230632064A062F}{[<017D0179>-83 <0017000A>]TJ}
\GA{0623063306470644}{1682}{0623063306470644}{[<013C02670218000A>]TJ}
\GA{06230635062D06270628}{2252}{06230635062D06270628}{[<000E010F01F501F3000A>]TJ}
\GA{06230635063A0631}{1641}{06230635063A0631}{[<014501150149000A>]TJ}
\GA{062306350641062706310627}{2155}{062306350641062706310627}{[<000D0016010F012C0149000A>]TJ}
\GA{06230636064406270639}{2163}{06230636064406270639}{[<001B01D201D10148000A>]TJ}
\GA{062306360644062706390647}{2392}{062306360644062706390647}{[<0135021201D201D10148000A>]TJ}
\GA{0623063706460628062A}{2172}{0623063706460628062A}{[<0117022701230155000A>]TJ}
\GA{06230639062F0627062F}{1762}{06230639062F0627062F}{[<0014000D01270212000A>]TJ}
\GA{06230639063406270631}{1907}{06230639063406270631}{[<0016010F01510114000A>]TJ}
\GA{0623063906380645}{1784}{0623063906380645}{[<013F01560114000A>]TJ}
\GA{0623063906440645}{1107}{0623063906440645}{[<015C015B0212000A>]TJ}
\GA{0623063906440649}{1288}{0623063906440649}{[<018501840212000A>]TJ}
\GA{062306390646064A}{1439}{062306390646064A}{[<01FB01F70114000A>]TJ}
\GA{0623064206310628}{1798}{0623064206310628}{[<000E01450129000A>]TJ}
\GA{06230642063706270631}{1708}{06230642063706270631}{[<0016010F01570129000A>]TJ}
\GA{062306420644}{1173}{062306420644}{[<013C0129000A>]TJ}
\GA{0623064206480644}{1477}{0623064206480644}{[<001F01590129000A>]TJ}
\GA{06230643062B0631}{1442}{06230643062B0631}{[<01B801B6013A000A>]TJ}
\GA{06230644062D0642064606270647}{2085}{06230644062D0642064606270647}{[<0022010F0123012B01A10166000A>]TJ}
\GA{062306440641}{1414}{062306440641}{[<0128013D000A>]TJ}
\GA{0623064406410627}{1016}{0623064406410627}{[<010F012C013D000A>]TJ}
\GA{06230644064106270646}{1588}{06230644064106270646}{[<0021010F012C013D000A>]TJ}
\GA{0623064406480641}{1737}{0623064406480641}{[<001C0159013D000A>]TJ}
\GA{062306450627}{852}{062306450627}{[<010F0140000A>]TJ}
\GA{06230645062B06270644}{1699}{06230645062B06270644}{[<001F010F01250140000A>]TJ}
\GA{06230645062B062706440647}{1641}{06230645062B062706440647}{[<02420240010F01250140000A>]TJ}
\GA{06230646}{806}{06230646}{[<0021000A>]TJ}
\GA{062306460627}{653}{062306460627}{[<010F011D000A>]TJ}
\GA{062306460647}{803}{062306460647}{[<0135011D000A>]TJ}
\GA{06230648}{634}{06230648}{[<0023000A>]TJ}
\GA{062306480627062E06310647}{2098}{062306480627062E06310647}{[<002201EF01EC000D0023000A>]TJ}
\GA{062306480627062E063106470627}{2410}{062306480627062E063106470627}{[<010F013701EF01EC000D0023000A>]TJ}
\GA{06230648062706330637}{2170}{06230648062706330637}{[<0153014E000D0023000A>]TJ}
\GA{062306480631062F}{1483}{062306480631062F}{[<001400160023000A>]TJ}
\GA{062306480631062F06460627}{1902}{062306480631062F06460627}{[<010F011D001400160023000A>]TJ}
\GA{062306480644}{1237}{062306480644}{[<001F0023000A>]TJ}
\GA{0623064806440627}{1276}{0623064806440627}{[<018D018B0023000A>]TJ}
\GA{0623064A}{998}{0623064A}{[<0025000A>]TJ}
\GA{0623064A0629}{803}{0623064A0629}{[<0136011B000A>]TJ}
\GA{0623064A06360627}{1375}{0623064A06360627}{[<010F014A011B000A>]TJ}
\GA{0623064A064706450627}{1457}{0623064A064706450627}{[<010F01410266025D000A>]TJ}
\GA{0623064E}{234}{0623064E}{1 0 0 1 113 -17 Tm<0273>Tj 1 0 0 1 0 0 Tm<000A>Tj}
\GA{0623064E0632064C}{633}{0623064E0632064C}{1 0 0 1 -54 0 Tm<0027>Tj 1 0 0 1 0 0 Tm<0017>Tj 1 0 0 1 512 -17 Tm<0273>Tj 1 0 0 1 399 0 Tm<000A>Tj}
\GA{0625062B06280627062A}{1855}{0625062B06280627062A}{[<0010010F019601E1000C>]TJ}
\GA{062506300627}{884}{062506300627}{[<000D0015000C>]TJ}
\GA{0625063206270621}{1214}{0625063206270621}{[<0008000D0017000C>]TJ}
\GA{0625063506280639}{1652}{0625063506280639}{[<011201220149000C>]TJ}
\GA{06250635062806390627}{1754}{06250635062806390627}{[<010F011601220149000C>]TJ}
\GA{06250639064506270644}{1755}{06250639064506270644}{[<001F010F024C0246000C>]TJ}
\GA{062506440627}{859}{062506440627}{[<018D018B000C>]TJ}
\GA{062506440649}{935}{062506440649}{[<02570255000C>]TJ}
\GA{06250644064A06470627}{1079}{06250644064A06470627}{[<010F02660261013D000C>]TJ}
\GA{062506450627}{835}{062506450627}{[<010F0140000C>]TJ}
\GA{06250646}{789}{06250646}{[<0021000C>]TJ}
\GA{062506460647}{786}{062506460647}{[<0135011D000C>]TJ}
\GA{06250647064506270644}{1716}{06250647064506270644}{[<001F010F024C024B000C>]TJ}
\GA{0625064A06310627062F0647}{1811}{0625064A06310627062F0647}{[<00220014000D0163015E>-83 <000C>]TJ}
\GA{0627}{217}{0627}{[<000D>]TJ}
\GA{0627062A06410642}{1392}{0627062A06410642}{[<0143012C011E000D>]TJ}
\GA{0627062B064606270646}{1501}{0627062B064606270646}{[<0021010F019701E1000D>]TJ}
\GA{0627062B0646064A}{1234}{0627062B0646064A}{[<01830181017F000D>]TJ}
\GA{0627062B0646064A0646}{1460}{0627062B0646064A0646}{[<01EB01E9019701E1000D>]TJ}
\GA{0627062B06520646064E062706460650}{1501}{0627062B06520646064E062706460650}{[-32 <002B>32 <0021010F>149 <0029>-149 <0197>60 <002D>-60 <01E1000D>]TJ}
\GA{0627062D062A064A06270637}{2381}{0627062D062A064A06270637}{[<001A010F012101240130000D>]TJ}
\GA{0627062E062A06440641062A}{2574}{0627062E062A06440641062A}{[<0117012C013E0124012F000D>]TJ}
\GA{06270633062A0626064606270641}{2729}{06270633062A0626064606270641}{[<001C010F012301200229014E000D>]TJ}
\GA{06270633062A062E06310627062C}{2860}{06270633062A062E06310627062C}{[<0012000D014501320124014E000D>]TJ}
\GA{06270633062A062E06310627062C0647}{3184}{06270633062A062E06310627062C0647}{[<01350215000D014501320124014E000D>]TJ}
\GA{06270633062A062E0631062C}{2643}{06270633062A062E0631062C}{[<0012014501320124014E000D>]TJ}
\GA{06270633062A062E0631062C06460627}{3110}{06270633062A062E0631062C06460627}{[<010F01230131014501320124014E000D>]TJ}
\GA{06270633062A062E0631062C064606270647}{3479}{06270633062A062E0631062C064606270647}{[<0022010F01230131014501320124014E000D>]TJ}
\GA{06270633062A063906450627064406470627}{2781}{06270633062A063906450627064406470627}{[<010F01BC01BB010F014101160124014E000D>]TJ}
\GA{06270633062A064606280637064606270647}{2910}{06270633062A064606280637064606270647}{[<0022010F01230157012201230229014E000D>]TJ}
\GA{062706330645}{1126}{062706330645}{[<022A0218000D>]TJ}
\GA{062706330652062A}{1668}{062706330652062A}{[<0117>-135 <002D>135 <014E000D>]TJ}
\GA{0627063906440645}{1090}{0627063906440645}{[<015C015B0212000D>]TJ}
\GA{062706440622062D0627062F}{2144}{062706440622062D0627062F}{[<0014010F0214018F018B000D>]TJ}
\GA{062706440622062E0631}{1737}{062706440622062E0631}{[<01EF01EC018F018B000D>]TJ}
\GA{062706440623062C063206270621}{2335}{062706440623062C063206270621}{[<0008000D01EE01ED018E018B000D>]TJ}
\GA{062706440623062E064A0631}{2014}{062706440623062E064A0631}{[<01B801B20213018E018B000D>]TJ}
\GA{06270644062306310636}{2470}{06270644062306310636}{[<00190016018E018B000D>]TJ}
\GA{0627064406230631064206270645}{2234}{0627064406230631064206270645}{[<0020010F01290016018E018B000D>]TJ}
\GA{0627064406230635062D}{1812}{0627064406230635062D}{1 0 0 1 0 0 Tm<020F>Tj 1 0 0 1 104 -2 Tm<0173>Tj 1 0 0 1 953 0 Tm<018E>Tj 1 0 0 1 1293 0 Tm<018B>Tj 1 0 0 1 1595 0 Tm<000D>Tj}
\GA{0627064406230635063A0631}{2266}{0627064406230635063A0631}{[<014501150149018E018B000D>]TJ}
\GA{0627064406230635064106270631}{2563}{0627064406230635064106270631}{[<0016010F012C0149018E018B000D>]TJ}
\GA{062706440623063506480644}{2505}{062706440623063506480644}{[<001F01590149018E018B000D>]TJ}
\GA{0627064406230636064406270639}{2788}{0627064406230636064406270639}{[<001B01D201D10148018E018B000D>]TJ}
\GA{062706440623063706480644}{2374}{062706440623063706480644}{[<001F01590155018E018B000D>]TJ}
\GA{0627064406230639062F0627062F}{2387}{0627064406230639062F0627062F}{[<0014000D01270212018E018B000D>]TJ}
\GA{0627064406230639063406270631}{2532}{0627064406230639063406270631}{[<0016010F01510114018E018B000D>]TJ}
\GA{0627064406230639064506270644}{2397}{0627064406230639064506270644}{[<001F010F024C0246018E018B000D>]TJ}
\GA{06270644062306390645062F0629}{2405}{06270644062306390645062F0629}{[<000F0127024C0246018E018B000D>]TJ}
\GA{06270644062306420644}{1798}{06270644062306420644}{[<013C0129018E018B000D>]TJ}
\GA{0627064406230643062B0631}{2067}{0627064406230643062B0631}{[<01B801B6013A018E018B000D>]TJ}
\GA{062706440623064406480641}{2362}{062706440623064406480641}{[<001C0159013D018E018B000D>]TJ}
\GA{0627064406230648062A06270631}{2077}{0627064406230648062A06270631}{[<0016010F011E0023018E018B000D>]TJ}
\GA{06270644062306480644}{1862}{06270644062306480644}{[<001F0023018E018B000D>]TJ}
\GA{062706440623064806440649}{1977}{062706440623064806440649}{[<025702550023018E018B000D>]TJ}
\GA{062706440627062B0646064A0646}{2102}{062706440627062B0646064A0646}{[<01EB01E9019701E1018D018B000D>]TJ}
\GA{06270644062806270628}{1791}{06270644062806270628}{[<000E010F0122013D000D>]TJ}
\GA{06270644062806270642064A}{1578}{06270644062806270642064A}{[<02580253010F0122013D000D>]TJ}
\GA{06270644062806270642064A0629}{1783}{06270644062806270642064A0629}{[<013601210129010F0122013D000D>]TJ}
\GA{062706440628062A0629}{1259}{062706440628062A0629}{[<013601240122013D000D>]TJ}
\GA{0627064406280631063006480646}{2363}{0627064406280631063006480646}{[<00210023001501B801B3013D000D>]TJ}
\GA{06270644062806310648062C}{2002}{06270644062806310648062C}{[<0012002301B801B3013D000D>]TJ}
\GA{0627064406280639062F}{1473}{0627064406280639062F}{[<012701160122013D000D>]TJ}
\GA{06270644062806480632062C06270646064A}{2949}{06270644062806480632062C06270646064A}{[<02580252010F0215001701590122013D000D>]TJ}
\GA{062706440628064A063106480646064A}{2319}{062706440628064A063106480646064A}{[<02580252002301B801B20122013D000D>]TJ}
\GA{062706440628064A0648062A}{2151}{062706440628064A0648062A}{[<0010015901210122013D000D>]TJ}
\GA{06270644062A062706330639}{1926}{06270644062A062706330639}{[<0112014E010F0124013D000D>]TJ}
\GA{06270644062A0627063306390629}{2178}{06270644062A0627063306390629}{[<01360116014E010F0124013D000D>]TJ}
\GA{06270644062A06270644064A}{1583}{06270644062A06270644064A}{[<02580255010F0124013D000D>]TJ}
\GA{06270644062A062D06410629}{2003}{06270644062A062D06410629}{[<0136012C01330124013D000D>]TJ}
\GA{06270644062A062F0642064A0642}{2253}{06270644062A062F0642064A0642}{[<01430121012901270124013D000D>]TJ}
\GA{06270644062A063306390629}{1949}{06270644062A063306390629}{[<0136011601500229013D000D>]TJ}
\GA{06270644062A0641062706360644}{2585}{06270644062A0641062706360644}{[<013C0148010F012C0124013D000D>]TJ}
\GA{06270644062A064106270648062A}{2569}{06270644062A064106270648062A}{[<00100023010F012C0124013D000D>]TJ}
\GA{06270644062A0648062706330639}{2259}{06270644062A0648062706330639}{[<0112014E000D01590124013D000D>]TJ}
\GA{06270644062A064A}{1120}{06270644062A064A}{[<01FB01F8013D000D>]TJ}
\GA{06270644062B06270644062B}{1923}{06270644062B06270644062B}{[<0118013D010F0125013D000D>]TJ}
\GA{06270644062B06270644062B0629}{1663}{06270644062B06270644062B0629}{[<01360125013D010F0125013D000D>]TJ}
\GA{06270644062B062706450646}{1869}{06270644062B062706450646}{[<01420140010F0125013D000D>]TJ}
\GA{06270644062B0627064506460629}{1877}{06270644062B0627064506460629}{[<013601230140010F0125013D000D>]TJ}
\GA{06270644062B06270646064A}{1599}{06270644062B06270646064A}{[<02580252010F0125013D000D>]TJ}
\GA{06270644062B06270646064A0629}{1686}{06270644062B06270646064A0629}{[<0136019501DF010F0125013D000D>]TJ}
\GA{06270644062B0644062B064A0646}{1837}{06270644062B0644062B064A0646}{[<01EB01E90125013E0125013D000D>]TJ}
\GA{06270644062B064806270628062A}{2217}{06270644062B064806270628062A}{[<01E201DE000D01590125013D000D>]TJ}
\GA{06270644062B064806270644062B}{2256}{06270644062B064806270644062B}{[<0118013D000D01590125013D000D>]TJ}
\GA{06270644062B0648062706450646}{2202}{06270644062B0648062706450646}{[<01420140000D01590125013D000D>]TJ}
\GA{06270644062B064806270646064A}{1932}{06270644062B064806270646064A}{[<02580252000D01590125013D000D>]TJ}
\GA{06270644062C06280631}{1489}{06270644062C06280631}{[<01B801B3027A01A20166000D>]TJ}
\GA{06270644062C062F06480644}{2322}{06270644062C062F06480644}{[<001F0023012701A20166000D>]TJ}
\GA{06270644062C06300631}{1718}{06270644062C06300631}{[<0016012601A20166000D>]TJ}
\GA{06270644062C06320621}{1572}{06270644062C06320621}{[<0008014401A20166000D>]TJ}
\GA{06270644062C06320626064A0646}{2141}{06270644062C06320626064A0646}{[<01EB01E9011A014401A20166000D>]TJ}
\GA{06270644062C06450644}{1509}{06270644062C06450644}{[<013C019401930190000D>]TJ}
\GA{06270644062C0645064A0639}{1602}{06270644062C0645064A0639}{[<01120121019401930190000D>]TJ}
\GA{06270644062C0647062A064A0646}{2242}{06270644062C0647062A064A0646}{[<01EB01E90124013801A20166000D>]TJ}
\GA{06270644062C064A0628}{1975}{06270644062C064A0628}{[<0119012101A20166000D>]TJ}
\GA{06270644062D0627062F064A}{2291}{06270644062D0627062F064A}{[<00250014010F01A10166000D>]TJ}
\GA{06270644062D0627062F064A0629}{2096}{06270644062D0627062F064A0629}{[<0136011B0014010F01A10166000D>]TJ}
\GA{06270644062D06270634064A0629}{2268}{06270644062D06270634064A0629}{[<01360121014F010F01A10166000D>]TJ}
\GA{06270644062D062706350644}{2419}{06270644062D062706350644}{[<013C0149010F01A10166000D>]TJ}
\GA{06270644062D0627063506440629}{2366}{06270644062D0627063506440629}{[<024302410149010F01A10166000D>]TJ}
\GA{06270644062D063306270628}{2571}{06270644062D063306270628}{[<000E010F015001A10166000D>]TJ}
\GA{06270644062D0642}{1455}{06270644062D0642}{[<014301A10166000D>]TJ}
\GA{06270644062D0642064A06420649}{2372}{06270644062D0642064A06420649}{[<016901670121012B01A10166000D>]TJ}
\GA{06270644062D0642064A0642064A}{2372}{06270644062D0642064A0642064A}{[<016A01670121012B01A10166000D>]TJ}
\GA{06270644062D0645062F}{1336}{06270644062D0645062F}{[<0127019401920190000D>]TJ}
\GA{06270644062E0627062A06450629}{1894}{06270644062E0627062A06450629}{[<013601C601C4010F01A00166000D>]TJ}
\GA{06270644062E06270631062C}{2137}{06270644062E06270631062C}{[<00120016010F01A00166000D>]TJ}
\GA{06270644062E06270644064A0629}{1875}{06270644062E06270644064A0629}{[<01360121013D010F01A00166000D>]TJ}
\GA{06270644062E062706450633}{2545}{06270644062E062706450633}{[<014C0140010F01A00166000D>]TJ}
\GA{06270644062E0627064506330629}{2413}{06270644062E0627064506330629}{[<013601500140010F01A00166000D>]TJ}
\GA{06270644062E0637}{1599}{06270644062E0637}{[<015301A00166000D>]TJ}
\GA{06270644062E0637064A0646}{2159}{06270644062E0637064A0646}{[<01EB01E9015701A00166000D>]TJ}
\GA{06270644062E06450633}{1944}{06270644062E06450633}{[<014C019401910190000D>]TJ}
\GA{06270644062E0648062706450633}{2878}{06270644062E0648062706450633}{[<014C0140000D015901A00166000D>]TJ}
\GA{06270644062F0627062606310629}{2021}{06270644062F0627062606310629}{[<000F0163015D000D02450240000D>]TJ}
\GA{06270644062F0627062E0644}{2313}{06270644062F0627062E0644}{[<013C0213000D02450240000D>]TJ}
\GA{06270644062F0631062C0629}{2230}{06270644062F0631062C0629}{[<01360215001602450240000D>]TJ}
\GA{06270644062F063906480649}{2432}{06270644062F063906480649}{[<00240159011402450240000D>]TJ}
\GA{06270644062F06410639}{1634}{06270644062F06410639}{[<0112012A02450240000D>]TJ}
\GA{06270644062F0642062706260642}{2167}{06270644062F0642062706260642}{[<0143011A010F012902450240000D>]TJ}
\GA{06270644062F0642064A06420629}{2142}{06270644062F0642064A06420629}{[<0136012B0121012902450240000D>]TJ}
\GA{06270644062F06480631}{1645}{06270644062F06480631}{[<0016002302450240000D>]TJ}
\GA{06270644062F064A0646}{1553}{06270644062F064A0646}{[<01A901A702450240000D>]TJ}
\GA{062706440630063106270639}{2002}{062706440630063106270639}{[<001B000D001602440240000D>]TJ}
\GA{062706440630064A}{1610}{062706440630064A}{[<002502440240000D>]TJ}
\GA{062706440631062706280639}{1625}{062706440631062706280639}{[<0112011C000D01F201F0000D>]TJ}
\GA{0627064406310627062806390629}{1877}{0627064406310627062806390629}{[<01360116011C000D01F201F0000D>]TJ}
\GA{06270644063106280639}{1491}{06270644063106280639}{[<0112011C>-83 <01F201F0000D>]TJ}
\GA{062706440631062D06450646}{2070}{062706440631062D06450646}{[<0142024C024901F201F0000D>]TJ}
\GA{062706440631062D064A0645}{1940}{062706440631062D064A0645}{[<01720170013001F201F0000D>]TJ}
\GA{0627064406310633062706440629}{2067}{0627064406310633062706440629}{[<02430240010F014E01F201F0000D>]TJ}
\GA{06270644063106420645}{1542}{06270644063106420645}{[<013F012901F201F0000D>]TJ}
\GA{062706440631064206480645}{1817}{062706440631064206480645}{[<00200159012901F201F0000D>]TJ}
\GA{0627064406310648062706280639}{2025}{0627064406310648062706280639}{[<0112011C000D002301F201F0000D>]TJ}
\GA{062706440631064A062D06270646}{2251}{062706440631064A062D06270646}{[<0021010F01F50206>-83 <01F201F0000D>]TJ}
\GA{06270644063206270626062F0629}{1962}{06270644063206270626062F0629}{[<000F017D0178000D01F101F0000D>]TJ}
\GA{062706440632064A0627062F0629}{2085}{062706440632064A0627062F0629}{[<000F0014010F011B>-122 <01F101F0000D>]TJ}
\GA{062706440632064A062C0627062A}{2605}{062706440632064A062C0627062A}{[<0010010F01F60206>-83 <01F101F0000D>]TJ}
\GA{062706440633062706280639}{1872}{062706440633062706280639}{[<0112011C010F0150013D000D>]TJ}
\GA{0627064406330627062806390629}{2124}{0627064406330627062806390629}{[<01360116011C010F0150013D000D>]TJ}
\GA{0627064406330627062806420629}{2136}{0627064406330627062806420629}{[<0136012B011C010F0150013D000D>]TJ}
\GA{0627064406330627062F0633}{2631}{0627064406330627062F0633}{[<00180014010F0150013D000D>]TJ}
\GA{0627064406330627062F06330629}{2586}{0627064406330627062F06330629}{[<0136014E0014010F0150013D000D>]TJ}
\GA{062706440633062806390629}{1949}{062706440633062806390629}{[<0136011601220150013D000D>]TJ}
\GA{062706440633062A064A0646064A0629}{2315}{062706440633062A064A0646064A0629}{[<013601210228012102290150013D000D>]TJ}
\GA{062706440633062F0633}{2423}{062706440633062F0633}{[<001801270150013D000D>]TJ}
\GA{06270644063306370631}{1854}{06270644063306370631}{[<014501570150013D000D>]TJ}
\GA{06270644063306470645}{1754}{06270644063306470645}{[<013F0267021A013D000D>]TJ}
\GA{0627064406330648062706280639}{2205}{0627064406330648062706280639}{[<0112011C000D01590150013D000D>]TJ}
\GA{06270644063306480627062F0633}{2964}{06270644063306480627062F0633}{[<00180014000D01590150013D000D>]TJ}
\GA{06270644063406270647064A0629}{2264}{06270644063406270647064A0629}{[<013601210137010F0151013D000D>]TJ}
\GA{06270644063406430644}{2091}{06270644063406430644}{[<023602330151013D000D>]TJ}
\GA{062706440635062D0627062D}{2538}{062706440635062D0627062D}{[<0013010F0216014B013D000D>]TJ}
\GA{0627064406350641}{2119}{0627064406350641}{[<0128014B013D000D>]TJ}
\GA{06270644063506410631}{1835}{06270644063506410631}{[<0145012C014B013D000D>]TJ}
\GA{0627064406350641063106270646}{2624}{0627064406350641063106270646}{[<0021000D0145012C014B013D000D>]TJ}
\GA{062706440635064806270628}{2602}{062706440635064806270628}{[<000E000D0159014B013D000D>]TJ}
\GA{06270644063606280637}{2109}{06270644063606280637}{[<01530122014A013D000D>]TJ}
\GA{06270644063606310628}{2381}{06270644063606310628}{[<000E0202021E013D000D>]TJ}
\GA{06270644063606440639}{1804}{06270644063606440639}{[<0112013E014A013D000D>]TJ}
\GA{062706440637062706470631064A0646}{2757}{062706440637062706470631064A0646}{[<01A901A7>-83 <01450137010F0157013D000D>]TJ}
\GA{0627064406370628064A0628}{2314}{0627064406370628064A0628}{[<0119022601220157013D000D>]TJ}
\GA{0627064406370631064A0642}{2205}{0627064406370631064A0642}{[<0143011B>-122 <01450157013D000D>]TJ}
\GA{062706440637064A0628064A0646}{2191}{062706440637064A0628064A0646}{[<01EB01E9012201210157013D000D>]TJ}
\GA{062706440638064406450627062A}{2567}{062706440638064406450627062A}{[<0010010F01D5>-1 <01D40156013D000D>]TJ}
\GA{062706440639062706310641}{2369}{062706440639062706310641}{[<001C0016010F0116013D000D>]TJ}
\GA{062706440639062706340631}{1884}{062706440639062706340631}{[<02020219010F0116013D000D>]TJ}
\GA{0627064406390627063406310629}{2253}{0627064406390627063406310629}{[<000F02020219010F0116013D000D>]TJ}
\GA{062706440639062706440645}{1428}{062706440639062706440645}{[<025C0259010F0116013D000D>]TJ}
\GA{062706440639062706440645064A0646}{2102}{062706440639062706440645064A0646}{[<01EB01E9018A0189010F0116013D000D>]TJ}
\GA{062706440639062F062F}{1679}{062706440639062F062F}{[<001401270116013D000D>]TJ}
\GA{062706440639063106480633}{2493}{062706440639063106480633}{[<0018002301450116013D000D>]TJ}
\GA{0627064406390632064A0632}{1659}{0627064406390632064A0632}{[<0162015E>-83 <01440116013D000D>]TJ}
\GA{062706440639063406310627062A}{2834}{062706440639063406310627062A}{[<0010000D0202021B0116013D000D>]TJ}
\GA{0627064406390634063106480646}{2663}{0627064406390634063106480646}{[<002100230202021B0116013D000D>]TJ}
\GA{06270644063906450644}{1865}{06270644063906450644}{[<013C01410116013D000D>]TJ}
\GA{06270644063A06440637}{1706}{06270644063A06440637}{[<0153013E0115013D000D>]TJ}
\GA{06270644064106310633062E}{1888}{06270644064106310633062E}{1 0 0 1 0 0 Tm<020E>Tj 1 0 0 1 104 2 Tm<01A5>Tj 1 0 0 1 775 0 Tm<0145>Tj 1 0 0 1 1118 0 Tm<012C>Tj 1 0 0 1 1496 0 Tm<013D>Tj 1 0 0 1 1671 0 Tm<000D>Tj}
\GA{06270644064106350644}{2136}{06270644064106350644}{[<013C014B012C013D000D>]TJ}
\GA{06270644064106350644064A0646}{2449}{06270644064106350644064A0646}{[<01EB01E9013E014B012C013D000D>]TJ}
\GA{06270644064106360644}{2136}{06270644064106360644}{[<013C014A012C013D000D>]TJ}
\GA{0627064406410646}{1385}{0627064406410646}{[<0142012C013D000D>]TJ}
\GA{06270644064206370631}{1664}{06270644064206370631}{[<01450157012B013D000D>]TJ}
\GA{062706440642064806270646064A0646}{2282}{062706440642064806270646064A0646}{[<01EB01E9011D000D0159012B013D000D>]TJ}
\GA{06270644064206480633}{2107}{06270644064206480633}{[<00180159012B013D000D>]TJ}
\GA{06270644064206480633064A0646}{2443}{06270644064206480633064A0646}{[<01EB01E9014E0159012B013D000D>]TJ}
\GA{06270644064206480645}{1567}{06270644064206480645}{[<00200159012B013D000D>]TJ}
\GA{0627064406420648064A}{1879}{0627064406420648064A}{[<00250159012B013D000D>]TJ}
\GA{062706440642064A06270633}{2235}{062706440642064A06270633}{[<0018010F0121012B013D000D>]TJ}
\GA{0627064406430627063406270646064A}{2639}{0627064406430627063406270646064A}{[<02580252010F014F02370233013D000D>]TJ}
\GA{06270644064306270634064A}{2182}{06270644064306270634064A}{[<0203021902370233013D000D>]TJ}
\GA{062706440643062A06270628}{2137}{062706440643062A06270628}{[<000E010F01E801E7013D000D>]TJ}
\GA{06270644064306330631}{2098}{06270644064306330631}{[<0202021A013B0274013D000D>]TJ}
\GA{062706440643063306480631}{2477}{062706440643063306480631}{[<001601590150013B0274013D000D>]TJ}
\GA{062706440643064406270645}{2035}{062706440643064406270645}{[<002001D202350233013D000D>]TJ}
\GA{062706440644063006270646}{1824}{062706440644063006270646}{[<0021000D0244026F0268000D>]TJ}
\GA{0627064406440630064A0646}{1742}{0627064406440630064A0646}{[<01A901A70244026F0268000D>]TJ}
\GA{0627064406440647}{954}{0627064406440647}{[<00B4027B00B2000D>]TJ}
\GA{0627064406450623062E06480630}{2311}{0627064406450623062E06480630}{[<00150159012F0110018A0189000D>]TJ}
\GA{06270644064506260627062A}{1971}{06270644064506260627062A}{[<0010010F0120018A0189000D>]TJ}
\GA{062706440645062A063306270648064A064A0646}{3085}{062706440645062A063306270648064A064A0646}{[<01EB01E9011B>-122 <0023010F01500229018A0189000D>]TJ}
\GA{062706440645062A063406270628064706270646}{2945}{062706440645062A063406270628064706270646}{[<0021010F0266025E010F01510229018A0189000D>]TJ}
\GA{062706440645062A0642062F0645}{2117}{062706440645062A0642062F0645}{[<00200127012B0124018A0189000D>]TJ}
\GA{062706440645062A0642062F0645064A0646}{2814}{062706440645062A0642062F0645064A0646}{[<01EB01E901400127012B0124018A0189000D>]TJ}
\GA{062706440645062B0644062B}{1896}{062706440645062B0644062B}{[<0118013E0125018A0189000D>]TJ}
\GA{062706440645062C063006480631}{2120}{062706440645062C063006480631}{[<00160023012601D001CD01CC000D>]TJ}
\GA{062706440645062C06330637064A}{2554}{062706440645062C06330637064A}{[<015A0157015001D001CD01CC000D>]TJ}
\GA{062706440645062C064506480639}{2198}{062706440645062C064506480639}{[<001B0159014101D001CD01CC000D>]TJ}
\GA{062706440645062C064706480644}{2188}{062706440645062C064706480644}{[<001F0159013801D001CD01CC000D>]TJ}
\GA{062706440645062D064A0637}{1845}{062706440645062D064A0637}{[<0153012101CF01CD01CC000D>]TJ}
\GA{062706440645062D064A06370627062A}{2800}{062706440645062D064A06370627062A}{[<0010010F0157012101CF01CD01CC000D>]TJ}
\GA{062706440645062D064A0637064A0629}{2268}{062706440645062D064A0637064A0629}{[<013601210157012101CF01CD01CC000D>]TJ}
\GA{062706440645062D064A0637064A0646}{2405}{062706440645062D064A0637064A0646}{[<01EB01E90157012101CF01CD01CC000D>]TJ}
\GA{062706440645062E062706450633}{2547}{062706440645062E062706450633}{[<014C0140010F01CE01CD01CC000D>]TJ}
\GA{062706440645062E06450633}{2392}{062706440645062E06450633}{[<014C014101CE01CD01CC000D>]TJ}
\GA{0627064406450630064306480631}{2251}{0627064406450630064306480631}{[<00160159013A>195 <0126018A0189000D>]TJ}
\GA{06270644064506300643064806310629}{2620}{06270644064506300643064806310629}{[<000F00160159013A>195 <0126018A0189000D>]TJ}
\GA{0627064406450630064306480631064A0646}{3041}{0627064406450630064306480631064A0646}{[<01A901A7>-83 <00160159013A>195 <0126018A0189000D>]TJ}
\GA{06270644064506310627062A0628}{2223}{06270644064506310627062A0628}{[<01E301E0000D0145018A0189000D>]TJ}
\GA{062706440645063106280639}{1681}{062706440645063106280639}{[<0112011C>-83 <0145018A0189000D>]TJ}
\GA{062706440645063106280639064A0646}{2314}{062706440645063106280639064A0646}{[<01EB01E90116011C>-83 <0145018A0189000D>]TJ}
\GA{0627064406450631062A06280629}{1781}{0627064406450631062A06280629}{[<0136019601E00145018A0189000D>]TJ}
\GA{0627064406450631064106480639}{2095}{0627064406450631064106480639}{[<001B0159012A0145018A0189000D>]TJ}
\GA{062706440645063106430628}{2311}{062706440645063106430628}{[<0119013A>146 <0145018A0189000D>]TJ}
\GA{062706440645063106430632064A0629}{2156}{062706440645063106430632064A0629}{[<0136011B>-122 <01C901C8>293 <0145018A0189000D>]TJ}
\GA{06270644064506330627062D0627062A}{3130}{06270644064506330627062D0627062A}{[<0010010F0214010F0150018A0189000D>]TJ}
\GA{06270644064506330627062D0629}{2354}{06270644064506330627062D0629}{[<01360214010F0150018A0189000D>]TJ}
\GA{0627064406450633062A062E0631062C}{2998}{0627064406450633062A062E0631062C}{[<00120145013201240150018A0189000D>]TJ}
\GA{0627064406450633062F0633}{2603}{0627064406450633062F0633}{[<001801270150018A0189000D>]TJ}
\GA{062706440645063306390648062F064A}{3065}{062706440645063306390648062F064A}{[<00250014015901160150018A0189000D>]TJ}
\GA{0627064406450634062706280647}{1938}{0627064406450634062706280647}{[<0135011C010F0151018A0189000D>]TJ}
\GA{0627064406450634062A06310643}{2346}{0627064406450634062A06310643}{[<001E01B801B50151018A0189000D>]TJ}
\GA{0627064406450634064706480631}{2156}{0627064406450634064706480631}{[<001601590267021B018A0189000D>]TJ}
\GA{0627064406450635063706410649}{2747}{0627064406450635063706410649}{[<016901680157014B018A0189000D>]TJ}
\GA{0627064406450636063106480628}{2961}{0627064406450636063106480628}{[<000E00230202021E018A0189000D>]TJ}
\GA{062706440645063606440639}{1984}{062706440645063606440639}{[<0112013E014A018A0189000D>]TJ}
\GA{062706440645063606440639064A0646}{2617}{062706440645063606440639064A0646}{[<01EB01E90116013E014A018A0189000D>]TJ}
\GA{0627064406450637064406480628}{2622}{0627064406450637064406480628}{[<000E016501640157018A0189000D>]TJ}
\GA{06270644064506370644064806280629}{2348}{06270644064506370644064806280629}{[<0136011C>-83 <016501640157018A0189000D>]TJ}
\GA{062706440645063906340631}{1871}{062706440645063906340631}{[<0202021B0116018A0189000D>]TJ}
\GA{062706440645063906380645}{2011}{062706440645063906380645}{[<013F01560116018A0189000D>]TJ}
\GA{06270644064506390644064806450629}{2279}{06270644064506390644064806450629}{[<01360140016501640116018A0189000D>]TJ}
\GA{06270644064506420627062F064A0631}{2104}{06270644064506420627062F064A0631}{[<0163015E0014010F012B018A0189000D>]TJ}
\GA{0627064406450642062706440629}{1724}{0627064406450642062706440629}{[<02430240010F012B018A0189000D>]TJ}
\GA{0627064406450642062F06270631}{2037}{0627064406450642062F06270631}{[<0016000D0127012B018A0189000D>]TJ}
\GA{0627064406450642062F06270631064A0646}{2827}{0627064406450642062F06270631064A0646}{[<01A901A7>-83 <0016000D0127012B018A0189000D>]TJ}
\GA{0627064406450642062F0645}{1873}{0627064406450642062F0645}{[<00200127012B018A0189000D>]TJ}
\GA{0627064406450642064A06270633}{2415}{0627064406450642064A06270633}{[<0018010F0121012B018A0189000D>]TJ}
\GA{062706440645064406420628}{2030}{062706440645064406420628}{[<0119012B013E018A0189000D>]TJ}
\GA{0627064406450648063606480639}{2500}{0627064406450648063606480639}{[<001B015901480159018A0189000D>]TJ}
\GA{062706440645064A063206270646}{1910}{062706440645064A063206270646}{[<0021000D01B701B2018A0189000D>]TJ}
\GA{062706440646062706420644064A0646}{2117}{062706440646062706420644064A0646}{[<01EB01E9013E0129010F0123013D000D>]TJ}
\GA{062706440646062C06480645}{2043}{062706440646062C06480645}{[<0020015901340123013D000D>]TJ}
\GA{062706440646063306280629}{1827}{062706440646063306280629}{[<0136012201500228013D000D>]TJ}
\GA{06270644064606480631}{1380}{06270644064606480631}{[<001601590123013D000D>]TJ}
\GA{0627064406470627062F064A}{2125}{0627064406470627062F064A}{[<00250014010F01BC01BB000D>]TJ}
\GA{062706440647062C0631064A0629}{2326}{062706440647062C0631064A0629}{[<0136011B>-122 <0145013401BC01BB000D>]TJ}
\GA{062706440647062F0627064A0629}{1939}{062706440647062F0627064A0629}{[<0136011B000D012701BC01BB000D>]TJ}
\GA{0627064406470646062F064A}{2161}{0627064406470646062F064A}{[<00250127012301BC01BB000D>]TJ}
\GA{0627064406470646062F064A0629}{1966}{0627064406470646062F064A0629}{[<0136011B0127012301BC01BB000D>]TJ}
\GA{0627064406480627062D062F}{2031}{0627064406480627062D062F}{[<01270214000D0159013D000D>]TJ}
\GA{062706440648062A0631}{1346}{062706440648062A0631}{[<016301610159013D000D>]TJ}
\GA{062706440648062C0647}{1722}{062706440648062C0647}{[<013502150159013D000D>]TJ}
\GA{06270644064806330637}{2056}{06270644064806330637}{[<0153014E0159013D000D>]TJ}
\GA{062706440648064106270621}{1642}{062706440648064106270621}{[<0008010F012A0159013D000D>]TJ}
\GA{062706440648064206480641}{2360}{062706440648064206480641}{[<001C015901290159013D000D>]TJ}
\GA{062706440648064406270621}{1760}{062706440648064406270621}{[<0008018D018B0159013D000D>]TJ}
\GA{062706440648064706270628}{2344}{062706440648064706270628}{[<000E010F01370159013D000D>]TJ}
\GA{06270644064A063306270631}{1832}{06270644064A063306270631}{[<0016010F01500226013D000D>]TJ}
\GA{06270644064A0645064A0646}{1480}{06270644064A0645064A0646}{[<01EB01E9017701750174000D>]TJ}
\GA{0627064406520642064F0637065206310650}{1664}{0627064406520642064F0637065206310650}{[17 <002B>-17 <0145>-62 <002D>62 <0157>58 <002A>-58 <012B>143 <002D>-143 <013D000D>]TJ}
\GA{06270645062A062D06270646}{2185}{06270645062A062D06270646}{[<0021010F021601240140000D>]TJ}
\GA{06270645062A062D062706460627}{2032}{06270645062A062D062706460627}{[<010F011D010F021601240140000D>]TJ}
\GA{06270645062A062D062706460647}{2182}{06270645062A062D062706460647}{[<0135011D010F021601240140000D>]TJ}
\GA{06270646062D063706270637}{2431}{06270646062D063706270637}{[<001A010F015701F50208000D>]TJ}
\GA{06270646062D0637062706370647}{2585}{06270646062D0637062706370647}{[<01350155010F015701F50208000D>]TJ}
\GA{0627064F0648}{617}{0627064F0648}{1 0 0 1 0 0 Tm<0023>Tj 1 0 0 1 220 -44 Tm<002A>Tj 1 0 0 1 400 0 Tm<000D>Tj}
\GA{0628}{926}{0628}{[<000E>]TJ}
\GA{062806230631062806390629}{1896}{062806230631062806390629}{[<01360116011C>-83 <00160110011C>]TJ}
\GA{062806230631064206270645}{1854}{062806230631064206270645}{[<0020010F012900160110011C>]TJ}
\GA{0628062306420644}{1418}{0628062306420644}{[<013C01290110011C>]TJ}
\GA{0628062306440641}{1659}{0628062306440641}{[<0128013D0110011C>]TJ}
\GA{062806230646}{1051}{062806230646}{[<00210110011C>]TJ}
\GA{0628062306460647}{1048}{0628062306460647}{[<0135011D0110011C>]TJ}
\GA{06280625063206270621}{1511}{06280625063206270621}{[<0008000D0017010E022B>]TJ}
\GA{06280627062B0646062A064A}{1636}{06280627062B0646062A064A}{[<01FB01F802280224010F011C>]TJ}
\GA{06280627062B0646062A064A0646}{1912}{06280627062B0646062A064A0646}{[<01EB01E9012402280224010F011C>]TJ}
\GA{06280627062B0646064A0646}{1662}{06280627062B0646064A0646}{[<01EB01E9019701E1010F011C>]TJ}
\GA{062806270633062A0628062706460629}{2273}{062806270633062A0628062706460629}{[<0136011D010F01220229014E010F011C>]TJ}
\GA{062806270642064A}{1132}{062806270642064A}{[<02580253010F011C>]TJ}
\GA{0628062706440623062C063206270621}{2537}{0628062706440623062C063206270621}{[<0008000D01EE01ED018E018B010F011C>]TJ}
\GA{06280627064406230639063406270631}{2734}{06280627064406230639063406270631}{[<0016010F01510114018E018B010F011C>]TJ}
\GA{062806270644062306480644}{2064}{062806270644062306480644}{[<001F0023018E018B010F011C>]TJ}
\GA{0628062706440623064A06450646}{2114}{0628062706440623064A06450646}{[<014201C601C1018E018B010F011C>]TJ}
\GA{062806270644062C062F06480644064A0646}{2856}{062806270644062C062F06480644064A0646}{[<01EB01E9013D0023012701A20166010F011C>]TJ}
\GA{062806270644062D064506310629}{1779}{062806270644062D064506310629}{[<000F0145019401920190010F011C>]TJ}
\GA{0628062706440630063106270639}{2204}{0628062706440630063106270639}{[<001B000D001602440240010F011C>]TJ}
\GA{0628062706440631064206480645}{2019}{0628062706440631064206480645}{[<00200159012901F201F0010F011C>]TJ}
\GA{062806270644063406430644}{2293}{062806270644063406430644}{[<023602330151013D010F011C>]TJ}
\GA{062806270644063506410629}{2073}{062806270644063506410629}{[<0136012C014B013D010F011C>]TJ}
\GA{0628062706440641}{1599}{0628062706440641}{[<0128013D010F011C>]TJ}
\GA{0628062706440641063106270633062E}{2307}{0628062706440641063106270633062E}{1 0 0 1 0 0 Tm<020E>Tj 1 0 0 1 104 2 Tm<01A5>Tj 1 0 0 1 775 0 Tm<000D>Tj 1 0 0 1 992 0 Tm<0145>Tj 1 0 0 1 1335 0 Tm<012C>Tj 1 0 0 1 1713 0 Tm<013D>Tj 1 0 0 1 1888 0 Tm<010F>Tj 1 0 0 1 2117 0 Tm<011C>Tj}
\GA{06280627064406440647}{1156}{06280627064406440647}{[<00B4027B00B2010F011C>]TJ}
\GA{06280627064406450631062A06280629}{1983}{06280627064406450631062A06280629}{[<0136019601E00145018A0189010F011C>]TJ}
\GA{0628062A06270631064A062E}{1690}{0628062A06270631064A062E}{[<020E02040016010F019801DE>]TJ}
\GA{0628062A0627063306390629}{1957}{0628062A0627063306390629}{[<01360116014E010F019801DE>]TJ}
\GA{0628062A062D0635064A0644}{2288}{0628062A062D0635064A0644}{[<013C0121014B01D801D701D6>]TJ}
\GA{0628062A063306390629}{1790}{0628062A063306390629}{[<01360116015002290221>]TJ}
\GA{0628062A06440643}{1427}{0628062A06440643}{[<026D026C019801DE>]TJ}
\GA{0628062B06270644062B}{1702}{0628062B06270644062B}{[<0118013D010F019901DE>]TJ}
\GA{0628062B0627064506460629}{1656}{0628062B0627064506460629}{[<013601230140010F019901DE>]TJ}
\GA{0628062B06270646064A}{1378}{0628062B06270646064A}{[<02580252010F019901DE>]TJ}
\GA{0628062B06270646064A0629}{1465}{0628062B06270646064A0629}{[<0136019501DF010F019901DE>]TJ}
\GA{0628062B0644062B}{1495}{0628062B0644062B}{[<0118013E019901DE>]TJ}
\GA{0628062B0644062B0629}{1235}{0628062B0644062B0629}{[<01360125013E019901DE>]TJ}
\GA{0628062B064506270646064A0629}{1567}{0628062B064506270646064A0629}{[<0136019501DF010F01E601E501E4>]TJ}
\GA{0628062D063306270628}{2365}{0628062D063306270628}{[<000E010F015001F50207>]TJ}
\GA{0628062D064A062B}{1769}{0628062D064A062B}{[<0118012101F50207>]TJ}
\GA{0628062E06450633}{1858}{0628062E06450633}{[<014C024C020C020A>]TJ}
\GA{0628062E064506330629}{1726}{0628062E064506330629}{[<01360150024C020C020A>]TJ}
\GA{0628062E06450633064A}{1889}{0628062E06450633064A}{[<0203021A024C020C020A>]TJ}
\GA{0628063006440643}{1654}{0628063006440643}{[<026B0268017C017A>]TJ}
\GA{06280631}{475}{06280631}{[<0163015F>]TJ}
\GA{06280631064206480645}{1567}{06280631064206480645}{[<0020015901290163015F>]TJ}
\GA{06280631064706270646}{1728}{06280631064706270646}{[<0021010F01370163015F>]TJ}
\GA{062806310647062706460647}{1725}{062806310647062706460647}{[<0135011D010F01370163015F>]TJ}
\GA{0628063306280639}{1448}{0628063306280639}{[<0112012201B001AD>]TJ}
\GA{06280633062806390629}{1700}{06280633062806390629}{[<01360116012201B001AD>]TJ}
\GA{06280633062A}{1594}{06280633062A}{[<011701B001AD>]TJ}
\GA{06280633062A0629}{1334}{06280633062A0629}{[<0136012401B001AD>]TJ}
\GA{062806330645}{1075}{062806330645}{[<022A01FF01FD>]TJ}
\GA{06280634063906310629}{1789}{06280634063906310629}{[<000F0145011601B101AD>]TJ}
\GA{06280634064A0621}{1621}{06280634064A0621}{[<00080203020001FD>]TJ}
\GA{06280635062D064A062D}{2405}{06280635062D064A062D}{[<012D01210133014B011C>]TJ}
\GA{0628063506480631062A0647}{2225}{0628063506480631062A0647}{[<0135011E00160159014B011C>]TJ}
\GA{06280637}{941}{06280637}{[<0153011C>]TJ}
\GA{0628063706440645064A06480633}{2791}{0628063706440645064A06480633}{[<00180159012101D5>-1 <01D40157011C>]TJ}
\GA{06280639062F}{1027}{06280639062F}{[<01270116011C>]TJ}
\GA{06280639062F062F}{1477}{06280639062F062F}{[<001401270116011C>]TJ}
\GA{06280639062F0647}{1396}{06280639062F0647}{[<002201270116011C>]TJ}
\GA{06280639062F06470627}{1708}{06280639062F06470627}{[<010F013701270116011C>]TJ}
\GA{06280639062F064706450627}{1923}{06280639062F064706450627}{[<010F024C024B01270116011C>]TJ}
\GA{06280639063406310629}{1858}{06280639063406310629}{[<000F0202021B0116011C>]TJ}
\GA{0628063906340631064A0646}{2279}{0628063906340631064A0646}{[<01A901A7>-83 <0202021B0116011C>]TJ}
\GA{062806390636}{1737}{062806390636}{[<01460116011C>]TJ}
\GA{0628063906360627}{1507}{0628063906360627}{[<010F014A0116011C>]TJ}
\GA{0628063906480646}{1473}{0628063906480646}{[<002101590116011C>]TJ}
\GA{06280639064A06460647}{1423}{06280639064A06460647}{[<0135012301210116011C>]TJ}
\GA{0628063A064A0627062B}{1955}{0628063A064A0627062B}{[<0011010F01210115011C>]TJ}
\GA{0628064106310633062E}{1686}{0628064106310633062E}{1 0 0 1 0 0 Tm<020E>Tj 1 0 0 1 104 2 Tm<01A5>Tj 1 0 0 1 775 0 Tm<0145>Tj 1 0 0 1 1118 0 Tm<012C>Tj 1 0 0 1 1496 0 Tm<011C>Tj}
\GA{06280642062F0631}{1438}{06280642062F0631}{[<00160127012B011C>]TJ}
\GA{062806420649}{1092}{062806420649}{[<01690167011C>]TJ}
\GA{06280642064A}{1092}{06280642064A}{[<016A0167011C>]TJ}
\GA{06280642064A06270633}{2033}{06280642064A06270633}{[<0018010F0121012B011C>]TJ}
\GA{06280643062B064A0631}{1571}{06280643062B064A0631}{[<01B801B20125013B011C>]TJ}
\GA{062806430645}{883}{062806430645}{[<01AB>-1 <01AA011C>]TJ}
\GA{06280644}{834}{06280644}{[<013C011C>]TJ}
\GA{06280644063A}{880}{06280644063A}{[<0111013E011C>]TJ}
\GA{06280644063A064606270647}{1595}{06280644063A064606270647}{[<0022010F01230115013E011C>]TJ}
\GA{062806450627}{667}{062806450627}{[<010F01C601C2>]TJ}
\GA{06280645062B0644}{1326}{06280645062B0644}{[<013C012501C601C2>]TJ}
\GA{06280645062B06440647}{1273}{06280645062B06440647}{[<02420241012501C601C2>]TJ}
\GA{062806450631062A06280629}{1647}{062806450631062A06280629}{[<0136019601E0014501C601C2>]TJ}
\GA{062806450631062A0628062A064A0646}{2278}{062806450631062A0628062A064A0646}{[<01EB01E9012402270223014501C601C2>]TJ}
\GA{062806450642062F06270631}{1903}{062806450642062F06270631}{[<0016000D0127012B01C601C2>]TJ}
\GA{062806450646063206440629}{1532}{062806450646063206440629}{[<0243024001B701B401C601C2>]TJ}
\GA{06280646}{747}{06280646}{[<01A901A8>]TJ}
\GA{06280646063306280629}{1668}{06280646063306280629}{[<01360122015002280221>]TJ}
\GA{0628064606350641}{2142}{0628064606350641}{[<0128014B019701DE>]TJ}
\GA{06280647}{569}{06280647}{[<0135011C>]TJ}
\GA{062806470627}{760}{062806470627}{[<010F0266025E>]TJ}
\GA{0628064706300627}{1219}{0628064706300627}{[<000D01260266025E>]TJ}
\GA{062806480627062D062F}{1829}{062806480627062D062F}{[<01270214000D0159011C>]TJ}
\GA{062806480627062D062F0629}{2198}{062806480627062D062F0629}{[<000F01270214000D0159011C>]TJ}
\GA{0628064A062A}{1360}{0628064A062A}{[<011702260221>]TJ}
\GA{0628064A0646}{950}{0628064A0646}{[<01EB01E9011C>]TJ}
\GA{0628064A06460627}{950}{0628064A06460627}{[<010F012302260221>]TJ}
\GA{0628064A06460647}{1100}{0628064A06460647}{[<0135012302260221>]TJ}
\GA{0628064A0646064706450627}{1627}{0628064A0646064706450627}{[<010F01410266026302260221>]TJ}
\GA{062806500647064E06410652062A}{1792}{062806500647064E06410652062A}{[<0117>-38 <002D>38 <012C>167 <0029>-167 <0266>11 <002B>-11 <025E>]TJ}
\GA{062A0627063306390629}{1732}{062A0627063306390629}{[<01360116014E010F011E>]TJ}
\GA{062A06270644064A}{1137}{062A06270644064A}{[<02580255010F011E>]TJ}
\GA{062A062706450629}{1187}{062A062706450629}{[<01360140010F011E>]TJ}
\GA{062A0628064A0646062A}{1864}{062A0628064A0646062A}{[<01170228012102270223>]TJ}
\GA{062A0628064A064A06460647}{1604}{062A0628064A064A06460647}{[<013501230226012102270223>]TJ}
\GA{062A062D062A}{1525}{062A062D062A}{[<011701F50209>]TJ}
\GA{062A062D062A0647}{1265}{062A062D062A0647}{[<0135012401F50209>]TJ}
\GA{062A062D06350644}{2008}{062A062D06350644}{[<013C014B01F50209>]TJ}
\GA{062A062D0642064A06420627}{1871}{062A062D0642064A06420627}{[<010F012B0121012B01F50209>]TJ}
\GA{062A062D0648064A0644}{1943}{062A062D0648064A0644}{[<013C011B>-122 <015901F50209>]TJ}
\GA{062A062E062A06440641}{2088}{062A062E062A06440641}{[<0128013E012401F40209>]TJ}
\GA{062A0631064306460627}{1260}{062A0631064306460627}{[<010F01870186>146 <01630161>]TJ}
\GA{062A06330639}{1204}{062A06330639}{[<011201B001AF>]TJ}
\GA{062A063306390629}{1456}{062A063306390629}{[<0136011601B001AF>]TJ}
\GA{062A063606270639064A0641}{2867}{062A063606270639064A0641}{[<012801210114010F014A011E>]TJ}
\GA{062A06360639064A0641}{2527}{062A06360639064A0641}{[<012801210116014A011E>]TJ}
\GA{062A0639062706440649}{1503}{062A0639062706440649}{[<02570255010F0116011E>]TJ}
\GA{062A064106270648062A}{2123}{062A064106270648062A}{[<00100023010F012C011E>]TJ}
\GA{062A06420631064A06280627}{1686}{062A06420631064A06280627}{[<010F019601DC>-83 <0145012B011E>]TJ}
\GA{062A06420631064A0628064A}{2011}{062A06420631064A0628064A}{[<01830180017E>-83 <0145012B011E>]TJ}
\GA{062A06420639}{1061}{062A06420639}{[<0112012B011E>]TJ}
\GA{062A064306480646}{1695}{062A064306480646}{[<00210159013B011E>]TJ}
\GA{062A06440643}{1202}{062A06440643}{[<026D026C011E>]TJ}
\GA{062A0644064A0647}{1010}{062A0644064A0647}{[<01350121013E011E>]TJ}
\GA{062A0645}{594}{062A0645}{[<025C025A>]TJ}
\GA{062A064506270645}{1119}{062A064506270645}{[<0020010F01C601C4>]TJ}
\GA{062A0645062706450647}{1435}{062A0645062706450647}{[<01350140010F01C601C4>]TJ}
\GA{062A06450627064506470627}{1423}{062A06450627064506470627}{[<010F02660272010F01C601C4>]TJ}
\GA{062A0645064A064A06320627}{1448}{062A0645064A064A06320627}{[<000D01B701B2012101C601C4>]TJ}
\GA{062A064606350641}{2214}{062A064606350641}{[<0128014B019701E0>]TJ}
\GA{062A06460635064A0641}{2458}{062A06460635064A0641}{[<01280121014B019701E0>]TJ}
\GA{062A0648062706330639}{1813}{062A0648062706330639}{[<0112014E000D0159011E>]TJ}
\GA{062A06480627063306390627}{1915}{062A06480627063306390627}{[<010F0116014E000D0159011E>]TJ}
\GA{062B06270644062B}{1477}{062B06270644062B}{[<0118013D010F011F>]TJ}
\GA{062B06270644062B0629}{1217}{062B06270644062B0629}{[<01360125013D010F011F>]TJ}
\GA{062B06270644062B06470627}{1281}{062B06270644062B06470627}{[<010F02660265013D010F011F>]TJ}
\GA{062B0627064506460629}{1431}{062B0627064506460629}{[<013601230140010F011F>]TJ}
\GA{062B06270646064A}{1153}{062B06270646064A}{[<02580252010F011F>]TJ}
\GA{062B06270646064A0629}{1240}{062B06270646064A0629}{[<0136019501DF010F011F>]TJ}
\GA{062B0644062B}{1270}{062B0644062B}{[<0118013E011F>]TJ}
\GA{062B0644062B0629}{1010}{062B0644062B0629}{[<01360125013E011F>]TJ}
\GA{062B0644062B0645062706260629}{1892}{062B0644062B0645062706260629}{[<0136011A010F01410125013E011F>]TJ}
\GA{062B0645}{594}{062B0645}{[<025C025B>]TJ}
\GA{062B064506270646}{1239}{062B064506270646}{[<0021010F01C601C5>]TJ}
\GA{062B0645062706460645062706260629}{1903}{062B0645062706460645062706260629}{[<0136011A010F01C601C3010F01C601C5>]TJ}
\GA{062B064506270646064A0629}{1488}{062B064506270646064A0629}{[<0136019501DF010F01C601C5>]TJ}
\GA{062B06480627}{752}{062B06480627}{[<000D0159011F>]TJ}
\GA{062B064806270644062B}{1810}{062B064806270644062B}{[<0118013D000D0159011F>]TJ}
\GA{062B0648062706450646}{1756}{062B0648062706450646}{[<01420140000D0159011F>]TJ}
\GA{062B06480627064506460627}{1614}{062B06480627064506460627}{[<010F01230140000D0159011F>]TJ}
\GA{062B064806270646064A}{1486}{062B064806270646064A}{[<02580252000D0159011F>]TJ}
\GA{062C}{661}{062C}{[<0012>]TJ}
\GA{062C062706390644}{1869}{062C062706390644}{[<013C0212010F0215>]TJ}
\GA{062C062706480632}{1634}{062C062706480632}{[<00170023010F0215>]TJ}
\GA{062C06270648063206460627}{2053}{062C06270648063206460627}{[<010F011D00170023010F0215>]TJ}
\GA{062C06280631}{1155}{062C06280631}{[<01B801B30215>]TJ}
\GA{062C062806310627}{1372}{062C062806310627}{[<000D01B801B30215>]TJ}
\GA{062C062F062706480644}{2297}{062C062F062706480644}{[<001F0023000D01270215>]TJ}
\GA{062C062F06480644}{2080}{062C062F06480644}{[<001F002301270215>]TJ}
\GA{062C06300631}{1476}{062C06300631}{[<001601260215>]TJ}
\GA{062C063006310647}{1845}{062C063006310647}{[<0022001601260215>]TJ}
\GA{062C063006480631}{1876}{062C063006480631}{[<0016002301260215>]TJ}
\GA{062C06320621}{1259}{062C06320621}{[<000801EE01ED>]TJ}
\GA{062C063206210627}{1476}{062C063206210627}{[<000D000801EE01ED>]TJ}
\GA{062C06320626064A0646}{1828}{062C06320626064A0646}{[<01EB01E9011A01EE01ED>]TJ}
\GA{062C0639064406460627}{1691}{062C0639064406460627}{[<010F0123013E01160131>]TJ}
\GA{062C06450634064A062F}{2013}{062C06450634064A062F}{[<012701210151024C024A>]TJ}
\GA{062C0645064A0639}{1467}{062C0645064A0639}{[<01120121024C024A>]TJ}
\GA{062C064A0628}{1782}{062C064A0628}{[<011901210131>]TJ}
\GA{062D}{661}{062D}{[<0013>]TJ}
\GA{062D0627062F064A0629}{1854}{062D0627062F064A0629}{[<0136011B0014010F0214>]TJ}
\GA{062D06270634064A0629}{2026}{062D06270634064A0629}{[<01360121014F010F0214>]TJ}
\GA{062D062706350644}{2177}{062D062706350644}{[<013C0149010F0214>]TJ}
\GA{062D062A0649}{1383}{062D062A0649}{[<01FA01F80130>]TJ}
\GA{062D06300641}{2060}{062D06300641}{[<001C01260214>]TJ}
\GA{062D063306270628}{2378}{062D063306270628}{[<000E010F01500130>]TJ}
\GA{062D0633062806460627}{1940}{062D0633062806460627}{[<010F0123022701500130>]TJ}
\GA{062D06330628064606270647}{2309}{062D06330628064606270647}{[<0022010F0123022701500130>]TJ}
\GA{062D063306280647}{1846}{062D063306280647}{[<0135012201500130>]TJ}
\GA{062D06350644}{2021}{062D06350644}{[<013C014B0130>]TJ}
\GA{062D06350644062A}{2457}{062D06350644062A}{[<0117013E014B0130>]TJ}
\GA{062D0635064406460627}{2047}{062D0635064406460627}{[<010F0123013E014B0130>]TJ}
\GA{062D06350644064606270647}{2416}{062D06350644064606270647}{[<0022010F0123013E014B0130>]TJ}
\GA{062D063506440647}{1968}{062D063506440647}{[<02420241014B0130>]TJ}
\GA{062D064A062B}{1782}{062D064A062B}{[<011801210130>]TJ}
\GA{062D064A064606260630}{1858}{062D064A064606260630}{[<01260120022801210130>]TJ}
\GA{062D064E0647064E062C0652}{1684}{062D064E0647064E062C0652}{[-160 <002D>160 <012E>76 <0029>-76 <0138>-27 <0029>27 <0130>]TJ}
\GA{062D064E0648064E06470652}{1369}{062D064E0648064E06470652}{[2 <002D>-2 <0022>125 <0029>-125 <0159>-27 <0029>27 <0130>]TJ}
\GA{062D064E064A0652062B064F}{1782}{062D064E064A0652062B064F}{[-183 <002A>183 <0118>99 <002D>-99 <0121>-27 <0029>27 <0130>]TJ}
\GA{062E062706440642}{1617}{062E062706440642}{[<0143013D010F0213>]TJ}
\GA{062E062706450633}{2303}{062E062706450633}{[<014C0140010F0213>]TJ}
\GA{062E0627064506330629}{2171}{062E0627064506330629}{[<013601500140010F0213>]TJ}
\GA{062E0631062C}{1539}{062E0631062C}{[<001201EF01EC>]TJ}
\GA{062E0637}{1406}{062E0637}{[<0153012F>]TJ}
\GA{062E063706280629}{1829}{062E063706280629}{[<013601220157012F>]TJ}
\GA{062E06440642}{1491}{062E06440642}{[<01A401A30213>]TJ}
\GA{062E06450633}{1809}{062E06450633}{[<014C024C0248>]TJ}
\GA{062E064506330629}{1677}{062E064506330629}{[<01360150024C0248>]TJ}
\GA{062E06450633064A}{1840}{062E06450633064A}{[<0203021A024C0248>]TJ}
\GA{062E0648062706450633}{2685}{062E0648062706450633}{[<014C0140000D0159012F>]TJ}
\GA{062F}{450}{062F}{[<0014>]TJ}
\GA{062F0627062606310629}{1625}{062F0627062606310629}{[<000F0163015D000D0014>]TJ}
\GA{062F0631062C0629}{1834}{062F0631062C0629}{[<0136021500160014>]TJ}
\GA{062F0633062A06480631}{2006}{062F0633062A06480631}{[<001601590124014E0014>]TJ}
\GA{062F0633062A064806310627}{2223}{062F0633062A064806310627}{[<000D001601590124014E0014>]TJ}
\GA{062F06420627}{974}{062F06420627}{[<010F01290014>]TJ}
\GA{062F0642062706260642}{1771}{062F0642062706260642}{[<0143011A010F01290014>]TJ}
\GA{062F06420629}{1124}{062F06420629}{[<013601290014>]TJ}
\GA{062F0642064A06420629}{1746}{062F0642064A06420629}{[<0136012B012101290014>]TJ}
\GA{062F064A062F0647}{1470}{062F064A062F0647}{[<0022017D01790014>]TJ}
\GA{062F064F0648}{850}{062F064F0648}{[<0023>73 <002A>-73 <0014>]TJ}
\GA{06300627062A}{1593}{06300627062A}{[<0010000D0015>]TJ}
\GA{0630063106270639}{1606}{0630063106270639}{[<001B000D00160015>]TJ}
\GA{06300631062706390627}{1685}{06300631062706390627}{[<010F0212000D00160015>]TJ}
\GA{06300631063906270646}{2040}{06300631063906270646}{[<0021010F021200160015>]TJ}
\GA{063006430631}{1000}{063006430631}{[<01CA01C8>293 <0015>]TJ}
\GA{06300643063106460627}{1419}{06300643063106460627}{[<010F011D01CA01C8>293 <0015>]TJ}
\GA{063006440643}{1453}{063006440643}{[<026B02680015>]TJ}
\GA{0630064A}{1214}{0630064A}{[<00250015>]TJ}
\GA{0631}{399}{0631}{[<0016>]TJ}
\GA{0631062406480633}{2191}{0631062406480633}{[<00180023000B0016>]TJ}
\GA{06310627}{616}{06310627}{[<000D0016>]TJ}
\GA{06310627062806390629}{1551}{06310627062806390629}{[<01360116011C000D0016>]TJ}
\GA{063106270628063906470627}{1791}{063106270628063906470627}{[<010F01380116011C000D0016>]TJ}
\GA{06310628}{1325}{06310628}{[<000E0016>]TJ}
\GA{063106280639}{1165}{063106280639}{[<0112011C>-83 <0016>]TJ}
\GA{063106410639064606270647}{1902}{063106410639064606270647}{[<0022010F01230116012A0016>]TJ}
\GA{063106420645}{1216}{063106420645}{[<013F01290016>]TJ}
\GA{0631064206480645}{1491}{0631064206480645}{[<0020015901290016>]TJ}
\GA{06310648062706280639}{1699}{06310648062706280639}{[<0112011C000D00230016>]TJ}
\GA{063106480627062806390627}{1801}{063106480627062806390627}{[<010F0116011C000D00230016>]TJ}
\GA{0632}{399}{0632}{[<0017>]TJ}
\GA{063206270626062F}{1267}{063206270626062F}{[<017D0178000D0017>]TJ}
\GA{063206270626062F0627}{1484}{063206270626062F0627}{[<000D017D0178000D0017>]TJ}
\GA{063206270648064A0629}{1707}{063206270648064A0629}{[<0136011B>-122 <0023000D0017>]TJ}
\GA{063206270648064A062A064A}{2116}{063206270648064A062A064A}{[<01830182017E>-83 <0023000D0017>]TJ}
\GA{0632062F06460627}{1268}{0632062F06460627}{[<010F011D00140017>]TJ}
\GA{0632062F064606270647}{1637}{0632062F064606270647}{[<0022010F011D00140017>]TJ}
\GA{06320650}{399}{06320650}{[13 <002B>-13 <0017>]TJ}
\GA{0633}{992}{0633}{[<0018>]TJ}
\GA{0633062706260631}{1386}{0633062706260631}{[<0163015D010F014E>]TJ}
\GA{06330627062806390629}{1732}{06330627062806390629}{[<01360116011C010F014E>]TJ}
\GA{06330627062F0633}{2239}{06330627062F0633}{[<00180014010F014E>]TJ}
\GA{06330627062F06330629}{2194}{06330627062F06330629}{[<0136014E0014010F014E>]TJ}
\GA{063306280639}{1305}{063306280639}{[<01120122014E>]TJ}
\GA{0633062806390629}{1557}{0633062806390629}{[<013601160122014E>]TJ}
\GA{0633062806390645062706260629}{2439}{0633062806390645062706260629}{[<0136011A010F014101160122014E>]TJ}
\GA{0633062806390647}{1557}{0633062806390647}{[<013501160122014E>]TJ}
\GA{06330628063906470627}{1797}{06330628063906470627}{[<010F013801160122014E>]TJ}
\GA{06330628063906480646}{2095}{06330628063906480646}{[<0021015901160122014E>]TJ}
\GA{063306280642}{1419}{063306280642}{[<01430122014E>]TJ}
\GA{0633062A}{1451}{0633062A}{[<0117014E>]TJ}
\GA{0633062A0629}{1191}{0633062A0629}{[<01360124014E>]TJ}
\GA{0633062A0645062706260629}{1756}{0633062A0645062706260629}{[<0136011A010F01DA01D90275>]TJ}
\GA{0633062A064A0646}{1572}{0633062A064A0646}{[<01EB01E90124014E>]TJ}
\GA{0633062F0633}{2031}{0633062F0633}{[<00180127014E>]TJ}
\GA{063306310647}{1266}{063306310647}{[<002202020218>]TJ}
\GA{06330637062D}{1758}{06330637062D}{[<012D0157014E>]TJ}
\GA{063306370631}{1462}{063306370631}{[<01450157014E>]TJ}
\GA{063306460629}{1191}{063306460629}{[<01360123014E>]TJ}
\GA{063306470645}{1326}{063306470645}{[<013F02670218>]TJ}
\GA{06330647064506470627}{1886}{06330647064506470627}{[<010F0138014102670218>]TJ}
\GA{063306470648}{1149}{063306470648}{[<015902670218>]TJ}
\GA{0633064706480627}{1366}{0633064706480627}{[<000D015902670218>]TJ}
\GA{0633064806270621}{1511}{0633064806270621}{[<0008000D0159014E>]TJ}
\GA{06330648062706280639}{1813}{06330648062706280639}{[<0112011C000D0159014E>]TJ}
\GA{063306480627062F0633}{2572}{063306480627062F0633}{[<00180014000D0159014E>]TJ}
\GA{0633064A0646}{1328}{0633064A0646}{[<01EB01E9014E>]TJ}
\GA{063306500647}{947}{063306500647}{[<0135>-32 <002B>32 <014E>]TJ}
\GA{06330650064A0646064F}{1328}{06330650064A0646064F}{[21 <002A>-21 <01EB01E9>-32 <002B>32 <014E>]TJ}
\GA{0634062606460627}{1285}{0634062606460627}{[<010F01230225014F>]TJ}
\GA{06340628064A0647}{1435}{06340628064A0647}{[<013501210227014F>]TJ}
\GA{06340628064A06470627}{1499}{06340628064A06470627}{[<010F026602610227014F>]TJ}
\GA{06340628064A06470647}{1649}{06340628064A06470647}{[<0135026602610227014F>]TJ}
\GA{0634062F}{1039}{0634062F}{[<0127014F>]TJ}
\GA{06340631062D}{1558}{06340631062D}{[<001302020219>]TJ}
\GA{06340639062806270646}{1979}{06340639062806270646}{[<0021010F01220116014F>]TJ}
\GA{0634063906310629}{1646}{0634063906310629}{[<000F01450116014F>]TJ}
\GA{06340639064A06310629}{1852}{06340639064A06310629}{[<000F01B801B20116014F>]TJ}
\GA{063406430644}{1699}{063406430644}{[<02360233014F>]TJ}
\GA{063406470631}{1147}{063406470631}{[<014502670219>]TJ}
\GA{0634064E06340652}{1647}{0634064E06340652}{[-550 <002D>550 <014D>-46 <0029>46 <014F>]TJ}
\GA{06350627062D0628}{2465}{06350627062D0628}{[<01190130010F0149>]TJ}
\GA{063506270631}{1326}{063506270631}{[<0016010F0149>]TJ}
\GA{0635062D}{953}{0635062D}{1 0 0 1 0 0 Tm<020F>Tj 1 0 0 1 104 -2 Tm<0173>Tj}
\GA{0635062D062A0647}{1486}{0635062D062A0647}{[<0135012401F501F3>]TJ}
\GA{0635062D064A062D}{1746}{0635062D064A062D}{[<012D012101F501F3>]TJ}
\GA{0635062D064A062D0627}{1870}{0635062D064A062D0627}{[<010F0216012101F501F3>]TJ}
\GA{0635063A064A06310629}{1982}{0635063A064A06310629}{[<000F01B801B201150149>]TJ}
\GA{063506410627}{1305}{063506410627}{[<010F012C0149>]TJ}
\GA{063506410631}{1419}{063506410631}{[<0145012C0149>]TJ}
\GA{0635064106310627}{1636}{0635064106310627}{[<000D0145012C0149>]TJ}
\GA{06350641064806410627}{1945}{06350641064806410627}{[<010F012A0159012C0149>]TJ}
\GA{063506480631}{1442}{063506480631}{[<001601590149>]TJ}
\GA{0635064E06320652}{1086}{0635064E06320652}{[3 <002D>-3 <0201>125 <0029>-125 <021D>]TJ}
\GA{0635065006410652063106500649}{2183}{0635065006410652063106500649}{[<0024>17 <002B>-17 <0145>-38 <002D>38 <012C>-81 <002B>81 <0149>]TJ}
\GA{063606310628}{2012}{063606310628}{[<000E0202021C>]TJ}
\GA{06360631062806460627}{1813}{06360631062806460627}{[<010F019701DE>-83 <0202021C>]TJ}
\GA{063606310628064606270647}{2182}{063606310628064606270647}{[<0022010F019701DE>-83 <0202021C>]TJ}
\GA{063606310628064706450627}{2392}{063606310628064706450627}{[<010F01410266025E>-83 <0202021C>]TJ}
\GA{063606390641}{2069}{063606390641}{[<012801160148>]TJ}
\GA{0636063906410647}{1821}{0636063906410647}{[<0135012C01160148>]TJ}
\GA{06360639064106470627}{2061}{06360639064106470627}{[<010F0138012C01160148>]TJ}
\GA{063606440639}{1388}{063606440639}{[<0112013E0148>]TJ}
\GA{0636064406390627}{1490}{0636064406390627}{[<010F0116013E0148>]TJ}
\GA{0637}{792}{0637}{[<001A>]TJ}
\GA{06370631064A0642}{1829}{06370631064A0642}{[<0143011B>-122 <01450155>]TJ}
\GA{063706440628064606270647}{1850}{063706440628064606270647}{[<0022010F01230122013E0155>]TJ}
\GA{0637064E06470652}{946}{0637064E06470652}{[40 <002D>-40 <0135>-71 <0029>71 <0155>]TJ}
\GA{0638062706470631}{1591}{0638062706470631}{[<01450137010F0154>]TJ}
\GA{0639}{540}{0639}{[<001B>]TJ}
\GA{06390627063406310629}{1885}{06390627063406310629}{[<000F02020219010F0212>]TJ}
\GA{063906280627062F}{1400}{063906280627062F}{[<0014010F01220114>]TJ}
\GA{06390628063106460627}{1358}{06390628063106460627}{[<010F011D01B801B30212>]TJ}
\GA{0639062F062F}{1311}{0639062F062F}{[<001401270212>]TJ}
\GA{0639062F062F0627}{1528}{0639062F062F0627}{[<000D001401270212>]TJ}
\GA{0639062F062F06470627}{1992}{0639062F062F06470627}{[<010F0137001401270212>]TJ}
\GA{063906310636}{2162}{063906310636}{[<0019019E0114>]TJ}
\GA{063906310641}{1933}{063906310641}{[<001C019E0114>]TJ}
\GA{063906310641062A}{2128}{063906310641062A}{[<0117012A019E0114>]TJ}
\GA{063906340631}{1410}{063906340631}{[<0202021B0114>]TJ}
\GA{0639063406310627062A}{2553}{0639063406310627062A}{[<0010000D0202021B0114>]TJ}
\GA{0639063406310627062A0647}{2196}{0639063406310627062A0647}{[<0135011E000D0202021B0114>]TJ}
\GA{06390634063106270646}{2199}{06390634063106270646}{[<0021000D0202021B0114>]TJ}
\GA{0639063406310629}{1779}{0639063406310629}{[<000F0202021B0114>]TJ}
\GA{063906340631064A0646}{2200}{063906340631064A0646}{[<01A901A7>-83 <0202021B0114>]TJ}
\GA{063906440645}{873}{063906440645}{[<015C015B0212>]TJ}
\GA{063906440649}{1054}{063906440649}{[<018501840212>]TJ}
\GA{06390644064A0647}{1210}{06390644064A0647}{[<01350121013E0212>]TJ}
\GA{06390644064A06470627}{1274}{06390644064A06470627}{[<010F02660261013E0212>]TJ}
\GA{06390644064A064706450627}{1737}{06390644064A064706450627}{[<010F014102660261013E0212>]TJ}
\GA{063906450627}{935}{063906450627}{[<010F024C0246>]TJ}
\GA{063906450644}{1350}{063906450644}{[<013C024C0246>]TJ}
\GA{0639064506440627}{1397}{0639064506440627}{[<01D201D1024C0246>]TJ}
\GA{06390645064406460627}{1376}{06390645064406460627}{[<010F0123013E024C0246>]TJ}
\GA{063906450648062F}{1501}{063906450648062F}{[<00140159024C0246>]TJ}
\GA{063906450648062F0627}{1718}{063906450648062F0627}{[<000D00140159024C0246>]TJ}
\GA{063906450648062F064A}{2265}{063906450648062F064A}{[<002500140159024C0246>]TJ}
\GA{06390646}{1092}{06390646}{[<01420114>]TJ}
\GA{06390646062F}{1192}{06390646062F}{[<012701230114>]TJ}
\GA{063906460647}{1100}{063906460647}{[<013501230114>]TJ}
\GA{063A0627064A0629}{1188}{063A0627064A0629}{[<0136011B010F0211>]TJ}
\GA{063A06410631062706460647}{1984}{063A06410631062706460647}{[<0135011D000D0145012C0113>]TJ}
\GA{063A06440637}{1338}{063A06440637}{[<0153013E0211>]TJ}
\GA{063A064406370647}{1517}{063A064406370647}{[<01350157013E0211>]TJ}
\GA{063A06440638}{1338}{063A06440638}{[<0152013E0211>]TJ}
\GA{063A064A0627062B}{1876}{063A064A0627062B}{[<0011010F01210113>]TJ}
\GA{063A064A0631064706450627}{1835}{063A064A0631064706450627}{[<010F024C024B01B801B20211>]TJ}
\GA{06410623062E063006460627}{2080}{06410623062E063006460627}{[<010F011D012602130110012A>]TJ}
\GA{0641062506300627}{1191}{0641062506300627}{[<000D0015010E012A>]TJ}
\GA{064106250646}{1096}{064106250646}{[<0021010E012A>]TJ}
\GA{0641062506460647}{1093}{0641062506460647}{[<0135011D010E012A>]TJ}
\GA{06410627062D06340629}{2126}{06410627062D06340629}{[<013601510130010F012A>]TJ}
\GA{0641062706300627}{1191}{0641062706300627}{[<000D0015010F012A>]TJ}
\GA{064106270644062A064106270648062A}{2876}{064106270644062A064106270648062A}{[<00100023010F012C0124013D010F012A>]TJ}
\GA{064106270644063206270648064A062A06270646}{2996}{064106270644063206270648064A062A06270646}{[<0021010F019801DC>-83 <0023000D01F101F0010F012A>]TJ}
\GA{0641062706440645062D064A0637}{2152}{0641062706440645062D064A0637}{[<0153012101CF01CD01CC010F012A>]TJ}
\GA{06410628062706440623062C063206270621}{2886}{06410628062706440623062C063206270621}{[<0008000D01EE01ED018E018B010F0122012A>]TJ}
\GA{0641062806270644063406430644}{2642}{0641062806270644063406430644}{[<023602330151013D010F0122012A>]TJ}
\GA{0641062A064306480646}{2044}{0641062A064306480646}{[<00210159013B0124012A>]TJ}
\GA{0641062C0645064A0639}{1856}{0641062C0645064A0639}{[<01120121014101A2019F>]TJ}
\GA{0641062D06310631062A}{2324}{0641062D06310631062A}{[<00100016014501A1019F>]TJ}
\GA{0641062D06350644}{2022}{0641062D06350644}{[<013C014B01A1019F>]TJ}
\GA{0641062E0631062C}{1660}{0641062E0631062C}{[<0012014501A0019F>]TJ}
\GA{0641062E0637}{1407}{0641062E0637}{[<015301A0019F>]TJ}
\GA{0641063106270633062E}{1630}{0641063106270633062E}{1 0 0 1 0 0 Tm<020E>Tj 1 0 0 1 104 2 Tm<01A5>Tj 1 0 0 1 775 0 Tm<000D>Tj 1 0 0 1 992 0 Tm<0145>Tj 1 0 0 1 1335 0 Tm<012A>Tj}
\GA{0641063106270639}{1395}{0641063106270639}{[<001B000D0145012A>]TJ}
\GA{064106310633062E}{1413}{064106310633062E}{1 0 0 1 0 0 Tm<020E>Tj 1 0 0 1 104 2 Tm<01A5>Tj 1 0 0 1 775 0 Tm<0145>Tj 1 0 0 1 1118 0 Tm<012A>Tj}
\GA{064106310633062E0627}{1517}{064106310633062E0627}{1 0 0 1 0 0 Tm<010F>Tj 1 0 0 1 229 0 Tm<01F4>Tj 1 0 0 1 284 12 Tm<01C7>Tj 1 0 0 1 879 0 Tm<0145>Tj 1 0 0 1 1222 0 Tm<012A>Tj}
\GA{06410631063606460627}{1809}{06410631063606460627}{[<010F012301480145012A>]TJ}
\GA{064106310636064606270647}{2178}{064106310636064606270647}{[<0022010F012301480145012A>]TJ}
\GA{064106330637062D}{2053}{064106330637062D}{[<012D01570150012A>]TJ}
\GA{0641063506480644}{1965}{0641063506480644}{[<001F0159014B012A>]TJ}
\GA{064106360631062806460627}{2085}{064106360631062806460627}{[<010F019701DE>-83 <0202021E012A>]TJ}
\GA{064106360644}{1661}{064106360644}{[<013C014A012A>]TJ}
\GA{0641063606440627062A}{2634}{0641063606440627062A}{[<001001D201D1014A012A>]TJ}
\GA{0641063906440645}{1144}{0641063906440645}{[<015C015B0116012A>]TJ}
\GA{0641063906440649}{1325}{0641063906440649}{[<018501840116012A>]TJ}
\GA{064106390645064406460627}{1794}{064106390645064406460627}{[<010F0123013E01410116012A>]TJ}
\GA{06410640}{480}{06410640}{[<0274012A>]TJ}
\GA{06410641064A}{1197}{06410641064A}{[<016A0168012A>]TJ}
\GA{0641064306270646}{1583}{0641064306270646}{[<002102370233012A>]TJ}
\GA{06410643064A0641}{2132}{06410643064A0641}{[<01280121013B012A>]TJ}
\GA{064106440627}{986}{064106440627}{[<01D201D1012A>]TJ}
\GA{06410644063006440643}{1973}{06410644063006440643}{[<026B026802440241012A>]TJ}
\GA{064106440643}{1307}{064106440643}{[<026D026C012A>]TJ}
\GA{0641064406450627}{993}{0641064406450627}{[<010F01D5>-1 <01D4012A>]TJ}
\GA{064106440648}{868}{064106440648}{[<01650164012A>]TJ}
\GA{064106450627}{620}{064106450627}{[<010F024C0247>]TJ}
\GA{06410645062C064506480639}{2349}{06410645062C064506480639}{[<001B015901410134024C0247>]TJ}
\GA{0641064606360639}{1754}{0641064606360639}{[<0112014A0123012A>]TJ}
\GA{06410646063606390647}{2006}{06410646063606390647}{[<01350116014A0123012A>]TJ}
\GA{0641064706300647}{1525}{0641064706300647}{[<002201260138012A>]TJ}
\GA{064106470648}{1030}{064106470648}{[<01590138012A>]TJ}
\GA{0641064806420647}{1314}{0641064806420647}{[<013501290159012A>]TJ}
\GA{0641064A}{713}{0641064A}{[<02580254>]TJ}
\GA{0641064A062D062F062B}{2470}{0641064A062D062F062B}{[<0011012702160121012A>]TJ}
\GA{0641064A063306270648064A}{2500}{0641064A063306270648064A}{[<00250023010F01500226012A>]TJ}
\GA{0641064A064206480644}{1865}{0641064A064206480644}{[<001F0159012B0121012A>]TJ}
\GA{0641064A064306480646}{2044}{0641064A064306480646}{[<00210159013B0121012A>]TJ}
\GA{0641064A06450627}{1231}{0641064A06450627}{[<010F01410121012A>]TJ}
\GA{0641064A06460628063A064A}{1908}{0641064A06460628063A064A}{[<01CB019A012202280121012A>]TJ}
\GA{0641064A064606350641}{2510}{0641064A064606350641}{[<0128014B01230121012A>]TJ}
\GA{0641064A0647}{918}{0641064A0647}{[<01350121012A>]TJ}
\GA{0641064A06470627}{982}{0641064A06470627}{[<010F02660261012A>]TJ}
\GA{0641064E064A064E062F06520646064F}{1582}{0641064E064A064E062F06520646064F}{[9 <002A>-9 <0021>-50 <002D>50 <0127>188 <0029>-188 <0121>193 <0029>-193 <012A>]TJ}
\GA{0642}{687}{0642}{[<001D>]TJ}
\GA{06420627062606450629}{1341}{06420627062606450629}{[<013601C601C0010F0129>]TJ}
\GA{064206270646064806460647}{1628}{064206270646064806460647}{[<0135011D0159011D010F0129>]TJ}
\GA{064206280644}{1183}{064206280644}{[<013C01220129>]TJ}
\GA{0642062F}{766}{0642062F}{[<01270129>]TJ}
\GA{0642062F0633}{1758}{0642062F0633}{[<001801270129>]TJ}
\GA{06420631064A06280627}{1413}{06420631064A06280627}{[<010F019601DC>-83 <01450129>]TJ}
\GA{06420633062D}{1502}{06420633062D}{[<012D01500129>]TJ}
\GA{064206330645062A0647}{1949}{064206330645062A0647}{[<01350124014101500129>]TJ}
\GA{06420633064506460627}{1799}{06420633064506460627}{[<010F0123014101500129>]TJ}
\GA{064206330645064606270647}{2168}{064206330645064606270647}{[<0022010F0123014101500129>]TJ}
\GA{0642063306450647}{1705}{0642063306450647}{[<0135014101500129>]TJ}
\GA{0642063506280627}{1490}{0642063506280627}{[<010F0122014B0129>]TJ}
\GA{0642063506280629}{1640}{0642063506280629}{[<01360122014B0129>]TJ}
\GA{064206370631}{1189}{064206370631}{[<014501570129>]TJ}
\GA{0642063706310627}{1406}{0642063706310627}{[<000D014501570129>]TJ}
\GA{06420637063106470627}{1870}{06420637063106470627}{[<010F0137014501570129>]TJ}
\GA{06420639062D}{1300}{06420639062D}{[<012D01160129>]TJ}
\GA{06420639062F}{1132}{06420639062F}{[<012701160129>]TJ}
\GA{064206390632}{1004}{064206390632}{[<014401160129>]TJ}
\GA{06420643}{1117}{06420643}{[<01390129>]TJ}
\GA{064206480633}{1632}{064206480633}{[<001801590129>]TJ}
\GA{0642064806330647}{1587}{0642064806330647}{[<0135014E01590129>]TJ}
\GA{0643}{657}{0643}{[<001E>]TJ}
\GA{06430627}{774}{06430627}{[<02370231>]TJ}
\GA{064306270646}{1346}{064306270646}{[<002102370231>]TJ}
\GA{064306270646062A}{1820}{064306270646062A}{[<01E201DF02370231>]TJ}
\GA{06430628}{1542}{06430628}{[<0119013A>]TJ}
\GA{0643062A062706280647}{1366}{0643062A062706280647}{[<0135011C010F01880186>]TJ}
\GA{0643062A0628}{1786}{0643062A0628}{[<01190124013A>]TJ}
\GA{0643062A06280647}{1526}{0643062A06280647}{[<013501220124013A>]TJ}
\GA{0643062B064A0631}{1452}{0643062B064A0631}{[<01B801B20125013A>]TJ}
\GA{0643062B064A06310629}{1821}{0643062B064A06310629}{[<000F01B801B20125013A>]TJ}
\GA{0643062C}{811}{0643062C}{[<022E0230>]TJ}
\GA{0643062D}{811}{0643062D}{[<022D0230>]TJ}
\GA{0643062F}{1077}{0643062F}{[<023F023B>]TJ}
\GA{0643063006440643}{2080}{0643063006440643}{[<026B0268023E023B>]TJ}
\GA{064306310629}{1212}{064306310629}{[<000F01CA01C8>]TJ}
\GA{06430632}{843}{06430632}{[<01C901C8>]TJ}
\GA{064306330631}{1592}{064306330631}{[<0202021A013A>]TJ}
\GA{06430637}{1410}{06430637}{[<0153013A>]TJ}
\GA{06430644}{1189}{06430644}{[<02360231>]TJ}
\GA{064306440647}{1141}{064306440647}{[<024202340231>]TJ}
\GA{0643064406470627}{1397}{0643064406470627}{[<010F013802320231>]TJ}
\GA{064306450627}{794}{064306450627}{[<023A02390238>]TJ}
\GA{06430646063306280629}{2094}{06430646063306280629}{[<0136012201500228013A>]TJ}
\GA{06430647}{1010}{06430647}{[<023D023B>]TJ}
\GA{06430648}{1004}{06430648}{[<0159013A>]TJ}
\GA{0643064A0641}{1908}{0643064A0641}{[<01280121013A>]TJ}
\GA{0643064A0641064A0629}{1904}{0643064A0641064A0629}{[<01360121012C0121013A>]TJ}
\GA{0643064E062D0652}{811}{0643064E062D0652}{1 0 0 1 -86 0 Tm<002D>Tj 1 0 0 1 0 0 Tm<022D>Tj 1 0 0 1 167 26 Tm<0029>Tj 1 0 0 1 138 0 Tm<0230>Tj}
\GA{0644}{603}{0644}{[<001F>]TJ}
\GA{06440623063906440649}{1696}{06440623063906440649}{[<018501840212018E018B>]TJ}
\GA{064406230646}{1214}{064406230646}{[<0021018E018B>]TJ}
\GA{0644062306460627}{1061}{0644062306460627}{[<010F011D018E018B>]TJ}
\GA{0644062306460647}{1211}{0644062306460647}{[<0135011D018E018B>]TJ}
\GA{0644062606440627}{1110}{0644062606440627}{[<01D201D10120013D>]TJ}
\GA{06440627}{642}{06440627}{[<018D018B>]TJ}
\GA{06440628}{1058}{06440628}{[<0119013D>]TJ}
\GA{0644062C}{697}{0644062C}{[<022E0166>]TJ}
\GA{0644062C06450634064A062F}{1931}{0644062C06450634064A062F}{[<012701210151019401930190>]TJ}
\GA{0644062D}{697}{0644062D}{[<022D0166>]TJ}
\GA{0644062F}{629}{0644062F}{[<02450240>]TJ}
\GA{0644062F06410639}{1417}{0644062F06410639}{[<0112012A02450240>]TJ}
\GA{06440632}{508}{06440632}{[<01F101F0>]TJ}
\GA{06440635062D062A0647}{2130}{06440635062D062A0647}{[<013501240133014B013D>]TJ}
\GA{0644063606390641}{2268}{0644063606390641}{[<01280116014A013D>]TJ}
\GA{0644063606440639}{1587}{0644063606440639}{[<0112013E014A013D>]TJ}
\GA{06440637}{926}{06440637}{[<0153013D>]TJ}
\GA{06440640}{360}{06440640}{[<0274013D>]TJ}
\GA{0644064206370631}{1447}{0644064206370631}{[<01450157012B013D>]TJ}
\GA{06440642064A06270645}{1478}{06440642064A06270645}{[<0020010F0121012B013D>]TJ}
\GA{064406430646}{1563}{064406430646}{[<0142013B0274013D>]TJ}
\GA{0644064406230639062F0627062F}{2353}{0644064406230639062F0627062F}{[<0014000D0127021201D3026A0268>]TJ}
\GA{06440644062306420644}{1764}{06440644062306420644}{[<013C012901D3026A0268>]TJ}
\GA{06440644062306480644}{1828}{06440644062306480644}{[<001F002301D3026A0268>]TJ}
\GA{06440644062C06300631}{1498}{06440644062C06300631}{[<00160126016F016C016B>]TJ}
\GA{06440644062F0627062606310629}{1993}{06440644062F0627062606310629}{[<000F0163015D000D0245026F0268>]TJ}
\GA{064406440633062A0629}{1570}{064406440633062A0629}{[<01360124015002690268>]TJ}
\GA{064406440639062F062F}{1666}{064406440639062F062F}{[<00140127011602690268>]TJ}
\GA{06440644064306330631}{2085}{06440644064306330631}{[<0202021A013B027402690268>]TJ}
\GA{064406440645062A0642064A0646}{2020}{064406440645062A0642064A0646}{[<01EB01E9012B012401D5>41 <026E0268>]TJ}
\GA{064406440645062D062706330628064A0646}{2973}{064406440645062D062706330628064A0646}{[<01EB01E90122014E010F021601D5>41 <026E0268>]TJ}
\GA{064406440645063106280639}{1747}{064406440645063106280639}{[<0112011C>-83 <014501D5>41 <026E0268>]TJ}
\GA{064406440647}{737}{064406440647}{[<00B4027B00B2>]TJ}
\GA{064406440648062C06480628}{2674}{064406440648062C06480628}{[<000E0159013101650164013D>]TJ}
\GA{06440645}{441}{06440645}{[<025C0259>]TJ}
\GA{064406450627}{584}{064406450627}{[<010F018A0189>]TJ}
\GA{06440645062B0644062B}{1679}{06440645062B0644062B}{[<0118013E0125018A0189>]TJ}
\GA{06440645062B0644062B064A}{1524}{06440645062B0644062B064A}{[<01FB01F9013E0125018A0189>]TJ}
\GA{06440645062C064506480639}{1981}{06440645062C064506480639}{[<001B0159014101D001CD01CC>]TJ}
\GA{06440645062D064A0637}{1628}{06440645062D064A0637}{[<0153012101CF01CD01CC>]TJ}
\GA{06440645062D064A063706470627}{2047}{06440645062D064A063706470627}{[<010F01380157012101CF01CD01CC>]TJ}
\GA{06440645063106280639}{1464}{06440645063106280639}{[<0112011C>-83 <0145018A0189>]TJ}
\GA{06440645063106280639064A}{1852}{06440645063106280639064A}{[<01CB019B011C>-83 <0145018A0189>]TJ}
\GA{064406450646}{970}{064406450646}{[<0142018A0189>]TJ}
\GA{064406460627}{648}{064406460627}{[<010F0123013D>]TJ}
\GA{0644064606350641}{2146}{0644064606350641}{[<0128014B0123013D>]TJ}
\GA{06440647}{545}{06440647}{[<02420240>]TJ}
\GA{06440648}{520}{06440648}{[<0159013D>]TJ}
\GA{06440648062A0631}{1129}{06440648062A0631}{[<016301610159013D>]TJ}
\GA{0644064A062D06350644}{2395}{0644064A062D06350644}{[<013C014B01330121013D>]TJ}
\GA{0644064A0633}{1498}{0644064A0633}{[<014C0226013D>]TJ}
\GA{0644064A063306470644}{1903}{0644064A063306470644}{[<013C0267021A0226013D>]TJ}
\GA{0644064A063906440645}{1268}{0644064A063906440645}{[<015C015B01160121013D>]TJ}
\GA{0644064A06420644}{1441}{0644064A06420644}{[<013C012B0121013D>]TJ}
\GA{0644064A064306480646}{1924}{0644064A064306480646}{[<00210159013B0121013D>]TJ}
\GA{0644064A06440627}{1110}{0644064A06440627}{[<01D201D10121013D>]TJ}
\GA{0644064A0646062A06380645}{1980}{0644064A0646062A06380645}{[<013F0156012402280121013D>]TJ}
\GA{0644064E062F0652}{629}{0644064E062F0652}{[11 <002D>-11 <0245>308 <0029>-308 <0240>]TJ}
\GA{064406500642064F063706520631064D}{1447}{064406500642064F063706520631064D}{[<00280145>-62 <002D>62 <0157>58 <002A>-58 <012B>193 <002B>-193 <013D>]TJ}
\GA{0645}{452}{0645}{[<0020>]TJ}
\GA{06450624064406410647}{1666}{06450624064406410647}{[<0135012C013D01580140>]TJ}
\GA{064506260627062A}{1788}{064506260627062A}{[<0010010F01200140>]TJ}
\GA{06450627}{618}{06450627}{[<010F0140>]TJ}
\GA{0645062706260629}{1187}{0645062706260629}{[<0136011A010F0140>]TJ}
\GA{064506270626062A064A0646}{1848}{064506270626062A064A0646}{[<01EB01E9019801DB010F0140>]TJ}
\GA{06450628}{1272}{06450628}{[<01190140>]TJ}
\GA{06450628062A062F06260627}{1767}{06450628062A062F06260627}{[<010F011A0127012401220140>]TJ}
\GA{0645062A062D06270630064A064A0646}{2796}{0645062A062D06270630064A064A0646}{[<01EB01E9011B0015010F021601240140>]TJ}
\GA{0645062A063306270648064A062A06270646}{3177}{0645062A063306270648064A062A06270646}{[<0021010F019801DC>-83 <0023010F015002290140>]TJ}
\GA{0645062A063306270648064A064A0646}{2902}{0645062A063306270648064A064A0646}{[<01EB01E9011B>-122 <0023010F015002290140>]TJ}
\GA{0645062A063406270628064706270646}{2762}{0645062A063406270628064706270646}{[<0021010F0266025E010F015102290140>]TJ}
\GA{0645062A0634062706280647064A0646}{2721}{0645062A0634062706280647064A0646}{[<01EB01E90266025E010F015102290140>]TJ}
\GA{0645062A06460627063306280629}{2297}{0645062A06460627063306280629}{[<01360122014E010F012301240140>]TJ}
\GA{0645062B062706440647}{1407}{0645062B062706440647}{[<02420240010F01250140>]TJ}
\GA{0645062B0644}{1277}{0645062B0644}{[<013C01250140>]TJ}
\GA{0645062B06440627}{1324}{0645062B06440627}{[<01D201D101250140>]TJ}
\GA{0645062B0644062B0627}{1303}{0645062B0644062B0627}{[<010F0125013E01250140>]TJ}
\GA{0645062B0644062B064A}{1558}{0645062B0644062B064A}{[<01FB01F9013E01250140>]TJ}
\GA{0645062B06440647}{1224}{0645062B06440647}{[<0242024101250140>]TJ}
\GA{0645062C}{664}{0645062C}{1 0 0 1 0 0 Tm<0210>Tj 1 0 0 1 104 4 Tm<022F>Tj}
\GA{0645062C064506480639}{1615}{0645062C064506480639}{[<001B0159024C01BF01BD>]TJ}
\GA{0645062C064506480639064706450627}{2634}{0645062C064506480639064706450627}{[<010F0141013801140159024C01BF01BD>]TJ}
\GA{0645062C064706480644}{1943}{0645062C064706480644}{1 0 0 1 0 0 Tm<001F>Tj 1 0 0 1 603 0 Tm<0159>Tj 1 0 0 1 948 0 Tm<0138>Tj 1 0 0 1 1338 0 Tm<01F6>Tj 1 0 0 1 1393 -19 Tm<01A6>Tj}
\GA{0645062C0647064806440627}{1982}{0645062C0647064806440627}{1 0 0 1 0 0 Tm<018D>Tj 1 0 0 1 340 0 Tm<018B>Tj 1 0 0 1 642 0 Tm<0159>Tj 1 0 0 1 987 0 Tm<0138>Tj 1 0 0 1 1377 0 Tm<01F6>Tj 1 0 0 1 1432 -19 Tm<01A6>Tj}
\GA{0645062D}{664}{0645062D}{1 0 0 1 0 0 Tm<020F>Tj 1 0 0 1 104 4 Tm<022F>Tj}
\GA{0645062D06270630064A0627}{1703}{0645062D06270630064A0627}{1 0 0 1 0 0 Tm<010F>Tj 1 0 0 1 229 0 Tm<011B>Tj 1 0 0 1 419 0 Tm<0015>Tj 1 0 0 1 869 0 Tm<010F>Tj 1 0 0 1 1098 0 Tm<01F5>Tj 1 0 0 1 1153 -19 Tm<01A6>Tj}
\GA{0645062D062706440629}{1379}{0645062D062706440629}{1 0 0 1 0 0 Tm<0243>Tj 1 0 0 1 404 0 Tm<0240>Tj 1 0 0 1 545 0 Tm<010F>Tj 1 0 0 1 774 0 Tm<01F5>Tj 1 0 0 1 829 -19 Tm<01A6>Tj}
\GA{0645062D062F0628}{2002}{0645062D062F0628}{1 0 0 1 0 0 Tm<000E>Tj 1 0 0 1 926 0 Tm<0127>Tj 1 0 0 1 1397 0 Tm<01F5>Tj 1 0 0 1 1452 -19 Tm<01A6>Tj}
\GA{0645062D0645062F}{1201}{0645062D0645062F}{[<0127024C01BE01BD>]TJ}
\GA{0645062D06450648062F}{1525}{0645062D06450648062F}{[<00140159024C01BE01BD>]TJ}
\GA{0645062D064A0637}{1600}{0645062D064A0637}{1 0 0 1 0 0 Tm<0153>Tj 1 0 0 1 751 0 Tm<0121>Tj 1 0 0 1 995 0 Tm<01F5>Tj 1 0 0 1 1050 -19 Tm<01A6>Tj}
\GA{0645062D064A063706470627}{2019}{0645062D064A063706470627}{1 0 0 1 0 0 Tm<010F>Tj 1 0 0 1 229 0 Tm<0138>Tj 1 0 0 1 619 0 Tm<0157>Tj 1 0 0 1 1170 0 Tm<0121>Tj 1 0 0 1 1414 0 Tm<01F5>Tj 1 0 0 1 1469 -19 Tm<01A6>Tj}
\GA{0645062D064A0637064A}{1985}{0645062D064A0637064A}{1 0 0 1 0 0 Tm<015A>Tj 1 0 0 1 585 0 Tm<0157>Tj 1 0 0 1 1136 0 Tm<0121>Tj 1 0 0 1 1380 0 Tm<01F5>Tj 1 0 0 1 1435 -19 Tm<01A6>Tj}
\GA{0645062E0627064506330627}{2020}{0645062E0627064506330627}{1 0 0 1 0 0 Tm<010F>Tj 1 0 0 1 229 0 Tm<0150>Tj 1 0 0 1 797 0 Tm<0140>Tj 1 0 0 1 1186 0 Tm<010F>Tj 1 0 0 1 1415 0 Tm<01F4>Tj 1 0 0 1 1470 -19 Tm<01A6>Tj}
\GA{0645062E062A06440629}{1440}{0645062E062A06440629}{1 0 0 1 0 0 Tm<0243>Tj 1 0 0 1 404 0 Tm<0241>Tj 1 0 0 1 591 0 Tm<0124>Tj 1 0 0 1 835 0 Tm<01F4>Tj 1 0 0 1 890 -19 Tm<01A6>Tj}
\GA{0645062E0631062C}{1609}{0645062E0631062C}{1 0 0 1 0 0 Tm<0012>Tj 1 0 0 1 661 0 Tm<0145>Tj 1 0 0 1 1004 0 Tm<01F4>Tj 1 0 0 1 1059 -19 Tm<01A6>Tj}
\GA{0645062E064A06440629}{1440}{0645062E064A06440629}{1 0 0 1 0 0 Tm<0243>Tj 1 0 0 1 404 0 Tm<0241>Tj 1 0 0 1 591 0 Tm<0121>Tj 1 0 0 1 835 0 Tm<01F4>Tj 1 0 0 1 890 -19 Tm<01A6>Tj}
\GA{0645062F}{860}{0645062F}{[<01270140>]TJ}
\GA{064506310627062A}{1962}{064506310627062A}{[<0010000D019E019C>]TJ}
\GA{064506310627062A0628}{2127}{064506310627062A0628}{[<01E301E0000D019E019C>]TJ}
\GA{064506310627062A06280647}{1902}{064506310627062A06280647}{[<0135019601E0000D019E019C>]TJ}
\GA{064506310627062A062806470627}{1956}{064506310627062A062806470627}{[<010F026602620279000D019E019C>]TJ}
\GA{0645063106280639}{1590}{0645063106280639}{[<0112011C>-88 <019E019C>]TJ}
\GA{06450631062806390647}{1842}{06450631062806390647}{[<01350116011C>-88 <019E019C>]TJ}
\GA{0645063106280639064A}{1978}{0645063106280639064A}{[<01CB019B011C>-88 <019E019C>]TJ}
\GA{064506310629}{1188}{064506310629}{[<000F019E019C>]TJ}
\GA{06450631062A06280629}{1685}{06450631062A06280629}{[<0136019601E0019E019C>]TJ}
\GA{06450631062A064A0646}{1769}{06450631062A064A0646}{[<01EB01E9011E019E019C>]TJ}
\GA{06450631064106480639}{1999}{06450631064106480639}{[<001B0159012A019E019C>]TJ}
\GA{064506310641064806390627}{2078}{064506310641064806390627}{[<010F02120159012A019E019C>]TJ}
\GA{064506310641064806390647}{2228}{064506310641064806390647}{[<013502120159012A019E019C>]TJ}
\GA{0645063106430632}{1271}{0645063106430632}{[<01C901C8>391 <019E019C>]TJ}
\GA{06450632}{819}{06450632}{[<019D019C>]TJ}
\GA{06450633062306440629}{1791}{06450633062306440629}{[<02430240011001500140>]TJ}
\GA{0645063306270648064A0627}{2127}{0645063306270648064A0627}{[<010F011B>-122 <0023010F01500140>]TJ}
\GA{0645063306270648064A0629}{2277}{0645063306270648064A0629}{[<0136011B>-122 <0023010F01500140>]TJ}
\GA{06450633062A0639064A06460627}{2284}{06450633062A0639064A06460627}{[<010F012301210116012401500140>]TJ}
\GA{064506330637062D}{2147}{064506330637062D}{[<012D015701500140>]TJ}
\GA{0645063306390648062F}{2118}{0645063306390648062F}{[<00140159011601500140>]TJ}
\GA{06450634062706280647}{1755}{06450634062706280647}{[<0135011C010F01510140>]TJ}
\GA{064506340627062806470627}{1946}{064506340627062806470627}{[<010F0266025E010F01510140>]TJ}
\GA{06450634062A064506440629}{2255}{06450634062A064506440629}{[<024302410141012401510140>]TJ}
\GA{064506340643064806430627}{2518}{064506340643064806430627}{[<02370231>146 <0159013B01510140>]TJ}
\GA{06450634064706480631}{1973}{06450634064706480631}{[<001601590267021B0140>]TJ}
\GA{06450635063106270639}{2209}{06450635063106270639}{[<001B000D0202021F0140>]TJ}
\GA{064506360631064806280647}{2504}{064506360631064806280647}{[<0135011C>-83 <00230202021E0140>]TJ}
\GA{0645063606440639}{1801}{0645063606440639}{[<0112013E014A0140>]TJ}
\GA{06450636064406390627}{1903}{06450636064406390627}{[<010F0116013E014A0140>]TJ}
\GA{0645063606440639064A0646}{2434}{0645063606440639064A0646}{[<01EB01E90116013E014A0140>]TJ}
\GA{06450637}{1140}{06450637}{[<01530140>]TJ}
\GA{06450639}{882}{06450639}{[<01120140>]TJ}
\GA{064506390627}{984}{064506390627}{[<010F01160140>]TJ}
\GA{06450639062A062F06440629}{2015}{06450639062A062F06440629}{[<024302400127012401160140>]TJ}
\GA{06450639063106410629}{1772}{06450639063106410629}{[<0136012A014501160140>]TJ}
\GA{064506390644064806450627}{1946}{064506390644064806450627}{[<010F01400165016401160140>]TJ}
\GA{064506390644064806450629}{2096}{064506390644064806450629}{[<013601400165016401160140>]TJ}
\GA{06450639064406480645064A0646}{2477}{06450639064406480645064A0646}{[<01EB01E901400165016401160140>]TJ}
\GA{064506410631062F}{1560}{064506410631062F}{[<00140145012C0140>]TJ}
\GA{06450642062F06270631}{1854}{06450642062F06270631}{[<0016000D0127012B0140>]TJ}
\GA{06450642063306480645}{2132}{06450642063306480645}{[<002001590150012B0140>]TJ}
\GA{0645064306310631}{1449}{0645064306310631}{[<001601BA01B90140>]TJ}
\GA{06450643063106310627}{1666}{06450643063106310627}{[<000D001601BA01B90140>]TJ}
\GA{064506430631063106270646}{2238}{064506430631063106270646}{[<0021000D001601BA01B90140>]TJ}
\GA{06450643063106310629}{1818}{06450643063106310629}{[<000F001601BA01B90140>]TJ}
\GA{064506450627}{682}{064506450627}{[<010F0250024F>]TJ}
\GA{0645064506270633}{1674}{0645064506270633}{[<0018010F0250024F>]TJ}
\GA{06450645062706330627}{1479}{06450645062706330627}{[<010F014E010F0250024F>]TJ}
\GA{06450646}{1004}{06450646}{[<01420140>]TJ}
\GA{06450646062A06350641}{2604}{06450646062A06350641}{[<0128014B012401230140>]TJ}
\GA{06450646062D0637}{1994}{06450646062D0637}{[<0153013301230140>]TJ}
\GA{06450646062D06370627}{2023}{06450646062D06370627}{[<010F0157013301230140>]TJ}
\GA{06450646062D06370647}{2173}{06450646062D06370647}{[<01350157013301230140>]TJ}
\GA{06450646063706420629}{1941}{06450646063706420629}{[<0136012B015701230140>]TJ}
\GA{064506460647}{1012}{064506460647}{[<013501230140>]TJ}
\GA{0645064606470627}{1076}{0645064606470627}{[<010F026602630140>]TJ}
\GA{06450646064706450627}{1539}{06450646064706450627}{[<010F0141026602630140>]TJ}
\GA{06450647}{768}{06450647}{[<01350140>]TJ}
\GA{06450648}{734}{06450648}{[<01590140>]TJ}
\GA{0645064806270632064A0627}{1891}{0645064806270632064A0627}{[<010F011B>-122 <0017000D01590140>]TJ}
\GA{064506480627064106420627}{1853}{064506480627064106420627}{[<010F012B012A000D01590140>]TJ}
\GA{0645064806360639}{1925}{0645064806360639}{[<0112014801590140>]TJ}
\GA{06450648063606480639}{2317}{06450648063606480639}{[<001B0159014801590140>]TJ}
\GA{0645064A063206270646}{1727}{0645064A063206270646}{[<0021000D01B701B20140>]TJ}
\GA{0645064F062D0650064A0637064C}{1600}{0645064F062D0650064A0637064C}{1 0 0 1 239 0 Tm<0027>Tj 1 0 0 1 0 0 Tm<0153>Tj 1 0 0 1 751 0 Tm<0121>Tj 1 0 0 1 900 0 Tm<002B>Tj 1 0 0 1 995 0 Tm<01F5>Tj 1 0 0 1 1055 -19 Tm<002A>Tj 1 0 0 1 1050 -19 Tm<01A6>Tj}
\GA{0645064F0648}{734}{0645064F0648}{[<0159>83 <002A>-83 <0140>]TJ}
\GA{06450650064606520647064F}{1012}{06450650064606520647064F}{[136 <002A>-136 <0135>99 <002D>-99 <0123>66 <002B>-66 <0140>]TJ}
\GA{0646}{572}{0646}{[<0021>]TJ}
\GA{06460623062E0630}{1556}{06460623062E0630}{[<012602130110011D>]TJ}
\GA{06460627}{419}{06460627}{[<010F011D>]TJ}
\GA{0646062706420635}{1895}{0646062706420635}{[<01470129010F011D>]TJ}
\GA{06460627064206350627}{1665}{06460627064206350627}{[<010F014B0129010F011D>]TJ}
\GA{06460628}{1046}{06460628}{[<01E301DF>]TJ}
\GA{06460628062F0623}{1147}{06460628062F0623}{[<000A0127019601DF>]TJ}
\GA{06460628064A0646}{1202}{06460628064A0646}{[<01EB01EA019601DF>]TJ}
\GA{0646062C}{647}{0646062C}{[<02100205>]TJ}
\GA{0646062C06280631}{1283}{0646062C06280631}{[<01B801B3027A01F60208>]TJ}
\GA{0646062C06450639}{1272}{0646062C06450639}{[<0112024C020D020B>]TJ}
\GA{0646062D}{647}{0646062D}{[<020F0205>]TJ}
\GA{0646062D062A0627062C}{1776}{0646062D062A0627062C}{[<0012010F012401F50208>]TJ}
\GA{0646062D062A062C}{1525}{0646062D062A062C}{[<012E012401F50208>]TJ}
\GA{0646062D06300641}{2096}{0646062D06300641}{[<001C012601F50208>]TJ}
\GA{0646062E0631062C}{1646}{0646062E0631062C}{[<0012014501F40208>]TJ}
\GA{0646062F}{651}{0646062F}{[<017D017B>]TJ}
\GA{0646062F062E0644}{1901}{0646062F062E0644}{[<013C0213017D017B>]TJ}
\GA{06460631}{544}{06460631}{[<01630160>]TJ}
\GA{0646063106330645}{1453}{0646063106330645}{[<022A021801630160>]TJ}
\GA{06460631064A062F}{1278}{06460631064A062F}{[<017D0179>-83 <01630160>]TJ}
\GA{06460632}{544}{06460632}{[<01620160>]TJ}
\GA{0646063306280629}{1334}{0646063306280629}{[<0136012201B001AE>]TJ}
\GA{06460633062A062E0631062C}{2569}{06460633062A062E0631062C}{[<001201450132012401B001AE>]TJ}
\GA{06460633062A063906450644}{2428}{06460633062A063906450644}{[<013C01410116012401B001AE>]TJ}
\GA{06460633062A06420635064A}{2573}{06460633062A06420635064A}{[<0203021F012B012401B001AE>]TJ}
\GA{064606330645064A}{1759}{064606330645064A}{[<015A014101B001AE>]TJ}
\GA{0646063406310639}{1603}{0646063406310639}{[<001B0202020001FE>]TJ}
\GA{064606350641}{1917}{064606350641}{[<0128014B011D>]TJ}
\GA{06460635064106460627}{1763}{06460635064106460627}{[<010F0123012C014B011D>]TJ}
\GA{06460635064106470627}{1909}{06460635064106470627}{[<010F0138012C014B011D>]TJ}
\GA{064606350644}{1556}{064606350644}{[<013C014B011D>]TJ}
\GA{064606360639}{1405}{064606360639}{[<0112014A011D>]TJ}
\GA{06460637}{941}{06460637}{[<0153011D>]TJ}
\GA{0646063706440628}{1821}{0646063706440628}{[<0119013E0157011D>]TJ}
\GA{0646063906310641}{1882}{0646063906310641}{[<001C01450116011D>]TJ}
\GA{0646063906450644}{1663}{0646063906450644}{[<013C01410116011D>]TJ}
\GA{0646064106310636}{2123}{0646064106310636}{[<00190145012C011D>]TJ}
\GA{0646064106330647}{1515}{0646064106330647}{[<01350150012C011D>]TJ}
\GA{0646064106390644}{1578}{0646064106390644}{[<013C0116012C011D>]TJ}
\GA{0646064206330645}{1513}{0646064206330645}{[<022A021A012B011D>]TJ}
\GA{06460642063506460627}{1763}{06460642063506460627}{[<010F0123014B012B011D>]TJ}
\GA{064606420635064606270647}{2132}{064606420635064606270647}{[<0022010F0123014B012B011D>]TJ}
\GA{0646064206370629}{1498}{0646064206370629}{[<01360157012B011D>]TJ}
\GA{06460643062A06280647}{1645}{06460643062A06280647}{[<013501220124013B011D>]TJ}
\GA{06460646062A0647064A}{1586}{06460646062A0647064A}{[<01FB0277026402280222>]TJ}
\GA{0646064606350641}{2169}{0646064606350641}{[<0128014B019701DF>]TJ}
\GA{0646064606420635}{2001}{0646064606420635}{[<0147012B019701DF>]TJ}
\GA{06460647}{569}{06460647}{[<0135011D>]TJ}
\GA{0646064706450644}{1638}{0646064706450644}{[<013C01410266025F>]TJ}
\GA{06460648}{535}{06460648}{[<0159011D>]TJ}
\GA{064606480639}{1075}{064606480639}{[<001B0159011D>]TJ}
\GA{0646064E0627}{514}{0646064E0627}{[<010F>125 <0029>-125 <022C>]TJ}
\GA{0646064E06370652}{941}{0646064E06370652}{[-306 <002D>306 <0153>212 <0029>-212 <011D>]TJ}
\GA{0646064F06470652}{569}{0646064F06470652}{[40 <002D>-40 <0135>219 <002A>-219 <011D>]TJ}
\GA{06460650063506520641064F}{1917}{06460650063506520641064F}{[-406 <002A>406 <0128>-179 <002D>179 <014B>178 <002B>-178 <011D>]TJ}
\GA{0647}{369}{0647}{[<0022>]TJ}
\GA{064706300627}{1140}{064706300627}{[<000D01260137>]TJ}
\GA{064706300647}{1292}{064706300647}{[<002201260137>]TJ}
\GA{06470630064A0646}{1630}{06470630064A0646}{[<01A901A701260137>]TJ}
\GA{0647064306300627}{1535}{0647064306300627}{[<000D023E023C0137>]TJ}
\GA{064706450627}{896}{064706450627}{[<010F024C024B>]TJ}
\GA{0647064606270643}{1582}{0647064606270643}{[<001E010F01230137>]TJ}
\GA{06470648}{797}{06470648}{[<01590137>]TJ}
\GA{0647064A}{1028}{0647064A}{[<02580256>]TJ}
\GA{0647064E06340652062A}{1903}{0647064E06340652062A}{[<0117>-62 <002D>62 <0151>125 <0029>-125 <0137>]TJ}
\GA{0647064F0648064E}{797}{0647064F0648064E}{[125 <0029>-125 <0159>132 <002A>-132 <0137>]TJ}
\GA{0648}{400}{0648}{[<0023>]TJ}
\GA{06480622062E0631}{1495}{06480622062E0631}{[<01EF01EC00090023>]TJ}
\GA{06480622062E06310647}{1864}{06480622062E06310647}{[<002201EF01EC00090023>]TJ}
\GA{064806230628064A}{1368}{064806230628064A}{[<02580251000A0023>]TJ}
\GA{06480623062B0628062A}{2006}{06480623062B0628062A}{[<011702270224000A0023>]TJ}
\GA{06480623062C063206270621}{2110}{06480623062C063206270621}{[<0008000D01EE01ED000A0023>]TJ}
\GA{06480623062D062F}{1711}{06480623062D062F}{[<01270214000A0023>]TJ}
\GA{06480623062E0630}{1711}{06480623062E0630}{[<01260213000A0023>]TJ}
\GA{06480623062E063006460627}{2130}{06480623062E063006460627}{[<010F011D01260213000A0023>]TJ}
\GA{06480623062E0630064606270647}{2499}{06480623062E0630064606270647}{[<0022010F011D01260213000A0023>]TJ}
\GA{06480623063106280639}{1799}{06480623063106280639}{[<0112011C>-83 <0016000A0023>]TJ}
\GA{064806230631062806390629}{2051}{064806230631062806390629}{[<01360116011C>-83 <0016000A0023>]TJ}
\GA{064806230631062806390645062706260629}{2933}{064806230631062806390645062706260629}{[<0136011A010F01410116011C>-83 <0016000A0023>]TJ}
\GA{0648062306310628063906480646}{2589}{0648062306310628063906480646}{[<002101590116011C>-83 <0016000A0023>]TJ}
\GA{06480623063106280639064A0646}{2432}{06480623063106280639064A0646}{[<01EB01E90116011C>-83 <0016000A0023>]TJ}
\GA{064806230631062F06460627}{1902}{064806230631062F06460627}{[<010F011D00140016000A0023>]TJ}
\GA{0648062306330642063706460627}{2604}{0648062306330642063706460627}{[<010F01230157012B014E000A0023>]TJ}
\GA{06480623063306470644}{2082}{06480623063306470644}{[<013C02670218000A0023>]TJ}
\GA{064806230635062D062706280647}{2295}{064806230635062D062706280647}{[<0135011C010F01F501F3000A0023>]TJ}
\GA{0648062306420644}{1573}{0648062306420644}{[<013C0129000A0023>]TJ}
\GA{064806230643062B0631}{1842}{064806230643062B0631}{[<01B801B6013A000A0023>]TJ}
\GA{0648062306450627}{1252}{0648062306450627}{[<010F0140000A0023>]TJ}
\GA{064806230646}{1206}{064806230646}{[<0021000A0023>]TJ}
\GA{0648062306460627}{1053}{0648062306460627}{[<010F011D000A0023>]TJ}
\GA{0648062306480631062F062A06470627}{2643}{0648062306480631062F062A06470627}{[<010F02660260001400160023000A0023>]TJ}
\GA{0648062306480631062F06460627}{2302}{0648062306480631062F06460627}{[<010F011D001400160023000A0023>]TJ}
\GA{0648062306480644}{1637}{0648062306480644}{[<001F0023000A0023>]TJ}
\GA{06480623064A06360627}{1775}{06480623064A06360627}{[<010F014A011B000A0023>]TJ}
\GA{06480625062D062F0649}{2458}{06480625062D062F0649}{[<00240127021402700023>]TJ}
\GA{064806250638064706270631}{2202}{064806250638064706270631}{[<0016010F0138015402700023>]TJ}
\GA{064806250646}{1189}{064806250646}{[<002102700023>]TJ}
\GA{06480625064606450627}{1284}{06480625064606450627}{[<010F01C601C302700023>]TJ}
\GA{06480625064A06310627062F}{1759}{06480625064A06310627062F}{[<0014000D0163015E02700023>]TJ}
\GA{06480627}{617}{06480627}{[<000D0023>]TJ}
\GA{06480627062B064606270646}{1901}{06480627062B064606270646}{[<0021010F019701E1000D0023>]TJ}
\GA{06480627062B0646064A0646}{1860}{06480627062B0646064A0646}{[<01EB01E9019701E1000D0023>]TJ}
\GA{06480627062D062F}{1694}{06480627062D062F}{[<01270214000D0023>]TJ}
\GA{06480627062D062F0627}{1911}{06480627062D062F0627}{[<000D01270214000D0023>]TJ}
\GA{06480627062D062F0629}{2063}{06480627062D062F0629}{[<000F01270214000D0023>]TJ}
\GA{064806270633062A06260646062706410647}{2820}{064806270633062A06260646062706410647}{[<0135012A010F012301200229014E000D0023>]TJ}
\GA{064806270633062A062E0631062C}{3043}{064806270633062A062E0631062C}{[<0012014501320124014E000D0023>]TJ}
\GA{064806270633062A06420635064A064606270647}{3615}{064806270633062A06420635064A064606270647}{[<0022010F01230226014B012B0124014E000D0023>]TJ}
\GA{06480627063906440645}{1490}{06480627063906440645}{[<015C015B0212000D0023>]TJ}
\GA{0648062706440622062E0631}{2137}{0648062706440622062E0631}{[<01EF01EC018F018B000D0023>]TJ}
\GA{0648062706440623062C063206270621}{2735}{0648062706440623062C063206270621}{[<0008000D01EE01ED018E018B000D0023>]TJ}
\GA{0648062706440623063306470644}{2707}{0648062706440623063306470644}{[<013C02670218018E018B000D0023>]TJ}
\GA{0648062706440623064806440649}{2377}{0648062706440623064806440649}{[<025702550023018E018B000D0023>]TJ}
\GA{0648062706440625063506280639}{2694}{0648062706440625063506280639}{[<011201220149018C018B000D0023>]TJ}
\GA{06480627064406280633064A0637}{2599}{06480627064406280633064A0637}{[<0153012101500227013D000D0023>]TJ}
\GA{064806270644062A064106270648062A}{2969}{064806270644062A064106270648062A}{[<00100023010F012C0124013D000D0023>]TJ}
\GA{064806270644062B06270644062B}{2323}{064806270644062B06270644062B}{[<0118013D010F0125013D000D0023>]TJ}
\GA{064806270644062B0627064506460629}{2277}{064806270644062B0627064506460629}{[<013601230140010F0125013D000D0023>]TJ}
\GA{064806270644062B06270646064A}{1999}{064806270644062B06270646064A}{[<02580252010F0125013D000D0023>]TJ}
\GA{064806270644062B0644062B0629}{1856}{064806270644062B0644062B0629}{[<01360125013E0125013D000D0023>]TJ}
\GA{064806270644062B064506270646064A0629}{2170}{064806270644062B064506270646064A0629}{[<0136019501DF010F017701760174000D0023>]TJ}
\GA{064806270644062C062F06480644}{2722}{064806270644062C062F06480644}{[<001F0023012701A20166000D0023>]TJ}
\GA{064806270644062D06300641}{2702}{064806270644062D06300641}{[<001C012601A10166000D0023>]TJ}
\GA{064806270644062D063306270628}{2971}{064806270644062D063306270628}{[<000E010F015001A10166000D0023>]TJ}
\GA{064806270644062D0645062F}{1736}{064806270644062D0645062F}{[<0127019401920190000D0023>]TJ}
\GA{064806270644062F063906480649}{2832}{064806270644062F063906480649}{[<00240159011402450240000D0023>]TJ}
\GA{0648062706440630064A}{2010}{0648062706440630064A}{[<002502440240000D0023>]TJ}
\GA{0648062706440633064406270645}{2503}{0648062706440633064406270645}{[<002001D201D10150013D000D0023>]TJ}
\GA{0648062706440633064506480627062A}{3311}{0648062706440633064506480627062A}{[<0010000D015901410150013D000D0023>]TJ}
\GA{0648062706440635062D064A062D}{3007}{0648062706440635062D064A062D}{[<012D01210133014B013D000D0023>]TJ}
\GA{0648062706440635064406480629}{2456}{0648062706440635064406480629}{[<000F01650164014B013D000D0023>]TJ}
\GA{064806270644063706310641064A0646}{2741}{064806270644063706310641064A0646}{[<01EB01E9012A01450157013D000D0023>]TJ}
\GA{06480627064406390627064206280629}{2305}{06480627064406390627064206280629}{[<013601220129010F0116013D000D0023>]TJ}
\GA{0648062706440639062F062706440629}{2391}{0648062706440639062F062706440629}{[<02430240000D01270116013D000D0023>]TJ}
\GA{06480627064406390634063106480646}{3063}{06480627064406390634063106480646}{[<002100230202021B0116013D000D0023>]TJ}
\GA{064806270644063906340631064A0646}{2881}{064806270644063906340631064A0646}{[<01A901A7>-83 <0202021B0116013D000D0023>]TJ}
\GA{064806270644063906450644}{2265}{064806270644063906450644}{[<013C01410116013D000D0023>]TJ}
\GA{064806270644064206370631}{2064}{064806270644064206370631}{[<01450157012B013D000D0023>]TJ}
\GA{06480627064406440647}{1354}{06480627064406440647}{[<00B4027B00B2000D0023>]TJ}
\GA{0648062706440645063106280639}{2081}{0648062706440645063106280639}{[<0112011C>-83 <0145018A0189000D0023>]TJ}
\GA{06480627064406450633062A063906450644}{3257}{06480627064406450633062A063906450644}{[<013C0141011601240150018A0189000D0023>]TJ}
\GA{06480627064406460627064206350629}{2661}{06480627064406460627064206350629}{[<0136014B0129010F0123013D000D0023>]TJ}
\GA{064806270644064606330628}{2487}{064806270644064606330628}{[<011901500228013D000D0023>]TJ}
\GA{06480627064406460642063506270646}{2937}{06480627064406460642063506270646}{[<0021010F014B012B0123013D000D0023>]TJ}
\GA{064806270645062A062D06270646}{2585}{064806270645062A062D06270646}{[<0021010F021601240140000D0023>]TJ}
\GA{06480628}{1326}{06480628}{[<000E0023>]TJ}
\GA{06480628062706440631064206480645}{2502}{06480628062706440631064206480645}{[<00200159012901F201F0010F011C>-83 <0023>]TJ}
\GA{0648062806270644063906430633}{3110}{0648062806270644063906430633}{[<014C013B0116013D010F011C>-83 <0023>]TJ}
\GA{06480628062706440641062706310633064A0629}{3274}{06480628062706440641062706310633064A0629}{[<01360121014E0016010F012C013D010F011C>-83 <0023>]TJ}
\GA{064806280645062B06440647}{1756}{064806280645062B06440647}{[<02420241012501C601C2>-83 <0023>]TJ}
\GA{06480628064A0646}{1433}{06480628064A0646}{[<01EB01E9011C>-83 <0023>]TJ}
\GA{0648062A062D0635064A0644}{2652}{0648062A062D0635064A0644}{[<013C0121014B01F502090023>]TJ}
\GA{0648062A0631}{1009}{0648062A0631}{[<016301610023>]TJ}
\GA{0648062A063106470627}{1690}{0648062A063106470627}{[<010F0137016301610023>]TJ}
\GA{0648062A063306270648064A}{2504}{0648062A063306270648064A}{[<00250023010F01B001AF0023>]TJ}
\GA{0648062A06330639064A0646}{2237}{0648062A06330639064A0646}{[<01EB01E9011601B001AF0023>]TJ}
\GA{0648062A06460635064A0641}{2858}{0648062A06460635064A0641}{[<01280121014B019701E00023>]TJ}
\GA{0648062A064A064206460627}{1738}{0648062A064A064206460627}{[<010F0123012B019501E00023>]TJ}
\GA{0648062B06270644062B0629}{1617}{0648062B06270644062B0629}{[<01360125013D010F011F0023>]TJ}
\GA{0648062B0627064506460629}{1831}{0648062B0627064506460629}{[<013601230140010F011F0023>]TJ}
\GA{0648062B06270646064A0629}{1640}{0648062B06270646064A0629}{[<0136019501DF010F011F0023>]TJ}
\GA{0648062B0644062B}{1670}{0648062B0644062B}{[<0118013E011F0023>]TJ}
\GA{0648062B0644062B0627}{1260}{0648062B0644062B0627}{[<010F0125013E011F0023>]TJ}
\GA{0648062B0644062B0629}{1410}{0648062B0644062B0629}{[<01360125013E011F0023>]TJ}
\GA{0648062B0644062B0645062706260629}{2292}{0648062B0644062B0645062706260629}{[<0136011A010F01410125013E011F0023>]TJ}
\GA{0648062B0644062B06480646}{1948}{0648062B0644062B06480646}{[<002101590125013E011F0023>]TJ}
\GA{0648062B0644062B064A}{1515}{0648062B0644062B064A}{[<01FB01F9013E011F0023>]TJ}
\GA{0648062B0644062B064A0646}{1791}{0648062B0644062B064A0646}{[<01EB01E90125013E011F0023>]TJ}
\GA{0648062B0645062706460645062706260629}{2303}{0648062B0645062706460645062706260629}{[<0136011A010F01C601C3010F01C601C50023>]TJ}
\GA{0648062B064506270646064A0629}{1888}{0648062B064506270646064A0629}{[<0136019501DF010F01C601C50023>]TJ}
\GA{0648062B064506270646064A0646}{2017}{0648062B064506270646064A0646}{[<01EB01E9011D010F01C601C50023>]TJ}
\GA{0648062B06450646}{1453}{0648062B06450646}{[<014201C601C50023>]TJ}
\GA{0648062C}{1061}{0648062C}{[<00120023>]TJ}
\GA{0648062C062F}{1477}{0648062C062F}{[<012702150023>]TJ}
\GA{0648062C062F062706480644}{2697}{0648062C062F062706480644}{[<001F0023000D012702150023>]TJ}
\GA{0648062D06350644}{2421}{0648062D06350644}{[<013C014B01300023>]TJ}
\GA{0648062D064806440647}{1945}{0648062D064806440647}{[<02420240015901300023>]TJ}
\GA{0648062D064A064606260630}{2258}{0648062D064A064606260630}{[<012601200228012101300023>]TJ}
\GA{0648062E0627062A06450629}{2052}{0648062E0627062A06450629}{[<013601C601C4010F02130023>]TJ}
\GA{0648062E06270631062C}{2295}{0648062E06270631062C}{[<00120016010F02130023>]TJ}
\GA{0648062E0627064506330629}{2571}{0648062E0627064506330629}{[<013601500140010F02130023>]TJ}
\GA{0648062E0631062C}{1939}{0648062E0631062C}{[<001201EF01EC0023>]TJ}
\GA{0648062E064506330629}{2077}{0648062E064506330629}{[<01360150024C02480023>]TJ}
\GA{0648062E064506330645062706260629}{2959}{0648062E064506330645062706260629}{[<0136011A010F01410150024C02480023>]TJ}
\GA{0648062E06450633064A0646}{2458}{0648062E06450633064A0646}{[<01EB01E90150024C02480023>]TJ}
\GA{0648062F}{850}{0648062F}{[<00140023>]TJ}
\GA{0648062F0642064A06420629}{2146}{0648062F0642064A06420629}{[<0136012B0121012900140023>]TJ}
\GA{06480630063106270639}{2006}{06480630063106270639}{[<001B000D001600150023>]TJ}
\GA{0648063006440643}{1853}{0648063006440643}{[<026B026800150023>]TJ}
\GA{064806310627062806390629}{1951}{064806310627062806390629}{[<01360116011C000D00160023>]TJ}
\GA{0648063106280639}{1565}{0648063106280639}{[<0112011C>-83 <00160023>]TJ}
\GA{06480631062806390647}{1817}{06480631062806390647}{[<01350116011C>-83 <00160023>]TJ}
\GA{064806310641063906460627}{1933}{064806310641063906460627}{[<010F01230116012A00160023>]TJ}
\GA{0648063106410639064606270647}{2302}{0648063106410639064606270647}{[<0022010F01230116012A00160023>]TJ}
\GA{06480632}{799}{06480632}{[<00170023>]TJ}
\GA{06480632062F06460627}{1668}{06480632062F06460627}{[<010F011D001400170023>]TJ}
\GA{06480632064A0627062F0629}{2159}{06480632064A0627062F0629}{[<000F0014010F011B>-122 <00170023>]TJ}
\GA{06480632064A062F}{1533}{06480632064A062F}{[<017D0179>-83 <00170023>]TJ}
\GA{064806330627062806390629}{2132}{064806330627062806390629}{[<01360116011C010F014E0023>]TJ}
\GA{064806330627062F06330629}{2594}{064806330627062F06330629}{[<0136014E0014010F014E0023>]TJ}
\GA{0648063306280639}{1705}{0648063306280639}{[<01120122014E0023>]TJ}
\GA{06480633062806390629}{1957}{06480633062806390629}{[<013601160122014E0023>]TJ}
\GA{06480633062806390645062706260629}{2839}{06480633062806390645062706260629}{[<0136011A010F014101160122014E0023>]TJ}
\GA{064806330628063906480646}{2495}{064806330628063906480646}{[<0021015901160122014E0023>]TJ}
\GA{0648063306280639064A}{2093}{0648063306280639064A}{[<01CB019B0122014E0023>]TJ}
\GA{0648063306280639064A0646}{2338}{0648063306280639064A0646}{[<01EB01E901160122014E0023>]TJ}
\GA{06480633062A0629}{1591}{06480633062A0629}{[<01360124014E0023>]TJ}
\GA{06480633062A0645062706260629}{2156}{06480633062A0645062706260629}{[<0136011A010F01DA01D902750023>]TJ}
\GA{06480633062A06480646}{2129}{06480633062A06480646}{[<002101590124014E0023>]TJ}
\GA{06480633062A064A0646}{1972}{06480633062A064A0646}{[<01EB01E90124014E0023>]TJ}
\GA{064806330637062D}{2158}{064806330637062D}{[<012D0157014E0023>]TJ}
\GA{064806330645064A062A06470627}{2029}{064806330645064A062A06470627}{[<010F0266026401210250024D0023>]TJ}
\GA{06480633064606480631062F}{2406}{06480633064606480631062F}{[<0014001601590123014E0023>]TJ}
\GA{064806330647064806440629}{2094}{064806330647064806440629}{[<024302400159026702180023>]TJ}
\GA{0648063606310628}{2412}{0648063606310628}{[<000E0202021C0023>]TJ}
\GA{06480636063106280647}{2138}{06480636063106280647}{[<0135011C>-83 <0202021C0023>]TJ}
\GA{064806360639}{1591}{064806360639}{[<011201480023>]TJ}
\GA{0648063606390641}{2469}{0648063606390641}{[<0128011601480023>]TJ}
\GA{06480636063906460627}{1937}{06480636063906460627}{[<010F0123011601480023>]TJ}
\GA{064806360639064606270647}{2306}{064806360639064606270647}{[<0022010F0123011601480023>]TJ}
\GA{0648063606390647}{1843}{0648063606390647}{[<0135011601480023>]TJ}
\GA{0648063606440639064A}{2176}{0648063606440639064A}{[<01CB019B013E01480023>]TJ}
\GA{064806370631064A0642}{2229}{064806370631064A0642}{[<0143011B>-122 <014501550023>]TJ}
\GA{0648063906340631}{1810}{0648063906340631}{[<0202021B01140023>]TJ}
\GA{064806390634063106480646}{2782}{064806390634063106480646}{[<002100230202021B01140023>]TJ}
\GA{0648063906340631064A0646}{2600}{0648063906340631064A0646}{[<01A901A7>-83 <0202021B01140023>]TJ}
\GA{0648063906440649}{1454}{0648063906440649}{[<0185018402120023>]TJ}
\GA{0648063A06440637}{1738}{0648063A06440637}{[<0153013E02110023>]TJ}
\GA{06480641064A}{1113}{06480641064A}{[<025802540023>]TJ}
\GA{0648064206270644}{1527}{0648064206270644}{[<001F010F01290023>]TJ}
\GA{06480642062A}{1578}{06480642062A}{[<011701290023>]TJ}
\GA{06480642062F}{1166}{06480642062F}{[<012701290023>]TJ}
\GA{064806420631064A0628}{2188}{064806420631064A0628}{[<01E301DC>-83 <014501290023>]TJ}
\GA{0648064206330645064606270647}{2568}{0648064206330645064606270647}{[<0022010F01230141015001290023>]TJ}
\GA{064806420639}{1188}{064806420639}{[<011201290023>]TJ}
\GA{0648064206480639}{1580}{0648064206480639}{[<001B015901290023>]TJ}
\GA{0648064306270646}{1600}{0648064306270646}{[<002102370231>146 <0023>]TJ}
\GA{0648064306300627}{1401}{0648064306300627}{[<000D023E023B>293 <0023>]TJ}
\GA{0648064306330631}{1846}{0648064306330631}{[<0202021A013A>146 <0023>]TJ}
\GA{06480643063306310627}{2063}{06480643063306310627}{[<000D0202021A013A>146 <0023>]TJ}
\GA{0648064306450627}{1048}{0648064306450627}{[<023A02390238>146 <0023>]TJ}
\GA{0648064406230646}{1614}{0648064406230646}{[<0021018E018B0023>]TJ}
\GA{064806440627}{1042}{064806440627}{[<018D018B0023>]TJ}
\GA{064806440628064A062706460647}{1861}{064806440628064A062706460647}{[<0135011D010F01210122013D0023>]TJ}
\GA{0648064406330647064806440629}{2305}{0648064406330647064806440629}{[<0243024001590267021A013D0023>]TJ}
\GA{064806440644062A062706330639}{2313}{064806440644062A062706330639}{[<0112014E010F0124026902680023>]TJ}
\GA{064806440644062B06270644062B}{2310}{064806440644062B06270644062B}{[<0118013D010F0125026902680023>]TJ}
\GA{064806440644062B062706450646}{2256}{064806440644062B062706450646}{[<01420140010F0125026902680023>]TJ}
\GA{064806440644062B06270646064A}{1986}{064806440644062B06270646064A}{[<02580252010F0125026902680023>]TJ}
\GA{064806440644062D0627062F064A}{2471}{064806440644062D0627062F064A}{[<00250014010F016E016C016B0023>]TJ}
\GA{064806440644062E062706450633}{2725}{064806440644062E062706450633}{[<014C0140010F016D016C016B0023>]TJ}
\GA{0648064406440631062706280639}{2022}{0648064406440631062706280639}{[<0112011C000D0145026902680023>]TJ}
\GA{0648064406440633062706280639}{2259}{0648064406440633062706280639}{[<0112011C010F0150026902680023>]TJ}
\GA{06480644064406330627062F0633}{3018}{06480644064406330627062F0633}{[<00180014010F0150026902680023>]TJ}
\GA{0648064406440639062706340631}{2271}{0648064406440639062706340631}{[<02020219010F0116026902680023>]TJ}
\GA{064806440644063906340631064A0646}{2868}{064806440644063906340631064A0646}{[<01A901A7>-83 <0202021B0116026902680023>]TJ}
\GA{0648064406450627}{984}{0648064406450627}{[<010F018A01890023>]TJ}
\GA{06480644064706300627}{1553}{06480644064706300627}{[<000D012601BC01BB0023>]TJ}
\GA{064806440648}{920}{064806440648}{[<0159013D0023>]TJ}
\GA{06480644064A06430646}{2022}{06480644064A06430646}{[<0142013B0121013D0023>]TJ}
\GA{064806450627}{1018}{064806450627}{[<010F01400023>]TJ}
\GA{06480645062706260629}{1587}{06480645062706260629}{[<0136011A010F01400023>]TJ}
\GA{06480645062D064A0637}{2000}{06480645062D064A0637}{1 0 0 1 0 0 Tm<0153>Tj 1 0 0 1 751 0 Tm<0121>Tj 1 0 0 1 995 0 Tm<01F5>Tj 1 0 0 1 1050 -19 Tm<01A6>Tj 1 0 0 1 1600 0 Tm<0023>Tj}
\GA{06480645063106280639}{1990}{06480645063106280639}{[<0112011C>-88 <019E019C0023>]TJ}
\GA{0648064506310641064806390647}{2628}{0648064506310641064806390647}{[<013502120159012A019E019C0023>]TJ}
\GA{06480645063106430632}{1671}{06480645063106430632}{[<01C901C8>391 <019E019C0023>]TJ}
\GA{064806450633062A063906450644}{3074}{064806450633062A063906450644}{[<013C014101160124015001400023>]TJ}
\GA{064806450634062706280647064A0646}{2877}{064806450634062706280647064A0646}{[<01EB01E90266025E010F015101400023>]TJ}
\GA{0648064506340643064806430627}{2918}{0648064506340643064806430627}{[<02370231>146 <0159013B015101400023>]TJ}
\GA{064806450639}{1282}{064806450639}{[<011201400023>]TJ}
\GA{064806450642062F06270631}{2254}{064806450642062F06270631}{[<0016000D0127012B01400023>]TJ}
\GA{064806450646}{1404}{064806450646}{[<014201400023>]TJ}
\GA{0648064506460647}{1412}{0648064506460647}{[<0135012301400023>]TJ}
\GA{06480645064606470627062C0627}{2311}{06480645064606470627062C0627}{[<010F0215010F0266026301400023>]TJ}
\GA{064806460623062E0630}{1956}{064806460623062E0630}{[<012602130110011D0023>]TJ}
\GA{06480646062A06310643}{1796}{06480646062A06310643}{[<001E01B801B5011D0023>]TJ}
\GA{06480646062C06390644}{2052}{06480646062C06390644}{[<013C011601F602080023>]TJ}
\GA{06480646062D06300641}{2496}{06480646062D06300641}{[<001C012601F502080023>]TJ}
\GA{06480646062E0631062C0647}{2370}{06480646062E0631062C0647}{[<01350215014501F402080023>]TJ}
\GA{06480646063106410639}{1732}{06480646063106410639}{[<0112012A016301600023>]TJ}
\GA{064806460631064A062F}{1678}{064806460631064A062F}{[<017D0179>-83 <016301600023>]TJ}
\GA{064806460632064A062F}{1678}{064806460632064A062F}{[<017D0179>-83 <016201600023>]TJ}
\GA{06480646063306280629}{1734}{06480646063306280629}{[<0136012201B001AE0023>]TJ}
\GA{064806460633062A06420635064A}{2973}{064806460633062A06420635064A}{[<0203021F012B012401B001AE0023>]TJ}
\GA{0648064606330645064A0647}{2197}{0648064606330645064A0647}{[<01350121014101B001AE0023>]TJ}
\GA{0648064606330645064A06470627}{2261}{0648064606330645064A06470627}{[<010F02660261014101B001AE0023>]TJ}
\GA{0648064606350641}{2317}{0648064606350641}{[<0128014B011D0023>]TJ}
\GA{0648064606350644}{1956}{0648064606350644}{[<013C014B011D0023>]TJ}
\GA{064806460636063106280647}{2305}{064806460636063106280647}{[<0135011C>-83 <0202021E011D0023>]TJ}
\GA{0648064606360639}{1805}{0648064606360639}{[<0112014A011D0023>]TJ}
\GA{06480646064106310636}{2523}{06480646064106310636}{[<00190145012C011D0023>]TJ}
\GA{064806460642063306450647}{2378}{064806460642063306450647}{[<013501410150012B011D0023>]TJ}
\GA{0648064606420635064606270647}{2532}{0648064606420635064606270647}{[<0022010F0123014B012B011D0023>]TJ}
\GA{06480646064206480644}{1916}{06480646064206480644}{[<001F0159012B011D0023>]TJ}
\GA{064806460643062A0628}{2305}{064806460643062A0628}{[<01190124013B011D0023>]TJ}
\GA{0648064606440642064A}{1689}{0648064606440642064A}{[<016A0167013E011D0023>]TJ}
\GA{06480646064606350641}{2569}{06480646064606350641}{[<0128014B019701DF0023>]TJ}
\GA{064806460646064206350647}{2321}{064806460646064206350647}{[<0135014B012B019701DF0023>]TJ}
\GA{06480647}{769}{06480647}{[<00220023>]TJ}
\GA{0648064706300627}{1540}{0648064706300627}{[<000D012601370023>]TJ}
\GA{0648064706300647}{1692}{0648064706300647}{[<0022012601370023>]TJ}
\GA{064806470640}{1037}{064806470640}{[<027401370023>]TJ}
\GA{06480647064306300627}{1935}{06480647064306300627}{[<000D023E023C01370023>]TJ}
\GA{064806470648}{1197}{064806470648}{[<015901370023>]TJ}
\GA{06480648062A0631}{1409}{06480648062A0631}{[<0163016100230023>]TJ}
\GA{0648064806360639}{1991}{0648064806360639}{[<0112014800230023>]TJ}
\GA{064806480636063906460627}{2337}{064806480636063906460627}{[<010F01230116014800230023>]TJ}
\GA{0648064A062806420649}{1848}{0648064A062806420649}{[<01690167019601DC>-83 <0023>]TJ}
\GA{0648064A062D06350644}{2491}{0648064A062D06350644}{[<013C014B01F50206>-83 <0023>]TJ}
\GA{0648064A063306270631}{1822}{0648064A063306270631}{[<0016010F01B001AC>-83 <0023>]TJ}
\GA{0648064A06330631064A}{2310}{0648064A06330631064A}{[<0025020201FF01FC>-83 <0023>]TJ}
\GA{0648064A0634062706280647}{1992}{0648064A0634062706280647}{[<0135011C010F01B101AC>-83 <0023>]TJ}
\GA{0648064A063406310649}{2310}{0648064A063406310649}{[<00240202020001FC>-83 <0023>]TJ}
\GA{0648064A0635064A0631}{1983}{0648064A0635064A0631}{[<01B801B2014B011B>-122 <0023>]TJ}
\GA{0648064A064306480646}{2217}{0648064A064306480646}{[<00210159013B011B>-122 <0023>]TJ}
\GA{0648064A06460628063A064A}{2166}{0648064A06460628063A064A}{[<01CB019A012202280220>-83 <0023>]TJ}
\GA{0648064E}{400}{0648064E}{[61 <0029>-61 <0023>]TJ}
\GA{0648064E0628064E062D0652062C064B0627}{1888}{0648064E0628064E062D0652062C064B0627}{[<010F>92 <0026>-92 <0217>94 <002D>-94 <01F5>-76 <0029>76 <0207>-22 <0029>-61 <0023>]TJ}
\GA{0649}{764}{0649}{[<0024>]TJ}
\GA{064A}{764}{064A}{[<0025>]TJ}
\GA{064A0627}{419}{064A0627}{[<010F011B>]TJ}
\GA{064A0628}{1067}{064A0628}{[<01E301DC>]TJ}
\GA{064A062806420649}{1365}{064A062806420649}{[<01690167019601DC>]TJ}
\GA{064A06280644063A}{1153}{064A06280644063A}{[<0111013E019601DC>]TJ}
\GA{064A062A0645}{750}{064A062A0645}{[<01720171011B>]TJ}
\GA{064A062A064A06420646}{1795}{064A062A064A06420646}{[<0142012B012102290220>]TJ}
\GA{064A062C}{647}{064A062C}{[<02100204>]TJ}
\GA{064A062C062706480632}{1670}{064A062C062706480632}{[<00170023010F01F60206>]TJ}
\GA{064A062D}{647}{064A062D}{[<020F0204>]TJ}
\GA{064A062D062A0627062C}{1776}{064A062D062A0627062C}{[<0012010F012401F50206>]TJ}
\GA{064A062D063306280647}{1833}{064A062D063306280647}{[<01350122015001F50206>]TJ}
\GA{064A062D06350644}{2008}{064A062D06350644}{[<013C014B01F50206>]TJ}
\GA{064A062E0631062C}{1646}{064A062E0631062C}{[<0012014501F40206>]TJ}
\GA{064A062F}{651}{064A062F}{[<017D0179>]TJ}
\GA{064A0632}{475}{064A0632}{[<0162015E>]TJ}
\GA{064A0632064A062F}{1209}{064A0632064A062F}{[<017D0179>-83 <0162015E>]TJ}
\GA{064A063306270631}{1339}{064A063306270631}{[<0016010F01B001AC>]TJ}
\GA{064A063306270648064A}{2104}{064A063306270648064A}{[<00250023010F01B001AC>]TJ}
\GA{064A0633062A064406320645}{1947}{064A0633062A064406320645}{[<00200144013E012401B001AC>]TJ}
\GA{064A0635064A0631}{1461}{064A0635064A0631}{[<01B801B2014B011B>]TJ}
\GA{064A0637}{941}{064A0637}{[<0153011B>]TJ}
\GA{064A0639062A062F}{1271}{064A0639062A062F}{[<012701240116011B>]TJ}
\GA{064A0642062F062D}{1700}{064A0642062F062D}{[<00130127012B011B>]TJ}
\GA{064A06420639}{1061}{064A06420639}{[<0112012B011B>]TJ}
\GA{064A0643062A06410649}{1924}{064A0643062A06410649}{[<016901680124013B011B>]TJ}
\GA{064A064306480646}{1695}{064A064306480646}{[<00210159013B011B>]TJ}
\GA{064A0644064A0647}{1010}{064A0644064A0647}{[<01350121013E011B>]TJ}
\GA{064A0645064A0646}{1198}{064A0645064A0646}{[<01EB01E901C601C1>]TJ}
\GA{064A0645064A06460647}{1305}{064A0645064A06460647}{[<01350123012101C601C1>]TJ}
\GA{064A0645064A064606470627}{1369}{064A0645064A064606470627}{[<010F02660263012101C601C1>]TJ}
\GA{064A06460628063A064A}{1683}{064A06460628063A064A}{[<01CB019A012202280220>]TJ}
\GA{064A0647}{569}{064A0647}{[<0135011B>]TJ}
\GA{064A064706450644}{1638}{064A064706450644}{[<013C01410266025D>]TJ}
\GA{064A0648}{535}{064A0648}{[<0159011B>]TJ}
\GA{064A0648062A063106470627}{1825}{064A0648062A063106470627}{[<010F0137016301610159011B>]TJ}
\GA{064A064E06430652}{1012}{064A064E06430652}{[-174 <002D>174 <0139>212 <0029>-212 <011B>]TJ}
\GA{064A064E06480652}{535}{064A064E06480652}{[36 <002D>-36 <0159>212 <0029>-212 <011B>]TJ}
\GA{0660}{585}{0660}{[<0030>]TJ}
\GA{0661}{585}{0661}{[<0031>]TJ}
\GA{06610660}{1170}{06610660}{[<00310030>]TJ}
\GA{0661066006690662}{2340}{0661066006690662}{[<0031003000390032>]TJ}
\GA{0661066306610661}{2340}{0661066306610661}{[<0031003300310031>]TJ}
\GA{0662}{585}{0662}{[<0032>]TJ}
\GA{0663}{585}{0663}{[<0033>]TJ}
\GA{0664}{585}{0664}{[<0034>]TJ}
\GA{0665}{585}{0665}{[<0035>]TJ}
\GA{0666}{585}{0666}{[<0036>]TJ}
\GA{0667}{585}{0667}{[<0037>]TJ}
\GA{0668}{585}{0668}{[<0038>]TJ}
\GA{066806600660066306630665066106660668}{5265}{066806600660066306630665066106660668}{[<003800300030003300330035003100360038>]TJ}
\GA{066806600665066306600666066306660668}{5265}{066806600665066306600666066306660668}{[<003800300035003300300036003300360038>]TJ}
\GA{0669}{585}{0669}{[<0039>]TJ}
\GA{067E064E06460652062C}{1100}{067E064E06460652062C}{[<012E>60 <002D>-60 <0197>149 <0029>-149 <01DD>]TJ}
\GL{0621}\GL{0622}\GL{0623}\GL{0624}\GL{0625}\GL{0626}\GL{0627}\GL{0628}%
\GL{0629}\GL{062A}\GL{062B}\GL{062C}\GL{062D}\GL{062E}\GL{062F}\GL{0630}%
\GL{0631}\GL{0632}\GL{0633}\GL{0634}\GL{0635}\GL{0636}\GL{0637}\GL{0638}%
\GL{0639}\GL{063A}\GL{0640}\GL{0641}\GL{0642}\GL{0643}\GL{0644}\GL{0645}%
\GL{0646}\GL{0647}\GL{0648}\GL{0649}\GL{064A}\GL{064B}\GL{064C}\GL{064D}%
\GL{064E}\GL{064F}\GL{0650}\GL{0652}\GL{067E}\GN{0660}\GN{0661}\GN{0662}%
\GN{0663}\GN{0664}\GN{0665}\GN{0666}\GN{0667}\GN{0668}\GN{0669}\GP{060C}%
\GP{061B}\GP{061F}%
 
\AddChapter{about}{About this book}{}
\AddChapter{contents}{Contents}{}
\AddChapter{s0}{What was known and what is wanted}{خطبة الكتاب}
\AddChapter{s1}{From one chord to the next}{الفصل الأول في معرفة وتر قوس هي مجموع القوس المعلومة الوتر ونصف تمامها إلى نصف الدور}
\AddChapter{s2}{The polygon inside the circle and the one around it}{الفصل الثاني في معرفة محيط أي مضلع يكون في الدائرة ومحيط المضلع الذي عليها المشابه له}
\AddChapter{s3}{How many sides?}{الفصل الثالث في أنا نقسم المحيط بكم ضلعا ونستقصي في العمل إلى أية مرتبة ليحصل لنا المحيط بحيث لا يعتد بشعرة}
\AddChapter{s4}{How many places?}{في المرتبة التي ننتهي إليها في العمل}
\AddChapter{s5}{The plan of the 28 operations}{الفصل الرابع في الأعمال}
\AddChapter{s6}{The 28 square roots}{جداول الأعمال}
\AddChapter{s7}{The side of the last polygon}{الفصل الخامس في استخراج ضلع واحد من المضلع الذي يكون أضلاعه في الدائرة ا ب ح يو يب مح}
\AddChapter{s8}{The two perimeters and the circle between them}{الفصل السادس في استخراج محيط المضلع الذي في الدائرة والذي عليها المتشابهان}
\AddChapter{s9}{What was neglected}{الفصل السابع فيما يعتد عن إهمال الكسور الزائدة أو الباقية في آخر مراتب الأعمال السابقة}
\AddChapter{s10}{The circumference in decimal fractions}{الفصل الثامن في تحويل مقدار المحيط إلى الرقوم الهندية على أن نصف القطر واحد}
\AddChapter{s11}{How to find the circumference from the radius}{الفصل التاسع في كيفية العمل بالجدولين}
\AddChapter{s12}{How to find the radius from the circumference}{في معرفة القطر من المحيط}
\AddChapter{s13}{How wrong the common rule is}{الفصل العاشر في معرفة التفاوت بين ما هو المشهور والمستعمل عند القوم وبين ما حصلناه}
\AddChapter{s14}{The chords that prove the mistakes}{الخاتمة في إثبات غلط أبي الوفاء وأبي الريحان}
\AddChapter{s15}{The test of Abū al-Wafāʾ and al-Bīrūnī}{في استخراج وتر جزء ونصف وامتحان ما حسبه أبو الوفاء وامتحان وتر الجزئين}
\AddChapter{notes}{Notes}{}
\AddChapter{words}{Glossary}{}
\AddChapter{original}{The Arabic text}{}
\AddChapter{readings}{Readings}{}
\AddChapter{earlier}{Who worked on this text before}{}
\AddChapter{made}{How the English was made}{}
\AddChapter{edition}{Text, sources, and credits}{}

\renewcommand{\ENtitle}{al-K\=ash\={\i}, \emph{The Treatise on the Circumference}}
\begin{document}
\pagestyle{nila}
\WideText\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{al-Kashi, The Treatise on the Circumference}
\ENhead{\Series{ARABIC AND ENGLISH}}\vskip 8mm\SAhead{\fontsize{25}{38}\selectfont\color{Ink}الرسالة المحيطية}\SAhead{\fontsize{13.4}{22}\selectfont\color{Ink}غياث الدين جمشيد الكاشي}\vskip 4mm\ENhead{\fontsize{25}{30}\selectfont\color{Ink}al-Kāshī}\vskip 3pt\ENhead{\fontsize{18}{23}\selectfont\color{Ink}The Treatise on the Circumference}\vskip 4pt\ENhead{\fontsize{12.4}{16.4}\selectfont\color{Ink}The circumference of the circle to sixteen decimals, calculated in Samarkand in 1424, with all its 28 square roots}\vskip 5mm\Rule\vskip 5mm
{\ENset\fontsize{11}{15.6}\selectfont\noindent How exactly can one know the circumference of a circle? Al-Kāshī sets himself a measure: in a circle 600,000 times as wide as the Earth the error shall be less than the breadth of a horsehair. He begins with the hexagon, doubles its sides 27 times, and comes to a polygon with 805,306,368 sides. For this he draws 28 square roots, one from the other, each to twenty places in the reckoning by sixties, and he writes all of them down so that others can check them. The result is right in every digit: 6.2831853071795865 for the radius one. For 172 years nobody is known to have come further. On the way he explains fractions in tenths, hundredths, and thousandths, which he calls his own invention, puts the digits into verses, and shows where two great predecessors went wrong.\par}\vskip 6mm
\begin{multicols}{2}\raggedcolumns\textwidth\linewidth
\CRow{about}{0}{About this book}{}{0}
\CRow{contents}{0}{Contents}{}{0}
\CRow{s0}{0}{Preface and two theorems}{}{0}
\CRow{s3}{0}{How many sides, how many places}{}{0}
\CRow{s5}{0}{The 28 square roots}{}{0}
\CRow{s8}{0}{The circumference}{}{0}
\CRow{s10}{0}{Decimal fractions}{}{0}
\CRow{s11}{0}{The use of the tables}{}{0}
\CRow{s14}{0}{The proof of the mistakes}{}{0}
\CRow{notes}{0}{Notes}{}{0}
\CRow{words}{0}{Glossary}{}{0}
\CRow{original}{0}{The Arabic text}{}{0}
\CRow{readings}{0}{Readings}{}{0}
\CRow{earlier}{0}{Who worked on this text before}{}{0}
\CRow{made}{0}{How the English was made}{}{0}
\CRow{edition}{0}{Text, sources, and credits}{}{0}
\end{multicols}
\vfill\Rule\vskip 6pt{\ENset\sffamily\fontsize{8.6}{11.4}\selectfont\color{Ink}\noindent\textbf{Earlier work.} Paul Luckey translated the treatise into German, with a commentary (1953); 24 of the 28 root tables are left out there. Boris A. Rosenfeld and Adolf P. Yushkevich translated it into Russian (1954 and 1956). Mohammad K. Azarian translated the first section (2004) and the introduction (2009) into English and wrote a summary of the whole (2010). A complete English translation is not known to us. See \Go{earlier}{Who worked on this text before}.\par\vskip 5pt\noindent\textbf{Generated under the coordination of Floris Alderliefste.} Arabic text AI-transcribed from the facsimile of the manuscript in Mashhad and compared with the printed text of 1953, first glossary, calculations, and first English translation by Google Gemini 4 Carbon (effort high). That English read beside the Arabic by Anthropic Claude Opus 5.6 (effort high). All tables cell by cell, the 28 root extractions, notes, and glossary by Claude Opus 5.6 (effort extra high). The English as it stands here, written anew from the Arabic, the figures, and the typesetting by Claude Opus 5.6 (effort max); the new English read beside the Arabic by another Claude Opus 5.6 (effort high).\par}\clearpage
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About this book}{}{}\Full{\textbf{The man.} Ghiyāth al-Dīn Jamshīd al-Kāshī came from Kāshān in Iran and calls himself a physician. He was one of the astronomers whom Ulugh Beg, the ruler of Samarkand, gathered around him, and he died there on 22 June 1429. This treatise is of July 1424.}
\Full{\textbf{The way.} If one adds the diameter to the chord of an arc and multiplies by the radius, one has the square of the chord of a larger arc, that which lies halfway to the semicircle (passage 4). So one addition and one square root lead from a polygon to the one with twice as many sides. He does this 28 times. The last root gives the side of the polygon in the circle, and a simple proportion the polygon around it. Between the two lies the circumference, and they differ by less than half a hair.}
\Full{\textbf{The tables.} Before he calculates he works out how many sides and how many places he needs, and afterward he follows every rounding through to the end. Each of the 28 roots fills a page of the manuscript, with two tests. They stand here one by one, cell by cell as he wrote them, for the first time in type as far as we know. The notes to passage 11 explain how one reads them.}
\Full{\textbf{How to read it.} Passages 1 to 5 are the introduction and the two theorems, 6 to 9 the plan, 10 to 16 the calculation, 17 to 22 the result and its errors. The root tables of passages 13 to 15 can be passed over; the last table of passage 15 shows the 28 roots side by side. Passages 23 and 24 bring the decimal fractions, 25 to 30 the use of two tables for any circle, 31 the error of $3\tfrac17$, 32 to 36 the proof that Abū al-Wafāʾ and al-Bīrūnī made a mistake. A click on the number of a passage leads to the Arabic, and the labels at the right lead to the notes.}
\Full{\textbf{Numbers.} He calculates in sixties. We write 6,16;59,28 for $6\cdot 60+16+\tfrac{59}{60}+\tfrac{28}{3600}$; the semicolon divides the whole number from the fraction. The places after it are minutes, seconds, thirds, and so on; a “unit of the ninth place” is $1/60^9$. A number that stands in the sixties is “raised once,” in the sixties of sixties “raised twice.” To raise a number by one place is to multiply it by 60, to lower it, to divide it by 60.}
\Full{\textbf{Letters and brackets.} The points of the figures are named after the Arabic letters: A, B, G, D, E, Z, H, T, I, K, L stand for \SA{ا ب ج د ه ز ح ط ي ك ل}. Square brackets hold what we have added. Beside a number they give the right value where the manuscript has a slip.}

\Ptitle{contents}{Contents}{BEFORE THE TEXT}{Contents}{}{}
\CRow{about}{0}{About this book}{}{3.4}
\CRow{s0}{0}{What was known and what is wanted}{}{3.4}
\CRow{s1}{0}{From one chord to the next}{}{3.4}
\CRow{s2}{0}{The polygon inside the circle and the one around it}{}{3.4}
\CRow{s3}{0}{How many sides?}{}{3.4}
\CRow{s4}{0}{How many places?}{}{3.4}
\CRow{s5}{0}{The plan of the 28 operations}{}{3.4}
\CRow{s6}{0}{The 28 square roots}{}{3.4}
\CRow{s7}{0}{The side of the last polygon}{}{3.4}
\CRow{s8}{0}{The two perimeters and the circle between them}{}{3.4}
\CRow{s9}{0}{What was neglected}{}{3.4}
\CRow{s10}{0}{The circumference in decimal fractions}{}{3.4}
\CRow{s11}{0}{How to find the circumference from the radius}{}{3.4}
\CRow{s12}{0}{How to find the radius from the circumference}{}{3.4}
\CRow{s13}{0}{How wrong the common rule is}{}{3.4}
\CRow{s14}{0}{The chords that prove the mistakes}{}{3.4}
\CRow{s15}{0}{The test of Abū al-Wafāʾ and al-Bīrūnī}{}{3.4}
\CRow{notes}{0}{Notes}{}{3.4}
\CRow{words}{0}{Glossary}{}{3.4}
\CRow{original}{0}{The Arabic text}{}{3.4}
\CRow{readings}{0}{Readings}{}{3.4}
\CRow{earlier}{0}{Who worked on this text before}{}{3.4}
\CRow{made}{0}{How the English was made}{}{3.4}
\CRow{edition}{0}{Text, sources, and credits}{}{3.4}

\clearpage
\HeadC{s0}{What was known and what is wanted}{Passages 1–3}{What was known and what is wanted}{}{خطبة الكتاب}
\OrigHead{\SA{خطبة الكتاب}}
\Guide{The best values up to his time leave the circumference of the heavens uncertain by a hundred thousand farsakhs and more, and two of them rest on mistakes. Al-Kāshī sets himself an aim: in a circle greater than the heavens the error shall be less than a horsehair.}
\Pr{\AtKey{eP01}\Mk{mP01}{1}{10}{0}{0}}{\hyperlink{oP01}{\color{Ochre}1}}{In the name of God, the Merciful, the Compassionate.}
\Pr{}{}{Praise be to God, who knows the ratio of the diameter to the circumference and is acquainted with the measure of all that is compound and all that is simple, Creator of the earth and the heavens, who set light in the darkness. Blessing and peace upon Muḥammad the Chosen, the center of the circle of prophethood and the circumference around the regions of right guidance and justice, and upon his good family and his pure companions.}
\Pr{}{}{Now to the matter. The neediest of God’s creatures for His forgiveness, Jamshīd ibn Masʿūd ibn Maḥmūd, the physician from Kāshān, called Ghiyāth (may God make his circumstances good), says:}
\Pr{}{}{Archimedes proved that the circumference is greater than three times the diameter, by less than a seventh of the diameter and by more than ten parts of seventy-one. These two amounts differ by one part in 497. So in a circle whose diameter is 497 cubits, or rods, or farsakhs, the circumference remains unknown, or in doubt, within one cubit, or rod, or farsakh. In the greatest circle on the globe of the Earth it remains unknown within five farsakhs, because the diameter of the Earth is about five times that number of farsakhs. And in the belt of the sphere of the zodiac it remains unknown by much more than a hundred thousand farsakhs. These amounts are monstrous for circumferences. How will it be with areas?}
\Pr{}{}{The reason is this. He found the perimeter of a polygon with ninety-six sides in the circle. It is less than the circumference of the circle, because each of its sides is shorter than the arc whose chord it is, and so all the sides together are shorter than the circumference around them. He also found the perimeter of another polygon, similar to the first, around the circle, and proved that it is more than the circumference, by the first proposition of the first book of his treatise. The two differ by the amount just named.}
\Pr{\AtKey{eP02}\Mk{mP02}{11}{22}{0}{0}}{\hyperlink{oP02}{\color{Ochre}2}}{Abū al-Wafāʾ al-Būzjānī found the chord of half a part, of the 360 parts of the circumference, in the parts of which the diameter has 120, by an approximate calculation. He multiplied it by 720 and had the perimeter of the polygon in the circle. He also found the perimeter of the similar polygon around it, and he says: If the diameter is 120, the circumference is 376 and a fraction, which is more than 59 minutes, 10 seconds, 59 thirds, and less than 59 minutes, 23 seconds, 54 thirds, 12 fourths. The two amounts differ by 12 seconds, 55 thirds, 12 fourths. In the greatest circle on the Earth that comes close to a thousand cubits. Besides, he made a mistake in the chord of half a part. He took it as 0;31,24,55,54,55, and that is not right. The right value is 0;31,24,56,58,36, and we shall prove it.}
\Pr{}{}{Abū al-Rayḥān al-Bīrūnī found the chord of two parts of the 360 of the circumference. From it he had the perimeter of a polygon with 180 sides in the circle, 6,16;59,10,48,00, and that of the similar one around it, 6,17;01,58,19,06. He took half their sum as the circumference of the circle and converted it, from the denominator of the fraction in these digits, into Indian numerals, the diameter being one. In a circle as large as the greatest on the Earth that makes nearly a farsakh. Besides, he made a mistake in the chord of two parts. He calculated it as 2;05,39,43,36, and it ought to be 2;05,39,26,22. Yet in the table of sines of his \emph{Canon of Masʿūd} he has the sine of one part, which is half the chord of two parts, as 1;02,49,43, and that is right. He made the mistake in doubling it.}
\Pr{\AtKey{eP03}\Mk{mP03}{23}{25}{0}{0}}{\hyperlink{oP03}{\color{Ochre}3}}{Since these works are defective, we wished to find the circumference of the circle, in the parts in which the diameter is known, in such a way that we are certain of this: the difference between it and the truth does not come to one hair, which is a sixth of the width of a medium-sized barleycorn, in a circle whose diameter is six hundred thousand times the diameter of the Earth. In a smaller circle it then counts for nothing.}
\Pr{}{}{So I wrote this treatise, which contains the way to find it. I called it \emph{The Treatise on the Circumference} and put it into ten sections and a conclusion, asking the help of God, the Mighty, the Giver. He is the guide to the right way.}
\HeadC{s1}{From one chord to the next}{Passage 4}{From one chord to the next}{}{الفصل الأول في معرفة وتر قوس هي مجموع القوس المعلومة الوتر ونصف تمامها إلى نصف الدور}
\OrigHead{\SA{الفصل الأول في معرفة وتر قوس هي مجموع القوس المعلومة الوتر ونصف تمامها إلى نصف الدور}}
\Guide{The theorem on which everything rests. If a chord is known, one addition and one square root give the chord of a larger arc, that which lies halfway to the semicircle.}
\par\needspace{105pt}
\Pr{\AtKey{eP04}\Mk{mP04}{26}{33}{0}{0}}{\hyperlink{oP04}{\color{Ochre}4}}{\textbf{Section 1. How to know the chord of an arc that is made up of an arc with a known chord and half its supplement to the semicircle.}}
\Pr{}{}{I say: Add the diameter to the chord of any arc that is less than half the circumference. The product of this sum and the radius is equal to the square of the chord of another arc, the one that is made up of the first arc and half its supplement to the semicircle.}
\Pr{}{}{To show this, we draw on the line \emph{AB} the semicircle \emph{AGB} about the center \emph{E} and join the chord \emph{AG}, wherever it may fall. We bisect the arc \emph{GB}, its supplement to the semicircle, at the point \emph{D}, and join \emph{AD}. The claim is that the product of the radius and the sum of \emph{AB} and \emph{AG} is equal to the square of \emph{AD}.}
\FigWith{\ENset}{}{}{Proof. We join \emph{BD}. The angle \emph{ADB} is a right angle, by Proposition 30 of Book III of the \emph{Elements}. Then we draw from the point \emph{D} the perpendicular \emph{DZ} to the line \emph{AB}. This makes two triangles, \emph{DBZ} and \emph{DAZ}, similar to each other and to the triangle \emph{ADB}, by Proposition 8 of Book VI of the \emph{Elements}. So the diameter \emph{AB} is to \emph{AD} as \emph{AD} to \emph{AZ}, and by Proposition 19 of Book VII of the \emph{Elements} the product of the diameter \emph{AB} and \emph{AZ} is equal to the square of \emph{AD}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (35,0) arc[start angle=0,end angle=180,radius=35];
\draw[line width=0.45pt] (-35,0) -- (35,0);
\draw[line width=0.45pt] (-35,0) -- (-10.82,33.29);
\draw[line width=0.45pt] (-35,0) -- (20.57,28.32);
\draw[line width=0.45pt] (35,0) -- (20.57,28.32);
\draw[line width=0.45pt] (20.57,28.32) -- (20.57,0);
\draw[line width=0.45pt] (0,0) -- (-22.91,16.64);
\draw[line width=0.45pt] (0,0) -- (20.57,28.32);
\node[inner sep=0pt] at (-37.73,-0.99) {\FE{A}};
\node[inner sep=0pt] at (37.73,-0.99) {\FE{B}};
\node[inner sep=0pt] at (0,-2.9) {\FE{E}};
\node[inner sep=0pt] at (20.57,-2.9) {\FE{Z}};
\node[inner sep=0pt] at (-11.71,36.05) {\FE{G}};
\node[inner sep=0pt] at (22.28,30.66) {\FE{D}};
\node[inner sep=0pt] at (-24.69,18.93) {\FE{H}};
\end{tikzpicture}}{\textbf{Figure 1.} The theorem of the first section.\enspace{\color{Faint}Mashhad manuscript, p. 3}}{58}
\Pr{}{}{Then we draw from the point \emph{E} the perpendicular \emph{EH} to \emph{AG}. The point \emph{H} is the middle of \emph{AG}, by Proposition 3 of Book III of the \emph{Elements}. We join \emph{ED}. The angle \emph{BAG} at the circumference has half the arc \emph{GB} as its measure, and this is also the measure of the angle \emph{BED}. So the two angles are equal. The triangles \emph{AHE} and \emph{EZD} are then equal, because the angles at \emph{H} and \emph{Z} are right, the angles at \emph{E} and \emph{A} are equal, and the sides \emph{AE} and \emph{ED} are equal. So the side \emph{EZ} is equal to the side \emph{AH}, which is half of \emph{AG}.}
\Pr{}{}{Now the product of the diameter and \emph{AZ}, that is, the radius together with \emph{EZ}, or rather with half of \emph{AG}, was equal to the square of \emph{AD}. And the product of one of two lines and half the other is equal to the product of half the first and the whole of the other. So the product of the radius and the sum of the diameter and twice \emph{EZ}, that is, of the diameter and \emph{AG}, is equal to the square of \emph{AD}. That is what we wanted.}
\Pr{}{}{Therefore, if \emph{AG} is known in the parts of which the radius has sixty, we add the diameter to it and raise the sum by one place, and the result is the square of \emph{AD}.}
\HeadC{s2}{The polygon inside the circle and the one around it}{Passage 5}{The polygon inside the circle and the one around it}{}{الفصل الثاني في معرفة محيط أي مضلع يكون في الدائرة ومحيط المضلع الذي عليها المشابه له}
\OrigHead{\SA{الفصل الثاني في معرفة محيط أي مضلع يكون في الدائرة ومحيط المضلع الذي عليها المشابه له}}
\Guide{From the hexagon he comes by repeated halving to polygons with as many sides as he likes. The last chord gives the perimeter of the inner polygon and, without another root, that of the outer one.}
\par\needspace{105pt}
\Pr{\AtKey{eP05}\Mk{mP05}{34}{39}{0}{0}}{\hyperlink{oP05}{\color{Ochre}5}}{\textbf{Section 2. How to know the perimeter of any polygon in the circle, and that of the similar polygon around it.}}
\Pr{}{}{On the diameter \emph{AB} we draw the semicircle \emph{AGB} about the center \emph{E}, and we let \emph{AG} be a sixth of the circumference. The chord \emph{AG} is then equal to \emph{AE}, the radius, by Proposition 15 of Book IV of the \emph{Elements}. Then we bisect \emph{GB}, the supplement of \emph{AG} to the semicircle, at \emph{D}, and \emph{DB} at \emph{Z}, and \emph{ZB} at \emph{H}, and so on as far as we wish. By what we said in the section before, \emph{AD} becomes known from \emph{AG}, \emph{AZ} from \emph{AD}, \emph{AH} from \emph{AZ}, and so on as far as we want.}
\Pr{}{}{Suppose we have found \emph{AH} and want to know the chord \emph{BH}. We take the square of \emph{AH} from the square of the diameter, and the square of the chord \emph{BH} is left. For the angle \emph{AHB} is a right angle, by Proposition 30 of Book III of the \emph{Elements}, and so the square of \emph{AB} is equal to the squares of \emph{AH} and \emph{HB}, by the Figure of the Bride.}
\FigWith{\ENset}{}{}{Then we bisect the arc \emph{BH} at \emph{T} and join \emph{ET}, which bisects the chord at \emph{I}. We make \emph{KL} tangent to the circle at the point \emph{T}, by drawing from \emph{T} the perpendiculars \emph{TK} and \emph{TL} to \emph{TE} on both sides. We join \emph{EH} and produce it to \emph{L}, and likewise \emph{EB} to \emph{K}, so that \emph{KL} is parallel to \emph{BH}. As \emph{BH} is a side of the polygon in the circle, so \emph{KL} is a side of the similar polygon around it.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (40,0) arc[start angle=0,end angle=180,radius=40];
\draw[line width=0.45pt] (-40,0) -- (40,0);
\draw[line width=0.45pt] (-40,0) -- (-20,34.64);
\draw[line width=0.45pt] (-40,0) -- (20,34.64);
\draw[line width=0.45pt] (-40,0) -- (34.64,20);
\draw[line width=0.45pt] (-40,0) -- (38.64,10.35);
\draw[line width=0.45pt] (0,0) -- (38.64,10.35);
\draw[line width=0.45pt] (40,0) -- (38.64,10.35);
\draw[line width=0.45pt] (106,0) arc[start angle=0,end angle=38,radius=44];
\draw[line width=0.45pt] (62,0) -- (108.54,0);
\draw[line width=0.45pt] (62,0) -- (98.67,28.65);
\draw[line width=0.45pt] (62,0) -- (103.6,14.32);
\draw[line width=0.45pt] (106,0) -- (96.67,27.09);
\draw[line width=0.45pt] (108.54,0) -- (98.67,28.65);
\node[inner sep=0pt] at (-42.73,-0.99) {\FE{A}};
\node[inner sep=0pt] at (42.51,-1.45) {\FE{B}};
\node[inner sep=0pt] at (0,-2.9) {\FE{E}};
\node[inner sep=0pt] at (-21.45,37.15) {\FE{G}};
\node[inner sep=0pt] at (21.45,37.15) {\FE{D}};
\node[inner sep=0pt] at (37.15,21.45) {\FE{Z}};
\node[inner sep=0pt] at (41.44,11.1) {\FE{H}};
\node[inner sep=0pt] at (59.27,-0.99) {\FE{E}};
\node[inner sep=0pt] at (105.22,-2.9) {\FE{B}};
\node[inner sep=0pt] at (94.37,29.02) {\FE{H}};
\node[inner sep=0pt] at (106.5,15.1) {\FE{T}};
\node[inner sep=0pt] at (98.52,14.57) {\FE{I}};
\node[inner sep=0pt] at (110.91,-1.66) {\FE{K}};
\node[inner sep=0pt] at (100.61,30.81) {\FE{L}};
\end{tikzpicture}}{\textbf{Figure 2.} The polygon in the circle and the one around it. At the right the last arc is drawn once more, with a wider angle.\enspace{\color{Faint}Mashhad manuscript, p. 5}}{60}
\Pr{}{}{The triangles \emph{EKT} and \emph{ELT} are equal to each other and similar to the triangles \emph{EBI} and \emph{EHI}, which are equal too. So \emph{EI} is to \emph{ET}, the radius, as \emph{BI} to \emph{KT}, and \emph{BH} is to \emph{KL} in the same ratio. Therefore \emph{EI} is to \emph{IT}, the excess of the consequent over the antecedent, as the chord \emph{BH} to the excess of \emph{KL} over \emph{BH}. The same ratio holds between all the sides of the polygon in the circle, of which \emph{BH} is one, and all the excesses of the sides of the polygon around it, of which \emph{KL} is one, over those sides.}
\Pr{}{}{And \emph{EI} is half of \emph{AH}. For the triangles \emph{AHB} and \emph{EIB} are similar, because the angles at \emph{H} and \emph{I} are right, and the angle \emph{A} at the circumference, which stands on the arc \emph{BH}, is equal to the angle \emph{E} at the center, which stands on half the arc \emph{BH}, that is, on \emph{BT}. And \emph{EB} is half of \emph{AB}, so \emph{EI} is half of \emph{AH}.}
\Pr{}{}{So when \emph{EI} has become known, and \emph{BH}, and the ratios just named, both polygons become known, the one in the circle and the one around it. That is what we wanted.}
\HeadC{s3}{How many sides?}{Passages 6–8}{How many sides?}{}{الفصل الثالث في أنا نقسم المحيط بكم ضلعا ونستقصي في العمل إلى أية مرتبة ليحصل لنا المحيط بحيث لا يعتد بشعرة}
\OrigHead{\SA{الفصل الثالث في أنا نقسم المحيط بكم ضلعا ونستقصي في العمل إلى أية مرتبة ليحصل لنا المحيط بحيث لا يعتد بشعرة}}
\Guide{The hair is turned into a fraction of the circumference, and from this follows the number of sides: the triangle has to be doubled 28 times. A table gives the numbers of sides and the arcs.}
\par\needspace{279pt}
\Pr{\AtKey{eP06}\Mk{mP06}{40}{45}{0}{0}}{\hyperlink{oP06}{\color{Ochre}6}}{\textbf{Section 3. Into how many sides we divide the circumference, and to which place we carry the calculation, so that we have the circumference to less than a hair in the circle just named.}}
\par\needspace{236pt}
\Pr{}{}{Know that the circle whose diameter is six hundred thousand times the diameter of the Earth also has a circumference six hundred thousand times that of the Earth. So:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{47.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{114.12mm}}{\toprule 
One degree of it & 1,666 and \Fr{2}{3} times the circumference of the Earth\\
and a minute of it & 27 and \Fr{3}{4} times it, approximately\\
and a second of it & 3,704 farsakhs, approximately, the circumference of the Earth being 8,000 farsakhs\\
and a unit of the third place & 62 farsakhs, approximately\\
and a unit of the fourth place & a farsakh and a third of a tenth, approximately\\
and a unit of the fifth place & 206 cubits, approximately\\
and a unit of the sixth place & 3 cubits and a third, approximately\\
and a unit of the seventh place & a finger and a third of a finger, that is, 48 hairs\\
and a unit of the eighth place & four-fifths of the thickness of a hair from the mane of a packhorse, and even less\\
\bottomrule}{}\hss}
\Pr{}{}{This is when the circumference is 360. When it is 366 [376] and a fraction, a unit of the eighth place is much less than four-fifths of the thickness of a hair. So if we find the perimeters of two polygons whose difference does not reach one unit of the eighth place, then the difference between them does not reach one hair at all, and still more surely neither does the difference between either of them and the true circumference of the circle.}
\Pr{\AtKey{eP07}\Mk{mP07}{46}{52}{0}{0}}{\hyperlink{oP07}{\color{Ochre}7}}{You have learned two things. The polygon inside is to the excess of the polygon outside over it as the distance of the center of the circle from the middle of a side is to what this distance lacks to the radius. What it lacks is the distance of the middle of the side from the middle of the arc whose chord the side is, and this is the arrow of the arc, its sagitta. And the ratio of the radius to the circumference is less than a sixth, by less than a third of a seventh of it.}
\Pr{}{}{So we have to suppose a polygon in the circle with so many sides that the sagitta of the arc of each side is to what the sagitta lacks to the radius in a ratio less than that of a sixth of one unit of the eighth place to one, by a third of a seventh of it or more. That is, the sagitta is 8 units of the ninth place or less. The chord of the supplement of the arc of each side then falls short of the diameter by less than 16 units of the ninth place, because this chord is twice the distance just named. So the square of the diameter exceeds the square of this chord by less than about four times that, raised by one place, that is, by less than 1 unit of the seventh place and 4 of the eighth. Its root, which is the chord of each side, therefore does not exceed 7 units of the fourth place.}
\Pr{}{}{If we halve a third of the circumference twenty-eight times, we get an arc of 5 units of the fourth place, 47 of the fifth, and a fraction, in the parts of which the circumference has 360, as this table shows.}
\par\needspace{467pt}
\Pr{\AtKey{eP08}\Mk{mP08}{53}{55}{0}{0}}{\hyperlink{oP08}{\color{Ochre}8}}{Table in which the number of sides is doubled, one time after another, beginning with the triangle, and a third of the circumference is halved, one time after another:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{5.43mm}>{\raggedleft\arraybackslash}p{5.16mm}>{\raggedleft\arraybackslash}p{5.27mm}>{\raggedleft\arraybackslash}p{5.27mm}>{\raggedleft\arraybackslash}p{5.27mm}>{\raggedleft\arraybackslash}p{5.27mm}>{\raggedleft\arraybackslash}p{7.26mm}>{\raggedleft\arraybackslash}p{7.37mm}>{\raggedleft\arraybackslash}p{5.91mm}>{\raggedleft\arraybackslash}p{4.84mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}}{\toprule \TabHead{No.} & \TabHead{r. 5} & \TabHead{r. 4} & \TabHead{r. 3} & \TabHead{r. 2} & \TabHead{r. 1} & \TabHead{sides} & \TabHead{parts} & \TabHead{min} & \TabHead{sec} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13}\\[2pt]\midrule
0 &  &  &  &  &  & 3 & 120 &  &  &  &  &  &  &  &  &  &  &  &  & \\
1 &  &  &  &  &  & 6 & 60 &  &  &  &  &  &  &  &  &  &  &  &  & \\
2 &  &  &  &  &  & 12 & 30 &  &  &  &  &  &  &  &  &  &  &  &  & \\
3 &  &  &  &  &  & 24 & 15 &  &  &  &  &  &  &  &  &  &  &  &  & \\
4 &  &  &  &  &  & 48 & 7 & 30 &  &  &  &  &  &  &  &  &  &  &  & \\
5 &  &  &  &  & 1 & 36 & 3 & 45 &  &  &  &  &  &  &  &  &  &  &  & \\
6 &  &  &  &  & 3 & 12 & 1 & 52 & 30 &  &  &  &  &  &  &  &  &  &  & \\
7 &  &  &  &  & 6 & 24 & 0 & 56 & 15 &  &  &  &  &  &  &  &  &  &  & \\
8 &  &  &  &  & 12 & 48 & 0 & 28 & 7 & 30 &  &  &  &  &  &  &  &  &  & \\
9 &  &  &  &  & 25 & 36 & 0 & 14 & 3 & 45 &  &  &  &  &  &  &  &  &  & \\
10 &  &  &  &  & 51 & 12 & 0 & 7 & 1 & 52 & 30 &  &  &  &  &  &  &  &  & \\
11 &  &  &  & 1 & 42 & 24 & 0 & 3 & 30 & 56 & 15 &  &  &  &  &  &  &  &  & \\
12 &  &  &  & 3 & 24 & 48 & 0 & 1 & 45 & 28 & 7 & 30 &  &  &  &  &  &  &  & \\
13 &  &  &  & 6 & 49 & 36 & 0 & 0 & 52 & 44 & 3 & 45 &  &  &  &  &  &  &  & \\
14 &  &  &  & 13 & 39 & 12 & 0 & 0 & 26 & 22 & 1 & 52 & 30 &  &  &  &  &  &  & \\
15 &  &  &  & 27 & 18 & 24 & 0 & 0 & 13 & 11 & 0 & 56 & 15 &  &  &  &  &  &  & \\
16 &  &  &  & 54 & 36 & 48 & 0 & 0 & 6 & 35 & 30 & 28 & 7 & 30 &  &  &  &  &  & \\
17 &  &  & 1 & 49 & 13 & 36 & 0 & 0 & 3 & 17 & 45 & 14 & 3 & 45 &  &  &  &  &  & \\
18 &  &  & 3 & 38 & 27 & 12 & 0 & 0 & 1 & 38 & 52 & 37 & 1 & 52 & 30 &  &  &  &  & \\
19 &  &  & 7 & 16 & 54 & 24 & 0 & 0 & 0 & 49 & 26 & 18 & 30 & 56 & 15 &  &  &  &  & \\
20 &  &  & 14 & 33 & 48 & 48 & 0 & 0 & 0 & 24 & 43 & 9 & 15 & 28 & 7 & 30 &  &  &  & \\
21 &  &  & 29 & 7 & 37 & 36 & 0 & 0 & 0 & 12 & 21 & 34 & 37 & 44 & 3 & 45 &  &  &  & \\
22 &  &  & 58 & 15 & 15 & 12 & 0 & 0 & 0 & 6 & 10 & 47 & 18 & 52 & 1 & 52 & 30 &  &  & \\
23 &  & 1 & 56 & 30 & 30 & 24 & 0 & 0 & 0 & 3 & 5 & 23 & 39 & 26 & 0 & 56 & 15 &  &  & \\
24 &  & 3 & 53 & 1 & 0 & 48 & 0 & 0 & 0 & 1 & 32 & 41 & 49 & 43 & 0 & 28 & 7 & 30 &  & \\
25 &  & 7 & 46 & 2 & 1 & 36 & 0 & 0 & 0 & 0 & 46 & 20 & 54 & 51 & 30 & 14 & 3 & 45 &  & \\
26 &  & 15 & 32 & 4 & 3 & 12 & 0 & 0 & 0 & 0 & 23 & 10 & 27 & 25 & 45 & 7 & 1 & 52 & 30 & \\
27 &  & 31 & 4 & 8 & 6 & 24 & 0 & 0 & 0 & 0 & 11 & 35 & 13 & 42 & 52 & 33 & 30 & 56 & 15 & \\
28 & 1 & 2 & 8 & 16 & 12 & 48 & 0 & 0 & 0 & 0 & 5 & 47 & 36 & 51 & 26 & 16 & 45 & 28 & 7 & 30\\
\bottomrule}{Columns: the number of the doubling; the number of the sides, raised five times (r. 5) down to units; the arc in parts, minutes, seconds, and the places 3 to 13.}\hss}
\HeadC{s4}{How many places?}{Passage 9}{How many places?}{}{في المرتبة التي ننتهي إليها في العمل}
\OrigHead{\SA{في المرتبة التي ننتهي إليها في العمل}}
\Guide{An error in one side is multiplied by eight hundred million. Al-Kāshī goes backward from the end to the beginning and finds that he must calculate to the eighteenth sexagesimal place.}
\Pr{\AtKey{eP09}\Mk{mP09}{56}{61}{0}{0}}{\hyperlink{oP09}{\color{Ochre}9}}{The chord of this arc is certainly less than 7 units of the fourth place. For the chord of any arc, when the circumference is 360 and the diameter 120, does not exceed the arc by as much as a third of a seventh of it. If we make in the circle the polygon of which this is one side, the number of its sides is 800,335,168 [805,306,368]. Raised, it was 1,02,08,16,12,48.}
\Pr{}{}{The first place of this number is raised five times. So we have to find the one side in such a way that the neglect of the fractions does not come to one unit of the thirteenth place. Then, when we multiply it by that number, it does not come to one unit of the eighth place in the circumference, since what is raised five times, multiplied by the thirteenth place, gives the eighth.}
\Pr{}{}{And the first place of the one side is less than 7 units of the fourth place, and its last is the thirteenth. Less than 7 of the fourth, multiplied by the thirteenth, is less than 7 of the seventeenth place. So the error in the square of the side must not reach that amount, nor in what this square lacks to the square of the diameter, nor in that when it is lowered by one place, and so on back to the beginning of the work.}
\Pr{}{}{So if we find the chords as we said in the first two sections, until we have the perimeter of a polygon with 1,02,08,16,12,48 sides, and carry the calculation to the eighteenth place, we get what we seek.}
\HeadC{s5}{The plan of the 28 operations}{Passage 10}{The plan of the 28 operations}{}{الفصل الرابع في الأعمال}
\OrigHead{\SA{الفصل الرابع في الأعمال}}
\Guide{The rule in a few lines, and how he guards himself against mistakes: with the sum of the digits, and by squaring every root again.}
\par\needspace{88pt}
\Pr{\AtKey{eP10}\Mk{mP10}{62}{68}{0}{0}}{\hyperlink{oP10}{\color{Ochre}10}}{\textbf{Section 4. The operations.}}
\Pr{}{}{To the side of the hexagon, which is 1,00, we added the diameter, which is 2,00. That made 3,00. We raised it by one place, so that it became 3,00,00, and took its root. To this we added 2,00, raised the sum by one place, and took its root. In this way we carried out twenty-eight operations.}
\Pr{}{}{We did not go on from one operation to the next before we had done the work two or three times over, and with care for the balance of the operation. We multiplied the root that came out by itself, did this again two or three times, and added to the second product what was left over in the operation. The sum is equal to the number if the work is right. This was a test, to make sure that it is correct, so that no slip should happen and creep into what comes after.}
\Pr{}{}{Since the digits are many, we did not use those that are not needed. The way to extract the root, and to get the square from the root, in this form, is among the things that we have found ourselves, and it is the easiest way in this field. We have put the tables of the operations into this section, so that they may serve calculators as a model, and as a road for whoever wants to see that it is right. These are the tables of the operations.}
\HeadC{s6}{The 28 square roots}{Passages 11–15}{The 28 square roots}{}{جداول الأعمال}
\OrigHead{\SA{جداول الأعمال}}
\Guide{The calculation itself. Each operation begins with the root of the one before, and the chord comes closer to the diameter each time. At the end stands the square of the side of the last polygon.}
\Pr{\AtKey{eP11}\Mk{mP11}{69}{75}{0}{0}}{\hyperlink{oP11}{\color{Ochre}11}}{In the name of God, the Merciful, the Compassionate.}
\Pr{}{}{The first operation. From it comes the chord of a third of the circumference, which is the chord of the supplement of the sixth.}
\par\needspace{700pt}
\Pr{}{}{[The heads of the columns:] the balance, raised twice, raised once, degree, minute, second, third, fourth, fifth, sixth, seventh, eighth, ninth, tenth, eleventh, twelfth, thirteenth, fourteenth, fifteenth, sixteenth, seventeenth, eighteenth.}
\TabRow{\TabPiece{164.00mm}{[Operation] 1; [sides] 6}{\TabType{\ENset}{7.4}{8.71}{7.2}{0.55mm}}{>{\centering\arraybackslash}p{6.54mm}>{\centering\arraybackslash}p{4.85mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{8.28mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.29mm}>{\centering\arraybackslash}p{5.36mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 43 &  & 55 &  & 22 &  & 58 &  & 27 &  & 57 &  & 56 &  & 0 &  & 44 &  & 25 &  &  & \\
\midrule
 & 3 & 0 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 31\\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 42\\
 & 2 &  &  &  &  &  &  &  &  &  & 1 & 49 & 48 & 49 & 59 & 43 & 34 & 47 & 7 & 9 & 35 &  &  & 1\\
 & 1 & 56 & 49 &  &  &  &  &  &  &  & 1 & 47 & 23 & 13 & 44 & 24 & 53 & 51 & 52 & 45 & 54 &  &  & 56\\
 &  & 3 & 11 &  &  &  &  &  &  &  &  & 2 & 25 & 36 & 15 & 18 & 40 & 55 & 14 & 23 & 41 &  &  & 22\\
 &  & 3 & 9 & 40 & 25 &  &  &  &  &  &  & 2 & 25 & 29 & 32 & 9 & 51 & 9 & 6 & 25 & 2 &  &  & 42\\
 &  &  & 1 & 19 & 35 &  &  &  &  &  &  &  &  & 6 & 43 & 8 & 49 & 46 & 7 & 58 & 39 &  &  & 48\\
 &  &  & 1 & 16 & 12 & 28 & 4 &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 &  &  & 58\\
 &  &  &  & 3 & 22 & 31 & 56 &  &  &  &  &  &  & 3 & 15 & 18 & 3 & 49 & 12 & 3 [2] & 47 &  &  & 57\\
54 &  &  &  & 3 & 20 & 55 & 3 & 28 & 4 &  &  &  &  & 3 & 13 & 59 & 22 & 53 & 8 & 12 & 8 &  &  & \\
 &  &  &  &  & 1 & 36 & 52 & 31 & 56 &  &  &  &  &  & 1 & 18 & 40 & 56 & 3 & 50 & 39 &  &  & \\
11 &  &  &  &  & 1 & 33 & 31 & 50 & 40 & 24 & 9 &  &  &  & 1 & 16 & 12 & 36 & 50 & 52 & 30 &  &  & \\
 &  &  &  &  &  & 3 & 20 & 41 & 15 & 35 & 51 &  &  &  &  & 2 & 28 & 19 & 12 & 58 & 9 &  &  & \\
6 &  &  &  &  &  & 3 & 17 & 27 & 13 & 39 & 4 & 12 & 9 &  &  & 2 & 25 & 29 & 32 & 9 & 52 &  &  & \\
 &  &  &  &  &  &  & 3 & 14 & 1 & 56 & 46 & 47 & 51 &  &  &  & 2 & 49 & 40 & 48 & 17 &  &  & \\
24 &  &  &  &  &  &  & 3 & 13 & 59 & 22 & 53 & 8 & 11 & 16 & 16 &  & 2 & 46 & 16 & 36 & 46 &  &  & \\
 &  &  &  &  &  &  &  &  & 2 & 33 & 53 & 39 & 39 & 43 & 44 &  &  & 3 & 24 & 11 & 31 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 20 & 55 & 4 &  &  & \\
36 &  &  &  &  &  &  &  &  & 2 & 32 & 25 & 13 & 41 & 45 & 0 & 58 & 8 & 32 & 16 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 16 & 27 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 28 & 25 & 57 & 58 & 43 & 1 & 51 & 27 & 44 &  &  &  &  & \\
13 &  &  &  &  &  &  &  &  &  & 1 & 26 & 36 & 9 & 8 & 43 & 18 & 16 & 40 & 36 & 50 & 25 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 1 & 49 & 48 & 49 & 59 & 43 & 34 & 47 & 7 & 9 & 35 &  &  & \\
43 &  &  &  &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 & 1 & 28 & 25 &  &  & \\
33 &  &  &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 & 0 & 44 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 & 0 &  &  &  &  &  &  & \\
51 &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 54 & 56 &  &  &  & 3 & 27 & 50 & 45 &  & \\
56 &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 54 & 57 &  &  &  &  & 3 & 27 & 50 & 45 & 56 &  & \\
31 &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 27 &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 &  & \\
5 &  &  &  &  & 3 & 27 & 50 & 44 & 58 &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 &  & \\
43 &  &  &  & 3 & 27 & 50 & 22 &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 &  & \\
25 &  &  & 3 & 26 & 55 &  &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 & 1 &  & \\
 &  & 2 & 43 &  &  &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 & 1 & 28 &  & \\
 & 1 &  &  &  &  &  &  &  &  &  &  & 3 & 27 & 50 & 45 & 56 & 55 & 55 & 52 & 1 & 28 & 50 &  & \\
\midrule
\multicolumn{25}{@{}p{164.00mm}@{}}{Its test by obtaining its square}\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 58 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 48 & 41 & 34 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 42 & 34 & 24 & 53 & 10 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 22 & 30 & 6 & 44 & 0 & 21 & 16 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 56 & 15 & 46 & 38 & 30 & 17 & 36 & 56 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 1 & 40 & 8 & 20 & 10 & 15 & 24 & 46 & 24 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 42 & 0 & 43 & 51 & 20 & 8 & 4 & 40 & 36 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 31 & 30 & 6 & 0 & 55 & 20 & 32 & 21 & 16 & 18 & 54 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 25 & 22 & 13 & 38 & 30 & 0 & 22 & 54 & 8 & 9 & 54 & 40 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 44 & 17 & 55 & 28 & 25 & 15 & 24 & 0 & 58 & 25 & 12 & 20 & 54 &  & \\
 &  &  &  &  &  &  &  & 0 & 0 & 31 & 32 & 22 & 55 & 11 & 22 & 40 & 36 & 0 & 27 & 53 & 12 & 20 &  & \\
 &  &  &  &  &  &  & 0 & 56 & 0 & 0 & 40 & 20 & 9 & 10 & 29 & 58 & 18 & 54 & 0 & 57 & 52 & 16 &  & \\
 &  &  &  &  &  & 0 & 57 & 40 & 8 & 0 & 0 & 16 & 8 & 24 & 10 & 13 & 57 & 39 & 54 & 0 & 56 & 0 &  & \\
 &  &  &  &  & 0 & 27 & 40 & 51 & 51 & 20 & 0 & 0 & 42 & 32 & 11 & 15 & 29 & 27 & 39 & 12 & 0 & 0 &  & \\
 &  &  &  & 0 & 58 & 19 & 21 & 52 & 15 & 20 & 32 & 0 & 0 & 19 & 48 & 23 & 45 & 28 & 56 & 0 & 0 & 1 &  & \\
 &  &  & 0 & 22 & 41 & 34 & 24 & 45 & 20 & 54 & 54 & 8 & 0 & 0 & 41 & 48 & 23 & 20 & 0 & 0 & 30 & 48 &  & \\
 &  & 0 & 55 & 15 & 46 & 53 & 10 & 9 & 54 & 55 & 6 & 25 & 12 & 0 & 0 & 41 & 4 & 0 & 0 & 22 & 44 & 17 &  & \\
 & 0 & 43 & 39 & 25 & 20 & 10 & 21 & 16 & 26 & 6 & 25 & 39 & 53 & 12 & 0 & 0 & 0 & 0 & 18 & 20 & 12 & 55 &  & \\
\midrule
 &  & 44 & 35 & 4 & 47 & 25 & 57 & 31 & 57 & 53 & 55 & 2 & 55 & 3 & 51 & 59 & 59 & 43 & 50 & 16 & 34 &  &  & \\
 &  & 44 & 35 & 4 & 47 & 25 & 57 & 31 & 57 & 53 & 55 & 2 & 55 & 3 & 51 & 59 & 59 & 43 & 50 & 16 & 34 &  &  & \\
 & 1 & 30 & 49 & 50 & 25 & 8 & 4 & 56 & 4 & 12 & 9 & 54 & 9 & 52 & 16 & 0 & 0 & 32 & 16 & 10 & 25 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 16 & 27 &  &  & \\
\midrule
 & 3 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 &  &  & \\
 &  &  &  & 2 & 2 & 2 & 4 & 2 & 3 & 3 & 4 & 4 & 3 & 5 & 6 & 6 & 7 & 7 & 6 &  &  &  &  & \\
\bottomrule}{Columns: bal., the balance; r2 and r1, raised twice and once; °, degrees; 1 to 20, the places of the fractions, 1 being the minutes. The first line is the root. Its last nine digits stand in the margin of the page, here in the last column. The figures at the foot are those carried in the addition above.}\hss}
\par\needspace{700pt}
\Pr{\AtKey{eP12}\Mk{mP12}{76}{78}{0}{0}}{\hyperlink{oP12}{\color{Ochre}12}}{The second operation. From it comes the chord of the supplement of half a sixth of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 2; [sides] 12}{\TabType{\ENset}{7.4}{9.44}{7.2}{0.55mm}}{>{\centering\arraybackslash}p{6.65mm}>{\centering\arraybackslash}p{4.96mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 55 &  & 54 &  & 39 &  & 57 &  & 25 &  & 2 &  & 41 &  & 7 &  & 56 &  & 38 &  &  & \\
\midrule
 & 3 & 43 & 55 & 22 & 58 & 27 & 57 & 56 & 0 & 44 & 25 & 31 & 42 & 1 & 56 & 22 & 42 & 48 & 58 & 57 &  &  &  & 3\\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 9\\
 & 2 &  &  &  &  &  &  &  &  &  &  & 12 & 11 & 11 & 49 & 3 & 43 & 46 & 39 & 36 & 56 &  &  & 14\\
 & 2 & 40 & 25 &  &  &  &  &  &  &  &  & 11 & 35 & 27 & 59 & 44 & 30 & 16 & 6 & 47 & 39 & 48 &  & 51\\
 &  & 3 & 30 &  &  &  &  &  &  &  &  &  & 35 & 43 & 49 & 19 & 13 & 30 & 32 & 49 & 16 & 12 &  & 43\\
55 &  & 3 & 27 & 48 & 36 &  &  &  &  &  &  &  & 34 & 46 & 23 & 59 & 13 & 30 & 48 & 20 & 22 & 59 &  & 4\\
 &  &  & 2 & 34 & 22 &  &  &  &  &  &  &  &  & 57 & 25 & 19 & 59 & 59 & 44 & 28 & 53 & 13 &  & 22\\
12 &  &  & 2 & 30 & 40 & 37 & 21 &  &  &  &  &  &  & 54 & 5 & 30 & 38 & 47 & 41 & 15 & 11 & 42 &  & 44\\
 &  &  &  & 3 & 41 & 50 & 36 &  &  &  &  &  &  & 3 & 19 & 49 & 21 & 12 & 3 & 13 & 41 & 31 &  & 46\\
57 &  &  &  & 3 & 40 & 13 & 51 & 0 & 9 &  &  &  &  & 3 & 17 & 2 & 55 & 55 & 36 & 34 & 33 & 55 &  & \\
 &  &  &  &  & 1 & 36 & 45 & 55 & 51 &  &  &  &  &  & 2 & 46 & 25 & 16 & 26 & 39 & 7 & 36 &  & \\
10 &  &  &  &  & 1 & 36 & 35 & 33 & 17 & 40 & 25 &  &  &  & 2 & 46 & 8 & 21 & 16 & 17 & 53 & 51 &  & \\
 &  &  &  &  &  &  & 10 & 22 & 34 & 4 & 0 &  &  &  &  &  & 16 & 55 & 10 & 21 & 13 & 45 &  & \\
43 &  &  &  &  &  &  & 7 & 43 & 38 & 39 & 49 & 40 & 4 &  &  &  & 15 & 27 & 17 & 19 & 39 & 20 &  & \\
 &  &  &  &  &  &  & 2 & 38 & 55 & 24 & 10 & 51 & 38 &  &  &  & 1 & 27 & 53 & 1 & 34 & 25 &  & \\
19 &  &  &  &  &  &  & 2 & 38 & 24 & 42 & 36 & 28 & 13 & 12 & 1 &  & 1 & 25 & 0 & 5 & 18 & 6 &  & \\
 &  &  &  &  &  &  &  &  & 30 & 41 & 34 & 23 & 24 & 49 & 55 &  &  & 2 & 52 & 56 & 16 & 19 &  & \\
50 &  &  &  &  &  &  &  &  & 27 & 2 & 45 & 19 & 23 & 50 & 37 & 34 & 49 & 2 & 50 & 0 & 10 & 35 &  & \\
 &  &  &  &  &  &  &  &  & 3 & 38 & 49 & 4 & 0 & 59 & 17 & 47 & 53 &  & 2 & 56 & 5 & 44 &  & \\
34 &  &  &  &  &  &  &  &  & 3 & 36 & 22 & 2 & 35 & 10 & 45 & 0 & 45 & 56 & 16 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 27 & 1 & 25 & 48 & 32 & 47 & 7 & 52 & 42 &  &  &  &  & \\
34 &  &  &  &  &  &  &  &  &  & 2 & 26 & 49 & 14 & 36 & 43 & 43 & 24 & 6 & 3 & 20 & 4 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 12 & 11 & 11 & 49 & 3 & 43 & 46 & 39 & 36 & 56 &  &  & \\
4 &  &  &  &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 15 & 52 & 38 &  &  & \\
28 &  &  &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 14 & 56 &  &  &  &  & \\
24 &  &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 7 &  &  &  &  &  &  & \\
35 &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 4 & 41 &  &  &  & 3 & 51 & 49 & 19 & 54 & \\
51 &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 2 &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & \\
24 &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 25 &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & \\
1 &  &  &  &  & 3 & 51 & 49 & 18 & 57 &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & \\
23 &  &  &  & 3 & 51 & 48 & 39 &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 15 & \\
48 &  &  & 3 & 50 & 54 &  &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 15 & 53 & \\
 &  & 2 & 55 &  &  &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 15 & 53 & 16 & \\
 & 1 &  &  &  &  &  &  &  &  &  &  & 3 & 51 & 49 & 19 & 54 & 50 & 5 & 22 & 15 & 53 & 16 & 3 & \\
\midrule
\multicolumn{25}{@{}p{164.00mm}@{}}{Its test by obtaining its square}\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 44 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 22 & 40 & 20 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 4 & 20 & 10 & 39 & 36 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 43 & 3 & 40 & 19 & 48 & 28 & 36 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 51 & 39 & 25 & 3 & 36 & 14 & 18 & 42 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 14 & 46 & 45 & 38 & 42 & 2 & 36 & 20 & 54 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 9 & 12 & 50 & 45 & 54 & 27 & 57 & 3 & 48 & 9 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 3 & 8 & 15 & 12 & 36 & 33 & 9 & 40 & 51 & 1 & 40 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 38 & 2 & 45 & 8 & 6 & 9 & 6 & 48 & 27 & 17 & 55 & 0 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 56 & 34 & 50 & 2 & 42 & 5 & 51 & 13 & 18 & 21 & 15 & 1 & 26 &  & \\
 &  &  &  &  &  &  &  & 0 & 7 & 51 & 20 & 34 & 12 & 1 & 57 & 8 & 33 & 5 & 50 & 1 & 42 & 29 &  & \\
 &  &  &  &  &  &  & 0 & 41 & 6 & 25 & 50 & 24 & 24 & 42 & 2 & 51 & 3 & 45 & 0 & 28 & 34 & 51 &  & \\
 &  &  &  &  &  & 0 & 2 & 37 & 35 & 6 & 18 & 36 & 24 & 36 & 6 & 1 & 15 & 0 & 18 & 9 & 34 & 6 &  & \\
 &  &  &  &  & 0 & 25 & 1 & 50 & 36 & 54 & 4 & 33 & 53 & 12 & 15 & 50 & 0 & 6 & 6 & 9 & 1 & 38 &  & \\
 &  &  &  & 0 & 57 & 22 & 55 & 1 & 48 & 26 & 39 & 6 & 39 & 23 & 20 & 1 & 16 & 2 & 3 & 1 & 3 & 13 &  & \\
 &  &  & 0 & 39 & 52 & 15 & 22 & 30 & 1 & 18 & 38 & 57 & 2 & 55 & 1 & 52 & 25 & 58 & 0 & 21 & 8 & 24 &  & \\
 &  & 0 & 54 & 35 & 45 & 51 & 18 & 16 & 15 & 1 & 54 & 17 & 5 & 0 & 14 & 38 & 16 & 4 & 26 & 2 & 48 & 6 &  & \\
 & 0 & 55 & 49 & 30 & 35 & 6 & 37 & 3 & 23 & 45 & 0 & 50 & 1 & 22 & 4 & 47 & 6 & 32 & 35 & 28 & 1 & 54 &  & \\
\midrule
 & 0 & 56 & 44 & 47 & 11 & 1 & 18 & 0 & 55 & 47 & 0 & 15 & 48 & 46 & 57 & 40 & 56 & 28 & 19 & 48 & 25 & 8 &  & \\
 & 0 & 56 & 44 & 47 & 11 & 1 & 18 & 0 & 55 & 47 & 0 & 15 & 48 & 46 & 57 & 40 & 56 & 28 & 19 & 48 & 25 & 8 &  & \\
 & 1 & 50 & 25 & 48 & 36 & 25 & 21 & 54 & 9 & 10 & 25 & 0 & 4 & 28 & 1 & 0 & 49 & 52 & 16 & 24 & 4 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 56 & 5 & 44 &  & \\
\midrule
 & 3 & 43 & 55 & 22 & 58 & 27 & 57 & 56 & 0 & 44 & 25 & 31 & 42 & 1 & 56 & 22 & 42 & 48 & 58 & 57 & 0 & 0 &  & \\
 &  &  &  & 3 & 2 & 2 & 3 & 2 & 4 & 5 & 5 & 3 & 4 & 4 & 8 & 4 & 6 & 7 & 5 & 6 & 7 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{\AtKey{eP13}\Mk{mP13}{79}{85}{0}{0}}{\hyperlink{oP13}{\color{Ochre}13}}{The third operation. From it comes the chord of the supplement of a fourth of a sixth of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 3; [sides] 24}{\TabType{\ENset}{8.2}{9.75}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 58 &  & 58 &  & 24 &  & 10 &  & 48 &  & 24 &  & 30 &  & 46 &  & 47 &  & 22 &  &  & \\
\midrule
 & 3 & 55 & 54 & 39 & 57 & 25 & 2 & 41 & 7 & 56 & 38 & 3 & 9 & 14 & 51 & 43 & 4 & 22 & 44 & 46 &  &  &  & 13\\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4\\
 & 2 &  &  &  &  &  &  &  &  &  &  & 51 & 52 & 6 & 31 & 13 & 37 & 7 & 37 & 9 & 56 &  &  & 44\\
 & 2 & 52 & 4 &  &  &  &  &  &  &  &  & 51 & 33 & 18 & 28 & 40 & 58 & 37 & 20 & 16 & 31 & 35 &  & 26\\
 &  & 3 & 50 &  &  &  &  &  &  &  &  &  & 18 & 48 & 2 & 32 & 38 & 30 & 16 & 53 & 24 & 25 &  & 38\\
1 &  & 3 & 49 & 4 & 4 &  &  &  &  &  &  &  & 15 & 51 & 47 & 13 & 26 & 27 & 16 & 6 & 14 & 19 &  & 36\\
 &  &  & 1 & 35 & 53 &  &  &  &  &  &  &  & 2 & 56 & 15 & 19 & 12 & 3 & 0 & 47 & 10 & 6 &  & 37\\
56 &  &  & 1 & 35 & 10 & 33 & 36 &  &  &  &  &  & 2 & 54 & 29 & 39 & 27 & 50 & 59 & 57 & 8 & 37 &  & 48\\
 &  &  &  &  & 42 & 51 & 26 &  &  &  &  &  &  & 1 & 45 & 39 & 44 & 12 & 0 & 50 & 1 & 29 &  & 27\\
29 &  &  &  &  & 39 & 39 & 28 & 1 & 40 &  &  &  &  & 1 & 43 & 6 & 36 & 57 & 21 & 57 & 14 & 40 &  & \\
 &  &  &  &  & 3 & 11 & 58 & 39 & 27 &  &  &  &  &  & 2 & 33 & 7 & 14 & 38 & 52 & 46 & 49 &  & \\
44 &  &  &  &  & 3 & 10 & 21 & 26 & 40 & 38 & 24 &  &  &  & 2 & 30 & 41 & 58 & 37 & 41 & 19 & 3 &  & \\
 &  &  &  &  &  & 1 & 37 & 12 & 47 & 18 & 14 &  &  &  &  & 2 & 25 & 16 & 1 & 11 & 27 & 46 &  & \\
39 &  &  &  &  &  & 1 & 35 & 10 & 43 & 20 & 38 & 33 & 36 &  &  & 2 & 22 & 46 & 5 & 0 & 58 & 5 &  & \\
 &  &  &  &  &  &  & 2 & 2 & 3 & 57 & 35 & 29 & 33 &  &  &  & 2 & 29 & 56 & 10 & 29 & 41 &  & \\
2 &  &  &  &  &  &  & 1 & 58 & 58 & 24 & 10 & 48 & 24 & 15 & 0 &  & 2 & 26 & 44 & 1 & 49 & 19 &  & \\
 &  &  &  &  &  &  &  & 3 & 5 & 33 & 24 & 41 & 8 & 59 & 51 &  &  & 3 & 12 & 8 & 40 & 22 &  & \\
22 &  &  &  &  &  &  &  & 3 & 2 & 25 & 33 & 4 & 34 & 13 & 34 & 35 & 16 & 3 & 10 & 21 & 26 & 41 &  & \\
 &  &  &  &  &  &  &  &  & 3 & 7 & 51 & 36 & 34 & 46 & 17 & 7 & 48 &  & 1 & 47 & 13 & 41 &  & \\
48 &  &  &  &  &  &  &  &  & 3 & 6 & 23 & 29 & 52 & 55 & 50 & 24 & 12 & 40 & 49 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 28 & 6 & 41 & 50 & 26 & 43 & 35 & 41 & 55 &  &  &  &  & \\
14 &  &  &  &  &  &  &  &  &  & 1 & 27 & 14 & 49 & 43 & 55 & 29 & 58 & 34 & 18 & 36 & 4 &  &  & \\
6 &  &  &  &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & 33 & 34 & 22 &  &  & \\
55 &  &  &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & 32 & 47 &  &  &  &  & \\
21 &  &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 0 & 46 &  &  &  &  &  &  & \\
4 &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 48 & 30 &  &  &  & 3 & 57 & 56 & 48 & 21 & \\
9 &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 24 &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & \\
55 &  &  &  &  &  & 3 & 57 & 56 & 48 & 20 & 48 &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & \\
56 &  &  &  &  & 3 & 57 & 56 & 48 & 10 &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & \\
22 &  &  &  & 3 & 57 & 56 & 24 &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & 33 & \\
58 &  &  & 3 & 56 & 58 &  &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & 33 & 34 & \\
 &  & 2 & 58 &  &  &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & 33 & 34 & 44 & \\
 & 1 &  &  &  &  &  &  &  &  &  &  & 3 & 57 & 56 & 48 & 21 & 36 & 49 & 1 & 33 & 34 & 44 & 13 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 48 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 37 & 46 & 24 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 36 & 35 & 46 & 46 & 24 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 38 & 34 & 48 & 35 & 46 & 19 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 26 & 36 & 44 & 34 & 48 & 14 & 48 & 8 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 44 & 25 & 8 & 36 & 44 & 14 & 24 & 6 & 10 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 4 & 42 & 32 & 25 & 8 & 15 & 12 & 6 & 0 & 30 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 13 & 3 & 52 & 42 & 32 & 10 & 24 & 6 & 20 & 28 & 48 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 22 & 12 & 34 & 3 & 52 & 17 & 36 & 4 & 20 & 30 & 24 & 15 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 47 & 21 & 16 & 12 & 34 & 1 & 36 & 7 & 20 & 20 & 48 & 15 & 12 &  & \\
 &  &  &  &  &  &  &  & 0 & 46 & 45 & 26 & 21 & 16 & 5 & 12 & 0 & 40 & 35 & 12 & 10 & 24 & 20 &  & \\
 &  &  &  &  &  &  & 0 & 30 & 44 & 28 & 45 & 26 & 8 & 48 & 2 & 10 & 3 & 12 & 17 & 36 & 13 & 0 &  & \\
 &  &  &  &  &  & 0 & 24 & 29 & 0 & 44 & 28 & 18 & 48 & 3 & 40 & 10 & 24 & 1 & 36 & 22 & 0 & 20 &  & \\
 &  &  &  &  & 0 & 48 & 23 & 12 & 29 & 0 & 18 & 24 & 7 & 50 & 17 & 36 & 5 & 12 & 2 & 0 & 33 & 44 &  & \\
 &  &  &  & 0 & 10 & 46 & 24 & 23 & 12 & 12 & 0 & 7 & 40 & 37 & 36 & 8 & 48 & 6 & 30 & 3 & 4 & 34 &  & \\
 &  &  & 0 & 24 & 9 & 40 & 46 & 24 & 9 & 36 & 5 & 0 & 36 & 48 & 18 & 48 & 11 & 0 & 9 & 58 & 3 & 8 &  & \\
 &  & 0 & 58 & 23 & 12 & 9 & 40 & 19 & 12 & 4 & 0 & 24 & 0 & 18 & 24 & 23 & 30 & 16 & 52 & 10 & 11 & 1 &  & \\
 & 0 & 58 & 56 & 4 & 23 & 12 & 4 & 0 & 8 & 0 & 19 & 12 & 12 & 0 & 23 & 0 & 36 & 2 & 17 & 14 & 4 & 46 &  & \\
\midrule
 &  & 59 & 54 & 51 & 56 & 37 & 43 & 19 & 43 & 39 & 6 & 56 & 46 & 29 & 55 & 33 & 53 & 52 & 56 & 55 & 21 & 8 &  & \\
 &  & 59 & 54 & 51 & 56 & 37 & 43 & 19 & 43 & 39 & 6 & 56 & 46 & 29 & 55 & 33 & 53 & 52 & 56 & 55 & 21 & 8 &  & \\
 & 1 & 56 & 4 & 56 & 4 & 9 & 36 & 1 & 40 & 38 & 24 & 9 & 36 & 15 & 0 & 35 & 16 & 36 & 49 & 8 & 4 & 3 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 47 & 13 & 41 &  & \\
\midrule
 & 3 & 55 & 54 & 39 & 57 & 25 & 2 & 41 & 7 & 56 & 38 & 3 & 9 & 14 & 51 & 43 & 4 & 22 & 44 & 46 & 0 & 0 &  & \\
 &  &  &  &  &  &  & 2 & 2 & 3 & 3 & 2 & 3 & 6 & 5 & 5 & 6 & 5 & 7 & 6 & 4 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The fourth operation. From it comes the chord of the supplement of an arc that is one part in 48 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 4; [sides] 48}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 44 &  & 35 &  & 3 &  & 17 &  & 25 &  & 14 &  & 26 &  & 3 &  & 12 &  &  & \\
\midrule
 & 3 & 58 & 58 & 24 & 10 & 48 & 24 & 30 & 46 & 47 & 22 & 13 & 4 & 44 & 26 & 38 & 36 & 37 & 48 & 27 &  &  &  & 39\\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 10\\
 & 2 &  &  &  &  &  &  &  &  &  & 2 & 36 & 20 & 34 & 14 & 49 & 48 & 15 & 14 & 12 & 36 &  &  & 10\\
 & 2 & 56 & 1 &  &  &  &  &  &  &  & 2 & 35 & 39 & 57 & 34 & 16 & 38 & 48 & 45 & 52 & 10 & 1 &  & 28\\
 &  & 2 & 57 &  &  &  &  &  &  &  &  &  & 40 & 36 & 40 & 33 & 9 & 26 & 28 & 20 & 25 & 59 &  & 33\\
18 &  & 2 & 55 & 4 & 16 &  &  &  &  &  &  &  & 39 & 54 & 51 & 41 & 5 & 48 & 24 & 48 & 41 & 4 &  & 45\\
 &  &  & 2 & 19 & 54 &  &  &  &  &  &  &  &  & 41 & 48 & 52 & 3 & 38 & 3 & 31 & 44 & 55 &  & 47\\
9 &  &  & 2 & 19 & 41 & 40 & 25 &  &  &  &  &  &  & 39 & 54 & 51 & 41 & 5 & 48 & 24 & 48 & 41 &  & 32\\
 &  &  &  &  & 13 & 7 & 59 &  &  &  &  &  &  & 1 & 54 & 0 & 22 & 32 & 15 & 6 & 56 & 14 &  & 16\\
17 &  &  &  &  & 11 & 58 & 27 & 30 & 9 &  &  &  &  & 1 & 51 & 45 & 36 & 43 & 4 & 15 & 33 & 28 &  & \\
 &  &  &  &  & 1 & 9 & 32 & 0 & 37 &  &  &  &  &  & 2 & 14 & 45 & 49 & 10 & 51 & 22 & 46 &  & \\
43 &  &  &  &  & 1 & 7 & 51 & 15 & 51 & 46 & 49 &  &  &  & 2 & 11 & 43 & 2 & 33 & 37 & 9 & 46 &  & \\
 &  &  &  &  &  & 1 & 40 & 44 & 46 & 0 & 33 &  &  &  &  & 3 & 2 & 46 & 37 & 14 & 13 & 0 &  & \\
20 &  &  &  &  &  & 1 & 39 & 47 & 9 & 12 & 44 & 20 & 25 &  &  & 2 & 59 & 36 & 52 & 34 & 56 & 7 &  & \\
 &  &  &  &  &  &  &  & 57 & 36 & 47 & 48 & 52 & 39 &  &  &  & 3 & 9 & 44 & 39 & 16 & 53 &  & \\
38 &  &  &  &  &  &  &  & 55 & 52 & 48 & 21 & 32 & 7 & 43 & 16 &  & 3 & 7 & 35 & 50 & 55 & 9 &  & \\
 &  &  &  &  &  &  &  & 1 & 43 & 59 & 27 & 20 & 32 & 1 & 10 &  &  & 2 & 8 & 48 & 21 & 44 &  & \\
57 &  &  &  &  &  &  &  & 1 & 43 & 46 & 38 & 22 & 51 & 5 & 52 & 19 & 16 & 2 & 7 & 43 & 33 & 23 &  & \\
 &  &  &  &  &  &  &  &  &  & 12 & 48 & 57 & 40 & 55 & 18 & 19 & 20 &  & 1 & 4 & 48 & 21 &  & \\
55 &  &  &  &  &  &  &  &  &  & 11 & 58 & 27 & 30 & 19 & 44 & 31 & 26 & 36 & 9 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 50 & 30 & 10 & 35 & 33 & 47 & 54 & 1 & 39 &  &  &  &  & \\
46 &  &  &  &  &  &  &  &  &  &  & 47 & 53 & 50 & 1 & 18 & 58 & 5 & 46 & 25 & 14 & 24 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 36 & 20 & 34 & 14 & 49 & 48 & 15 & 14 & 12 & 36 &  &  & \\
53 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 52 & 6 & 12 &  &  & \\
38 &  &  &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 52 & 3 &  &  &  &  & \\
9 &  &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 26 &  &  &  &  &  &  & \\
28 &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 14 &  &  &  & 3 & 59 & 29 & 10 & 6 & \\
48 &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 25 &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & \\
6 &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 17 &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & \\
45 &  &  &  &  & 3 & 59 & 29 & 10 & 3 &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & \\
7 &  &  &  & 3 & 59 & 28 & 35 &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 52 & \\
46 &  &  & 3 & 58 & 44 &  &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 52 & 6 & \\
 &  & 2 & 59 &  &  &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 52 & 6 & 24 & \\
 & 1 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 29 & 10 & 6 & 34 & 50 & 28 & 52 & 6 & 24 & 39 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 32 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 47 & 31 & 28 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 45 & 46 & 13 & 23 & 28 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 33 & 44 & 15 & 34 & 28 & 18 & 40 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 28 & 32 & 27 & 33 & 0 & 27 & 25 & 2 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 10 & 27 & 32 & 24 & 12 & 26 & 15 & 2 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 10 & 9 & 50 & 20 & 32 & 19 & 15 & 2 & 15 & 13 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 39 & 9 & 50 & 7 & 20 & 16 & 20 & 1 & 39 & 12 & 45 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 12 & 38 & 21 & 7 & 20 & 5 & 50 & 1 & 24 & 9 & 21 & 19 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 3 & 11 & 48 & 28 & 36 & 5 & 50 & 0 & 30 & 7 & 56 & 13 & 45 &  & \\
 &  &  &  &  &  &  &  & 0 & 26 & 2 & 57 & 8 & 48 & 22 & 45 & 0 & 30 & 2 & 50 & 11 & 40 & 8 &  & \\
 &  &  &  &  &  &  & 0 & 14 & 25 & 34 & 2 & 12 & 7 & 0 & 1 & 57 & 2 & 50 & 4 & 10 & 6 & 32 &  & \\
 &  &  &  &  &  & 0 & 25 & 13 & 46 & 19 & 4 & 1 & 45 & 0 & 36 & 11 & 3 & 4 & 10 & 2 & 20 & 12 &  & \\
 &  &  &  &  & 0 & 17 & 24 & 35 & 10 & 16 & 15 & 10 & 0 & 9 & 3 & 24 & 16 & 15 & 2 & 20 & 4 & 20 &  & \\
 &  &  &  & 0 & 3 & 16 & 43 & 18 & 20 & 8 & 10 & 1 & 18 & 0 & 51 & 5 & 0 & 9 & 6 & 4 & 20 & 0 &  & \\
 &  &  & 0 & 35 & 2 & 57 & 12 & 28 & 14 & 35 & 0 & 42 & 7 & 22 & 1 & 15 & 2 & 48 & 16 & 54 & 0 & 30 &  & \\
 &  & 0 & 44 & 34 & 25 & 2 & 12 & 9 & 55 & 1 & 15 & 3 & 58 & 10 & 50 & 0 & 42 & 5 & 12 & 1 & 57 & 2 &  & \\
 & 0 & 59 & 43 & 16 & 25 & 40 & 1 & 45 & 0 & 51 & 7 & 5 & 5 & 50 & 6 & 4 & 1 & 18 & 0 & 36 & 7 & 48 &  & \\
\midrule
 & 1 & 0 & 28 & 25 & 57 & 13 & 59 & 45 & 18 & 51 & 16 & 31 & 19 & 50 & 35 & 13 & 40 & 18 & 49 & 9 & 53 & 37 &  & \\
 & 1 & 0 & 28 & 25 & 57 & 13 & 59 & 45 & 18 & 51 & 16 & 31 & 19 & 50 & 35 & 13 & 40 & 18 & 49 & 9 & 53 & 37 &  & \\
 & 1 & 58 & 1 & 32 & 16 & 20 & 25 & 0 & 9 & 4 & 49 & 10 & 25 & 3 & 16 & 11 & 16 & 0 & 9 & 2 & 24 & 25 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 4 & 48 & 21 &  & \\
\midrule
 & 3 & 58 & 58 & 24 & 10 & 48 & 24 & 30 & 46 & 47 & 22 & 13 & 4 & 44 & 26 & 38 & 36 & 37 & 48 & 27 & 0 & 0 &  & \\
 &  &  &  &  &  & 1 & 2 & 3 & 2 & 2 & 3 & 4 & 3 & 5 & 5 & 5 & 6 & 4 & 6 & 4 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The fifth operation. From it comes the chord of the supplement of an arc that is one part in 96 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 5; [sides] 1,36}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 56 &  & 8 &  & 42 &  & 6 &  & 26 &  & 35 &  & 40 &  & 40 &  & 17 &  &  & \\
\midrule
 & 3 & 59 & 44 & 35 & 3 & 17 & 25 & 14 & 26 & 3 & 12 & 39 & 10 & 10 & 28 & 33 & 45 & 47 & 32 & 16 &  &  &  & 55\\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 44\\
 & 2 &  &  &  &  &  &  &  &  &  & 3 & 42 & 49 & 50 & 9 & 20 & 27 & 47 & 49 & 31 & 11 &  &  & 14\\
 & 2 & 56 & 1 &  &  &  &  &  &  &  & 3 & 39 & 52 & 55 & 57 & 11 & 48 & 45 & 24 & 33 & 52 & 0 &  & 58\\
 &  & 3 & 43 &  &  &  &  &  &  &  &  & 2 & 56 & 54 & 12 & 8 & 39 & 2 & 24 & 57 & 19 & 0 &  & 19\\
 &  & 3 & 43 & 0 & 16 &  &  &  &  &  &  & 2 & 55 & 54 & 20 & 45 & 45 & 27 & 0 & 19 & 39 & 5 &  & 34\\
 &  &  &  & 34 & 47 &  &  &  &  &  &  &  &  & 59 & 51 & 22 & 53 & 35 & 24 & 37 & 39 & 55 &  & 54\\
32 &  &  &  & 31 & 58 & 57 & 4 &  &  &  &  &  &  & 55 & 58 & 12 & 3 & 39 & 0 & 24 & 38 & 59 &  & 29\\
 &  &  &  & 2 & 48 & 20 & 21 &  &  &  &  &  &  & 3 & 53 & 10 & 49 & 56 & 24 & 13 & 0 & 56 &  & 34\\
26 &  &  &  & 2 & 47 & 54 & 35 & 41 & 24 &  &  &  &  & 3 & 51 & 52 & 32 & 49 & 24 & 27 & 24 & 58 &  & \\
 &  &  &  &  &  & 25 & 45 & 33 & 2 &  &  &  &  &  & 1 & 18 & 17 & 6 & 59 & 45 & 35 & 58 &  & \\
22 &  &  &  &  &  & 23 & 59 & 13 & 44 & 24 & 36 &  &  &  & 1 & 15 & 57 & 33 & 30 & 40 & 4 & 50 &  & \\
 &  &  &  &  &  & 1 & 46 & 19 & 17 & 38 & 36 &  &  &  &  & 2 & 19 & 33 & 29 & 5 & 31 & 8 &  & \\
3 &  &  &  &  &  & 1 & 43 & 56 & 39 & 32 & 29 & 23 & 16 &  &  & 2 & 15 & 55 & 37 & 51 & 43 & 18 &  & \\
 &  &  &  &  &  &  & 2 & 22 & 38 & 6 & 7 & 15 & 54 &  &  &  & 3 & 37 & 51 & 13 & 47 & 50 &  & \\
40 &  &  &  &  &  &  & 2 & 19 & 55 & 30 & 9 & 7 & 30 & 40 & 25 &  & 3 & 35 & 53 & 3 & 39 & 47 &  & \\
 &  &  &  &  &  &  &  & 2 & 42 & 35 & 58 & 8 & 23 & 30 & 3 &  &  & 1 & 58 & 10 & 8 & 3 &  & \\
3 &  &  &  &  &  &  &  & 2 & 39 & 54 & 51 & 36 & 8 & 35 & 27 & 6 & 40 & 1 & 55 & 56 & 16 & 25 &  & \\
 &  &  &  &  &  &  &  &  & 2 & 41 & 6 & 32 & 14 & 54 & 36 & 27 & 5 &  & 2 & 13 & 51 & 38 &  & \\
17 &  &  &  &  &  &  &  &  & 2 & 39 & 54 & 51 & 36 & 8 & 35 & 27 & 33 & 46 & 40 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 11 & 40 & 38 & 46 & 0 & 59 & 32 & 0 & 52 &  &  &  &  & \\
16 &  &  &  &  &  &  &  &  &  & 1 & 7 & 57 & 48 & 55 & 51 & 39 & 4 & 13 & 2 & 44 & 49 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 42 & 49 & 50 & 9 & 20 & 27 & 47 & 49 & 31 & 11 &  &  & \\
53 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & 21 & 20 & 17 &  &  & \\
55 &  &  &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & 20 & 40 &  &  &  &  & \\
34 &  &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 10 & 40 &  &  &  &  &  &  & \\
18 &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 52 & 35 &  &  &  & 3 & 59 & 52 & 17 & 24 & \\
16 &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 26 &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & \\
43 &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 6 &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & \\
54 &  &  &  &  & 3 & 59 & 52 & 16 & 42 &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & \\
4 &  &  &  & 3 & 59 & 52 & 8 &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & 21 & \\
 &  &  & 3 & 58 & 56 &  &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & 21 & 20 & \\
 &  & 2 & 59 &  &  &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & 21 & 20 & 34 & \\
 & 1 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 52 & 17 & 24 & 12 & 53 & 11 & 21 & 20 & 34 & 55 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 29 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 54 & 28 & 31 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 34 & 53 & 6 & 27 & 4 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 19 & 33 & 26 & 50 & 24 & 3 & 52 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 58 & 18 & 41 & 31 & 44 & 7 & 12 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 14 & 57 & 2 & 17 & 44 & 4 & 32 & 37 & 48 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 44 & 13 & 46 & 54 & 8 & 2 & 32 & 23 & 48 & 5 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 55 & 43 & 16 & 13 & 4 & 7 & 44 & 13 & 18 & 3 & 24 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 17 & 54 & 5 & 41 & 4 & 1 & 52 & 40 & 36 & 1 & 54 & 15 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 40 & 16 & 43 & 51 & 20 & 5 & 52 & 9 & 48 & 5 & 48 & 8 & 14 &  & \\
 &  &  &  &  &  &  &  & 0 & 40 & 39 & 20 & 15 & 52 & 7 & 20 & 30 & 48 & 1 & 24 & 25 & 8 & 11 &  & \\
 &  &  &  &  &  &  & 0 & 35 & 39 & 20 & 37 & 20 & 2 & 16 & 38 & 30 & 4 & 24 & 6 & 4 & 33 & 50 &  & \\
 &  &  &  &  &  & 0 & 26 & 34 & 25 & 37 & 20 & 5 & 20 & 11 & 54 & 5 & 30 & 19 & 4 & 8 & 10 & 39 &  & \\
 &  &  &  &  & 0 & 6 & 25 & 34 & 32 & 40 & 5 & 20 & 28 & 0 & 1 & 42 & 23 & 50 & 25 & 40 & 9 & 20 &  & \\
 &  &  &  & 0 & 42 & 5 & 54 & 24 & 16 & 4 & 40 & 28 & 0 & 4 & 0 & 7 & 22 & 32 & 5 & 29 & 20 & 9 &  & \\
 &  &  & 0 & 8 & 41 & 18 & 5 & 36 & 3 & 28 & 24 & 30 & 4 & 0 & 17 & 20 & 9 & 55 & 36 & 40 & 29 & 20 &  & \\
 &  & 0 & 56 & 7 & 52 & 39 & 12 & 0 & 48 & 18 & 12 & 3 & 30 & 17 & 20 & 23 & 20 & 11 & 20 & 36 & 40 & 13 &  & \\
 & 0 & 59 & 55 & 4 & 7 & 28 & 5 & 36 & 4 & 12 & 2 & 36 & 15 & 10 & 23 & 20 & 26 & 40 & 11 & 20 & 15 & 35 &  & \\
\midrule
 & 1 & 0 & 51 & 21 & 23 & 38 & 10 & 22 & 31 & 1 & 18 & 13 & 56 & 55 & 1 & 33 & 32 & 40 & 24 & 58 & 39 & 16 &  & \\
 & 1 & 0 & 51 & 21 & 23 & 38 & 10 & 22 & 31 & 1 & 18 & 13 & 56 & 55 & 1 & 33 & 32 & 40 & 24 & 58 & 39 & 16 &  & \\
 & 1 & 58 & 1 & 52 & 16 & 1 & 4 & 29 & 24 & 0 & 36 & 11 & 16 & 20 & 25 & 26 & 40 & 26 & 40 & 4 & 49 & 50 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 13 & 51 & 38 &  & \\
\midrule
 & 3 & 59 & 44 & 35 & 3 & 17 & 25 & 14 & 26 & 3 & 12 & 39 & 10 & 10 & 28 & 33 & 45 & 47 & 32 & 16 & 0 & 0 &  & \\
 &  &  &  &  &  & 2 & 3 & 3 & 4 & 3 & 5 & 4 & 2 & 6 & 5 & 6 & 9 & 6 & 6 & 5 & 6 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The sixth operation. From it comes the chord of the supplement of an arc that is one part in 192 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 6; [sides] 3,12}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 2 &  & 10 &  & 17 &  & 40 &  & 37 &  & 1 &  & 18 &  & 16 &  &  & \\
\midrule
 & 3 & 59 & 56 & 8 & 42 & 6 & 26 & 35 & 40 & 40 & 17 & 55 & 44 & 14 & 58 & 19 & 34 & 54 & 29 & 34 &  &  &  & 54\\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 32\\
 & 2 &  &  &  &  &  &  &  &  &  & 3 & 38 & 8 & 36 & 42 & 17 & 41 & 28 & 23 & 53 & 44 &  &  & 35\\
 & 2 & 56 & 1 &  &  &  &  &  &  &  & 3 & 35 & 58 & 15 & 54 & 31 & 49 & 6 & 38 & 20 & 53 & 37 &  & 27\\
 &  & 3 & 55 &  &  &  &  &  &  &  &  & 2 & 10 & 20 & 47 & 45 & 52 & 21 & 45 & 32 & 50 & 23 &  & 38\\
 &  & 3 & 55 & 0 & 1 &  &  &  &  &  &  & 2 & 7 & 58 & 58 & 18 & 58 & 51 & 19 & 29 & 23 & 30 &  & 48\\
 &  &  &  & 8 & 41 &  &  &  &  &  &  &  & 2 & 21 & 49 & 26 & 53 & 30 & 26 & 3 & 26 & 53 &  & 41\\
 &  &  &  & 7 & 59 & 56 & 4 &  &  &  &  &  & 2 & 19 & 58 & 52 & 32 & 0 & 37 & 23 & 11 & 31 &  & 50\\
 &  &  &  &  & 41 & 10 & 22 &  &  &  &  &  &  & 1 & 50 & 34 & 21 & 29 & 48 & 40 & 15 & 22 &  & 24\\
 &  &  &  &  & 39 & 59 & 40 & 41 & 40 &  &  &  &  & 1 & 47 & 59 & 7 & 57 & 15 & 54 & 33 & 19 &  & \\
 &  &  &  &  & 1 & 10 & 41 & 54 & 0 &  &  &  &  &  & 2 & 35 & 13 & 32 & 32 & 45 & 42 & 3 &  & \\
 &  &  &  &  & 1 & 7 & 59 & 27 & 13 & 44 & 49 &  &  &  & 2 & 31 & 58 & 46 & 45 & 2 & 23 & 27 &  & \\
 &  &  &  &  &  & 2 & 42 & 26 & 46 & 55 & 28 &  &  &  &  & 3 & 14 & 45 & 47 & 43 & 18 & 36 &  & \\
 &  &  &  &  &  & 2 & 39 & 58 & 42 & 53 & 43 & 6 & 40 &  &  & 3 & 11 & 58 & 27 & 28 & 28 & 17 &  & \\
 &  &  &  &  &  &  & 2 & 28 & 4 & 1 & 45 & 49 & 4 &  &  &  & 2 & 47 & 20 & 14 & 50 & 19 &  & \\
 &  &  &  &  &  &  & 2 & 27 & 58 & 48 & 40 & 41 & 47 & 42 & 49 &  & 2 & 43 & 58 & 40 & 58 & 4 &  & \\
 &  &  &  &  &  &  &  &  & 5 & 13 & 5 & 7 & 16 & 32 & 9 &  &  & 3 & 21 & 33 & 52 & 15 &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 1 & 3 & 19 & 58 & 23 & 36 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 13 & 7 & 2 & 55 & 56 & 48 & 5 & 33 &  & 1 & 35 & 28 & 39 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 11 & 59 & 25 & 18 & 10 & 36 & 22 & 12 & 41 & 24 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 7 & 37 & 37 & 46 & 11 & 43 & 21 & 13 & 5 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 3 & 59 & 29 & 9 & 29 & 25 & 39 & 44 & 41 & 40 & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 38 & 8 & 36 & 42 & 17 & 41 & 28 & 23 & 53 & 44 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 2 & 36 & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 2 & 18 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 1 &  & 3 & 59 & 58 & 4 & 20 & \\
 &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 20 & 37 &  &  & 3 & 59 & 58 & 4 & 20 & 35 & \\
 &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 34 & 40 &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & \\
 &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 17 &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & \\
 &  &  &  &  & 3 & 59 & 58 & 4 & 10 &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 2 & \\
 &  &  &  & 3 & 59 & 58 & 2 &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 2 & 36 & \\
 &  &  & 3 & 58 & 59 &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 2 & 36 & 32 & \\
 &  & 2 & 59 &  &  &  &  &  &  &  &  & 3 & 59 & 58 & 4 & 20 & 35 & 21 & 14 & 2 & 36 & 32 & 54 & \\
 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 50 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 41 & 49 & 10 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 48 & 40 & 19 & 49 & 10 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 38 & 47 & 12 & 40 & 19 & 1 & 40 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 27 & 37 & 22 & 47 & 12 & 1 & 22 & 8 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 35 & 26 & 33 & 37 & 22 & 1 & 36 & 6 & 50 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 32 & 34 & 25 & 26 & 33 & 1 & 16 & 8 & 0 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 54 & 31 & 28 & 34 & 25 & 0 & 54 & 6 & 20 & 13 & 36 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 16 & 53 & 6 & 31 & 28 & 1 & 10 & 4 & 30 & 10 & 46 & 32 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 18 & 15 & 44 & 53 & 6 & 1 & 4 & 5 & 50 & 7 & 39 & 25 & 20 &  & \\
 &  &  &  &  &  &  &  & 0 & 1 & 17 & 42 & 15 & 44 & 1 & 48 & 5 & 20 & 9 & 55 & 18 & 0 & 23 &  & \\
 &  &  &  &  &  &  & 0 & 37 & 0 & 59 & 17 & 42 & 0 & 32 & 9 & 0 & 9 & 4 & 23 & 20 & 16 & 39 &  & \\
 &  &  &  &  &  & 0 & 40 & 36 & 23 & 0 & 59 & 0 & 36 & 2 & 40 & 15 & 18 & 21 & 20 & 21 & 35 & 1 &  & \\
 &  &  &  &  & 0 & 17 & 39 & 20 & 36 & 23 & 0 & 2 & 3 & 0 & 4 & 32 & 36 & 0 & 19 & 44 & 0 & 35 &  & \\
 &  &  &  & 0 & 10 & 16 & 43 & 39 & 20 & 1 & 14 & 0 & 10 & 5 & 6 & 10 & 40 & 33 & 18 & 0 & 32 & 11 &  & \\
 &  &  & 0 & 2 & 9 & 50 & 16 & 43 & 1 & 20 & 6 & 10 & 0 & 17 & 12 & 0 & 9 & 52 & 0 & 54 & 9 & 36 &  & \\
 &  & 0 & 59 & 1 & 58 & 9 & 50 & 0 & 34 & 6 & 40 & 10 & 29 & 0 & 40 & 11 & 6 & 0 & 16 & 16 & 12 & 9 &  & \\
 & 0 & 59 & 58 & 1 & 1 & 58 & 0 & 20 & 2 & 50 & 11 & 20 & 24 & 40 & 0 & 37 & 0 & 18 & 4 & 48 & 14 & 24 &  & \\
\midrule
 & 1 & 0 & 57 & 5 & 20 & 33 & 11 & 17 & 0 & 17 & 44 & 14 & 31 & 56 & 4 & 39 & 46 & 54 & 31 & 57 & 7 & 16 &  & \\
 & 1 & 0 & 57 & 5 & 20 & 33 & 11 & 17 & 0 & 17 & 44 & 14 & 31 & 56 & 4 & 39 & 46 & 54 & 31 & 57 & 7 & 16 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 0 & 4 & 1 & 40 & 4 & 49 & 26 & 40 & 22 & 49 & 0 & 1 & 5 & 24 & 4 & 16 & 49 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 35 & 28 & 39 &  & \\
\midrule
 & 3 & 59 & 56 & 8 & 42 & 6 & 26 & 35 & 40 & 40 & 17 & 55 & 44 & 14 & 58 & 19 & 34 & 54 & 29 & 34 & 0 & 0 &  & \\
 &  &  &  &  & 2 & 3 & 3 & 2 & 3 & 3 & 4 & 4 & 3 & 5 & 4 & 5 & 6 & 6 & 6 & 4 & 6 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The seventh operation. From it comes the chord of the supplement of an arc that is one part in 384 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 7; [sides] 6,24}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 45 &  & 32 &  & 33 &  & 32 &  & 54 &  & 1 &  & 54 &  & 51 &  &  & \\
\midrule
 & 3 & 59 & 59 & 2 & 10 & 17 & 40 & 37 & 1 & 18 & 16 & 54 & 32 & 35 & 27 & 38 & 48 & 41 & 50 & 24 &  &  &  & 41\\
 & 3 & 59 & 56 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 6\\
 &  &  & 3 & 2 & 9 &  &  &  &  &  &  &  & 3 & 21 & 49 & 59 & 15 & 33 & 34 & 27 & 17 & 51 &  & 50\\
50 &  &  & 2 & 59 & 59 & 3 & 45 &  &  &  &  &  & 3 & 19 & 59 & 35 & 54 & 15 & 54 & 50 & 3 & 11 &  & 27\\
 &  &  &  & 2 & 10 & 13 & 55 &  &  &  &  &  &  & 1 & 50 & 23 & 21 & 17 & 39 & 37 & 14 & 40 &  & 35\\
15 &  &  &  & 2 & 7 & 59 & 44 & 17 & 4 &  &  &  &  & 1 & 47 & 59 & 46 & 59 & 18 & 11 & 36 & 38 &  & 53\\
 &  &  &  &  & 2 & 14 & 11 & 19 & 57 &  &  &  &  &  & 2 & 23 & 34 & 18 & 21 & 25 & 38 & 2 &  & 38\\
42 &  &  &  &  & 2 & 11 & 59 & 44 & 5 & 30 & 9 &  &  &  & 2 & 19 & 59 & 43 & 7 & 59 & 8 & 23 &  & 54\\
 &  &  &  &  &  & 2 & 11 & 35 & 51 & 48 & 7 &  &  &  &  & 3 & 34 & 35 & 13 & 26 & 29 & 39 &  & 49\\
45 &  &  &  &  &  & 2 & 7 & 59 & 44 & 34 & 43 & 29 & 4 &  &  & 3 & 31 & 59 & 34 & 27 & 31 & 15 &  & \\
 &  &  &  &  &  &  & 3 & 36 & 7 & 13 & 24 & 25 & 28 &  &  &  & 2 & 35 & 38 & 58 & 58 & 24 &  & \\
11 &  &  &  &  &  &  & 3 & 35 & 59 & 33 & 58 & 36 & 22 & 24 & 36 &  & 2 & 31 & 59 & 41 & 41 & 14 &  & \\
 &  &  &  &  &  &  &  &  & 7 & 39 & 25 & 49 & 6 & 10 & 51 &  &  & 3 & 39 & 17 & 17 & 10 &  & \\
41 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 1 & 3 & 35 & 59 & 33 & 58 &  & \\
 &  &  &  &  &  &  &  &  & 3 & 39 & 26 & 18 & 1 & 3 & 45 & 50 & 47 &  & 3 & 17 & 43 & 12 &  & \\
51 &  &  &  &  &  &  &  &  & 3 & 35 & 59 & 33 & 58 & 36 & 23 & 13 & 14 & 36 & 36 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 26 & 44 & 2 & 27 & 22 & 37 & 33 & 5 & 14 &  &  &  &  & \\
44 &  &  &  &  &  &  &  &  &  & 3 & 23 & 59 & 35 & 25 & 21 & 1 & 55 & 51 & 14 & 31 & 21 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 44 & 27 & 2 & 1 & 35 & 37 & 13 & 59 & 52 & 39 &  &  & \\
36 &  &  &  &  &  &  &  &  &  &  & 2 & 43 & 59 & 40 & 14 & 29 & 50 & 57 & 50 & 36 & 58 & 10 & 1 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 27 & 21 & 47 & 5 & 46 & 16 & 9 & 15 & 40 & 49 & 59 & \\
43 &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 59 & 57 & 6 & 30 & 42 & 34 & 48 & 22 & 58 & 18 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 21 & 49 & 59 & 15 & 33 & 34 & 27 & 17 & 51 & 41 & \\
17 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 3 & 49 & 43 & \\
57 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 3 & 49 & 42 & 41 & \\
24 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 3 & 48 & 51 &  &  & \\
37 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 2 & 54 &  &  &  &  & \\
41 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 1 &  &  &  &  &  &  & \\
45 &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 4 & 54 &  &  &  & 3 & 59 & 59 & 31 & 5 & \\
18 &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 6 & 32 &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & \\
12 &  &  &  &  &  & 3 & 59 & 59 & 31 & 4 & 33 &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & \\
6 &  &  &  &  & 3 & 59 & 59 & 30 & 32 &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & \\
47 &  &  &  & 3 & 59 & 58 & 45 &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 3 & \\
 &  &  & 3 & 58 & 59 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 31 & 5 & 7 & 5 & 48 & 3 & 49 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 54 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 38 & 53 & 6 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 53 & 37 & 22 & 53 & 6 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 35 & 52 & 7 & 37 & 22 & 40 & 30 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 27 & 34 & 25 & 52 & 7 & 28 & 30 & 29 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 50 & 26 & 33 & 34 & 25 & 39 & 45 & 20 & 16 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 6 & 49 & 10 & 26 & 33 & 26 & 15 & 28 & 16 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 41 & 5 & 54 & 49 & 10 & 20 & 15 & 18 & 40 & 29 & 9 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 51 & 40 & 19 & 5 & 54 & 37 & 30 & 14 & 24 & 19 & 15 & 28 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 54 & 50 & 9 & 40 & 19 & 4 & 30 & 26 & 40 & 14 & 51 & 18 & 40 &  & \\
 &  &  &  &  &  &  &  & 0 & 1 & 53 & 6 & 50 & 9 & 30 & 45 & 3 & 12 & 27 & 30 & 14 & 24 & 32 &  & \\
 &  &  &  &  &  &  & 0 & 54 & 0 & 59 & 53 & 6 & 38 & 15 & 21 & 52 & 3 & 18 & 26 & 40 & 24 & 18 &  & \\
 &  &  &  &  &  & 0 & 32 & 53 & 6 & 0 & 59 & 40 & 30 & 27 & 12 & 22 & 33 & 3 & 12 & 45 & 0 & 1 &  & \\
 &  &  &  &  & 0 & 33 & 31 & 28 & 53 & 6 & 0 & 45 & 28 & 48 & 28 & 3 & 21 & 52 & 5 & 24 & 0 & 50 &  & \\
 &  &  &  & 0 & 32 & 32 & 27 & 31 & 28 & 40 & 30 & 0 & 32 & 29 & 42 & 27 & 12 & 36 & 54 & 0 & 6 & 46 &  & \\
 &  &  & 0 & 45 & 31 & 28 & 32 & 27 & 24 & 0 & 28 & 48 & 0 & 33 & 28 & 48 & 45 & 54 & 0 & 41 & 5 & 24 &  & \\
 &  & 0 & 59 & 44 & 15 & 31 & 28 & 24 & 45 & 17 & 4 & 29 & 42 & 0 & 32 & 48 & 36 & 0 & 51 & 36 & 54 & 5 &  & \\
 & 0 & 59 & 58 & 1 & 44 & 15 & 24 & 0 & 17 & 36 & 17 & 36 & 28 & 48 & 0 & 54 & 0 & 54 & 45 & 54 & 34 & 51 &  & \\
\midrule
 & 1 & 0 & 58 & 32 & 4 & 21 & 57 & 39 & 58 & 30 & 3 & 48 & 43 & 53 & 25 & 49 & 23 & 26 & 35 & 11 & 27 & 40 &  & \\
 & 1 & 0 & 58 & 32 & 4 & 21 & 57 & 39 & 58 & 30 & 3 & 48 & 43 & 53 & 25 & 49 & 23 & 26 & 35 & 11 & 27 & 40 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 33 & 45 & 17 & 4 & 18 & 9 & 17 & 4 & 48 & 36 & 0 & 1 & 48 & 36 & 43 & 21 & 28 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 17 & 43 & 12 &  & \\
\midrule
 & 3 & 59 & 59 & 2 & 10 & 17 & 40 & 37 & 1 & 18 & 16 & 54 & 32 & 35 & 27 & 38 & 48 & 41 & 50 & 24 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  & 4 & 5 & 5 & 4 & 6 & 6 & 7 & 7 & 8 & 8 & 9 & 5 & 6 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The eighth operation. From it comes the chord of the supplement of an arc that is one part in 768 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 8; [sides] 12,48}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 56 &  & 23 &  & 8 &  & 19 &  & 57 &  & 33 &  & 17 &  & 31 &  &  & \\
\midrule
 & 3 & 59 & 59 & 45 & 32 & 33 & 32 & 54 & 1 & 54 & 51 & 41 & 6 & 50 & 27 & 35 & 53 & 38 & 54 & 49 &  &  &  & 8\\
 & 3 & 59 & 56 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 29\\
 &  &  & 3 & 45 & 31 &  &  &  &  &  &  &  &  & 18 & 44 & 59 & 55 & 1 & 3 & 28 & 7 & 47 &  & 4\\
3 &  &  & 3 & 43 & 59 & 0 & 16 &  &  &  &  &  &  & 15 & 59 & 59 & 31 & 5 & 6 & 39 & 40 & 26 &  & 41\\
 &  &  &  & 1 & 32 & 33 & 16 &  &  &  &  &  &  & 2 & 45 & 0 & 23 & 55 & 56 & 48 & 27 & 21 &  & 15\\
24 &  &  &  & 1 & 31 & 59 & 57 & 4 & 49 &  &  &  &  & 2 & 43 & 59 & 55 & 3 & 37 & 23 & 16 & 39 &  & 7\\
 &  &  &  &  &  & 33 & 19 & 49 & 12 &  &  &  &  &  & 1 & 0 & 28 & 52 & 19 & 25 & 10 & 42 &  & 13\\
46 &  &  &  &  &  & 31 & 59 & 59 & 2 & 9 & 4 &  &  &  &  & 59 & 59 & 58 & 11 & 34 & 9 & 59 &  & 32\\
 &  &  &  &  &  & 1 & 19 & 50 & 10 & 45 & 47 &  &  &  &  &  & 28 & 54 & 7 & 51 & 0 & 43 &  & 11\\
47 &  &  &  &  &  & 1 & 15 & 59 & 57 & 42 & 39 & 10 & 1 &  &  &  & 27 & 59 & 59 & 9 & 23 & 57 &  & \\
 &  &  &  &  &  &  & 3 & 50 & 13 & 3 & 8 & 31 & 5 &  &  &  &  & 54 & 8 & 41 & 36 & 46 &  & \\
48 &  &  &  &  &  &  & 3 & 47 & 59 & 53 & 7 & 57 & 49 & 0 & 9 &  &  & 51 & 59 & 58 & 26 & 1 &  & \\
 &  &  &  &  &  &  &  & 2 & 13 & 10 & 0 & 33 & 16 & 50 & 18 &  &  & 2 & 8 & 43 & 10 & 45 &  & \\
54 &  &  &  &  &  &  &  & 2 & 11 & 59 & 56 & 1 & 27 & 9 & 57 & 0 & 9 & 2 & 7 & 59 & 56 & 8 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 10 & 4 & 31 & 49 & 40 & 21 & 35 & 44 &  &  & 43 & 14 & 37 &  & \\
25 &  &  &  &  &  &  &  &  & 1 & 7 & 59 & 57 & 57 & 6 & 43 & 18 & 36 & 46 & 49 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 4 & 33 & 52 & 33 & 38 & 17 & 7 & 52 & 5 &  &  &  &  & \\
10 &  &  &  &  &  &  &  &  &  & 2 & 3 & 59 & 56 & 15 & 54 & 36 & 37 & 28 & 23 & 50 & 1 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 33 & 56 & 17 & 43 & 40 & 30 & 23 & 41 & 58 & 59 &  &  & \\
31 &  &  &  &  &  &  &  &  &  &  &  & 31 & 59 & 59 & 2 & 10 & 13 & 19 & 20 & 52 & 40 & 17 & 4 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 1 & 56 & 18 & 41 & 30 & 17 & 4 & 21 & 6 & 18 & 42 & 56 & \\
50 &  &  &  &  &  &  &  &  &  &  &  & 1 & 55 & 59 & 56 & 30 & 22 & 3 & 17 & 38 & 10 & 55 & 58 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 18 & 44 & 59 & 55 & 1 & 3 & 28 & 7 & 46 & 58 & \\
18 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & 6 & 35 & 2 & \\
26 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & 6 & 35 & 2 & 8 & \\
46 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & 6 & 34 & 31 &  &  & \\
57 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & 6 & 17 &  &  &  &  & \\
7 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 54 & 33 &  & 3 & 59 & 59 & 52 & 46 & \\
35 &  &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 38 & 57 &  &  & 3 & 59 & 59 & 52 & 46 & 16 & \\
18 &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 19 &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & \\
50 &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 8 &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & \\
19 &  &  &  &  & 3 & 59 & 59 & 52 & 23 &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & 6 & \\
58 &  &  &  & 3 & 59 & 58 & 56 &  &  &  &  &  &  & 3 & 59 & 59 & 52 & 46 & 16 & 39 & 55 & 6 & 35 & \\
 &  &  & 3 & 58 & 59 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 32 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 13 & 31 & 28 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 7 & 12 & 47 & 31 & 28 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 15 & 6 & 53 & 12 & 47 & 29 & 52 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 41 & 14 & 45 & 6 & 53 & 12 & 8 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 4 & 40 & 19 & 14 & 45 & 6 & 32 & 4 & 59 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 0 & 29 & 3 & 56 & 40 & 19 & 14 & 0 & 2 & 41 & 2 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 0 & 8 & 28 & 31 & 3 & 56 & 38 & 16 & 5 & 45 & 0 & 56 &  & \\
 &  &  &  &  &  &  &  &  &  & 0 & 31 & 7 & 52 & 28 & 31 & 3 & 44 & 15 & 43 & 2 & 0 & 2 &  & \\
 &  &  &  &  &  &  &  &  & 0 & 17 & 30 & 29 & 7 & 52 & 27 & 4 & 1 & 32 & 5 & 28 & 4 & 45 &  & \\
 &  &  &  &  &  &  &  & 0 & 33 & 16 & 43 & 30 & 29 & 7 & 28 & 11 & 7 & 0 & 32 & 12 & 59 & 14 &  & \\
 &  &  &  &  &  &  & 0 & 57 & 32 & 27 & 16 & 43 & 28 & 56 & 3 & 4 & 3 & 52 & 1 & 16 & 38 & 57 &  & \\
 &  &  &  &  &  & 0 & 19 & 56 & 3 & 32 & 27 & 15 & 52 & 11 & 53 & 1 & 4 & 9 & 11 & 3 & 48 & 23 &  & \\
 &  &  &  &  & 0 & 8 & 18 & 41 & 56 & 3 & 30 & 48 & 6 & 31 & 4 & 8 & 2 & 32 & 27 & 33 & 2 & 12 &  & \\
 &  &  &  & 0 & 23 & 7 & 52 & 18 & 41 & 53 & 12 & 12 & 39 & 2 & 16 & 9 & 49 & 7 & 36 & 15 & 57 & 1 &  & \\
 &  &  & 0 & 56 & 22 & 37 & 7 & 52 & 17 & 44 & 21 & 51 & 4 & 24 & 5 & 23 & 29 & 27 & 4 & 24 & 8 & 13 &  & \\
 &  & 0 & 59 & 55 & 4 & 22 & 37 & 7 & 28 & 7 & 17 & 7 & 36 & 10 & 27 & 16 & 9 & 17 & 3 & 2 & 16 & 15 &  & \\
 & 0 & 59 & 58 & 1 & 55 & 4 & 21 & 28 & 3 & 4 & 2 & 32 & 18 & 3 & 31 & 21 & 9 & 21 & 8 & 47 & 4 & 8 &  & \\
\midrule
 & 1 & 0 & 58 & 53 & 45 & 20 & 38 & 22 & 36 & 26 & 53 & 47 & 32 & 28 & 9 & 8 & 52 & 17 & 2 & 24 & 52 & 11 &  & \\
 & 1 & 0 & 58 & 53 & 45 & 20 & 38 & 22 & 36 & 26 & 53 & 47 & 32 & 28 & 9 & 8 & 52 & 17 & 2 & 24 & 52 & 11 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 52 & 16 & 8 & 49 & 1 & 4 & 6 & 1 & 54 & 9 & 18 & 9 & 4 & 49 & 16 & 1 & 1 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 43 & 14 & 37 &  & \\
\midrule
 & 3 & 59 & 59 & 45 & 32 & 33 & 32 & 54 & 1 & 54 & 51 & 41 & 6 & 50 & 27 & 35 & 53 & 38 & 54 & 49 & 0 & 0 &  & \\
 &  &  &  &  &  & 2 & 4 & 3 & 3 & 3 & 4 & 5 & 4 & 6 & 4 & 4 & 6 & 6 & 6 & 5 & 6 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The ninth operation. From it comes the chord of the supplement of an arc that is one part in 1,536 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 9; [sides] 25,36}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 5 &  & 47 &  & 4 &  & 47 &  & 8 &  & 29 &  & 50 &  &  & \\
\midrule
 & 3 & 59 & 59 & 56 & 23 & 8 & 19 & 57 & 33 & 17 & 31 & 8 & 29 & 4 & 41 & 15 & 7 & 13 & 32 & 11 &  &  &  & 15\\
 & 3 & 59 & 56 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 57\\
 &  &  & 3 & 56 & 22 &  &  &  &  &  &  &  & 1 & 33 & 55 & 25 & 58 & 50 & 42 & 20 & 16 & 15 &  & 23\\
 &  &  & 3 & 55 & 59 & 0 & 1 &  &  &  &  &  & 1 & 31 & 59 & 59 & 18 & 26 & 5 & 40 & 8 & 31 &  & 28\\
 &  &  &  &  & 23 & 8 & 18 &  &  &  &  &  &  & 1 & 55 & 26 & 40 & 24 & 36 & 40 & 7 & 44 &  & 51\\
35 &  &  &  &  & 19 & 59 & 59 & 50 & 25 &  &  &  &  & 1 & 51 & 59 & 59 & 9 & 23 & 56 & 27 & 59 &  & 40\\
 &  &  &  &  & 3 & 8 & 19 & 7 & 8 &  &  &  &  &  & 3 & 26 & 41 & 15 & 12 & 43 & 39 & 45 &  & 19\\
0 &  &  &  &  & 3 & 7 & 59 & 58 & 34 & 26 & 49 &  &  &  & 3 & 23 & 59 & 58 & 27 & 50 & 2 & 8 &  & 11\\
 &  &  &  &  &  &  & 19 & 8 & 33 & 50 & 42 &  &  &  &  & 2 & 41 & 16 & 44 & 53 & 37 & 37 &  & 32\\
27 &  &  &  &  &  &  & 15 & 59 & 59 & 52 & 46 & 16 & 16 &  &  & 2 & 39 & 59 & 58 & 47 & 42 & 46 &  & \\
 &  &  &  &  &  &  & 3 & 8 & 33 & 57 & 55 & 52 & 13 &  &  &  & 1 & 16 & 46 & 5 & 54 & 51 &  & \\
15 &  &  &  &  &  &  & 3 & 7 & 59 & 58 & 35 & 3 & 44 & 52 & 49 &  & 1 & 15 & 59 & 59 & 25 & 39 &  & \\
 &  &  &  &  &  &  &  &  & 33 & 59 & 20 & 48 & 28 & 11 & 52 &  &  &  & 46 & 6 & 29 & 12 &  & \\
17 &  &  &  &  &  &  &  &  & 31 & 59 & 59 & 45 & 32 & 33 & 16 & 33 & 4 &  & 43 & 59 & 59 & 40 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 59 & 21 & 2 & 55 & 38 & 35 & 42 & 3 &  & 2 & 6 & 29 & 32 &  & \\
21 &  &  &  &  &  &  &  &  & 1 & 55 & 59 & 59 & 7 & 35 & 30 & 37 & 33 & 58 & 1 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 21 & 3 & 48 & 3 & 5 & 4 & 29 & 15 & 31 &  &  &  &  & \\
21 &  &  &  &  &  &  &  &  &  & 3 & 19 & 59 & 58 & 29 & 38 & 27 & 58 & 34 & 9 & 1 & 40 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 1 & 3 & 49 & 33 & 26 & 36 & 30 & 41 & 22 & 9 & 20 &  &  & \\
55 &  &  &  &  &  &  &  &  &  &  &  & 59 & 59 & 59 & 32 & 53 & 32 & 23 & 34 & 14 & 55 & 3 & 45 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 49 & 33 & 53 & 42 & 58 & 17 & 47 & 54 & 24 & 56 & 15 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 47 & 59 & 58 & 16 & 59 & 27 & 5 & 34 & 8 & 41 & 0 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 33 & 55 & 25 & 58 & 50 & 42 & 20 & 16 & 15 & 15 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 16 & 59 & 40 & \\
43 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 16 & 59 & 40 & 15 & \\
37 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 16 & 58 & 50 &  &  & \\
17 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 16 & 29 &  &  &  &  & \\
39 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 8 &  & 3 & 59 & 59 & 58 & 11 & \\
43 &  &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 8 & 47 &  &  & 3 & 59 & 59 & 58 & 11 & 34 & \\
51 &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 4 &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & \\
59 &  &  &  &  &  & 3 & 59 & 59 & 58 & 10 & 47 &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & \\
7 &  &  &  &  & 3 & 59 & 59 & 58 & 5 &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 16 & \\
 &  &  &  & 3 & 59 & 58 & 59 &  &  &  &  &  &  & 3 & 59 & 59 & 58 & 11 & 34 & 9 & 34 & 16 & 59 & \\
 &  &  & 3 & 58 & 59 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 11 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 10 & 49 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 40 & 18 & 41 &  & 49 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 51 & 39 & 20 &  & 51 &  & 49 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 28 & 50 & 9 &  & 38 &  & 51 & 1 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 27 & 32 &  & 48 &  & 38 & 1 & 35 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 57 & 22 & 37 &  & 22 &  & 48 & 3 & 20 & 15 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 15 & 56 & 3 &  & 5 &  & 22 & 4 & 15 & 31 & 20 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 50 & 14 & 45 &  & 26 &  & 5 & 2 & 20 & 39 & 57 & 3 &  & \\
 &  &  &  &  &  &  &  &  &  & 29 & 49 & 10 &  & 41 &  & 26 & 1 & 55 & 21 & 56 & 3 & 24 &  & \\
 &  &  &  &  &  &  &  &  & 8 & 28 & 31 &  & 25 &  & 41 & 4 & 45 & 18 & 1 & 1 & 52 & 40 &  & \\
 &  &  &  &  &  &  &  & 47 & 7 & 52 &  & 20 &  & 25 & 1 & 15 & 44 & 39 & 1 & 32 & 21 & 56 &  & \\
 &  &  &  &  &  &  & 4 & 46 & 13 &  & 21 &  & 20 & 4 & 10 & 11 & 45 & 3 & 48 & 18 & 1 & 4 &  & \\
 &  &  &  &  &  & 47 & 3 & 56 &  & 21 &  & 21 & 2 & 25 & 39 & 10 & 1 & 0 & 44 & 39 & 3 & 4 &  & \\
 &  &  &  &  & 5 & 46 & 13 &  & 42 &  & 21 & 0 & 40 & 22 & 43 & 3 & 20 & 11 & 45 & 7 & 36 & 11 &  & \\
 &  &  &  & 59 & 4 & 55 &  & 17 &  & 42 & 3 & 55 & 6 & 16 & 1 & 56 & 39 & 10 & 2 & 0 & 27 & 33 &  & \\
 &  &  & 59 & 58 & 1 &  & 41 &  & 17 & 0 & 20 & 36 & 49 & 0 & 32 & 22 & 43 & 6 & 40 & 7 & 15 & 47 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 6 & 5 & 41 & 3 & 55 & 3 & 8 & 3 & 8 & 6 & 16 & 3 & 52 & 24 & 10 & 12 & 30 &  & \\
\midrule
 & 1 & 0 & 58 & 59 & 10 & 35 & 9 & 28 & 33 & 50 & 21 & 4 & 6 & 13 & 56 & 7 & 1 & 29 & 44 & 11 & 25 & 12 &  & \\
 & 1 & 0 & 58 & 59 & 10 & 35 & 9 & 28 & 33 & 50 & 21 & 4 & 6 & 13 & 56 & 7 & 1 & 29 & 44 & 11 & 25 & 12 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 0 & 25 & 36 & 49 & 0 & 16 & 36 & 49 & 1 & 4 & 14 & 1 & 41 & 40 & 4 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 6 & 29 & 32 &  & \\
\midrule
 & 3 & 59 & 59 & 56 & 23 & 8 & 19 & 57 & 33 & 17 & 31 & 8 & 29 & 4 & 41 & 15 & 7 & 13 & 32 & 11 & 0 & 0 &  & \\
 &  &  &  &  &  & 1 & 3 & 1 & 3 & 3 & 3 & 5 & 3 & 4 & 5 & 6 & 5 & 6 & 6 & 6 & 6 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The tenth operation. From it comes the chord of the supplement of an arc that is one part in 3,072 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 10; [sides] 51,12}{\TabType{\ENset}{7.4}{9.44}{7.2}{0.55mm}}{>{\centering\arraybackslash}p{6.42mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{5.25mm}>{\centering\arraybackslash}p{11.05mm}>{\centering\arraybackslash}p{5.25mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 46 &  & 26 &  & 46 &  & 11 &  & 1 &  & 11 &  & 51 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 5 & 47 & 4 & 47 & 8 & 29 & 50 & 15 & 57 & 23 & 28 & 51 & 40 & 19 & 11 & 32 &  &  &  & 41\\
 & 3 & 59 & 59 & 56 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 51\\
 &  &  &  & 3 & 5 & 47 & 3 &  &  &  &  &  &  & 1 & 27 & 57 & 39 & 53 & 5 & 11 & 16 & 7 &  & 14\\
 &  &  &  & 3 & 3 & 59 & 59 & 3 & 16 &  &  &  &  & 1 & 23 & 59 & 59 & 50 & 30 & 44 & 19 & 43 &  & 21\\
 &  &  &  &  & 1 & 47 & 4 & 43 & 52 &  &  &  &  &  & 3 & 57 & 40 & 2 & 34 & 26 & 56 & 24 &  & 59\\
52 &  &  &  &  & 1 & 43 & 59 & 59 & 48 & 3 & 16 &  &  &  & 3 & 55 & 59 & 59 & 33 & 20 & 38 & 50 &  & 25\\
 &  &  &  &  &  & 3 & 4 & 44 & 4 & 26 & 34 &  &  &  &  & 1 & 40 & 3 & 1 & 6 & 17 & 34 &  & 0\\
41 &  &  &  &  &  & 3 & 3 & 59 & 59 & 39 & 12 & 27 & 16 &  &  & 1 & 39 & 59 & 59 & 48 & 42 & 19 &  & 45\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 1 & 17 & 35 & 15 &  & 19\\
 &  &  &  &  &  &  &  & 44 & 4 & 47 & 21 & 48 & 41 &  &  &  &  & 3 & 1 & 17 & 35 & 15 &  & \\
25 &  &  &  &  &  &  &  & 43 & 59 & 59 & 55 & 1 & 48 & 54 & 1 &  &  & 2 & 59 & 59 & 59 & 39 &  & \\
 &  &  &  &  &  &  &  &  & 4 & 47 & 26 & 46 & 52 & 29 & 27 &  &  &  & 1 & 17 & 35 & 36 &  & \\
25 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 1 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 47 & 26 & 47 & 19 & 35 & 55 & 29 & 39 &  &  &  &  &  &  & \\
53 &  &  &  &  &  &  &  &  &  & 43 & 59 & 59 & 55 & 1 & 48 & 56 & 2 & 24 & 1 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 26 & 47 & 24 & 34 & 6 & 33 & 36 & 55 & 10 &  &  &  &  & \\
34 &  &  &  &  &  &  &  &  &  & 3 & 23 & 59 & 59 & 36 & 57 & 30 & 30 & 44 & 1 & 25 & 21 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 47 & 24 & 57 & 9 & 3 & 6 & 11 & 9 & 6 & 39 &  &  & \\
43 &  &  &  &  &  &  &  &  &  &  & 2 & 43 & 59 & 59 & 41 & 28 & 35 & 7 & 3 & 38 & 12 & 10 & 1 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 24 & 57 & 27 & 34 & 31 & 4 & 5 & 28 & 26 & 49 & 59 & \\
31 &  &  &  &  &  &  &  &  &  &  &  & 3 & 23 & 59 & 59 & 36 & 57 & 30 & 30 & 44 & 2 & 9 & 33 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 57 & 27 & 57 & 33 & 33 & 34 & 44 & 24 & 40 & 26 & \\
37 &  &  &  &  &  &  &  &  &  &  &  &  &  & 55 & 59 & 59 & 53 & 40 & 29 & 33 & 8 & 33 & 22 [32] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 27 & 57 & 39 & 53 & 5 & 11 & 16 & 7 & 4 & \\
49 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 2 & 23 & \\
33 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 2 & 23 & 43 & \\
14 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 2 & 23 & 42 & 41 & \\
40 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 2 & 22 & 51 &  &  & \\
37 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 2 & 11 &  &  &  &  & \\
25 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 1 &  &  &  &  &  &  & \\
13 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 11 &  &  &  & 3 & 59 & 59 & 59 & 32 & \\
15 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 52 & 46 &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & \\
2 &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 26 &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & \\
 &  &  &  &  & 3 & 59 & 59 & 58 & 46 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & \\
 &  &  &  & 3 & 59 & 58 & 59 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 32 & 53 & 32 & 22 & 2 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 45 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 44 & 15 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 25 & 0 & 0 &  & 15 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 59 & 24 & 35 &  & 44 &  & 15 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 21 & 58 & 1 &  & 35 &  & 44 & 35 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 14 & 20 & 39 &  & 25 &  & 35 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 51 & 13 & 46 &  & 37 &  & 25 & 19 & 10 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 41 & 50 & 9 &  & 7 &  & 37 & 45 & 14 & 10 & 50 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 51 & 40 & 19 &  & 23 &  & 7 & 16 & 6 & 25 & 34 & 19 &  & \\
 &  &  &  &  &  &  &  &  &  & 11 & 50 & 9 &  & 9 &  & 23 & 10 & 44 & 9 & 6 & 45 & 14 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 10 & 49 &  & 50 &  & 9 & 39 & 6 & 6 & 4 & 16 & 6 & 11 &  & \\
 &  &  &  &  &  &  &  & 11 & 0 & 59 &  & 39 &  & 50 & 31 & 26 & 22 & 6 & 10 & 44 & 3 & 51 &  & \\
 &  &  &  &  &  &  & 46 & 10 & 49 &  & 10 &  & 39 & 39 & 6 & 17 & 46 & 39 & 6 & 2 & 34 & 0 &  & \\
 &  &  &  &  &  & 26 & 45 & 14 &  & 50 &  & 10 & 8 & 26 & 22 & 6 & 31 & 26 & 9 & 21 & 0 & 14 &  & \\
 &  &  &  &  & 46 & 25 & 34 &  & 24 &  & 50 & 0 & 46 & 4 & 46 & 39 & 6 & 7 & 31 & 0 & 51 & 3 &  & \\
 &  &  &  & 59 & 45 & 14 &  & 19 &  & 24 & 8 & 26 & 0 & 26 & 8 & 26 & 9 & 21 & 0 & 41 & 9 & 21 &  & \\
 &  &  & 59 & 58 & 1 &  & 40 &  & 19 & 35 & 16 & 4 & 46 & 0 & 46 & 2 & 1 & 0 & 51 & 7 & 31 & 44 &  & \\
 &  & 59 & 58 & 1 & 58 & 46 & 45 & 40 & 19 & 56 & 19 & 56 & 8 & 26 & 0 & 11 & 0 & 11 & 9 & 21 & 34 & 51 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 31 & 54 & 31 & 35 & 56 & 9 & 16 & 50 & 20 & 40 & 43 & 55 & 49 & 38 & 34 & 15 & 31 & 28 &  & \\
 & 1 & 0 & 59 & 0 & 31 & 54 & 31 & 35 & 56 & 9 & 16 & 50 & 20 & 40 & 43 & 55 & 49 & 38 & 34 & 15 & 31 & 28 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 35 & 16 & 11 & 16 & 35 & 16 & 2 & 1 & 0 & 1 & 2 & 1 & 43 & 21 & 28 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 17 & 35 & 36 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 5 & 47 & 4 & 47 & 8 & 29 & 50 & 15 & 57 & 23 & 28 & 51 & 40 & 19 & 11 & 32 & 0 & 0 &  & \\
 &  &  &  &  &  & 3 & 1 & 1 & 4 & 4 & 3 & 5 & 3 & 4 & 5 & 3 & 4 & 5 & 5 & 5 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{\AtKey{eP14}\Mk{mP14}{86}{87}{0}{0}}{\hyperlink{oP14}{\color{Ochre}14}}{The eleventh operation. From it comes the chord of the supplement of an arc that is one part in 6,144 of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 11; [sides] 1,42,24}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 56 &  & 36 &  & 41 &  & 32 &  & 42 &  & 25 &  & 44 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 46 & 26 & 46 & 11 & 1 & 11 & 51 & 41 & 51 & 14 & 21 & 59 & 25 & 0 & 45 & 19 &  &  &  & 25\\
 & 3 & 59 & 59 & 56 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 52\\
 &  &  &  & 3 & 46 & 26 & 45 &  &  &  &  &  &  & 1 & 35 & 11 & 10 & 35 & 3 & 3 & 23 & 47 &  & 26\\
3 &  &  &  & 3 & 43 & 59 & 59 & 0 & 16 &  &  &  &  & 1 & 31 & 59 & 59 & 57 & 24 & 7 & 51 & 4 &  & 23\\
 &  &  &  &  & 2 & 26 & 46 & 10 & 45 &  &  &  &  &  & 3 & 11 & 10 & 37 & 38 & 55 & 32 & 43 &  & 47\\
31 &  &  &  &  & 2 & 23 & 59 & 59 & 55 & 33 & 36 &  &  &  & 3 & 7 & 59 & 59 & 54 & 41 & 29 & 5 &  & 47\\
 &  &  &  &  &  & 2 & 46 & 10 & 49 & 38 & 15 &  &  &  &  & 3 & 10 & 37 & 44 & 14 & 3 & 38 &  & 39\\
44 &  &  &  &  &  & 2 & 43 & 59 & 59 & 55 & 21 & 40 & 1 &  &  & 3 & 7 & 59 & 59 & 54 & 41 & 29 &  & 26\\
 &  &  &  &  &  &  & 2 & 10 & 49 & 42 & 54 & 1 & 50 &  &  &  & 2 & 37 & 44 & 19 & 22 & 9 &  & 5\\
42 &  &  &  &  &  &  & 2 & 7 & 59 & 59 & 56 & 23 & 8 & 1 & 4 &  & 2 & 35 & 59 & 59 & 55 & 35 &  & \\
 &  &  &  &  &  &  &  & 2 & 49 & 42 & 57 & 38 & 42 & 13 & 17 &  &  & 1 & 44 & 19 & 26 & 34 &  & \\
14 &  &  &  &  &  &  &  & 2 & 47 & 59 & 59 & 55 & 15 & 22 & 9 & 17 & 24 & 1 & 43 & 59 & 59 & 56 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 42 & 57 & 43 & 26 & 51 & 8 & 42 & 1 &  &  & 19 & 26 & 38 &  & \\
51 &  &  &  &  &  &  &  &  & 1 & 39 & 59 & 59 & 57 & 10 & 34 & 37 & 15 & 10 & 25 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 57 & 43 & 29 & 40 & 34 & 4 & 45 & 50 & 20 &  &  &  &  & \\
20 &  &  &  &  &  &  &  &  &  & 2 & 55 & 59 & 59 & 55 & 1 & 48 & 55 & 58 & 13 & 12 & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 1 & 43 & 29 & 45 & 32 & 15 & 49 & 52 & 7 & 6 & 44 &  &  & \\
20 &  &  &  &  &  &  &  &  &  &  & 1 & 39 & 59 & 59 & 57 & 10 & 34 & 37 & 15 & 21 & 26 & 50 & 25 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 29 & 45 & 35 & 5 & 15 & 14 & 51 & 45 & 17 & 9 & 35 & \\
16 &  &  &  &  &  &  &  &  &  &  &  & 3 & 27 & 59 & 59 & 54 & 7 & 36 & 0 & 41 & 32 & 36 & 16 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 45 & 35 & 11 & 7 & 38 & 51 & 3 & 44 & 33 & 19 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 43 & 59 & 59 & 57 & 3 & 48 & 0 & 20 & 46 & 0 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 35 & 11 & 10 & 35 & 3 & 3 & 23 & 47 & 19 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 24 & 51 & \\
23 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 24 & 51 & 28 & \\
48 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 24 & 51 & 28 & 25 & \\
38 &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 24 & 50 & 44 &  &  & \\
28 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 24 & 25 &  &  &  &  & \\
20 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 4 & 42 &  &  &  &  &  &  & \\
5 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 22 & 32 &  &  &  & 3 & 59 & 59 & 59 & 53 & \\
50 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 12 & 41 &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & \\
32 &  &  &  &  &  & 3 & 59 & 59 & 59 & 52 & 36 &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & \\
58 &  &  &  &  & 3 & 59 & 59 & 58 & 56 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & \\
 &  &  &  & 3 & 59 & 58 & 59 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 24 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 26 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 39 & 25 & 34 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 & 38 & 21 &  & 34 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 & 46 & 13 &  & 46 &  & 34 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 46 & 13 &  & 51 &  & 46 & 24 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 26 & 22 & 37 &  & 59 &  & 51 & 36 & 24 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 52 & 25 & 34 &  & 23 &  & 59 & 43 & 52 & 24 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 25 & 51 & 8 &  & 57 &  & 23 & 43 & 52 & 28 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 44 & 24 & 35 &  & 33 &  & 57 & 21 & 28 & 28 & 12 & 32 &  & \\
 &  &  &  &  &  &  &  &  &  & 25 & 43 & 16 &  & 26 &  & 33 & 24 & 16 & 13 & 48 & 32 & 7 &  & \\
 &  &  &  &  &  &  &  &  & 42 & 24 & 35 &  & 41 &  & 26 & 48 & 32 & 15 & 36 & 15 & 43 & 26 &  & \\
 &  &  &  &  &  &  &  & 32 & 41 & 18 &  & 18 &  & 41 & 23 & 20 & 31 & 12 & 17 & 46 & 12 & 16 &  & \\
 &  &  &  &  &  &  & 41 & 31 & 28 &  & 43 &  & 18 & 41 & 4 & 15 & 0 & 35 & 32 & 13 & 52 & 16 &  & \\
 &  &  &  &  &  & 36 & 40 & 19 &  & 9 &  & 43 & 23 & 20 & 26 & 24 & 17 & 5 & 27 & 44 & 18 & 12 &  & \\
 &  &  &  &  & 56 & 35 & 24 &  & 51 &  & 9 & 39 & 12 & 15 & 0 & 30 & 4 & 13 & 20 & 36 & 24 & 11 &  & \\
 &  &  &  & 59 & 55 & 4 &  & 4 &  & 51 & 29 & 52 & 25 & 12 & 17 & 5 & 23 & 28 & 17 & 30 & 21 & 40 &  & \\
 &  &  & 59 & 58 & 1 &  & 40 &  & 4 & 38 & 16 & 19 & 12 & 28 & 42 & 13 & 20 & 30 & 48 & 10 & 25 & 38 &  & \\
 &  & 59 & 58 & 1 & 58 & 56 & 55 & 40 & 33 & 36 & 24 & 36 & 21 & 52 & 22 & 24 & 17 & 30 & 18 & 20 & 18 & 20 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 52 & 14 & 22 & 9 & 22 & 25 & 7 & 36 & 54 & 58 & 38 & 45 & 0 & 25 & 9 & 43 & 38 & 36 &  & \\
 & 1 & 0 & 59 & 0 & 52 & 14 & 22 & 9 & 22 & 25 & 7 & 36 & 54 & 58 & 38 & 45 & 0 & 25 & 9 & 43 & 38 & 36 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 52 & 16 & 21 & 36 & 28 & 1 & 17 & 4 & 29 & 24 & 10 & 25 & 32 & 16 & 10 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 26 & 38 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 46 & 26 & 46 & 11 & 1 & 11 & 51 & 41 & 51 & 14 & 21 & 59 & 25 & 0 & 45 & 19 & 0 & 0 &  & \\
 &  &  &  &  &  & 3 & 2 & 3 & 3 & 4 & 4 & 4 & 4 & 4 & 6 & 6 & 6 & 8 & 8 & 7 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twelfth operation. From it comes the chord of the supplement of an arc that is one part in 3,24,48 [12,288] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 12; [sides] 3,24,48}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{3.99mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{11.08mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 9 &  & 10 &  & 23 &  & 10 &  & 25 &  & 40 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 56 & 36 & 41 & 32 & 42 & 25 & 44 & 25 & 52 & 26 & 23 & 47 & 47 & 39 & 26 & 5 &  &  &  & 15\\
 & 3 & 59 & 59 & 56 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 52\\
 &  &  &  & 3 & 56 & 36 & 40 &  &  &  &  &  &  & 1 & 36 & 39 & 51 & 16 & 18 & 32 & 20 & 3 &  & 4\\
 &  &  &  & 3 & 55 & 59 & 59 & 0 & 1 &  &  &  &  & 1 & 35 & 59 & 59 & 59 & 19 & 20 & 18 & 32 &  & 24\\
 &  &  &  &  &  & 36 & 41 & 32 & 41 &  &  &  &  &  &  & 39 & 51 & 16 & 59 & 12 & 1 & 31 &  & 9\\
 &  &  &  &  &  & 35 & 59 & 59 & 59 & 43 & 21 &  &  &  &  & 35 & 59 & 59 & 59 & 44 & 45 & 7 &  & 57\\
 &  &  &  &  &  &  & 41 & 32 & 41 & 42 & 23 &  &  &  &  & 3 & 51 & 16 & 59 & 27 & 16 & 24 &  & 49\\
5 &  &  &  &  &  &  & 39 & 59 & 59 & 59 & 43 & 1 & 40 &  &  & 3 & 47 & 59 & 59 & 58 & 23 & 25 &  & 14\\
 &  &  &  &  &  &  & 1 & 32 & 41 & 42 & 40 & 24 & 12 &  &  &  & 3 & 16 & 59 & 28 & 52 & 59 &  & 52\\
33 &  &  &  &  &  &  & 1 & 31 & 59 & 59 & 59 & 21 & 1 & 48 & 49 &  & 3 & 15 & 59 & 59 & 58 & 37 &  & \\
 &  &  &  &  &  &  &  &  & 41 & 42 & 41 & 3 & 10 & 37 & 34 &  &  &  & 59 & 28 & 54 & 22 &  & \\
16 &  &  &  &  &  &  &  &  & 39 & 59 & 59 & 59 & 43 & 3 & 27 & 41 & 40 &  & 56 & 0 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 42 & 41 & 3 & 27 & 34 & 7 & 6 & 7 &  & 3 & 28 & 54 & 22 &  & \\
30 &  &  &  &  &  &  &  &  & 1 & 39 & 59 & 59 & 59 & 17 & 38 & 39 & 18 & 30 & 25 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 41 & 3 & 28 & 16 & 28 & 26 & 49 & 9 & 1 &  &  &  &  & \\
52 &  &  &  &  &  &  &  &  &  & 2 & 39 & 59 & 59 & 58 & 52 & 13 & 50 & 53 & 53 & 46 & 40 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 1 & 3 & 28 & 17 & 36 & 12 & 58 & 15 & 7 & 18 & 20 &  &  & \\
48 &  &  &  &  &  &  &  &  &  &  &  & 59 & 59 & 59 & 59 & 34 & 35 & 11 & 35 & 12 & 50 & 3 & 45 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 28 & 17 & 36 & 38 & 23 & 3 & 32 & 5 & 29 & 56 & 15 & \\
0 &  &  &  &  &  &  &  &  &  &  &  & 3 & 27 & 59 & 59 & 58 & 31 & 54 & 0 & 10 & 4 & 29 & 20 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 17 & 36 & 39 & 51 & 9 & 31 & 55 & 25 & 26 & 55 & \\
38 &  &  &  &  &  &  &  &  &  &  &  &  &  & 15 & 59 & 59 & 59 & 53 & 13 & 23 & 5 & 23 & 24 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 36 & 39 & 51 & 16 & 18 & 32 & 20 & 3 & 31 & \\
39 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & 20 & 51 & \\
0 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & 20 & 51 & 20 & \\
15 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & 20 & 51 & 20 & 15 & \\
19 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & 20 & 50 & 40 &  &  & \\
13 &  &  &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & 20 & 25 &  &  &  &  & \\
37 &  &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & 10 &  &  &  &  &  &  & \\
4 &  &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 23 &  &  &  & 3 & 59 &  & 59 & 58 & \\
30 &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 10 &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & \\
 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 9 &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & \\
 &  &  &  &  & 3 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & 3 & 59 &  & 59 & 58 & 18 & 20 & 46 & \\
 &  &  &  & 3 & 59 & 58 & 59 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 18 & 20 & 46 & 20 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 14 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 49 & 13 & 46 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 57 & 48 & 11 &  & 46 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 9 & 56 & 3 &  & 24 &  & 46 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 24 & 8 & 51 &  & 51 &  & 24 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 23 & 36 &  & 47 &  & 51 &  & 25 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 52 & 3 & 56 &  & 45 &  & 47 &  & 51 & 7 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 15 & 51 & 8 &  & 19 &  & 45 &  & 47 & 8 & 34 [33] &  & \\
 &  &  &  &  &  &  &  &  &  &  & 40 & 14 & 45 &  & 12 &  & 19 &  & 45 & 1 & 21 & 9 &  & \\
 &  &  &  &  &  &  &  &  &  & 25 & 39 & 20 &  & 36 &  & 12 &  & 19 & 3 & 36 & 1 & 30 &  & \\
 &  &  &  &  &  &  &  &  & 10 & 24 & 35 &  & 35 &  & 36 &  & 12 & 0 & 36 & 4 & 0 & 3 &  & \\
 &  &  &  &  &  &  &  & 23 & 9 & 50 &  & 14 &  & 35 &  & 36 & 7 & 48 & 0 & 40 & 9 & 12 &  & \\
 &  &  &  &  &  &  & 10 & 22 & 37 &  & 15 &  & 14 &  & 35 & 2 & 15 & 8 & 40 & 1 & 32 & 4 &  & \\
 &  &  &  &  &  & 9 & 9 & 50 &  & 47 &  & 15 &  & 14 & 6 & 0 & 2 & 30 & 19 & 56 & 0 & 40 &  & \\
 &  &  &  &  & 59 & 8 & 51 &  & 12 &  & 47 &  & 15 & 3 & 45 & 6 & 40 & 5 & 45 & 8 & 40 & 2 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 1 &  & 12 &  & 47 & 1 & 30 & 4 & 10 & 15 & 20 & 2 & 30 & 21 & 40 &  & \\
 &  &  & 59 & 58 & 1 &  & 10 &  & 1 &  & 12 & 3 & 27 & 1 & 40 & 9 & 35 & 6 & 40 & 6 & 15 & 35 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 59 & 58 & 10 & 9 & 1 & 1 & 30 & 3 & 50 & 3 & 50 & 4 & 10 & 16 & 40 & 10 & 0 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 57 & 19 & 19 & 47 & 20 & 42 & 11 & 42 & 6 & 8 & 47 & 23 & 3 & 44 & 28 & 34 & 42 & 47 &  & \\
 & 1 & 0 & 59 & 0 & 57 & 19 & 19 & 47 & 20 & 42 & 11 & 42 & 6 & 8 & 47 & 23 & 3 & 44 & 28 & 34 & 42 & 47 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 1 & 21 & 1 & 40 & 8 & 49 & 1 & 40 & 10 & 25 & 26 & 40 & 4 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 28 & 54 & 22 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 56 & 36 & 41 & 32 & 42 & 25 & 44 & 25 & 52 & 26 & 23 & 47 & 47 & 39 & 26 & 5 & 0 & 0 &  & \\
 &  &  &  &  &  & 2 & 1 & 1 & 2 & 3 & 2 & 4 & 3 & 4 & 3 & 6 & 5 & 6 & 6 & 4 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The thirteenth operation. From it comes the chord of the supplement of an arc that is one part in 6,49,36 [24,576] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 13; [sides] 6,49,36}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.54mm}>{\centering\arraybackslash}p{3.73mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{10.83mm}>{\centering\arraybackslash}p{10.83mm}>{\centering\arraybackslash}p{4.39mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 47 &  & 17 &  & 35 &  & 47 &  & 35 &  & 44 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 9 & 10 & 23 & 10 & 25 & 40 & 15 & 52 & 4 & 24 & 9 & 57 & 49 & 14 & 52 &  &  &  & 42\\
 & 3 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3\\
 &  &  &  &  & 3 & 9 & 10 & 23 & 9 &  &  &  &  &  & 2 & 7 & 23 & 53 & 53 & 25 & 57 & 18 &  & 15\\
2 &  &  &  &  & 3 & 7 & 59 & 59 & 59 & 2 & 49 &  &  &  & 2 & 3 & 59 & 59 & 59 & 46 & 52 & 11 &  & 53\\
 &  &  &  &  &  & 1 & 10 & 23 & 10 & 22 & 51 &  &  &  &  & 3 & 23 & 53 & 53 & 39 & 5 & 7 &  & 31\\
33 &  &  &  &  &  & 1 & 7 & 59 & 59 & 59 & 52 & 42 & 49 &  &  & 3 & 19 & 59 & 59 & 59 & 38 & 49 &  & 50\\
 &  &  &  &  &  &  & 2 & 23 & 10 & 22 & 58 & 33 & 3 &  &  &  & 3 & 53 & 53 & 39 & 26 & 18 &  & 58\\
52 &  &  &  &  &  &  & 2 & 19 & 59 & 59 & 59 & 45 & 10 & 10 & 25 &  & 3 & 51 & 59 & 59 & 59 & 35 &  & 28\\
 &  &  &  &  &  &  &  & 3 & 10 & 22 & 58 & 47 & 52 & 53 & 59 &  &  & 1 & 53 & 39 & 26 & 43 &  & 25\\
45 &  &  &  &  &  &  &  & 3 & 7 & 59 & 59 & 59 & 40 & 5 & 33 & 26 & 49 & 1 & 52 & 0 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  & 2 & 22 & 58 & 48 & 12 & 48 & 25 & 43 & 8 &  & 1 & 39 & 26 & 43 &  & \\
10 &  &  &  &  &  &  &  &  & 2 & 19 & 59 & 59 & 59 & 45 & 10 & 31 & 45 & 10 & 25 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 58 & 48 & 13 & 3 & 15 & 11 & 23 & 38 & 49 &  &  &  &  & \\
16 &  &  &  &  &  &  &  &  &  & 2 & 55 & 59 & 59 & 59 & 41 & 21 & 48 & 29 & 47 & 52 & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 48 & 13 & 3 & 33 & 49 & 35 & 9 & 1 & 59 & 44 &  &  & \\
39 &  &  &  &  &  &  &  &  &  &  & 2 & 47 & 59 & 59 & 59 & 42 & 12 & 38 & 6 & 38 & 2 & 5 & 24 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 13 & 3 & 34 & 7 & 22 & 30 & 55 & 21 & 41 & 54 & 36 & \\
2 &  &  &  &  &  &  &  &  &  &  &  &  & 11 & 59 & 59 & 59 & 58 & 43 & 45 & 34 & 45 & 34 & 27 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 3 & 34 & 7 & 23 & 47 & 9 & 46 & 56 & 20 & 9 & \\
47 &  &  &  &  &  &  &  &  &  &  &  &  &  & 59 & 59 & 59 & 59 & 53 & 38 & 47 & 53 & 47 & 45 [52] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 34 & 7 & 23 & 53 & 30 & 59 & 2 & 32 & 24 & \\
0 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 31 & 59 & 59 & 59 & 37 & 33 & 5 & 13 [14] & 55 [5] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 7 & 23 & 53 & 53 & 25 & 57 & 18 & 29 & \\
0 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 11 & 35 & \\
11 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 11 & 35 & 11 & \\
40 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 11 & 35 & 11 & 29 & \\
22 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 11 & 35 & 11 & 28 & 42 & \\
54 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 11 & 35 & 10 & 44 &  &  & \\
34 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 11 & 34 & 35 &  &  &  &  & \\
11 &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & 10 & 47 &  &  &  &  &  &  & \\
47 &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 34 & 35 &  &  &  & 3 & 59 & 59 & 59 & 59 & \\
54 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 34 & 17 &  &  &  &  & 3 & 59 &  &  & 59 & 34 & \\
49 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 47 &  &  &  &  &  & 3 & 59 &  &  & 59 & 34 & 35 & \\
 &  &  &  &  & 3 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 34 & 35 & 11 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 28 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 58 & 27 & 32 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 50 & 57 & 2 &  & 32 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 31 & 49 & 10 &  & 29 &  & 32 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 53 & 30 & 29 &  & 7 &  & 29 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 15 & 52 & 7 &  & 19 &  & 7 &  & 29 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 14 & 45 &  & 38 &  & 19 &  & 7 & 46 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 42 & 2 & 57 &  & 37 &  & 38 &  & 19 & 39 & 10 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 44 & 41 & 18 &  & 12 &  & 37 &  & 38 & 24 & 17 & 14 &  & \\
 &  &  &  &  &  &  &  &  &  & 35 & 43 & 16 &  & 21 &  & 12 &  & 37 & 41 & 31 & 8 & 47 &  & \\
 &  &  &  &  &  &  &  &  & 47 & 34 & 25 &  & 57 &  & 21 &  & 12 & 11 & 45 & 15 & 1 & 19 &  & \\
 &  &  &  &  &  &  &  & 35 & 46 & 13 &  & 8 &  & 57 &  & 21 & 2 & 21 & 4 & 15 & 30 & 55 &  & \\
 &  &  &  &  &  &  & 17 & 34 & 25 &  & 48 &  & 8 &  & 57 & 32 & 54 & 0 & 51 & 8 & 45 & 42 &  & \\
 &  &  &  &  &  & 47 & 16 & 43 &  & 11 &  & 48 &  & 8 & 34 & 28 & 11 & 54 & 1 & 45 & 11 & 45 &  & \\
 &  &  &  &  & 59 & 46 & 13 &  & 18 &  & 11 &  & 48 & 27 & 25 & 12 & 28 & 24 & 30 & 2 & 21 & 9 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 30 &  & 18 &  & 11 & 36 & 49 & 9 & 55 & 25 & 40 & 32 & 54 & 1 & 45 &  & \\
 &  &  & 59 & 58 & 1 &  & 47 &  & 30 &  & 18 & 27 & 25 & 13 & 19 & 20 & 25 & 34 & 28 & 24 & 30 & 3 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 59 & 58 & 47 & 46 & 30 & 13 & 19 & 9 & 55 & 27 & 25 & 27 & 25 & 25 & 40 & 30 & 48 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 58 & 35 & 34 & 12 & 34 & 24 & 25 & 35 & 31 & 21 & 59 & 16 & 34 & 14 & 23 & 50 & 8 & 24 &  & \\
 & 1 & 0 & 59 & 0 & 58 & 35 & 34 & 12 & 34 & 24 & 25 & 35 & 31 & 21 & 59 & 16 & 34 & 14 & 23 & 50 & 8 & 24 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 36 & 49 & 4 & 49 & 20 & 25 & 36 & 49 & 20 & 25 & 32 & 16 & 29 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 39 & 26 & 43 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 9 & 10 & 23 & 10 & 25 & 40 & 15 & 52 & 4 & 24 & 9 & 57 & 49 & 14 & 52 & 0 & 0 &  & \\
 &  &  &  & 2 & 2 & 2 & 3 & 3 & 2 & 3 & 3 & 3 & 5 & 5 & 5 & 6 & 7 & 6 & 5 & 5 & 7 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The fourteenth operation. From it comes the chord of the supplement of an arc that is one part in 13,39,12 [49,152] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 14; [sides] 13,39,12}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.66mm}>{\centering\arraybackslash}p{3.86mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{4.52mm}>{\centering\arraybackslash}p{7.75mm}>{\centering\arraybackslash}p{10.96mm}>{\centering\arraybackslash}p{4.52mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 56 &  & 49 &  & 23 &  & 56 &  & 53 &  & 53 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 47 & 17 & 35 & 47 & 35 & 44 & 42 & 3 & 15 & 53 & 31 & 50 & 58 & 28 & 25 &  &  &  & 39\\
 & 3 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 8\\
 &  &  &  &  & 3 & 47 & 17 & 35 & 46 &  &  &  &  &  & 3 & 8 & 9 & 38 & 56 & 6 & 2 & 55 &  & 38\\
3 &  &  &  &  & 3 & 43 & 59 & 59 & 59 & 0 & 16 &  &  &  & 3 & 7 & 59 & 59 & 59 & 55 & 1 & 23 &  & 38\\
 &  &  &  &  &  & 3 & 17 & 35 & 47 & 35 & 28 &  &  &  &  &  & 9 & 38 & 56 & 11 & 1 & 32 &  & 47\\
22 &  &  &  &  &  & 3 & 15 & 59 & 59 & 59 & 54 & 8 & 1 &  &  &  & 7 & 59 & 59 & 59 & 59 & 47 &  & 2\\
 &  &  &  &  &  &  & 1 & 35 & 47 & 35 & 34 & 34 & 2 &  &  &  & 1 & 38 & 56 & 11 & 1 & 45 &  & 24\\
36 &  &  &  &  &  &  & 1 & 31 & 59 & 59 & 59 & 57 & 33 & 42 & 49 &  & 1 & 35 & 59 & 59 & 59 & 57 &  & 44\\
 &  &  &  &  &  &  &  & 3 & 47 & 35 & 34 & 36 & 28 & 33 & 4 &  &  & 2 & 56 & 11 & 1 & 48 &  & 3\\
2 &  &  &  &  &  &  &  & 3 & 43 & 59 & 59 & 59 & 54 & 4 & 11 & 48 & 16 & 2 & 55 & 59 & 59 & 59 &  & \\
 &  &  &  &  &  &  &  &  & 3 & 35 & 34 & 36 & 34 & 28 & 52 & 43 & 34 &  &  & 11 & 1 & 49 &  & \\
58 &  &  &  &  &  &  &  &  & 3 & 31 & 59 & 59 & 59 & 54 & 23 & 16 & 17 & 42 & 49 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 34 & 36 & 34 & 34 & 29 & 27 & 17 & 15 & 39 &  &  &  &  & \\
12 &  &  &  &  &  &  &  &  &  & 3 & 31 & 59 & 59 & 59 & 54 & 23 & 16 & 18 & 30 & 24 & 49 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 36 & 34 & 34 & 35 & 4 & 0 & 57 & 9 & 0 & 11 &  &  & \\
29 &  &  &  &  &  &  &  &  &  &  & 2 & 35 & 59 & 59 & 59 & 55 & 52 & 13 & 7 & 58 & 3 & 19 & 21 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 34 & 34 & 35 & 8 & 8 & 44 & 1 & 2 & 7 & 40 & 39 & \\
3 &  &  &  &  &  &  &  &  &  &  &  &  & 31 & 59 & 59 & 59 & 59 & 9 & 10 & 23 & 10 & 22 & 16 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 34 & 35 & 8 & 9 & 34 & 50 & 38 & 57 & 18 & 23 & \\
13 &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 31 & 59 & 59 & 59 & 55 & 58 & 34 & 20 & 3 [4] & 46 [16] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 35 & 8 & 9 & 38 & 52 & 4 & 37 & 14 & 37 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 31 & 59 & 59 & 59 & 55 & 58 & 34 & 20 & 3 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 8 & 9 & 38 & 56 & 6 & 2 & 54 & 34 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 47 & 53 & \\
5 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 47 & 53 & 47 & \\
52 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 47 & 53 & 47 & 47 & \\
31 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 47 & 53 & 47 & 46 & 39 & \\
57 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 47 & 53 & 46 & 53 &  &  & \\
10 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 47 & 52 & 53 &  &  &  &  & \\
19 &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 46 & 56 &  &  &  &  &  &  & \\
58 &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 53 & 38 & 23 &  &  &  & 3 & 59 &  &  & 59 & \\
45 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 52 & 49 &  &  &  &  & 3 & 59 &  &  & 59 & 53 & \\
58 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 56 &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 53 & 38 & \\
 &  &  &  &  & 3 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 53 & 38 & 47 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 44 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 24 & 43 & 16 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 23 & 36 &  & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 & 1 & 58 &  & 19 &  & 16 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 38 & 46 & 13 &  & 22 &  & 19 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 38 & 37 & 22 &  & 15 &  & 22 &  & 19 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 8 & 37 & 22 &  & 8 &  & 15 &  & 22 & 22 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 39 & 7 & 52 &  & 0 &  & 8 &  & 15 & 1 & 52 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 53 & 38 & 21 &  & 30 &  & 0 &  & 8 & 43 & 52 & 2 &  & \\
 &  &  &  &  &  &  &  &  &  & 53 & 52 & 7 &  & 29 &  & 30 &  & 0 & 35 & 28 & 38 & 23 &  & \\
 &  &  &  &  &  &  &  &  & 56 & 52 & 7 &  & 45 &  & 29 &  & 30 & 35 & 28 & 31 & 2 & 19 &  & \\
 &  &  &  &  &  &  &  & 23 & 55 & 4 &  & 59 &  & 45 &  & 29 & 7 & 28 & 31 & 2 & 14 & 34 &  & \\
 &  &  &  &  &  &  & 49 & 22 & 37 &  & 56 &  & 59 &  & 45 & 36 & 24 & 6 & 32 & 14 & 34 & 36 &  & \\
 &  &  &  &  &  & 56 & 48 & 11 &  & 32 &  & 56 &  & 59 & 49 & 28 & 31 & 51 & 3 & 4 & 35 & 28 &  & \\
 &  &  &  &  & 59 & 55 & 4 &  & 34 &  & 32 &  & 56 & 49 & 28 & 43 & 17 & 14 & 57 & 7 & 28 & 34 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 52 &  & 34 &  & 32 & 52 & 16 & 43 & 17 & 20 & 19 & 36 & 24 & 7 & 4 &  & \\
 &  &  & 59 & 58 & 1 &  & 56 &  & 52 &  & 34 & 21 & 28 & 45 & 44 & 20 & 19 & 49 & 28 & 34 & 27 & 7 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 59 & 58 & 56 & 55 & 52 & 45 & 44 & 18 & 47 & 21 & 28 & 49 & 28 & 46 & 49 & 34 & 27 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 58 & 54 & 37 & 48 & 52 & 51 & 44 & 1 & 1 & 3 & 31 & 49 & 47 & 5 & 49 & 13 & 34 & 23 &  & \\
 & 1 & 0 & 59 & 0 & 58 & 54 & 37 & 48 & 52 & 51 & 44 & 1 & 1 & 3 & 31 & 49 & 47 & 5 & 49 & 13 & 34 & 23 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 52 & 16 & 40 & 1 & 8 & 49 & 52 & 16 & 46 & 49 & 46 & 49 & 25 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 11 & 1 & 49 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 47 & 17 & 35 & 47 & 35 & 44 & 42 & 3 & 15 & 53 & 31 & 50 & 58 & 28 & 25 & 0 & 0 &  & \\
 &  &  &  &  &  & 3 & 2 & 4 & 3 & 4 & 5 & 5 & 7 & 6 & 5 & 3 & 6 & 7 & 5 & 5 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The fifteenth operation. From it comes the chord of the supplement of an arc that is one part in 27,18,24 [98,304] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 15; [sides] 27,18,24}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{3.99mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{11.08mm}>{\centering\arraybackslash}p{4.65mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 12 &  & 20 &  & 59 &  & 13 &  & 28 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 56 & 49 & 23 & 56 & 53 & 53 & 39 & 8 & 38 & 38 & 47 & 2 & 24 & 44 & 3 &  &  &  & 15\\
 & 3 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19\\
 &  &  &  &  & 3 & 56 & 49 & 23 & 55 &  &  &  &  &  & 3 & 52 & 48 & 33 & 9 & 49 & 39 & 14 &  & 31\\
0 &  &  &  &  & 3 & 55 & 59 & 59 & 59 & 0 & 1 &  &  &  & 3 & 51 & 59 & 59 & 59 & 58 & 27 & 52 &  & 30\\
 &  &  &  &  &  &  & 49 & 23 & 56 & 53 & 52 &  &  &  &  &  & 48 & 33 & 9 & 51 & 11 & 22 &  & 58\\
50 &  &  &  &  &  &  & 47 & 59 & 59 & 59 & 59 & 38 & 24 &  &  &  & 47 & 59 & 59 & 59 & 59 & 40 &  & 12\\
 &  &  &  &  &  &  & 1 & 23 & 56 & 53 & 53 & 0 & 44 &  &  &  &  & 33 & 9 & 51 & 11 & 42 &  & 8\\
35 &  &  &  &  &  &  & 1 & 19 & 59 & 59 & 59 & 59 & 28 & 6 & 40 &  &  & 32 & 0 & 0 & 0 & 0 &  & 17\\
 &  &  &  &  &  &  &  & 3 & 56 & 53 & 53 & 1 & 16 & 31 & 58 &  &  & 1 & 9 & 51 & 11 & 42 &  & 28\\
0 &  &  &  &  &  &  &  & 3 & 55 & 59 & 59 & 59 & 58 & 26 & 16 & 18 & 1 & 1 & 8 & 0 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 53 & 53 & 1 & 18 & 5 & 42 & 29 & 1 &  & 1 & 51 & 11 & 42 &  & \\
24 &  &  &  &  &  &  &  &  &  & 51 & 59 & 59 & 59 & 59 & 39 & 21 & 5 & 36 & 49 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 53 & 1 & 18 & 6 & 3 & 7 & 55 & 47 & 55 &  &  &  &  & \\
56 &  &  &  &  &  &  &  &  &  & 1 & 51 & 59 & 59 & 59 & 59 & 15 & 31 & 35 & 16 & 21 & 4 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 1 & 1 & 18 & 6 & 3 & 52 & 24 & 12 & 38 & 41 & 56 &  &  & \\
26 &  &  &  &  &  &  &  &  &  &  &  & 59 & 59 & 59 & 59 & 59 & 36 & 10 & 29 & 36 & 44 & 3 & 45 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 1 & 18 & 6 & 3 & 52 & 48 & 2 & 9 & 5 & 11 & 56 & 15 & \\
39 &  &  &  &  &  &  &  &  &  &  &  & 1 & 15 & 59 & 59 & 59 & 59 & 29 & 49 & 17 & 30 & 31 & 44 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 6 & 3 & 52 & 48 & 32 & 19 & 47 & 41 & 24 & 31 & \\
20 &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 3 & 59 & 59 & 59 & 59 & 10 & 45 & 41 & 11 & 26 [55] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 3 & 52 & 48 & 33 & 9 & 2 & 0 & 13 & 5 & \\
33 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 59 & 59 & 59 & 59 & 59 & 12 & 20 & 59 & 0 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 52 & 48 & 33 & 9 & 49 & 39 & 14 & 5 & \\
7 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 41 & 58 & \\
33 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 41 & 58 & 26 & \\
30 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 41 & 58 & 26 & 56 & \\
45 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 41 & 58 & 26 & 56 & 15 & \\
2 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 41 & 58 & 26 & 28 &  &  & \\
20 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 41 & 58 & 13 &  &  &  &  & \\
7 &  &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 40 & 59 &  &  &  &  &  &  & \\
46 &  &  &  &  &  &  &  & 3 & 59 &  &  & 59 & 58 & 24 & 20 &  &  &  & 3 & 59 & 59 & 59 & 59 & \\
14 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 12 &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & \\
2 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 24 & \\
 &  &  &  &  & 3 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 24 & 41 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 17 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 8 & 16 & 43 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 12 & 7 & 52 &  & 43 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 58 & 11 & 48 &  & 8 &  & 43 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 30 & 57 & 2 &  & 56 &  & 8 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 31 & 29 & 30 &  & 13 &  & 56 &  & 8 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 30 & 29 &  & 27 &  & 13 &  & 56 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 15 & 18 & 41 &  & 59 &  & 27 &  & 13 &  & 56 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 28 & 14 & 45 &  & 11 &  & 59 &  & 27 &  & 13 & 3 &  & \\
 &  &  &  &  &  &  &  &  &  & 13 & 27 & 32 &  & 4 &  & 11 &  & 59 &  & 27 & 11 & 36 &  & \\
 &  &  &  &  &  &  &  &  & 59 & 12 & 47 &  & 47 &  & 4 &  & 11 &  & 59 & 6 & 0 & 19 &  & \\
 &  &  &  &  &  &  &  & 20 & 58 & 1 &  & 14 &  & 47 &  & 4 &  & 11 & 6 & 12 & 10 & 0 &  & \\
 &  &  &  &  &  &  & 12 & 19 & 40 &  & 14 &  & 14 &  & 47 &  & 4 & 3 & 48 & 10 & 20 & 30 &  & \\
 &  &  &  &  &  & 59 & 11 & 48 &  & 38 &  & 14 &  & 14 &  & 47 & 3 & 0 & 6 & 20 & 30 & 29 &  & \\
 &  &  &  &  & 59 & 58 & 1 &  & 8 &  & 38 &  & 14 &  & 14 & 5 & 36 & 5 & 0 & 18 & 41 & 7 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 13 &  & 8 &  & 38 &  & 14 & 2 & 36 & 9 & 20 & 14 & 45 & 4 & 7 &  & \\
 &  &  & 59 & 58 & 1 &  & 59 &  & 13 &  & 8 &  & 38 & 11 & 48 & 4 & 20 & 27 & 32 & 3 & 15 & 9 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 59 & 58 & 59 & 58 & 13 & 12 & 8 & 4 & 0 & 19 & 40 & 12 & 47 & 6 & 4 & 7 &  &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 58 & 59 & 23 & 42 & 57 & 27 & 56 & 18 & 22 & 15 & 58 & 54 & 30 & 40 & 56 & 29 & 22 & 7 &  & \\
 & 1 & 0 & 59 & 0 & 58 & 59 & 23 & 42 & 57 & 27 & 56 & 18 & 22 & 15 & 58 & 54 & 30 & 40 & 56 & 29 & 22 & 7 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 2 & 24 & 6 & 40 & 58 & 1 & 2 & 49 & 13 & 4 & 4 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 51 & 11 & 42 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 56 & 49 & 23 & 56 & 53 & 53 & 39 & 8 & 38 & 38 & 47 & 2 & 24 & 44 & 3 & 0 & 0 &  & \\
 &  &  &  &  & 2 & 2 & 2 & 3 & 1 & 2 & 2 & 3 & 3 & 3 & 5 & 3 & 4 & 5 & 4 & 4 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The sixteenth operation. From it comes the chord of the supplement of an arc that is one part in 54,36,48 [196,608] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 16; [sides] 54,36,48}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.54mm}>{\centering\arraybackslash}p{3.73mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{4.39mm}>{\centering\arraybackslash}p{10.83mm}>{\centering\arraybackslash}p{10.83mm}>{\centering\arraybackslash}p{4.39mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 48 &  & 5 &  & 14 &  & 48 &  & 22 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 12 & 20 & 59 & 13 & 28 & 15 & 19 & 31 & 30 & 58 & 12 & 8 & 17 & 28 &  &  &  & 3\\
 & 3 & 59 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  & 14\\
 &  &  &  &  &  & 3 & 12 & 20 & 59 & 13 & 27 &  &  &  &  & 3 & 18 & 32 & 13 & 49 & 49 & 13 &  & 24\\
40 &  &  &  &  &  & 3 & 11 & 59 & 59 & 59 & 59 & 2 & 24 &  &  & 3 & 15 & 59 & 59 & 59 & 59 & 40 &  & 14\\
 &  &  &  &  &  &  &  & 20 & 59 & 13 & 28 & 12 & 55 &  &  &  & 2 & 32 & 13 & 49 & 49 & 33 &  & 41\\
43 &  &  &  &  &  &  &  & 19 & 59 & 59 & 59 & 59 & 58 & 0 & 25 &  & 2 & 31 & 59 & 59 & 59 & 59 &  & 49\\
 &  &  &  &  &  &  &  &  & 59 & 13 & 28 & 12 & 57 & 31 & 5 &  &  &  & 13 & 49 & 49 & 34 &  & 38\\
56 &  &  &  &  &  &  &  &  & 55 & 59 & 59 & 59 & 59 & 54 & 26 & 23 & 16 &  & 12 & 0 & 0 & 0 &  & 3\\
 &  &  &  &  &  &  &  &  & 3 & 13 & 28 & 12 & 57 & 36 & 39 & 34 & 56 &  & 1 & 49 & 49 & 34 &  & 27\\
41 &  &  &  &  &  &  &  &  & 3 & 11 & 59 & 59 & 59 & 59 & 40 & 56 & 23 & 2 & 24 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 28 & 12 & 57 & 36 & 58 & 38 & 33 & 5 & 53 &  &  &  &  & \\
42 &  &  &  &  &  &  &  &  &  & 1 & 27 & 59 & 59 & 59 & 59 & 51 & 15 & 50 & 51 & 20 & 4 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 12 & 57 & 36 & 58 & 47 & 17 & 15 & 2 & 7 & 56 &  &  & \\
11 &  &  &  &  &  &  &  &  &  &  &  & 11 & 59 & 59 & 59 & 59 & 58 & 48 & 31 & 28 & 50 & 12 & 9 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 57 & 36 & 58 & 47 & 18 & 26 & 30 & 39 & 5 & 47 & 51 & \\
29 &  &  &  &  &  &  &  &  &  &  &  &  & 55 & 59 & 59 & 59 & 59 & 54 & 26 & 26 & 54 & 34 & 16 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 36 & 58 & 47 & 18 & 32 & 4 & 12 & 11 & 13 & 35 & \\
22 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 35 & 59 & 59 & 59 & 59 & 50 & 28 & 11 & 50 & 24 [42] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 58 & 47 & 18 & 32 & 13 & 43 & 59 & 23 & 11 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 55 & 59 & 59 & 59 & 59 & 54 & 26 & 26 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 47 & 18 & 32 & 13 & 49 & 32 & 56 & 17 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 43 & 59 & 59 & 59 & 59 & 43 & 42 [43] & 50 [10] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 18 & 32 & 13 & 49 & 49 & 13 & 27 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & \\
19 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 29 & \\
55 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 29 & 36 & \\
40 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 29 & 36 & 44 & \\
43 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 29 & 36 & 44 & 3 & \\
18 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 29 & 36 & 22 &  &  & \\
7 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 28 & 48 &  &  &  &  & \\
4 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 36 & 10 & 14 &  &  &  &  &  &  & \\
44 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 36 & 5 &  &  &  & 3 & 59 &  &  &  & \\
50 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 48 &  &  &  &  & 3 & 59 &  &  &  & 59 & \\
 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 36 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 38 & 2 & 57 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 49 & 37 & 22 &  & 57 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 41 & 48 & 11 &  & 24 &  & 57 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 14 & 40 & 19 &  & 48 &  & 24 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 24 & 13 & 46 &  & 7 &  & 48 &  & 25 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 14 & 23 & 36 &  & 27 &  & 7 &  & 48 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 13 & 46 &  & 50 &  & 27 &  & 7 &  & 49 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 22 & 2 & 57 &  & 9 &  & 50 &  & 27 &  & 7 & 39 &  & \\
 &  &  &  &  &  &  &  &  &  & 48 & 21 & 38 &  & 11 &  & 9 &  & 50 &  & 27 & 32 & 48 &  & \\
 &  &  &  &  &  &  &  &  & 14 & 47 & 12 &  & 41 &  & 11 &  & 9 &  & 50 & 11 & 12 & 4 &  & \\
 &  &  &  &  &  &  &  & 5 & 13 & 46 &  & 33 &  & 41 &  & 11 &  & 9 & 19 & 12 & 1 & 10 &  & \\
 &  &  &  &  &  &  & 48 & 4 & 55 &  & 33 &  & 33 &  & 41 &  & 11 & 11 & 12 & 2 & 0 & 3 &  & \\
 &  &  &  &  &  & 59 & 47 & 12 &  & 9 &  & 33 &  & 33 &  & 41 & 2 & 24 & 1 & 10 & 5 & 36 &  & \\
 &  &  &  &  & 59 & 58 & 1 &  & 17 &  & 9 &  & 33 &  & 33 & 17 & 36 & 0 & 15 & 3 & 16 & 19 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 48 &  & 17 &  & 9 &  & 33 & 38 & 24 & 1 & 50 & 0 & 42 & 11 & 12 &  & \\
 &  &  & 59 & 58 & 1 &  & 59 &  & 48 &  & 17 &  & 9 & 11 & 12 & 4 & 0 & 5 & 8 & 2 & 24 & 5 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 59 & 58 & 59 & 58 & 48 & 47 & 17 & 4 & 0 & 1 & 10 & 11 & 12 & 17 & 36 & 1 & 6 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 59 & 0 & 35 & 11 & 28 & 37 & 43 & 18 & 27 & 45 & 32 & 57 & 27 & 44 & 55 & 45 & 3 & 13 &  & \\
 & 1 & 0 & 59 & 0 & 59 & 0 & 35 & 11 & 28 & 37 & 43 & 18 & 27 & 45 & 32 & 57 & 27 & 44 & 55 & 45 & 3 & 13 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 38 & 24 & 0 & 25 & 3 & 16 & 38 & 24 & 8 & 4 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 49 & 49 & 34 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 12 & 20 & 59 & 13 & 28 & 15 & 19 & 31 & 30 & 58 & 12 & 8 & 17 & 28 & 0 & 0 &  & \\
 &  &  &  & 2 & 3 & 3 & 2 & 3 & 3 & 2 & 2 & 3 & 3 & 3 & 4 & 4 & 4 & 3 & 4 & 4 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The seventeenth operation. From it comes the chord of the supplement of an arc that is one part in 1,49,13,36 [393,216] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 17; [sides] 1,49,13,36}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{3.99mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{11.08mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 57 &  & 1 &  & 18 &  & 42 &  & 5 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 48 & 5 & 14 & 48 & 22 & 3 & 14 & 24 & 14 & 41 & 49 & 38 & 3 & 27 &  &  &  & 30\\
 & 3 & 59 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  & 46\\
 &  &  &  &  &  & 3 & 48 & 5 & 14 & 48 & 21 &  &  &  &  & 3 & 8 & 46 & 50 & 0 & 56 & 31 &  & 23\\
 &  &  &  &  &  & 3 & 47 & 59 &  &  & 59 & 0 & 9 &  &  & 3 & 7 & 59 &  &  & 59 & 55 &  & 1\\
 &  &  &  &  &  &  &  & 5 & 14 & 48 & 22 & 3 & 5 &  &  &  &  & 46 & 50 & 0 & 56 & 36 &  & 17\\
 &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 1 &  &  & 44 & 0 & 0 & 0 & 0 &  & 47\\
 &  &  &  &  &  &  &  & 1 & 14 & 48 & 22 & 3 & 5 & 30 & 13 &  &  & 2 & 50 & 0 & 56 & 36 &  & 11\\
 &  &  &  &  &  &  &  & 1 & 11 & 59 &  &  & 59 & 58 & 12 & 41 & 24 & 2 & 48 & 0 & 0 & 0 &  & 42\\
 &  &  &  &  &  &  &  &  & 2 & 48 & 22 & 3 & 5 & 32 & 1 & 0 & 25 &  & 2 & 0 & 56 & 36 &  & 30\\
 &  &  &  &  &  &  &  &  & 2 & 47 & 59 &  &  & 59 & 55 & 49 & 49 & 41 & 24 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 22 & 3 & 5 & 32 & 5 & 10 & 35 & 56 & 39 &  &  &  &  & \\
35 &  &  &  &  &  &  &  &  &  &  & 19 & 59 &  &  &  & 59 & 30 & 13 & 7 & 0 & 25 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 3 & 5 & 32 & 5 & 11 & 5 & 43 & 32 & 26 & 35 &  &  & \\
21 &  &  &  &  &  &  &  &  &  &  & 1 & 59 &  &  &  & 59 & 57 & 1 & 18 & 42 & 5 & 15 & 0 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 5 & 32 & 5 & 11 & 8 & 42 & 13 & 44 & 29 & 45 &  & \\
8 &  &  &  &  &  &  &  &  &  &  &  & 3 & 3 & 59 &  &  & 59 & 55 & 26 & 0 & 40 & 32 & 26 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 32 & 5 & 11 & 8 & 46 & 47 & 43 & 49 & 12 & 34 & \\
46 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 31 & 59 &  &  & 59 & 57 & 43 & 0 & 20 & 12 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 5 & 11 & 8 & 46 & 50 & 0 & 48 & 52 & 22 & \\
37 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 37 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 11 & 8 & 46 & 50 & 0 & 54 & 49 & 45 & \\
0 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 7 & 59 &  &  & 59 & 58 & 18 & 44 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 8 & 46 & 50 & 0 & 56 & 31 & 1 & \\
0 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & \\
37 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 37 & \\
2 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 37 & 24 & \\
13 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 37 & 24 & 11 & \\
42 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 37 & 24 & 10 & 30 & \\
7 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 37 & 24 & 5 &  &  & \\
19 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 36 & 42 &  &  &  &  & \\
18 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 2 & 18 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 54 & 1 &  &  &  & 3 & 59 &  &  &  & \\
 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 57 &  &  &  &  & 3 & 59 &  &  &  & 59 & \\
 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 54 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 42 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 11 & 41 & 18 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 & 10 & 49 &  & 18 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 17 & 46 & 13 &  & 30 &  & 18 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 16 & 43 &  & 24 &  & 30 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 0 & 59 &  & 29 &  & 24 &  & 30 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 46 & 22 & 37 &  & 16 &  & 29 &  & 24 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 30 & 45 & 14 &  & 38 &  & 16 &  & 29 &  & 25 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 5 & 29 & 30 &  & 36 &  & 38 &  & 16 &  & 29 & 45 &  & \\
 &  &  &  &  &  &  &  &  &  & 42 & 4 & 55 &  & 15 &  & 36 &  & 38 &  & 16 & 16 & 9 &  & \\
 &  &  &  &  &  &  &  &  & 18 & 41 & 18 &  & 25 &  & 15 &  & 36 &  & 38 & 0 & 57 & 0 &  & \\
 &  &  &  &  &  &  &  & 1 & 17 & 42 &  & 23 &  & 25 &  & 15 &  & 36 & 21 & 51 & 0 & 1 &  & \\
 &  &  &  &  &  &  & 57 & 0 & 59 &  & 23 &  & 23 &  & 25 &  & 15 & 43 & 42 & 0 & 23 & 0 &  & \\
 &  &  &  &  &  & 59 & 56 & 3 &  & 17 &  & 23 &  & 23 &  & 25 & 28 & 30 & 0 & 46 & 6 & 54 &  & \\
 &  &  &  &  & 59 & 58 & 1 &  & 4 &  & 17 &  & 23 &  & 23 & 4 & 45 & 0 & 30 & 13 & 48 & 16 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 57 &  & 4 &  & 17 &  & 23 & 39 & 54 & 0 & 5 & 9 & 0 & 32 & 12 &  & \\
 &  &  & 59 & 58 & 1 &  & 59 &  & 57 &  & 4 &  & 17 & 17 & 6 & 0 & 42 & 1 & 30 & 21 & 0 & 4 &  & \\
 & 0 & 59 & 58 & 1 & 58 & 59 & 58 & 59 & 58 & 57 & 56 & 4 & 0 & 57 & 0 & 18 & 12 & 36 & 3 & 30 & 2 & 30 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 59 & 0 & 53 & 3 & 36 & 25 & 10 & 4 & 32 & 42 & 6 & 48 & 12 & 34 & 18 & 42 & 49 & 4 &  & \\
 & 1 & 0 & 59 & 0 & 59 & 0 & 53 & 3 & 36 & 25 & 10 & 4 & 32 & 42 & 6 & 48 & 12 & 34 & 18 & 42 & 49 & 4 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 54 & 9 & 0 & 1 & 5 & 24 & 29 & 24 & 0 & 25 & 15 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 0 & 56 & 36 [37] &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 48 & 5 & 14 & 48 & 22 & 3 & 14 & 24 & 14 & 41 & 49 & 38 & 3 & 27 & 0 & 0 &  & \\
 &  &  &  & 2 & 3 & 3 & 2 & 3 & 3 & 2 & 3 & 3 & 3 & 3 & 4 & 6 & 4 & 6 & 4 & 4 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The eighteenth operation. From it comes the chord of the supplement of an arc that is one part in 3,38,27,12 [786,432] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 18; [sides] 3,38,27,12}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{3.79mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{10.89mm}>{\centering\arraybackslash}p{9.29mm}>{\centering\arraybackslash}p{4.46mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 15 &  & 19 &  & 40 &  & 31 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 57 & 1 & 18 & 42 & 5 & 30 & 46 & 23 & 1 & 17 & 47 & 11 & 42 & 30 &  &  &  & 22\\
 & 3 & 59 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  &  &  & 41\\
 &  &  &  &  &  & 3 & 57 & 1 & 18 & 42 & 4 &  &  &  &  & 2 & 7 & 8 & 30 & 12 & 14 & 23 &  & 27\\
 &  &  &  &  &  & 3 & 55 & 59 & 59 & 59 & 59 & 0 & 1 &  &  & 2 & 3 & 59 &  &  &  & 59 &  & 26\\
 &  &  &  &  &  &  & 1 & 1 & 18 & 42 & 5 & 30 & 45 &  &  &  & 3 & 8 & 30 & 12 & 14 & 24 &  & 25\\
19 &  &  &  &  &  &  &  & 59 &  &  &  &  & 59 & 33 & 45 &  & 3 & 8 & 0 & 0 & 0 & 0 &  & 31\\
 &  &  &  &  &  &  &  & 1 & 18 & 42 & 5 & 30 & 45 & 49 & 16 &  &  &  & 30 & 12 & 14 & 24 &  & 47\\
25 &  &  &  &  &  &  &  & 1 & 15 & 59 &  &  &  & 59 & 31 & 36 & 1 &  & 28 & 0 & 0 & 0 &  & 7\\
 &  &  &  &  &  &  &  &  & 2 & 42 & 5 & 30 & 45 & 49 & 44 & 41 & 46 &  & 2 & 12 & 14 & 24 &  & 33\\
34 &  &  &  &  &  &  &  &  & 2 & 39 & 59 &  &  &  & 59 & 0 & 25 & 46 & 40 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 5 & 30 & 45 & 49 & 45 & 41 & 20 & 25 & 2 &  &  &  &  & \\
6 &  &  &  &  &  &  &  &  &  & 2 & 3 & 59 &  &  &  & 59 & 13 & 50 & 19 & 36 & 1 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 1 & 30 & 45 & 49 & 45 & 42 & 6 & 34 & 42 & 53 & 59 &  &  & \\
15 &  &  &  &  &  &  &  &  &  &  & 1 & 27 & 59 &  &  &  & 59 & 27 & 14 & 25 & 42 & 52 & 4 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 45 & 49 & 45 & 42 & 7 & 7 & 28 & 28 & 16 & 7 & 56 & \\
19 &  &  &  &  &  &  &  &  &  &  &  & 2 & 43 & 59 &  &  & 59 & 58 & 58 & 56 & 53 & 22 & 22 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 49 & 45 & 42 & 7 & 8 & 29 & 31 & 22 & 45 & 34 & \\
6 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 47 & 59 &  &  &  & 59 & 19 & 47 & 42 & 27 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 45 & 42 & 7 & 8 & 30 & 11 & 35 & 3 & 7 & \\
17 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 43 & 59 &  &  &  & 59 & 21 & 16 [17] & 54 [3] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 42 & 7 & 8 & 30 & 12 & 13 & 46 & 13 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 39 & 59 &  &  &  & 59 & 22 & 46 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 7 & 8 & 30 & 12 & 14 & 23 & 27 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & \\
12 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 39 & \\
33 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 39 & 21 & \\
35 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 39 & 21 & 2 & \\
57 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 39 & 21 & 2 & 22 & \\
4 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 39 & 20 & 31 &  &  & \\
51 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 38 & 40 &  &  &  &  & \\
51 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 30 & 19 &  &  &  &  &  &  & \\
17 &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 15 &  &  &  & 3 & 59 &  &  &  & \\
 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  & 3 & 59 &  &  &  &  & \\
 &  &  &  &  &  & 3 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 58 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 7 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 & 6 & 53 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 31 & 46 & 13 &  & 53 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 25 & 30 & 29 &  & 19 &  & 53 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 26 & 24 & 35 &  & 15 &  & 19 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 27 & 25 & 34 &  & 6 &  & 15 &  & 20 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 41 & 26 & 33 &  & 59 &  & 6 &  & 15 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 22 & 40 & 19 &  & 58 &  & 59 &  & 6 &  & 15 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 31 & 21 & 38 &  & 45 &  & 58 &  & 59 &  & 6 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 40 & 30 & 29 &  & 18 &  & 45 &  & 58 &  & 59 &  & 6 &  & \\
 &  &  &  &  &  &  &  &  & 19 & 39 & 20 &  & 51 &  & 18 &  & 45 &  & 58 &  & 59 & 7 &  & \\
 &  &  &  &  &  &  &  & 15 & 18 & 41 &  & 50 &  & 51 &  & 18 &  & 45 &  & 58 & 6 & 30 &  & \\
 &  &  &  &  &  &  & 59 & 14 & 45 &  & 20 &  & 50 &  & 51 &  & 18 &  & 45 & 6 & 45 & 9 &  & \\
 &  &  &  &  &  & 59 & 58 & 1 &  & 4 &  & 20 &  & 50 &  & 51 &  & 18 & 10 & 15 & 8 & 33 &  & \\
 &  &  &  &  & 59 & 58 & 1 &  & 16 &  & 4 &  & 20 &  & 50 &  & 51 & 5 & 30 & 12 & 59 & 18 &  & \\
 &  &  &  & 59 & 58 & 1 &  & 59 &  & 16 &  & 4 &  & 20 &  & 50 & 7 & 45 & 6 & 58 & 27 & 20 &  & \\
 &  &  & 59 & 58 & 1 &  & 59 &  & 59 &  & 16 &  & 4 &  & 20 & 10 & 0 & 9 & 49 & 14 & 40 & 21 &  & \\
 &  & 59 & 58 & 1 & 58 & 59 & 58 & 59 & 58 & 59 & 58 & 16 & 15 & 4 & 4 & 45 & 12 & 40 & 20 & 40 & 11 & 22 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 59 & 0 & 57 & 31 & 38 & 22 & 1 & 46 & 22 & 39 & 38 & 5 & 52 & 52 & 30 & 0 & 52 & 14 &  & \\
 & 1 & 0 & 59 & 0 & 59 & 0 & 57 & 31 & 38 & 22 & 1 & 46 & 22 & 39 & 38 & 5 & 52 & 52 & 30 & 0 & 52 & 14 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 3 & 45 & 6 & 1 & 26 & 40 & 16 & 1 & 8 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 12 & 14 & 24 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 57 & 1 & 18 & 42 & 5 & 30 & 46 & 23 & 1 & 17 & 47 & 11 & 42 & 30 & 0 & 0 &  & \\
 &  &  & 2 & 2 & 3 & 3 & 2 & 3 & 3 & 3 & 2 & 4 & 3 & 4 & 6 & 5 & 6 & 5 & 6 & 5 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The nineteenth operation. From it comes the chord of the supplement of an arc that is one part in 7,16,54,24 [1,572,864] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 19; [sides] 7,16,54,24}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 48 &  & 49 &  & 55 &  & 7 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 15 & 19 & 40 & 31 & 22 & 41 & 27 & 26 & 25 & 31 & 47 & 7 & 33 &  &  &  & 50\\
 & 3 & 59 & 59 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  & 40\\
 &  &  &  &  &  &  & 3 & 15 & 19 & 40 & 31 & 22 & 40 &  &  &  & 3 & 1 & 55 & 31 & 41 & 48 &  & 21\\
 &  &  &  &  &  &  & 3 & 11 & 59 &  &  &  & 59 & 2 & 24 &  & 3 & 0 & 0 & 0 & 0 & 0 &  & 20\\
 &  &  &  &  &  &  &  & 3 & 19 & 40 & 31 & 22 & 41 & 25 & 2 &  &  & 1 & 55 & 31 & 41 & 48 &  & 25\\
5 &  &  &  &  &  &  &  & 3 & 15 & 59 &  &  &  & 59 & 41 & 4 & 1 & 1 & 52 & 0 & 0 & 0 &  & 30\\
 &  &  &  &  &  &  &  &  & 3 & 40 & 31 & 22 & 41 & 25 & 21 & 21 & 30 &  & 3 & 31 & 41 & 48 &  & 45\\
58 &  &  &  &  &  &  &  &  & 3 & 39 & 59 &  &  &  & 59 & 39 & 30 & 40 & 25 &  &  &  &  & 28\\
 &  &  &  &  &  &  &  &  &  &  & 31 & 22 & 41 & 25 & 21 & 42 & 0 & 6 & 42 &  &  &  &  & 53\\
8 &  &  &  &  &  &  &  &  &  &  & 27 & 59 &  &  &  & 59 & 57 & 23 & 38 & 50 & 49 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 22 & 41 & 25 & 21 & 42 & 2 & 43 & 3 & 42 & 11 &  &  & \\
33 &  &  &  &  &  &  &  &  &  &  & 3 & 19 & 59 &  &  &  & 59 & 41 & 23 & 11 & 52 & 21 & 40 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 41 & 25 & 21 & 42 & 3 & 1 & 40 & 30 & 18 & 38 & 20 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 39 & 59 &  &  &  & 59 & 45 & 6 & 33 & 30 & 26 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 25 & 21 & 42 & 3 & 1 & 55 & 23 & 45 & 7 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 23 & 59 &  &  &  & 59 & 52 & 10 & 56 & 30 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 21 & 42 & 3 & 1 & 55 & 31 & 34 & 11 & 24 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 19 & 59 &  &  &  & 59 & 52 & 33 & 17 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 42 & 3 & 1 & 55 & 31 & 41 & 38 & 7 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 39 & 59 &  &  &  & 59 & 50 & 41 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 3 & 1 & 55 & 31 & 41 & 47 & 26 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 59 &  &  &  &  & 59 & 48 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 1 & 55 & 31 & 41 & 47 & 38 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & 39 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & 39 & 50 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & 39 & 50 & 15 & \\
16 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & 39 & 50 & 14 & 50 & \\
18 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & 39 & 50 & 7 &  &  & \\
15 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 37 & 38 & 55 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 36 & 49 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 48 &  &  &  & 3 & 59 &  &  &  & \\
 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 28 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 45 & 27 & 32 & 32 & 33 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 30 & 44 & 15 & 42 & 42 & 43 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 25 & 29 & 30 & 14 & 14 & 14 & 14 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 20 & 24 & 35 & 5 & 5 & 5 & 5 & 5 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 21 & 19 & 40 & 5 & 5 & 5 & 5 & 5 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 40 & 20 & 39 & 59 & 59 & 59 & 59 & 59 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 50 & 39 & 20 & 40 & 40 & 40 & 40 & 40 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 7 & 49 & 10 & 49 & 49 & 49 & 49 & 49 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 55 & 6 & 53 & 42 & 42 & 42 & 42 & 42 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 49 & 54 & 5 & 12 & 12 & 12 & 12 & 12 &  &  &  &  &  & 20 &  & \\
 &  &  &  &  &  &  &  & 48 & 48 & 11 & 5 & 5 & 5 & 5 & 5 &  &  &  &  &  & 16 & 0 &  & \\
 &  &  &  &  &  &  & 59 & 47 & 12 & 1 & 1 & 1 & 1 & 1 &  &  &  &  &  & 16 & 48 & 17 &  & \\
 &  &  &  &  &  & 59 & 58 & 1 & 49 & 49 & 49 & 49 & 48 &  &  &  &  &  & 32 & 0 & 17 & 9 &  & \\
 &  &  &  &  & 59 & 58 & 1 & 59 & 59 & 59 & 58 &  &  &  &  &  &  & 40 & 0 & 32 & 40 & 19 &  & \\
 &  &  &  & 59 & 58 & 1 & 59 & 59 & 58 &  &  &  &  &  &  &  & 5 & 36 & 40 & 50 & 36 & 40 &  & \\
 &  &  & 59 & 58 & 1 & 59 & 58 &  &  &  &  &  &  &  &  & 44 & 0 & 5 & 43 & 45 & 50 & 5 &  & \\
 & 0 & 59 & 58 & 1 & 58 &  &  &  &  &  &  &  &  &  & 39 & 12 & 44 & 55 & 6 & 25 & 5 & 50 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 59 & 0 & 58 & 38 & 38 & 51 & 14 & 42 & 19 & 54 & 30 & 52 & 44 & 58 & 19 & 30 & 14 & 15 &  & \\
 & 1 &  & 59 &  & 59 &  & 58 & 38 & 38 & 51 & 14 & 42 & 19 & 54 & 30 & 52 & 44 & 58 & 19 & 30 & 14 & 15 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 38 & 24 & 40 & 1 & 50 & 25 & 0 & 49 & 42 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 31 & 41 & 48 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 15 & 19 & 40 & 31 & 22 & 41 & 27 & 26 & 25 & 31 & 47 & 7 & 33 & 0 & 0 &  & \\
 &  &  &  &  &  & 3 & 3 & 4 & 3 & 2 & 3 & 3 & 2 & 4 & 5 & 5 & 6 & 5 & 5 & 5 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{\AtKey{eP15}\Mk{mP15}{88}{92}{0}{0}}{\hyperlink{oP15}{\color{Ochre}15}}{The twentieth operation. From it comes the chord of the supplement of an arc that is one part in 14,33,48,48 [3,145,728] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 20; [sides] 14,33,48,48}{\TabType{\ENset}{8.2}{9.59}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 57 &  & 12 &  & 28 &  & 46 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 48 & 49 & 55 & 7 & 50 & 40 & 21 & 20 & 25 & 30 & 45 & 28 & 53 &  &  &  & 57\\
 & 3 & 59 &  &  &  & 59 & 56 & 0 & 0 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  &  &  & 40\\
 &  &  &  &  &  &  & 3 & 48 & 49 & 55 & 7 & 50 & 39 &  &  &  & 3 & 42 & 39 & 22 & 54 & 56 &  & 5\\
 &  &  &  &  &  &  & 3 & 47 & 59 &  &  &  & 59 & 0 & 9 &  & 3 & 40 & 0 &  &  & 0 &  & 18\\
 &  &  &  &  &  &  &  &  & 49 & 55 & 7 & 50 & 40 & 21 & 11 &  &  & 2 & 39 & 22 & 54 & 56 &  & 9\\
 &  &  &  &  &  &  &  &  & 47 & 59 &  &  &  & 59 & 58 & 50 & 24 & 2 & 36 & 0 & 0 & 0 &  & 26\\
 &  &  &  &  &  &  &  &  & 1 & 55 & 7 & 50 & 40 & 21 & 12 & 35 & 6 &  & 3 & 22 & 54 & 56 &  & 55\\
 &  &  &  &  &  &  &  &  & 1 & 51 & 59 &  &  &  & 59 & 57 & 23 & 25 & 4 &  &  &  &  & 39\\
 &  &  &  &  &  &  &  &  &  & 3 & 7 & 50 & 40 & 21 & 12 & 37 & 43 & 20 & 24 &  &  &  &  & 51\\
 &  &  &  &  &  &  &  &  &  & 3 & 3 & 59 &  &  &  & 59 & 55 & 43 & 7 & 31 & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 50 & 40 & 21 & 12 & 37 & 47 & 37 & 17 & 21 & 44 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 47 & 59 &  &  &  & 59 & 54 & 41 & 42 & 40 & 18 & 9 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 40 & 21 & 12 & 37 & 47 & 42 & 35 & 39 & 3 & 41 & 51 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 39 & 59 &  &  &  & 59 & 56 & 16 & 38 & 22 & 36 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 21 & 12 & 37 & 47 & 42 & 39 & 22 & 25 & 19 & 15 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 59 &  &  &  &  & 59 & 32 & 4 & 45 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 12 & 37 & 47 & 42 & 39 & 22 & 53 & 14 & 30 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 11 & 59 &  &  &  & 59 & 58 & 19 & 29 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 37 & 47 & 42 & 39 & 22 & 54 & 55 & 1 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 35 & 59 &  &  &  &  & 59 & 9 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 47 & 42 & 39 & 22 & 54 & 55 & 52 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 43 & 59 &  &  &  & 59 & 57 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 42 & 39 & 22 & 54 & 55 & 55 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 24 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 24 & 57 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 24 & 57 & 33 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 24 & 57 & 32 & 57 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 24 & 56 & 46 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 24 & 28 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 54 & 12 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & 3 & 59 &  &  &  & 59 & 58 & 57 &  &  &  & 3 & 59 &  &  &  & \\
 &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  & 3 & 59 &  &  &  & 59 & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 39 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 55 & 38 & 21 & 21 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 26 & 54 & 5 & 43 & 43 & 44 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 9 & 25 & 34 & 28 & 28 & 28 & 28 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 18 & 8 & 51 & 17 & 17 & 17 & 17 & 17 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 5 & 17 & 42 & 51 & 51 & 51 & 51 & 51 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 40 & 4 & 55 & 12 & 12 & 12 & 12 & 12 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 57 & 39 & 20 & 25 & 25 & 25 & 25 & 25 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 46 & 56 & 3 & 42 & 42 & 42 & 42 & 42 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & 28 & 45 & 14 & 10 & 10 & 10 & 10 & 10 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 12 & 27 & 32 & 18 & 18 & 18 & 18 & 18 &  &  &  &  &  & 9 &  & \\
 &  &  &  &  &  &  &  & 57 & 11 & 48 & 16 & 16 & 16 & 16 & 16 &  &  &  &  &  & 17 & 6 &  & \\
 &  &  &  &  &  &  &  & 56 & 3 & 15 & 15 & 15 & 15 & 15 &  &  &  &  &  & 4 & 45 & 4 &  & \\
 &  &  &  &  &  &  &  &  & 56 & 56 & 56 & 56 & 56 &  &  &  &  &  & 38 & 0 & 1 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 54 & 9 & 8 & 0 & 3 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 43 & 42 & 11 & 24 & 18 & 40 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 26 & 36 & 9 & 12 & 26 & 36 & 31 &  & \\
 & 1 & 0 & 59 & 0 & 59 & 0 & 57 & 0 & 59 & 0 & 59 & 1 &  &  & 11 & 24 & 5 & 36 & 21 & 28 & 43 & 42 &  & \\
\midrule
 & 1 & 0 & 59 & 0 & 59 & 0 & 58 & 55 & 23 & 58 & 32 & 56 & 19 & 13 & 35 & 41 & 33 & 16 & 10 & 27 & 24 & 5 &  & \\
 & 1 & 0 & 59 &  & 59 &  & 58 & 55 & 23 & 58 & 32 & 56 & 19 & 13 & 35 & 41 & 33 & 16 & 10 & 27 & 24 & 5 &  & \\
 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 58 & 1 & 54 & 9 & 2 & 24 & 13 & 4 & 35 & 16 & 54 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 22 & 54 & 56 &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 48 & 49 & 55 & 7 & 50 & 40 & 21 & 20 & 25 & 30 & 45 & 28 & 53 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  & 2 & 2 & 4 & 3 & 3 & 2 & 3 & 3 & 5 & 7 & 5 & 4 & 5 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-first operation. From it comes the chord of the supplement of an arc that is one part in 29,07,37,36 [6,291,456] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 21; [sides] 29,07,37,36}{\TabType{\ENset}{8.2}{9.91}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{4.24mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 18 &  & 7 &  & 11 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 57 & 12 & 28 & 46 & 57 & 40 & 5 & 18 & 9 & 26 & 55 & 39 & 51 &  &  &  & 44\\
 & 3 & 59 &  &  &  &  & 59 & 56 & 0 & 0 & 0 & 0 & 0 & 0 & 1 &  &  &  &  &  &  &  &  & 25\\
 &  &  &  &  &  &  &  & 1 & 12 & 28 & 46 & 57 & 40 & 5 & 17 &  &  &  &  &  &  &  &  & 1\\
 &  &  &  &  &  &  &  & 1 & 11 & 59 &  &  &  &  & 59 & 29 & 24 &  &  &  &  &  &  & 19\\
 &  &  &  &  &  &  &  &  &  & 28 & 46 & 57 & 40 & 5 & 17 & 40 & 2 &  &  &  &  &  &  & 25\\
 &  &  &  &  &  &  &  &  &  & 27 & 59 &  &  &  &  & 59 & 50 & 12 & 49 &  &  &  &  & 3\\
 &  &  &  &  &  &  &  &  &  &  & 46 & 57 & 40 & 5 & 17 & 40 & 12 & 42 & 50 &  &  &  &  & 14\\
 &  &  &  &  &  &  &  &  &  &  & 43 & 59 &  &  &  &  & 59 & 44 & 38 & 36 & 1 &  &  & 48\\
 &  &  &  &  &  &  &  &  &  &  & 2 & 57 & 40 & 5 & 17 & 40 & 12 & 58 & 12 & 14 & 59 &  &  & 34\\
 &  &  &  &  &  &  &  &  &  &  & 2 & 55 & 59 &  &  &  & 59 & 58 & 58 & 34 & 32 & 40 & 16 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 1 & 40 & 5 & 17 & 40 & 12 & 59 & 13 & 40 & 26 & 19 & 44 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 1 & 39 & 59 &  &  &  &  & 59 & 25 & 5 & 59 & 47 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 5 & 17 & 40 & 12 & 59 & 14 & 15 & 20 & 19 & 57 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & 14 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 17 & 40 & 12 & 59 & 14 & 15 & 21 & 43 & 43 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 15 & 59 &  &  &  &  & 59 & 33 & 28 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 40 & 12 & 59 & 14 & 15 & 22 & 10 & 15 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 39 & 59 &  &  &  &  & 59 & 25 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 12 & 59 & 14 & 15 & 22 & 10 & 50 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 12 & 0 & 0 & 0 & 0 & 0 & 0 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 56 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 12 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & 14 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & 14 & 23 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & 14 & 22 & 44 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & 14 & 11 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 36 & 7 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 18 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 48 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 14 & 47 & 12 & 12 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 13 & 46 & 33 & 33 & 34 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 25 & 2 & 57 & 11 & 11 & 11 & 11 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 24 & 35 & 38 & 38 & 38 & 38 & 39 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 18 & 41 & 5 & 5 & 5 & 5 & 5 & 5 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 25 & 0 & 59 & 18 & 18 & 18 & 18 & 18 & 18 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 44 & 24 & 35 & 36 & 36 & 36 & 36 & 36 & 36 &  & 6 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 11 & 43 & 16 & 40 & 40 & 40 & 40 & 40 & 40 &  & 0 & 18 &  & \\
 &  &  &  &  &  &  &  &  &  & 7 & 10 & 49 & 32 & 32 & 32 & 32 & 32 & 32 &  & 7 & 30 & 0 &  & \\
 &  &  &  &  &  &  &  &  & 18 & 6 & 53 & 4 & 4 & 4 & 4 & 4 & 4 &  & 13 & 12 & 2 & 55 &  & \\
 &  &  &  &  &  &  &  &  & 17 & 42 & 49 & 49 & 49 & 49 & 49 & 49 &  & 3 & 18 & 5 & 8 & 5 &  & \\
 &  &  &  &  &  &  &  &  &  & 17 & 17 & 17 & 17 & 17 & 17 &  & 2 & 6 & 1 & 17 & 8 & 4 &  & \\
\midrule
 &  &  &  &  &  &  &  &  & 36 & 14 & 23 & 28 & 50 & 2 & 38 & 32 & 1 & 27 & 24 & 16 & 48 & 9 &  & \\
 &  &  &  &  &  &  &  &  & 36 & 14 & 23 & 28 & 50 & 2 & 38 & 32 & 1 & 27 & 24 & 16 & 48 & 9 &  & \\
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 56 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 5 & 24 & 0 & 49 & 2 & 1 & 32 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 15 & 22 & 10 &  & \\
\midrule
 & 3 & 59 &  &  &  &  & 59 & 57 & 12 & 28 & 46 & 57 & 40 & 5 & 18 & 9 & 26 & 55 & 39 & 51 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 3 & 2 & 3 & 4 & 4 & 3 & 4 & 5 & 3 & 2 & 3 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-second operation. From it comes the chord of the supplement of an arc that is one part in 58,15,15,12 [12,582,912] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 22; [sides] 58,15,15,12}{\TabType{\ENset}{8.2}{9.91}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{3.99mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{11.08mm}>{\centering\arraybackslash}p{4.65mm}>{\centering\arraybackslash}p{4.65mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 49 &  & 31 &  & 47 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 18 & 7 & 11 & 44 & 25 & 1 & 19 & 25 & 3 & 14 & 48 & 34 &  &  &  & 56\\
 & 3 & 59 &  &  &  &  & 59 & 56 & 0 &  &  &  &  & 0 & 1 &  &  &  &  &  &  &  &  & 6\\
 &  &  &  &  &  &  &  & 3 & 18 & 7 & 11 & 44 & 25 & 1 & 18 &  &  &  &  &  &  &  &  & 15\\
 &  &  &  &  &  &  &  & 3 & 15 & 59 &  &  &  &  & 59 & 2 & 1 &  &  &  &  &  &  & 19\\
 &  &  &  &  &  &  &  &  & 2 & 7 & 11 & 44 & 25 & 1 & 19 & 23 & 2 &  &  &  &  &  &  & 50\\
 &  &  &  &  &  &  &  &  & 2 & 3 & 59 &  &  &  &  & 59 & 48 & 54 & 1 &  &  &  &  & 48\\
 &  &  &  &  &  &  &  &  &  & 3 & 11 & 44 & 25 & 1 & 19 & 23 & 13 & 20 & 47 &  &  &  &  & 24\\
 &  &  &  &  &  &  &  &  &  & 3 & 7 & 59 &  &  &  &  & 59 & 43 & 35 & 10 & 49 &  &  & 22\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 44 & 25 & 1 & 19 & 23 & 13 & 37 & 12 & 23 & 11 &  &  & 59\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 43 & 59 &  &  &  &  & 59 & 40 & 27 & 20 & 36 & 16 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 25 & 1 & 19 & 23 & 13 & 37 & 31 & 55 & 50 & 23 & 44 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 59 &  &  &  &  & 59 & 57 & 54 & 21 & 36 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 1 & 19 & 23 & 13 & 37 & 31 & 57 & 56 & 2 & 8 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 59 &  &  &  &  &  & 59 & 54 & 45 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 19 & 23 & 13 & 37 & 31 & 58 & 1 & 16 & 14 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 15 & 59 &  &  &  &  & 59 & 53 & 21 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 23 & 13 & 37 & 31 & 58 & 1 & 22 & 53 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 19 & 59 &  &  &  &  & 59 & 43 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 12 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 36 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 28 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 39 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 39 & 3 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 39 & 3 & 35 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 39 & 3 & 34 & 56 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 39 & 2 & 47 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 38 & 31 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 49 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 22 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 24 & 21 & 38 & 38 & 39 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 48 & 23 & 36 & 57 & 57 & 58 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 50 & 47 & 12 & 35 & 35 & 35 & 36 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 49 & 10 & 57 & 57 & 57 & 57 & 57 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 15 & 18 & 41 & 30 & 30 & 30 & 30 & 30 & 30 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 6 & 14 & 45 & 4 & 4 & 4 & 4 & 4 & 4 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 56 & 5 & 54 & 9 & 9 & 9 & 9 & 9 & 9 &  & 16 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 47 & 55 & 4 & 10 & 10 & 10 & 10 & 10 & 10 &  & 12 & 15 &  & \\
 &  &  &  &  &  &  &  &  &  & 31 & 46 & 13 & 8 & 8 & 8 & 8 & 8 & 8 &  & 4 & 54 & 8 &  & \\
 &  &  &  &  &  &  &  &  & 49 & 30 & 29 & 16 & 16 & 16 & 16 & 16 & 16 &  & 45 & 44 & 3 & 6 &  & \\
 &  &  &  &  &  &  &  &  & 48 & 11 & 42 & 42 & 42 & 42 & 42 & 42 &  & 38 & 23 & 28 & 56 & 5 &  & \\
 &  &  &  &  &  &  &  &  &  & 48 & 48 & 48 & 48 & 48 & 48 &  & 25 & 19 & 24 & 17 & 43 & 52 &  & \\
\midrule
 &  &  &  &  &  &  &  & 1 & 39 & 3 & 35 & 52 & 12 & 30 & 38 & 52 & 30 & 59 & 21 & 29 & 34 & 22 &  & \\
 &  &  &  &  &  &  &  & 1 & 39 & 3 & 35 & 52 & 12 & 30 & 38 & 52 & 30 & 59 & 21 & 29 & 34 & 22 &  & \\
 & 3 & 59 &  &  &  &  & 59 & 56 & 0 &  &  &  &  & 0 & 1 & 40 & 1 & 16 & 1 & 36 & 49 & 52 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 58 & 1 & 23 [24] &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 18 & 7 & 11 & 44 & 25 & 1 & 19 & 25 & 3 & 14 & 48 & 34 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 3 & 2 & 3 & 3 & 3 & 3 & 3 & 5 & 5 & 6 & 5 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-third operation. From it comes the chord of the supplement of an arc that is one part in 1,56,30,30,24 [25,165,824] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 23; [sides] 1,56,30,30,24}{\TabType{\ENset}{8.2}{9.91}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.92mm}>{\centering\arraybackslash}p{4.11mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{8.01mm}>{\centering\arraybackslash}p{4.78mm}>{\centering\arraybackslash}p{4.78mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 57 &  & 22 &  & 56 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 49 & 31 & 47 & 56 & 6 & 15 & 19 & 50 & 48 & 24 & 22 & 59 &  &  &  & 59\\
 & 3 & 59 &  &  &  &  & 59 & 56 & 0 &  &  &  &  & 0 & 1 &  &  &  &  &  &  &  &  & 1\\
 &  &  &  &  &  &  &  & 3 & 49 & 31 & 47 & 56 & 6 & 15 & 18 &  &  &  &  &  &  &  &  & 33\\
 &  &  &  &  &  &  &  & 3 & 47 & 59 &  &  &  &  & 59 & 0 & 9 &  &  &  &  &  &  & 49\\
 &  &  &  &  &  &  &  &  & 1 & 31 & 47 & 56 & 6 & 15 & 19 & 50 & 39 &  &  &  &  &  &  & 57\\
 &  &  &  &  &  &  &  &  & 1 & 27 & 59 &  &  &  &  & 59 & 57 & 56 & 4 &  &  &  &  & 40\\
 &  &  &  &  &  &  &  &  &  & 3 & 47 & 56 & 6 & 15 & 19 & 50 & 41 & 28 & 18 &  &  &  &  & 23\\
 &  &  &  &  &  &  &  &  &  & 3 & 43 & 59 &  &  &  &  & 59 & 55 & 5 & 56 & 16 &  &  & 19\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 56 & 6 & 15 & 19 & 50 & 41 & 33 & 13 & 2 & 44 &  &  & 33\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 55 & 59 &  &  &  &  & 59 & 54 & 51 & 7 & 6 & 1 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 6 & 15 & 19 & 50 & 41 & 33 & 18 & 11 & 36 & 53 & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & 45 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 15 & 19 & 50 & 41 & 33 & 18 & 11 & 42 & 8 & 5 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 11 & 59 &  &  &  &  & 59 & 57 & 7 & 14 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 19 & 50 & 41 & 33 & 18 & 11 & 45 & 0 & 51 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 15 & 59 &  &  &  &  & 59 & 55 & 43 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 50 & 41 & 33 & 18 & 11 & 45 & 5 & 8 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 47 & 59 &  &  &  &  & 59 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 40 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 32 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 16 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & 45 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & 45 & 53 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & 45 & 52 & 59 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & 44 & 56 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 54 & 22 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  & 59 & 58 & 57 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 18 & 41 & 41 & 41 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 40 & 22 & 37 & 55 & 55 & 56 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 57 & 39 & 20 & 42 & 42 & 42 & 43 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 49 & 56 & 3 & 42 & 42 & 42 & 42 & 43 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 33 & 48 & 11 & 7 & 7 & 7 & 7 & 7 & 7 [8] &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 32 & 27 & 16 & 16 & 16 & 16 & 16 & 16 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 59 & 0 & 59 & 32 & 32 & 32 & 32 & 32 & 32 &  & 47 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 56 & 58 & 1 & 2 & 2 & 2 & 2 & 2 & 2 &  & 31 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  & 22 & 55 & 4 & 2 & 2 & 2 & 2 & 2 & 2 &  & 0 & 57 & 12 &  & \\
 &  &  &  &  &  &  &  &  & 57 & 21 & 38 & 34 & 34 & 34 & 34 & 34 & 34 &  & 56 & 3 & 0 & 22 &  & \\
 &  &  &  &  &  &  &  &  & 56 & 3 & 25 & 25 & 25 & 25 & 25 & 25 &  & 53 & 12 & 21 & 38 & 1 &  & \\
 &  &  &  &  &  &  &  &  &  & 56 & 56 & 56 & 56 & 56 & 56 &  & 20 & 54 & 20 & 32 & 55 & 4 &  & \\
\midrule
 &  &  &  &  &  &  &  & 1 & 54 & 45 & 53 & 58 & 3 & 7 & 38 & 58 & 19 & 38 & 7 & 57 & 28 & 58 &  & \\
 &  &  &  &  &  &  &  & 1 & 54 & 45 & 53 & 58 & 3 & 7 & 38 & 58 & 19 & 38 & 7 & 57 & 28 & 58 &  & \\
 & 3 & 59 &  &  &  &  & 59 & 56 & 0 &  &  &  &  & 0 & 1 & 54 & 9 & 8 & 4 & 52 & 16 & 58 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 11 & 45 & 6 &  & \\
\midrule
 & 3 & 59 &  &  &  &  &  & 59 & 49 & 31 & 47 & 56 & 6 & 15 & 19 & 50 & 48 & 24 & 22 & 59 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 3 & 2 & 4 & 4 & 3 & 3 & 4 & 5 & 4 & 6 & 4 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-fourth operation. From it comes the chord of the supplement of an arc that is one part in 3,53,01,00,48 [50,331,648] of the circumference.}
\TabRow{\hss \TabPiece{166.99mm}{[Operation] 24; [sides] 3,53,01,00,48}{\TabType{\ENset}{9.0}{10.62}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{5.43mm}>{\centering\arraybackslash}p{3.50mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{7.86mm}>{\centering\arraybackslash}p{4.32mm}>{\centering\arraybackslash}p{4.32mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 20 &  & 44 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 57 & 22 & 56 & 59 & 1 & 33 & 49 & 57 & 40 & 23 & 19 & 33 & 0 &  &  & 14\\
 & 3 & 59 &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  & 0 & 1 &  &  &  &  &  &  & 45\\
 &  &  &  &  &  &  &  &  & 1 & 22 & 56 & 59 & 1 & 33 & 49 & 57 & 39 &  &  &  &  &  &  & 23\\
 &  &  &  &  &  &  &  &  & 1 & 19 & 59 &  &  &  &  &  & 59 & 26 & 40 &  &  &  &  & 27\\
 &  &  &  &  &  &  &  &  &  & 2 & 56 & 59 & 1 & 33 & 49 & 57 & 39 & 56 & 39 &  &  &  &  & 29\\
 &  &  &  &  &  &  &  &  &  & 2 & 55 & 59 &  &  &  &  &  & 59 & 1 & 52 & 16 &  &  & 24\\
 &  &  &  &  &  &  &  &  &  &  &  & 59 & 1 & 33 & 49 & 57 & 39 & 57 & 37 & 40 & 44 &  &  & 59\\
 &  &  &  &  &  &  &  &  &  &  &  & 55 & 59 &  &  &  &  &  & 59 & 41 & 40 & 35 & 16 & 24\\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 1 & 33 & 49 & 57 & 39 & 57 & 37 & 59 & 3 & 24 & 44 & 30\\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 59 &  &  &  &  &  &  & 59 & 1 & 6 & 21 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 33 & 49 & 57 & 39 & 57 & 38 & 0 & 2 & 18 & 23 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 31 & 59 &  &  &  &  &  & 59 & 29 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 49 & 57 & 39 & 57 & 38 & 0 & 2 & 48 & 29 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 47 & 59 &  &  &  &  &  & 59 & 24 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 56 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 36 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 56 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 36 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 41 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 41 & 28 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 41 & 28 & 14 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 40 & 44 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 20 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 24 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 59 & 23 & 36 & 36 & 36 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 24 & 58 & 1 & 24 & 24 & 24 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 29 & 23 & 36 & 34 & 34 & 34 & 35 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 27 & 28 & 31 & 55 & 55 & 55 & 55 & 56 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 23 & 26 & 33 & 1 & 1 & 1 & 1 & 1 & 1 [2] &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 45 & 22 & 37 & 4 & 4 & 4 & 4 & 4 & 4 & 4 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 14 & 44 & 15 & 38 & 38 & 38 & 38 & 38 & 38 & 38 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 44 & 13 & 46 & 30 & 30 & 30 & 30 & 30 & 30 & 30 &  & 8 &  & \\
 &  &  &  &  &  &  &  &  &  & 20 & 43 & 16 & 30 & 30 & 30 & 30 & 30 & 30 & 30 &  & 15 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 19 & 40 & 23 & 23 & 23 & 23 & 23 & 23 & 23 &  & 4 & 40 & 33 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 20 & 20 & 20 & 20 & 20 & 20 & 20 &  & 14 & 40 & 10 & 16 &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  & 41 & 28 & 29 & 30 & 46 & 54 & 58 & 49 & 38 & 18 & 30 & 20 & 34 &  & \\
 &  &  &  &  &  &  &  &  &  & 41 & 28 & 29 & 30 & 46 & 54 & 58 & 49 & 38 & 18 & 30 & 20 & 34 &  & \\
 & 3 & 59 &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  & 0 & 1 & 6 & 40 & 32 & 16 & 3 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 0 & 2 & 49 &  & \\
\midrule
 & 3 & 59 &  &  &  &  &  & 59 & 57 & 22 & 56 & 59 & 1 & 33 & 49 & 57 & 40 & 23 & 19 & 33 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 1 & 3 & 2 & 3 & 3 & 3 & 5 & 4 & 4 & 4 & 3 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-fifth operation. From it comes the chord of the supplement of an arc that is one part in 7,46,02,01,36 [100,663,296] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 25; [sides] 7,46,02,01,36}{\TabType{\ENset}{9.0}{10.62}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{3.53mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 50 &  & 11 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 20 & 44 & 14 & 45 & 23 & 27 & 29 & 24 & 59 & 24 & 30 &  &  &  & 3\\
 & 3 & 59 &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  & 0 & 1 &  &  &  &  &  &  & 41\\
 &  &  &  &  &  &  &  &  & 3 & 20 & 44 & 14 & 45 & 23 & 27 & 29 & 23 &  &  &  &  &  &  & 20\\
 &  &  &  &  &  &  &  &  & 3 & 19 & 59 &  &  &  &  &  & 59 & 1 & 40 &  &  &  &  & 51\\
 &  &  &  &  &  &  &  &  &  &  & 44 & 14 & 45 & 23 & 27 & 29 & 24 & 57 & 44 &  &  &  &  & 52\\
 &  &  &  &  &  &  &  &  &  &  & 43 & 59 &  &  &  &  &  & 59 & 56 & 22 & 1 &  &  & 21\\
 &  &  &  &  &  &  &  &  &  &  &  & 14 & 45 & 23 & 27 & 29 & 24 & 57 & 48 & 7 & 59 &  & 0 & 14\\
 &  &  &  &  &  &  &  &  &  &  &  & 11 & 59 &  &  &  &  &  &  & 59 & 1 & 6 & 9 & 27\\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 45 & 23 & 27 & 29 & 24 & 57 & 48 & 8 & 57 & 53 & 51 & 2\\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 43 & 59 &  &  &  &  &  & 59 & 46 & 35 & 3 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 23 & 27 & 29 & 24 & 57 & 48 & 9 & 11 & 18 & 48 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 19 & 59 &  &  &  &  &  & 59 & 53 & 27 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 27 & 29 & 24 & 57 & 48 & 9 & 11 & 25 & 21 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 23 & 59 &  &  &  &  &  & 59 & 43 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 28 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 24 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 56 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 48 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 40 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 40 & 22 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 40 & 22 & 3 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 40 & 11 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 50 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 27 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 14 & 26 & 33 & 33 & 34 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 21 & 13 & 46 & 12 & 12 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 52 & 20 & 39 & 53 & 53 & 53 & 53 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 51 & 51 & 8 & 28 & 28 & 28 & 28 & 29 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 20 & 50 & 9 & 0 & 0 & 0 & 0 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 41 & 19 & 40 & 31 & 31 & 31 & 31 & 31 & 31 & 31 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 40 & 19 & 39 & 39 & 39 & 39 & 39 & 39 & 39 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 11 & 2 & 57 & 37 & 37 & 37 & 37 & 37 & 37 & 37 &  & 17 &  & \\
 &  &  &  &  &  &  &  &  &  & 50 & 10 & 49 & 52 & 52 & 52 & 52 & 52 & 52 & 52 &  & 34 & 10 &  & \\
 &  &  &  &  &  &  &  &  &  & 49 & 10 & 20 & 20 & 20 & 20 & 20 & 20 & 20 &  & 2 & 30 & 8 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 49 & 49 & 49 & 49 & 49 & 49 & 49 &  & 9 & 10 & 0 & 33 &  & \\
\midrule
 &  &  &  &  &  &  &  &  & 1 & 40 & 22 & 7 & 22 & 41 & 43 & 44 & 41 & 38 & 52 & 9 & 23 & 47 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 40 & 22 & 7 & 22 & 41 & 43 & 44 & 41 & 38 & 52 & 9 & 23 & 47 &  & \\
 & 3 & 59 &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  & 0 & 1 & 41 & 40 & 2 & 1 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 9 & 11 & 26 &  & \\
\midrule
 & 3 & 59 &  &  &  &  &  &  & 59 & 20 & 44 & 14 & 45 & 23 & 27 & 29 & 24 & 59 & 24 & 30 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 2 & 4 & 3 & 5 & 5 & 4 & 4 & 5 & 4 & 4 & 3 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-sixth operation. From it comes the chord of the supplement of an arc that is one part in 15,32,04,03,12 [201,326,592] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 26; [sides] 15,32,04,03,12}{\TabType{\ENset}{8.2}{10.62}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{3.79mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{10.89mm}>{\centering\arraybackslash}p{9.29mm}>{\centering\arraybackslash}p{4.46mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 57 &  & 32 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 50 & 11 & 3 & 41 & 20 & 51 & 52 & 21 & 14 & 27 & 2 &  &  &  & 45\\
 & 3 & 59 &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  & 0 & 1 &  &  &  &  &  &  & 55\\
 &  &  &  &  &  &  &  &  & 3 & 50 & 11 & 3 & 41 & 20 & 51 & 52 & 20 &  &  &  &  &  &  & 20\\
 &  &  &  &  &  &  &  &  & 3 & 47 & 59 &  &  &  &  &  & 59 & 0 & 9 &  &  &  &  & 12\\
 &  &  &  &  &  &  &  &  &  & 2 & 11 & 3 & 41 & 20 & 51 & 52 & 21 & 14 & 18 &  &  &  &  & 58\\
 &  &  &  &  &  &  &  &  &  & 2 & 7 & 59 &  &  &  &  &  & 59 & 57 & 5 & 4 &  &  & 5\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 3 & 41 & 20 & 51 & 52 & 21 & 14 & 20 & 56 & 56 &  &  & 18\\
 &  &  &  &  &  &  &  &  &  &  & 2 & 59 &  &  &  &  &  &  & 59 & 56 & 18 & 33 & 45 & 35\\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 41 & 20 & 51 & 52 & 21 & 14 & 21 & 0 & 37 & 26 & 15 & 15\\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 39 & 59 &  &  &  &  &  & 59 & 55 & 29 [30] & 21 [3] & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 20 & 51 & 52 & 21 & 14 & 21 & 0 & 41 & 56 & 54 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 19 & 59 &  &  &  &  &  & 59 & 58 & 21 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 51 & 52 & 21 & 14 & 21 & 0 & 41 & 58 & 33 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 & 59 &  &  &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 52 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 20 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 12 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 20 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 55 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 55 & 5 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 55 & 4 & 45 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 54 & 32 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  & 59 & 58 & 57 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 35 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 18 & 34 & 25 & 25 & 26 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 5 & 17 & 42 & 16 & 16 & 16 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 58 & 4 & 55 & 13 & 13 & 13 & 13 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 12 & 57 & 2 & 7 & 7 & 7 & 7 & 7 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 20 & 11 & 48 & 45 & 45 & 45 & 45 & 45 & 46 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 55 & 19 & 40 & 52 & 52 & 52 & 52 & 52 & 52 & 52 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 45 & 54 & 5 & 24 & 24 & 24 & 24 & 24 & 24 & 24 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 32 & 44 & 15 & 9 & 9 & 9 & 9 & 9 & 9 & 9 &  & 19 &  & \\
 &  &  &  &  &  &  &  &  &  & 57 & 31 & 28 & 13 & 13 & 13 & 13 & 13 & 13 & 13 &  & 52 & 15 &  & \\
 &  &  &  &  &  &  &  &  &  & 56 & 3 & 35 & 35 & 35 & 35 & 35 & 35 & 35 &  & 42 & 45 & 30 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 56 & 56 & 56 & 56 & 56 & 56 & 56 &  & 30 & 24 & 24 & 0 &  & \\
\midrule
 &  &  &  &  &  &  &  &  & 1 & 55 & 5 & 31 & 50 & 40 & 25 & 56 & 9 & 40 & 8 & 22 & 6 & 44 &  & \\
 &  &  &  &  &  &  &  &  & 1 & 55 & 5 & 31 & 50 & 40 & 25 & 56 & 9 & 40 & 8 & 22 & 6 & 44 &  & \\
 & 3 & 59 &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  & 0 & 1 & 54 & 9 & 17 & 4 & 34 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 0 & 41 & 58 &  & \\
\midrule
 & 3 & 59 &  &  &  &  &  &  & 59 & 50 & 11 & 3 & 41 & 20 & 51 & 52 & 21 & 14 & 27 & 2 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  & 2 & 3 & 3 & 2 & 3 & 5 & 4 & 4 & 5 & 4 & 5 & 3 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-seventh operation. From it comes the chord of the supplement of an arc that is one part in 31,04,08,06,24 [402,653,184] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 27; [sides] 31,04,08,06,24}{\TabType{\ENset}{9.0}{11.43}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{3.53mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}>{\centering\arraybackslash}p{4.34mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 23 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 57 & 32 & 45 & 55 & 20 & 12 & 58 & 5 & 18 & 35 & 15 &  &  &  & 11\\
 & 3 & 59 &  &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  &  & 0 & 1 &  &  &  &  & 28\\
 &  &  &  &  &  &  &  &  &  & 1 & 32 & 45 & 55 & 20 & 12 & 58 & 5 & 18 & 34 &  &  &  &  & 50\\
 &  &  &  &  &  &  &  &  &  & 1 & 31 & 59 &  &  &  &  &  &  & 59 & 22 & 49 &  &  & 3\\
 &  &  &  &  &  &  &  &  &  &  &  & 45 &  &  &  &  &  &  & 34 & 52 & 11 &  & 0 & 14\\
 &  &  &  &  &  &  &  &  &  &  &  & 43 &  &  &  &  &  &  &  & 59 & 46 & 28 & 1 & 31\\
 &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  &  & 52 & 24 & 31 & 59 & 19\\
 &  &  &  &  &  &  &  &  &  &  &  & 1 & 51 &  &  &  &  &  &  &  & 59 & 25 & 38 & 38\\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  &  & 25 & 6 & 21 & 43\\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 19 &  &  &  &  &  &  & 59 & 58 & 58 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 12 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 56 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 4 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 1 & 16 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 32 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 58 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 58 & 46 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 58 & 46 & 11 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 58 & 23 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 38 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 19 & 37 & 22 & 22 & 22 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 31 & 18 & 41 & 18 & 18 & 19 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 14 & 30 & 29 & 48 & 48 & 48 & 49 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 13 & 46 & 16 & 16 & 16 & 16 & 16 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 50 & 2 & 57 & 11 & 11 & 11 & 11 & 11 & 11 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 28 & 49 & 10 & 13 & 13 & 13 & 13 & 13 & 13 & 13 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 11 & 27 & 32 & 21 & 21 & 21 & 21 & 21 & 21 & 21 & 21 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 23 & 10 & 49 & 17 & 17 & 17 & 17 & 17 & 17 & 17 & 17 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 22 & 37 & 48 & 48 & 48 & 48 & 48 & 48 & 48 & 48 &  & 11 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 22 & 22 & 22 & 22 & 22 & 22 & 22 & 22 &  & 4 & 13 &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  & 46 & 22 & 57 & 40 & 6 & 29 & 2 & 39 & 15 & 36 & 52 & 55 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 46 & 22 & 57 & 40 & 6 & 29 & 2 & 39 & 15 & 36 & 52 & 55 &  & \\
 & 3 & 59 &  &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  &  & 0 & 1 & 8 & 49 & 2 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 52 & 25 & 8 &  & \\
\midrule
 & 3 & 59 &  &  &  &  &  &  & 59 & 57 & 32 & 45 & 55 & 20 & 12 & 58 & 5 & 18 & 35 & 15 & 0 & 0 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 2 & 3 & 2 & 3 & 4 & 3 & 5 & 3 & 2 & 2 &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Pr{}{}{The twenty-eighth operation. From it comes the chord of the supplement of an arc that is one part in 1,02,08,16,12,48 [805,306,368] of the circumference.}
\TabRow{\TabPiece{164.00mm}{[Operation] 28; [sides] 1,02,08,16,12,48}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{3.79mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{10.89mm}>{\centering\arraybackslash}p{9.29mm}>{\centering\arraybackslash}p{4.46mm}}{\toprule \TabHead{bal.} & \TabHead{r2} & \TabHead{r1} & \TabHead{°} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19} & \TabHead{20} & \\[2pt]\midrule
 & 1 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 59 &  & 50 &  &  & \\
\midrule
 & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 23 & 11 & 28 & 50 & 3 & 14 & 31 & 19 & 38 & 43 &  &  &  & 47\\
 & 3 & 59 &  &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  &  & 0 & 1 &  &  &  &  & 52\\
 &  &  &  &  &  &  &  &  &  & 3 & 23 & 11 & 28 & 50 & 3 & 14 & 31 & 19 & 37 &  &  &  &  & 12\\
 &  &  &  &  &  &  &  &  &  & 3 & 19 & 59 &  &  &  &  &  &  & 59 & 1 & 40 &  &  & 30\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 11 &  &  &  &  &  &  & 38 & 41 & 20 &  &  & 48\\
 &  &  &  &  &  &  &  &  &  &  & 3 & 7 & 59 &  &  &  &  &  &  & 59 & 44 & 56 & 49 & 37\\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 28 &  &  &  &  &  &  & 41 & 35 & 3 & 11 & 49\\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 27 & 59 &  &  &  &  &  &  & 59 & 44 & 13 [1] & 54\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 50 &  &  &  &  &  &  & 35 & 18 & 58 & 40\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 47 &  &  &  &  &  &  &  & 59 & 56 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 0 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 12 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 28 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 16 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 36 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 4 & 0 &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  &  & 59 & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  &  & 59 & 41 & \\
 &  &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  &  & 59 & 40 & 47 & \\
 &  &  &  &  &  &  &  &  &  &  & 3 & 59 &  &  &  &  &  &  & 59 & 58 & 50 &  &  & \\
 &  &  &  &  &  &  &  &  &  & 3 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 58 & 59 &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 54 &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 49 & 53 & 6 & 6 & 6 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 37 & 48 & 11 & 4 & 4 & 4 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 48 & 36 & 23 & 12 & 12 & 12 & 12 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 30 & 47 & 12 & 49 & 49 & 49 & 49 & 50 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  & 12 & 29 & 30 & 17 & 17 & 17 & 17 & 17 & 17 [18] &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  & 52 & 11 & 48 & 18 & 18 & 18 & 18 & 18 & 18 & 18 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 47 & 51 & 8 & 20 & 20 & 20 & 20 & 20 & 20 & 20 & 20 &  & \\
 &  &  &  &  &  &  &  &  &  &  & 50 & 46 & 13 & 4 & 4 & 4 & 4 & 4 & 4 & 4 & 4 &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 49 & 10 & 57 & 57 & 57 & 57 & 57 & 57 & 57 & 57 &  & 44 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & 49 & 49 & 49 & 49 & 49 & 49 & 49 & 49 &  & 39 & 10 &  & \\
\midrule
 &  &  &  &  &  &  &  &  &  & 1 & 41 & 35 & 44 & 25 & 1 & 37 & 15 & 39 & 47 & 9 & 52 & 2 &  & \\
 &  &  &  &  &  &  &  &  &  & 1 & 41 & 35 & 44 & 25 & 1 & 37 & 15 & 39 & 47 & 9 & 52 & 2 &  & \\
 & 3 & 59 &  &  &  &  &  &  & 59 & 56 & 0 &  &  &  &  &  &  & 0 & 1 & 41 & 40 & 37 &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & 2 & 41 & 35 & 19 &  & \\
\midrule
 & 3 & 59 &  &  &  &  &  &  &  & 59 & 23 & 11 & 28 & 50 & 3 & 14 & 31 & 19 & 38 & 43 & 0 & 0 &  & \\
\multicolumn{25}{@{}p{164.00mm}@{}}{We took that square from the square of the diameter; there remained the square of the side, thus:}\\
 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 36 & 48 & 31 & 9 & 56 & 45 & 28 & 40 & 21 & 17 &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  & 2 & 3 & 2 & 4 & 4 & 4 & 5 & 5 & 3 & 2 & 3 &  &  & \\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{[The 28 roots side by side]}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{7.86mm}>{\raggedleft\arraybackslash}p{29.09mm}>{\raggedleft\arraybackslash}p{22.39mm}>{\raggedright\arraybackslash\hangindent=2mm}p{96.26mm}}{\toprule \TabHead{No.} & \TabHead{sides, in sixties} & \TabHead{sides} & \TabHead{root}\\[2pt]\midrule
1 & 6 & 6 & 1,43;55,22,58,27,57,56,00,44,25,31,42,01,56,22,42,48,58,57\\
2 & 12 & 12 & 1,55;54,39,57,25,02,41,07,56,38,03,09,14,51,43,04,22,44,46\\
3 & 24 & 24 & 1,58;58,24,10,48,24,30,46,47,22,13,04,44,26,38,36,37,48,27\\
4 & 48 & 48 & 1,59;44,35,03,17,25,14,26,03,12,39,10,10,28,33,45,47,32,16\\
5 & 1,36 & 96 & 1,59;56,08,42,06,26,35,40,40,17,55,44,14,58,19,34,54,29,34\\
6 & 3,12 & 192 & 1,59;59,02,10,17,40,37,01,18,16,54,32,35,27,38,48,41,50,24\\
7 & 6,24 & 384 & 1,59;59,45,32,33,32,54,01,54,51,41,06,50,27,35,53,38,54,49\\
8 & 12,48 & 768 & 1,59;59,56,23,08,19,57,33,17,31,08,29,04,41,15,07,13,32,11\\
9 & 25,36 & 1,536 & 1,59;59,59,05,47,04,47,08,29,50,15,57,23,28,51,40,19,11,32\\
10 & 51,12 & 3,072 & 1,59;59,59,46,26,46,11,01,11,51,41,51,14,21,59,25,00,45,19\\
11 & 1,42,24 & 6,144 & 1,59;59,59,56,36,41,32,42,25,44,25,52,26,23,47,47,39,26,05\\
12 & 3,24,48 & 12,288 & 1,59;59,59,59,09,10,23,10,25,40,15,52,04,24,09,57,49,14,52\\
13 & 6,49,36 & 24,576 & 1,59;59,59,59,47,17,35,47,35,44,42,03,15,53,31,50,58,28,25\\
14 & 13,39,12 & 49,152 & 1,59;59,59,59,56,49,23,56,53,53,39,08,38,38,47,02,24,44,03\\
15 & 27,18,24 & 98,304 & 1,59;59,59,59,59,12,20,59,13,28,15,19,31,30,58,12,08,17,28\\
16 & 54,36,48 & 196,608 & 1,59;59,59,59,59,48,05,14,48,22,03,14,24,14,41,49,38,03,27\\
17 & 1,49,13,36 & 393,216 & 1,59;59,59,59,59,57,01,18,42,05,30,46,23,01,17,47,11,42,30\\
18 & 3,38,27,12 & 786,432 & 1,59;59,59,59,59,59,15,19,40,31,22,41,27,26,25,31,47,07,33\\
19 & 7,16,54,24 & 1,572,864 & 1,59;59,59,59,59,59,48,49,55,07,50,40,21,20,25,30,45,28,53\\
20 & 14,33,48,48 & 3,145,728 & 1,59;59,59,59,59,59,57,12,28,46,57,40,05,18,09,26,55,39,51\\
21 & 29,07,37,36 & 6,291,456 & 1,59;59,59,59,59,59,59,18,07,11,44,25,01,19,25,03,14,48,34\\
22 & 58,15,15,12 & 12,582,912 & 1,59;59,59,59,59,59,59,49,31,47,56,06,15,19,50,48,24,22,59\\
23 & 1,56,30,30,24 & 25,165,824 & 1,59;59,59,59,59,59,59,57,22,56,59,01,33,49,57,40,23,19,33\\
24 & 3,53,01,00,48 & 50,331,648 & 1,59;59,59,59,59,59,59,59,20,44,14,45,23,27,29,24,59,24,30\\
25 & 7,46,02,01,36 & 100,663,296 & 1,59;59,59,59,59,59,59,59,50,11,03,41,20,51,52,21,14,27,02\\
26 & 15,32,04,03,12 & 201,326,592 & 1,59;59,59,59,59,59,59,59,57,32,45,55,20,12,58,05,18,35,15\\
27 & 31,04,08,06,24 & 402,653,184 & 1,59;59,59,59,59,59,59,59,59,23,11,28,50,03,14,31,19,38,43\\
28 & 1,02,08,16,12,48 & 805,306,368 & 1,59;59,59,59,59,59,59,59,59,50,47,52,12,30,48,37,49,54,40\\
\bottomrule}{This table is ours. It gathers the roots of the tables before it: each is the chord of the supplement of one side of the polygon, in twenty places from the sixties down to the eighteenth place of the fractions.}\hss}
\clearpage
\HeadC{s7}{The side of the last polygon}{Passage 16}{The side of the last polygon}{}{الفصل الخامس في استخراج ضلع واحد من المضلع الذي يكون أضلاعه في الدائرة ا ب ح يو يب مح}
\OrigHead{\SA{الفصل الخامس في استخراج ضلع واحد من المضلع الذي يكون أضلاعه في الدائرة ا ب ح يو يب مح}}
\Guide{The twenty-ninth root gives the side of the polygon with 805,306,368 sides.}
\par\needspace{560pt}
\Pr{\AtKey{eP16}\Mk{mP16}{93}{95}{0}{0}}{\hyperlink{oP16}{\color{Ochre}16}}{\textbf{Section 5. How to find one side of the polygon in the circle that has 1,02,08,16,12,48 sides.}}
\Pr{}{}{The square found in the twenty-eighth operation was this:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{8.2}{9.61}{7.7}{0.85mm}}{>{\centering\arraybackslash}p{8.95mm}>{\centering\arraybackslash}p{8.95mm}>{\centering\arraybackslash}p{8.95mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}>{\centering\arraybackslash}p{10.46mm}}{\toprule \TabHead{7ths} & \TabHead{8ths} & \TabHead{9ths} & \TabHead{10ths} & \TabHead{11ths} & \TabHead{12ths} & \TabHead{13ths} & \TabHead{14ths} & \TabHead{15ths} & \TabHead{16ths} & \TabHead{17ths} & \TabHead{18ths} & \TabHead{19ths} & \TabHead{20ths}\\[2pt]\midrule
 & 6 &  & 4 &  & 1 &  & 14 &  & 59 &  & 36 &  & 14\\
\multicolumn{14}{@{}p{164.00mm}@{}}{In the margin: 33, 36, 19, 25}\\
\midrule
 & 36 & 48 & 31 & 9 & 56 & 45 & 28 & 40 & 21 & 17 &  &  & \\
 & 36 &  &  &  &  &  &  &  &  &  &  &  & \\
 & 0 &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & 48 & 16 &  &  &  &  &  &  &  &  &  & \\
 &  &  & 15 &  &  &  &  &  &  &  &  &  & \\
 &  &  & 12 & 8 & 1 &  &  &  &  &  &  &  & \\
 &  &  & 3 & 1 & 55 &  &  &  &  &  &  &  & \\
 &  &  & 2 & 49 & 52 & 31 & 16 &  &  &  &  &  & \\
 &  &  &  & 12 & 3 & 14 & 12 &  &  &  &  &  & \\
 &  &  &  & 11 & 55 & 54 & 26 & 30 & 1 &  &  &  & \\
 &  &  &  &  & 7 & 19 & 46 & 10 & 20 &  &  &  & \\
 &  &  &  &  & 7 & 16 & 49 & 29 & 59 & 9 & 36 &  & \\
 &  &  &  &  &  & 2 & 56 & 40 & 21 & 7 & 24 &  & \\
 &  &  &  &  &  & 2 & 49 & 52 & 34 & 59 & 48 & 51 & 16\\
 &  &  &  &  &  &  & 6 & 47 & 46 & 7 & 35 & 8 & 44\\
 &  &  &  &  &  &  & 6 & 40 & 25 & 22 & 29 & 33 & 51\\
 &  &  &  &  &  &  &  & 7 & 20 & 45 & 5 & 34 & 53\\
 &  &  &  &  &  &  &  & 7 & 16 & 49 & 29 & 59 & 31\\
 &  &  &  &  &  &  &  &  & 3 & 55 & 35 & 35 & 22\\
 &  &  &  &  &  &  &  &  & 3 & 50 & 32 & 47 & 30\\
 &  &  &  &  &  &  &  &  &  & 5 & 2 & 47 & 52\\
\midrule
 &  &  &  &  &  &  &  &  &  & 12 & 8 & 2 & 30\\
 &  &  &  &  &  &  &  &  & 12 & 8 & 2 & 29 & 59\\
 &  &  &  &  &  &  &  & 12 & 8 & 2 & 29 & 59 & 12\\
 &  &  &  &  &  &  & 12 & 8 & 2 & 29 & 59 & 12 & 14\\
 &  &  &  &  &  & 12 & 8 & 2 & 29 & 58 & 36 &  & \\
 &  &  &  &  & 12 & 8 & 2 & 28 & 59 &  &  &  & \\
 &  &  &  & 12 & 8 & 2 & 14 &  &  &  &  &  & \\
 &  &  & 12 & 8 & 1 &  &  &  &  &  &  &  & \\
 &  & 12 & 4 &  &  &  &  &  &  &  &  &  & \\
 & 6 &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  &  &  &  &  & 1 & 54 &  &  & \\
 &  &  &  &  &  &  &  & 3 & 36 & 1 & 16 &  & \\
 &  &  &  &  &  &  & 3 & 18 & 2 & 24 & 0 & 19 & \\
 &  &  &  &  &  & 1 & 24 & 2 & 12 & 0 & 36 & 4 & 26\\
 &  &  &  &  & 3 & 36 & 0 & 56 & 0 & 33 & 8 & 24 & 19\\
 &  &  &  & 5 & 54 & 2 & 24 & 0 & 14 & 7 & 42 & 35 & 24\\
 &  &  & 1 & 24 & 3 & 56 & 0 & 36 & 3 & 16 & 32 & 27 & 21\\
 &  & 0 & 6 & 0 & 56 & 0 & 59 & 8 & 24 & 13 & 46 & 19 & 48\\
 & 0 & 24 & 0 & 4 & 0 & 14 & 13 & 46 & 35 & 24 & 8 & 24 & 8\\
\midrule
 &  & 24 & 7 & 34 & 57 & 51 & 5 & 51 & 9 & 55 & 10 & 34 & 26\\
 &  & 24 & 7 & 34 & 57 & 51 & 5 & 51 & 9 & 55 & 10 & 34 & 26\\
0 & 36 & 0 & 16 & 0 & 1 & 3 & 16 & 58 & 1 & 21 & 36 & 3 & 16\\
 &  &  &  &  &  &  &  &  &  & 5 & 2 & 47 & 52\\
\midrule
0 & 36 & 48 & 31 & 9 & 56 & 45 & 28 & 40 & 21 & 17 & 0 & 0 & 0\\
 &  &  &  & 1 & 1 & 2 & 2 & 2 & 2 & 3 & 2 & 2 & \\
\bottomrule}{}\hss}
\HeadC{s8}{The two perimeters and the circle between them}{Passages 17–20}{The two perimeters and the circle between them}{}{الفصل السادس في استخراج محيط المضلع الذي في الدائرة والذي عليها المتشابهان}
\OrigHead{\SA{الفصل السادس في استخراج محيط المضلع الذي في الدائرة والذي عليها المتشابهان}}
\Guide{The side is multiplied by the number of sides, the outer perimeter follows by a proportion, and the two agree to less than half a hair. Between them lies the result, which he also puts into a verse.}
\par\needspace{344pt}
\Pr{\AtKey{eP17}\Mk{mP17}{96}{100}{0}{0}}{\hyperlink{oP17}{\color{Ochre}17}}{\textbf{Section 6. How to find the perimeters of the two similar polygons, the one in the circle and the one around it, each of which has 800,335,168 [805,306,368] sides.}}
\par\needspace{301pt}
\Pr{}{}{We multiplied the root that came out in the fifth section, which is the length of one side, by the number of sides of this polygon. Raised, that number was 1,02,08,16,12,48:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{20.05mm}>{\raggedleft\arraybackslash}p{14.60mm}>{\raggedleft\arraybackslash}p{16.59mm}>{\raggedleft\arraybackslash}p{7.82mm}>{\raggedleft\arraybackslash}p{7.17mm}>{\raggedleft\arraybackslash}p{6.81mm}>{\raggedleft\arraybackslash}p{6.96mm}>{\raggedleft\arraybackslash}p{6.81mm}>{\raggedleft\arraybackslash}p{8.57mm}>{\raggedleft\arraybackslash}p{8.57mm}>{\raggedleft\arraybackslash}p{8.57mm}>{\raggedleft\arraybackslash}p{8.57mm}>{\raggedleft\arraybackslash}p{8.57mm}>{\raggedleft\arraybackslash}p{4.46mm}}{\toprule 
Multiplicand &  & 6 & 4 & 1 & 14 & 59 & 36 & 14 & 33 & 36 & 19 & 25 & \\
 & Multiplier & 4ths & 5ths & 6ths & 7ths & 8ths & 9ths & 10ths & 11ths & 12ths & 13ths & 14ths & \\
\midrule
raised 5 times & 1 & 6 & 4 & 1 & 14 & 59 & 36 & 14 & 33 & 36 & 19 & 25 & \\
\midrule
raised 4 times & 2 &  & 12 & 8 & 2 & 29 & 59 & 12 & 29 & 7 & 12 & 38 & 50\\
\midrule
raised 3 times & 8 &  & 0 & 48 & 0 & 8 & 7 & 52 & 1 & 52 & 4 & 48 & 3\\
 &  &  &  & 0 & 32 & 1 & 52 & 4 & 48 & 4 & 24 & 2 & 32\\
\midrule
raised twice & 16 &  &  & 1 & 36 & 0 & 16 & 15 & 44 & 3 & 44 & 9 & 36\\
 &  &  &  &  & 1 & 4 & 3 & 44 & 9 & 36 & 8 & 48 & 5\\
\midrule
raised once & 12 &  &  &  & 1 & 12 & 0 & 12 & 11 & 48 & 2 & 48 & 7\\
 &  &  &  &  &  & 0 & 48 & 2 & 48 & 7 & 12 & 6 & 36\\
\midrule
units & 48 &  &  &  &  & 4 & 48 & 0 & 48 & 47 & 12 & 11 & 12\\
 &  &  &  &  &  &  & 3 & 12 & 11 & 12 & 28 & 48 & 26\\
\midrule
Product &  & 6 & 16 & 59 & 28 & 1 & 34 & 51 & 46 & 14 & 49 & 46 & \\
 &  & raised once & parts & min. & sec. & 3rds & 4ths & 5ths & 6ths & 7ths & 8ths & 9ths & \\
\bottomrule}{}\hss}
\Pr{}{}{This is the perimeter of the polygon in the circle, in the parts of which the diameter has 120, and it is smaller than the circumference of the circle.}
\par\needspace{148pt}
\Pr{}{}{By what we showed in the second section, this perimeter is to the excess of all the sides of the similar polygon around the circle over it as half the root that came out in the twenty-eighth operation, which is this:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{7.14mm}>{\raggedleft\arraybackslash}p{6.58mm}>{\raggedleft\arraybackslash}p{5.63mm}>{\raggedleft\arraybackslash}p{6.41mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}>{\raggedleft\arraybackslash}p{7.78mm}}{\toprule \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths} & \TabHead{9ths} & \TabHead{10ths} & \TabHead{11ths} & \TabHead{12ths} & \TabHead{13ths} & \TabHead{14ths} & \TabHead{15ths} & \TabHead{16ths} & \TabHead{17ths} & \TabHead{18ths}\\[2pt]\midrule
59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 59 & 55 & 23 & 56 & 6 & 15 & 24 & 18 & 54 & 57 & 20\\
\midrule
\multicolumn{19}{@{}p{164.00mm}@{}}{to the excess of the radius over it, which is this:}\\
 &  &  &  &  &  &  &  &  & 4 & 36 & 3 & 53 & 44 & 35 & 41 & 5 & 2 & 40\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP18}\Mk{mP18}{101}{105}{0}{0}}{\hyperlink{oP18}{\color{Ochre}18}}{These are four numbers in proportion, of which the second is unknown. The first place of the first number is raised once, and the first of the fourth is the ninth. So their product is in the eighth place, and what comes out when it is divided by the third is in the ninth. We need nothing beyond that, and so we left out most of the digits. We say: 6,17 is to the unknown as sixty to 4 units of the ninth place and 36 of the tenth. We multiplied the first by the fourth, lowered, and 29 units of the ninth place came out. When we add them to the perimeter of that polygon, we get the perimeter of the polygon around the circle, thus:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{20.80mm}>{\raggedleft\arraybackslash}p{12.41mm}>{\raggedleft\arraybackslash}p{11.79mm}>{\raggedleft\arraybackslash}p{10.72mm}>{\raggedleft\arraybackslash}p{11.59mm}>{\raggedleft\arraybackslash}p{11.45mm}>{\raggedleft\arraybackslash}p{11.45mm}>{\raggedleft\arraybackslash}p{11.45mm}>{\raggedleft\arraybackslash}p{11.45mm}>{\raggedleft\arraybackslash}p{11.45mm}>{\raggedleft\arraybackslash}p{11.45mm}}{\toprule \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths} & \TabHead{9ths}\\[2pt]\midrule
6 & 16 & 59 & 28 & 1 & 34 & 51 & 46 & 14 & 50 & 15\\
\bottomrule}{}\hss}
\Pr{}{}{This is more than the circumference of the circle. What is too much and what is too little make together 29 units of the ninth place, the diameter being 120. In the parts of which the circumference has 360 it is certainly less than 29.}
\Pr{}{}{We showed in the third section that one unit of the eighth place, of the circumference of a circle whose diameter is six hundred thousand times the diameter of the Earth, is less than four-fifths of the width of a hair from the mane of a packhorse, which is a sixth of the width of a medium-sized barleycorn. So less than 29 units of its ninth place is less than two-fifths of the width of a hair. The difference between the two perimeters, one less than the true circumference of the circle and the other more, does not come to two-fifths of the width of a hair.}
\Pr{}{}{Now we add half the difference between the two polygons to the smaller and take it from the larger. Or rather, we round up what stands in the ninth place of the smaller, by 14 units, and drop what stands there in the larger, 15 units. Then this comes out:}
\TabRow{\TabPiece{164.00mm}{The circumference, the diameter being one hundred and twenty}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{22.22mm}>{\raggedleft\arraybackslash}p{13.84mm}>{\raggedleft\arraybackslash}p{13.22mm}>{\raggedleft\arraybackslash}p{12.15mm}>{\raggedleft\arraybackslash}p{13.02mm}>{\raggedleft\arraybackslash}p{12.87mm}>{\raggedleft\arraybackslash}p{12.87mm}>{\raggedleft\arraybackslash}p{12.87mm}>{\raggedleft\arraybackslash}p{12.87mm}>{\raggedleft\arraybackslash}p{12.87mm}}{\toprule \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths}\\[2pt]\midrule
6 & 16 & 59 & 28 & 1 & 34 & 51 & 46 & 14 & 50\\
\bottomrule}{}\hss}
\Pr{\AtKey{eP19}\Mk{mP19}{106}{112}{0}{0}}{\hyperlink{oP19}{\color{Ochre}19}}{This differs from the truth by less than a fifth of the width of a hair from the mane of a packhorse, which is a sixth of the width of a medium-sized barleycorn. That is what we wanted to show.}
\Pr{}{}{I have put the digits into a half-line, so that they make a verse:}
\Pr{}{}{\emph{wa yaw naṭ kaḥ a lad nā mū fa-yad-nū / muḥīṭun ḥaythu niṣfu l-quṭri sīnū}}
\Pr{}{}{[“6, 16, 59, 28, 1, 34, 51, 46, then 14, 50: / the circumference where the radius is 60.”]}
\Pr{}{}{If we take the radius as one, the circumference is the same number, lowered: what was raised becomes parts, the parts become minutes, and so on, until the units of the eighth place become units of the ninth. The difference from the true value then does not come to one unit of the ninth place; it is even less than a quarter of one. We took the radius as sixty in the work so far only so that the chords should not differ from those that are known and used in the handbooks of astronomy. Had we taken it as one, the digits would have been the same, and only their places different.}
\Pr{}{}{We have put its product with each of the sixty numbers into a table, so that it is easy to find from it the circumference from the diameter and the reverse. This is the table.}
\par\needspace{700pt}
\Pr{\AtKey{eP20}\Mk{mP20}{113}{114}{0}{0}}{\hyperlink{oP20}{\color{Ochre}20}}{Table of the multiples of the ratio of the circumference to the radius, the radius being one.}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{8.2}{9.98}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{10.55mm}>{\raggedleft\arraybackslash}p{19.80mm}>{\raggedleft\arraybackslash}p{12.29mm}>{\raggedleft\arraybackslash}p{11.74mm}>{\raggedleft\arraybackslash}p{10.78mm}>{\raggedleft\arraybackslash}p{11.56mm}>{\raggedleft\arraybackslash}p{11.43mm}>{\raggedleft\arraybackslash}p{11.43mm}>{\raggedleft\arraybackslash}p{11.43mm}>{\raggedleft\arraybackslash}p{11.43mm}>{\raggedleft\arraybackslash}p{11.43mm}>{\raggedleft\arraybackslash}p{11.43mm}}{\toprule \TabHead{No.} & \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths} & \TabHead{9ths}\\[2pt]\midrule
1 &  & 6 & 16 & 59 & 28 & 1 & 34 & 51 & 46 & 14 & 50\\
2 &  & 12 & 33 & 58 & 56 & 3 & 9 & 43 & 32 & 29 & 40\\
3 &  & 18 & 50 & 58 & 24 & 4 & 44 & 35 & 18 & 44 & 30\\
4 &  & 25 & 7 & 57 & 52 & 6 & 19 & 27 & 4 & 59 & 20\\
5 &  & 31 & 24 & 57 & 20 & 7 & 54 & 18 & 51 & 14 & 10\\
6 &  & 37 & 41 & 56 & 48 & 9 & 29 & 10 & 37 & 29 & 0\\
7 &  & 43 & 58 & 56 & 16 & 11 & 4 & 2 & 23 & 43 & 50\\
8 &  & 50 & 15 & 55 & 44 & 12 & 38 & 54 & 9 & 58 & 40\\
9 & 0 & 56 & 32 & 55 & 12 & 14 & 13 & 45 & 56 & 13 & 30\\
10 & 1 & 2 & 49 & 54 & 40 & 15 & 48 & 37 & 42 & 28 & 20\\
\midrule
11 & 1 & 9 & 6 & 54 & 8 & 17 & 23 & 29 & 28 & 43 & 10\\
12 & 1 & 15 & 23 & 53 & 36 & 18 & 58 & 21 & 14 & 58 & 0\\
13 & 1 & 21 & 40 & 53 & 4 & 20 & 33 & 13 & 1 & 12 & 50\\
14 & 1 & 27 & 57 & 52 & 32 & 22 & 8 & 4 & 47 & 27 & 40\\
15 & 1 & 34 & 14 & 52 & 0 & 23 & 42 & 56 & 33 & 42 & 30\\
16 & 1 & 40 & 31 & 51 & 28 & 25 & 17 & 48 & 19 & 57 & 20\\
17 & 1 & 46 & 48 & 50 & 56 & 26 & 52 & 40 & 6 & 12 & 10\\
18 & 1 & 53 & 5 & 50 & 24 & 28 & 27 & 31 & 52 & 27 & 0\\
19 & 1 & 59 & 22 & 49 & 52 & 30 & 2 & 23 & 38 & 41 & 50\\
20 & 2 & 5 & 39 & 49 & 20 & 31 & 37 & 15 & 24 & 56 & 40\\
\midrule
21 & 2 & 11 & 56 & 48 & 48 & 33 & 12 & 7 & 11 & 11 & 30\\
22 & 2 & 18 & 13 & 48 & 16 & 34 & 46 & 58 & 57 & 26 & 20\\
23 & 2 & 24 & 30 & 47 & 44 & 36 & 21 & 50 & 43 & 41 & 10\\
24 & 2 & 30 & 47 & 47 & 12 & 37 & 56 & 42 & 29 & 56 & 0\\
25 & 2 & 37 & 4 & 46 & 40 & 39 & 31 & 34 & 16 & 10 & 50\\
26 & 2 & 43 & 21 & 46 & 8 & 41 & 6 & 26 & 2 & 25 & 40\\
27 & 2 & 49 & 38 & 45 & 36 & 42 & 41 & 17 & 48 & 40 & 30\\
28 & 2 & 55 & 55 & 45 & 4 & 44 & 16 & 9 & 34 & 55 & 20\\
29 & 3 & 2 & 12 & 44 & 32 & 45 & 51 & 1 & 21 & 10 & 10\\
30 & 3 & 8 & 29 & 44 & 0 & 47 & 25 & 53 & 7 & 25 & 0\\
\midrule
31 & 3 & 14 & 46 & 43 & 28 & 49 & 0 & 44 & 53 & 39 & 50\\
32 & 3 & 21 & 3 & 42 & 56 & 50 & 35 & 36 & 39 & 54 & 40\\
33 & 3 & 27 & 20 & 42 & 24 & 52 & 10 & 28 & 26 & 9 & 30\\
34 & 3 & 33 & 37 & 41 & 52 & 53 & 45 & 20 & 12 & 24 & 20\\
35 & 3 & 39 & 54 & 41 & 20 & 55 & 20 & 11 & 58 & 39 & 10\\
36 & 3 & 46 & 11 & 40 & 48 & 56 & 55 & 3 & 44 & 54 & 0\\
37 & 3 & 52 & 28 & 40 & 16 & 58 & 29 & 55 & 31 & 8 & 50\\
38 & 3 & 58 & 45 & 39 & 45 & 0 & 4 & 47 & 17 & 23 & 40\\
39 & 4 & 5 & 2 & 39 & 13 & 1 & 39 & 39 & 3 & 38 & 30\\
40 & 4 & 11 & 19 & 38 & 41 & 3 & 14 & 30 & 49 & 53 & 20\\
\midrule
41 & 4 & 17 & 36 & 38 & 9 & 4 & 49 & 22 & 36 & 8 & 10\\
42 & 4 & 23 & 53 & 37 & 37 & 6 & 24 & 14 & 22 & 23 & 0\\
43 & 4 & 30 & 10 & 37 & 5 & 7 & 59 & 6 & 8 & 37 & 50\\
44 & 4 & 36 & 27 & 36 & 33 & 9 & 33 & 57 & 54 & 52 & 40\\
45 & 4 & 42 & 44 & 36 & 1 & 11 & 8 & 49 & 41 & 7 & 30\\
46 & 4 & 49 & 1 & 35 & 29 & 12 & 43 & 41 & 27 & 22 & 20\\
47 & 4 & 55 & 18 & 34 & 57 & 14 & 18 & 33 & 13 & 37 & 10\\
48 & 5 & 1 & 35 & 34 & 25 & 15 & 53 & 24 & 59 & 52 & 0\\
49 & 5 & 7 & 52 & 33 & 53 & 17 & 28 & 16 & 46 & 6 & 50\\
50 & 5 & 14 & 9 & 33 & 21 & 19 & 3 & 8 & 32 & 21 & 40\\
\midrule
51 & 5 & 20 & 26 & 32 & 49 & 20 & 38 & 0 & 18 & 36 & 30\\
52 & 5 & 26 & 43 & 32 & 17 & 22 & 12 & 52 & 4 & 51 & 20\\
53 & 5 & 33 & 0 & 31 & 45 & 23 & 47 & 43 & 51 & 6 & 10\\
54 & 5 & 39 & 17 & 31 & 13 & 25 & 22 & 35 & 37 & 21 & 0\\
55 & 5 & 45 & 34 & 30 & 41 & 26 & 57 & 27 & 23 & 35 & 50\\
56 & 5 & 51 & 51 & 30 & 9 & 28 & 32 & 19 & 9 & 50 & 40\\
57 & 5 & 58 & 8 & 29 & 37 & 30 & 7 & 10 & 56 & 5 & 30\\
58 & 6 & 4 & 25 & 29 & 5 & 31 & 42 & 2 & 42 & 20 & 20\\
59 & 6 & 10 & 42 & 28 & 33 & 33 & 16 & 54 & 28 & 35 & 10\\
60 & 6 & 16 & 59 & 28 & 1 & 34 & 51 & 46 & 14 & 50 & 0\\
\bottomrule}{}\hss}
\HeadC{s9}{What was neglected}{Passages 21–22}{What was neglected}{}{الفصل السابع فيما يعتد عن إهمال الكسور الزائدة أو الباقية في آخر مراتب الأعمال السابقة}
\OrigHead{\SA{الفصل السابع فيما يعتد عن إهمال الكسور الزائدة أو الباقية في آخر مراتب الأعمال السابقة}}
\Guide{Every root was rounded. Al-Kāshī follows the 28 small errors through the whole calculation and shows that together they do not touch the result.}
\par\needspace{105pt}
\Pr{\AtKey{eP21}\Mk{mP21}{115}{124}{0}{0}}{\hyperlink{oP21}{\color{Ochre}21}}{\textbf{Section 7. What comes of neglecting the fractions, in excess or left over, in the last places of the operations.}}
\Pr{}{}{Know that in the last place of these operations the difference does not reach one whole unit of that place, and it does not add up to one in the last place of the last operation either.}
\Pr{}{}{For the last place of the first operation was 57, and the true value is less than this by 20 units of the next place, the nineteenth. What was left over in the calculation was 3,16,27. Divided by the difference of the two squares, which was 3,27,50,45, it gives 56,40, and we took it as 57, to round up the fraction. So the square of the second operation is less by as much, that is, by 20, but in the eighteenth place. When we take this from what was left over in the second operation, 2,56,05, there remains 2,55,45. We divided it by the difference of the two squares, which was 3,51,49, and 45,28 came out. There we had divided 2,56,05 by the difference of the two squares, and 46 had come out. So the true value is less than this by 32 units of the nineteenth place.}
\Pr{}{}{In the same way it is found that in the last place of the third operation the true value is less by 6 units of the next place; in the fourth more by 15; in the fifth less by 28; in the sixth less by 15; in the seventh more by 22; in the eighth less by 6; in the ninth less by 24; in the tenth more by 18; in the eleventh less by 4; in the twelfth more by 12; in the thirteenth less by 5; in the fourteenth less by 16; in the fifteenth less by 17; in the sixteenth more by 9 [23]; in the seventeenth more by 16 [20]; in the eighteenth more by 8; in the nineteenth less by 3; in the twentieth less by 17; in the twenty-first less by 14; in the twenty-second more by 27; in the twenty-third by 3; in the twenty-fourth by 1; in the twenty-fifth by 18; in the twenty-sixth by 15; in the twenty-seventh by 10; and in the twenty-eighth by 26. All these are units of the nineteenth place for the root, and of the eighteenth for the square of the operation that follows. In the last seven the true value is more by these amounts.}
\Pr{}{}{So the square of the twenty-eighth operation is more by 10, but in the eighteenth place. Therefore the last place of the excess of the square of the diameter over it, the number 17, which stands in the seventeenth place, is less by 10 units of the eighteenth. The last place of its root, which we took as 25, is then less by 52 units of the fifteenth place. And the last place of the product, the perimeter, which we took as 46 in the ninth place, is less by 54 units of the tenth.}
\Pr{}{}{It is better to take the last place of the side as 24, and the last place of the perimeter in the circle as 45. Then what we add in rounding up is 15 units of the ninth place, and what we drop is 14.}
\Pr{}{}{I have spoken of this at length, so that it may be known: to neglect the fractions, in excess or left over, in the last places of these operations does not come to one whole unit of the ninth place in the circumference. We have also put these amounts into a table, so that copyists make fewer mistakes. This is the table.}
\par\needspace{476pt}
\Pr{\AtKey{eP22}\Mk{mP22}{125}{126}{0}{0}}{\hyperlink{oP22}{\color{Ochre}22}}{Table of what is neglected in the last places of the operations:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{27.75mm}>{\raggedright\arraybackslash\hangindent=2mm}p{18.10mm}>{\raggedleft\arraybackslash}p{21.32mm}>{\raggedright\arraybackslash\hangindent=2mm}p{31.82mm}}{\toprule \TabHead{Operation} & \TabHead{Place} & \TabHead{Amount} & \TabHead{The true value is}\\[2pt]\midrule
1 & 19ths & 20 & less\\
2 & 19ths & 32 & less\\
3 & 19ths & 6 & less\\
4 & 19ths & 15 & more\\
5 & 19ths & 28 & less\\
6 & 19ths & 15 & less\\
7 & 19ths & 22 & more\\
8 & 19ths & 6 & less\\
9 & 19ths & 24 & less\\
10 & 19ths & 18 & more\\
11 & 19ths & 4 & less\\
12 & 19ths & 12 & more\\
13 & 19ths & 5 & less\\
14 & 19ths & 16 & less\\
15 & 19ths & 17 & less\\
16 & 19ths & 9 [23] & more\\
17 & 19ths & 16 [20] & more\\
18 & 19ths & 8 & more\\
19 & 19ths & 3 & less\\
20 & 19ths & 17 & less\\
21 & 19ths & 14 & less\\
22 & 19ths & 27 & more\\
23 & 19ths & 3 & more\\
24 & 19ths & 1 & more\\
25 & 19ths & 18 & more\\
26 & 19ths & 15 & more\\
27 & 19ths & 10 & more\\
28 & 19ths & 26 & more\\
square of the side & 18ths & 10 & less\\
the side & 15ths & 52 & less\\
the circumference & 10ths & 54 & less\\
\bottomrule}{}\hss}
\HeadC{s10}{The circumference in decimal fractions}{Passages 23–24}{The circumference in decimal fractions}{}{الفصل الثامن في تحويل مقدار المحيط إلى الرقوم الهندية على أن نصف القطر واحد}
\OrigHead{\SA{الفصل الثامن في تحويل مقدار المحيط إلى الرقوم الهندية على أن نصف القطر واحد}}
\Guide{The number is turned from sixties into tenths, to sixteen decimals. He explains the new fractions, says that they are his invention, and gives two verses for remembering the digits, one Arabic and one Persian.}
\par\needspace{88pt}
\Pr{\AtKey{eP23}\Mk{mP23}{127}{131}{0}{0}}{\hyperlink{oP23}{\color{Ochre}23}}{\textbf{Section 8. How to turn the circumference into Indian numerals, the radius being one.}}
\Pr{}{}{The circumference is six times the radius and a fraction, which we have carried to the ninth place. We expressed this fraction with the denominator ten thousand, the thousand five times repeated. For one part of it does not exceed one unit of the ninth place by half a unit of the tenth, and it is also easy to work with. We have put its product with each of the nine digits into a table, to make the work with it easy. This is the table:}
\TabRow{\TabPiece{164.00mm}{The multiples of the ratio of the circumference and the diameter [radius]}{\TabType{\ENset}{8.2}{10.8}{7.7}{0.85mm}}{>{\raggedleft\arraybackslash}p{5.84mm}>{\raggedleft\arraybackslash}p{7.12mm}>{\raggedleft\arraybackslash}p{5.11mm}>{\raggedleft\arraybackslash}p{6.44mm}>{\raggedleft\arraybackslash}p{8.02mm}>{\raggedleft\arraybackslash}p{8.22mm}>{\raggedleft\arraybackslash}p{6.31mm}>{\raggedleft\arraybackslash}p{8.02mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{8.22mm}>{\raggedleft\arraybackslash}p{7.12mm}>{\raggedleft\arraybackslash}p{8.75mm}>{\raggedleft\arraybackslash}p{6.31mm}>{\raggedleft\arraybackslash}p{8.75mm}>{\raggedleft\arraybackslash}p{7.20mm}>{\raggedleft\arraybackslash}p{6.27mm}>{\raggedleft\arraybackslash}p{8.02mm}>{\raggedleft\arraybackslash}p{5.11mm}>{\raggedleft\arraybackslash}p{6.27mm}}{\toprule \TabHead{No.} & \TabHead{10s} & \TabHead{1s} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16}\\[2pt]\midrule
 & zero & six & two & eight & three & one & eight & five & three & zero & seven & one & seven & nine & five & eight & six & five\\
\midrule
1 & 0 & 6 & 2 & 8 & 3 & 1 & 8 & 5 & 3 & 0 & 7 & 1 & 7 & 9 & 5 & 8 & 6 & 5\\
2 & 1 & 2 & 5 & 6 & 6 & 3 & 7 & 0 & 6 & 1 & 4 & 3 & 5 & 9 & 1 & 7 & 3 & 0\\
3 & 1 & 8 & 8 & 4 & 9 & 5 & 5 & 5 & 9 & 2 & 1 & 5 & 3 & 8 & 7 & 5 & 9 & 5\\
4 & 2 & 5 & 1 & 3 & 2 & 7 & 4 & 1 & 2 & 2 & 8 & 7 & 1 & 8 & 3 & 4 & 6 & 0\\
5 & 3 & 1 & 4 & 1 & 5 & 9 & 2 & 6 & 5 & 3 & 5 & 8 & 9 & 7 & 9 & 3 & 2 & 5\\
6 & 3 & 7 & 6 & 9 & 9 & 1 & 1 & 1 & 8 & 4 & 3 & 0 & 7 & 7 & 5 & 1 & 9 & 0\\
7 & 4 & 3 & 9 & 8 & 2 & 2 & 9 & 7 & 1 & 5 & 0 & 2 & 5 & 7 & 1 & 0 & 5 & 5\\
8 & 5 & 0 & 2 & 6 & 5 & 4 & 8 & 2 & 4 & 5 & 7 & 4 & 3 & 6 & 6 & 9 & 2 & 0\\
9 & 5 & 6 & 5 & 4 & 8 & 6 & 6 & 7 & 7 & 6 & 4 & 6 & 1 & 6 & 2 & 7 & 8 & 5\\
10 & 6 & 2 & 8 & 3 & 1 & 8 & 5 & 3 & 0 & 7 & 1 & 7 & 9 & 5 & 8 & 6 & 5 & 0\\
\bottomrule}{Columns: the number; tens and units of the whole number; the sixteen decimal places. The line of words repeats the digits of the first line, so that a copyist cannot mistake them.}\hss}
\Pr{\AtKey{eP24}\Mk{mP24}{132}{138}{0}{0}}{\hyperlink{oP24}{\color{Ochre}24}}{Know that the 2 at the upper end of the places of the fraction stands to the six whole ones as minutes do, if ten minutes make one whole. If we wish, we call this place the tenths. The 8 to its right stands as seconds do, and we call them second tenths. The 3 after it, to its right, stands as thirds do, and we call them third tenths. So it goes on, after the pattern of the reckoning of the astronomers. That is why we took them with a simple denominator, which is one. This way in Indian reckoning is among the things that we have found ourselves, and so is the way in which it is set out in the table.}
\Pr{}{}{These digits, too, taken from left to right, we have put into a half-line, so that they make a verse:}
\Pr{}{}{\emph{wa-baḥjan ḥahaj ṣaz azun ṭah ḥawah / muḥīṭun li-quṭrin huwa thnāni minhu}}
\Pr{}{}{[“6; 2, 8, 3, 1, 8, 5, 3, 0, 7, 1, 7, 9, 5, 8, 6, 5: / the circumference for a diameter that is two of it.”]}
\Pr{}{}{And in Persian:}
\Pr{}{}{\emph{shash u du hasht u si yak hasht u panj u si ṣifrī / bi-haft u yak z-ū nuh panj u hasht u shash panj ast}}
\Pr{}{}{[“Six and two, eight and three, one, eight and five and three, a zero, / with seven and one, and of that [seven] again, nine, five, and eight and six, it is five.”]}
\HeadC{s11}{How to find the circumference from the radius}{Passages 25–28}{How to find the circumference from the radius}{}{الفصل التاسع في كيفية العمل بالجدولين}
\OrigHead{\SA{الفصل التاسع في كيفية العمل بالجدولين}}
\Guide{The use of the two tables, with one example worked out in sixties and twice in decimals, and with advice on how many places one really needs.}
\par\needspace{88pt}
\Pr{\AtKey{eP25}\Mk{mP25}{139}{141}{0}{0}}{\hyperlink{oP25}{\color{Ochre}25}}{\textbf{Section 9. How to work with the two tables.}}
\Pr{}{}{If the radius is known, in cubits or farsakhs or any other measure, we write it in letter numerals or in Indian numerals, whichever we like, and multiply it by the ratio of the circumference. To do so, we enter the table and take what stands beside its highest place, and write what we find in some spot. Then we enter with the next place, and write what we find under the first, lowered by one place; then with the next, and write what we find under that, lowered by one place more, until all is done. Then we add it all up. We leave out what reaches beyond the last place of what was taken first, and even some of its last places, if we do not need to be exact or if the circle is small.}
\Pr{}{}{What comes out is the circumference, in the parts in which the radius is known. Its highest place is one place above the highest place of the radius, whether a zero stands there or a number. That is, if the highest place of the radius is raised four times, the highest of the result is raised five times, and if it is the fourth place of the fractions, the highest of the result is the third. So it is in letter numerals. In Indian numerals, if it is the ten thousands, the result has hundred thousands, and if it is the third tenths, the result has second tenths. And as the places go down from right to left in letter numerals, they go down from left to right in Indian numerals.}
\par\needspace{123pt}
\Pr{\AtKey{eP26}\Mk{mP26}{142}{144}{0}{0}}{\hyperlink{oP26}{\color{Ochre}26}}{Example. We want to know the circumference of a circle whose diameter [radius] is 650,844 cubits or farsakhs and an eighth of a cubit or farsakh. We wrote it in letter numerals and in Indian numerals:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\centering\arraybackslash}p{12.80mm}>{\centering\arraybackslash}p{11.70mm}>{\centering\arraybackslash}p{11.34mm}>{\centering\arraybackslash}p{8.20mm}>{\centering\arraybackslash}p{6.48mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{0.80mm}>{\centering\arraybackslash}p{12.37mm}>{\centering\arraybackslash}p{10.77mm}>{\centering\arraybackslash}p{9.16mm}>{\centering\arraybackslash}p{6.76mm}>{\centering\arraybackslash}p{5.16mm}>{\centering\arraybackslash}p{3.56mm}>{\centering\arraybackslash}p{8.56mm}>{\centering\arraybackslash}p{9.47mm}>{\centering\arraybackslash}p{6.92mm}}{\toprule \TabHead{raised 3 times} & \TabHead{raised twice} & \TabHead{raised once} & \TabHead{cubits} & \TabHead{min.} & \TabHead{sec.} &  & \TabHead{100,000s} & \TabHead{10,000s} & \TabHead{1,000s} & \TabHead{100s} & \TabHead{10s} & \TabHead{1s} & \TabHead{tenths} & \TabHead{second} & \TabHead{third}\\[2pt]\midrule
3 & 0 & 47 & 24 & 7 & 30 &  & 6 & 5 & 0 & 8 & 4 & 4 & 1 & 2 & 5\\
\bottomrule}{On the left the number in letter numerals, on the right in Indian numerals, each with its whole part and its fraction: 650,844.125.}\hss}
\TabRow{\hss \TabPiece{170.00mm}{The operation in letter numerals}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{44.05mm}>{\raggedleft\arraybackslash}p{3.69mm}>{\raggedleft\arraybackslash}p{16.63mm}>{\raggedleft\arraybackslash}p{16.63mm}>{\raggedleft\arraybackslash}p{14.39mm}>{\raggedleft\arraybackslash}p{13.67mm}>{\raggedleft\arraybackslash}p{7.48mm}>{\raggedleft\arraybackslash}p{5.92mm}>{\raggedleft\arraybackslash}p{5.00mm}>{\raggedleft\arraybackslash}p{5.75mm}>{\raggedleft\arraybackslash}p{5.62mm}>{\raggedleft\arraybackslash}p{5.62mm}>{\raggedleft\arraybackslash}p{5.62mm}>{\raggedleft\arraybackslash}p{5.62mm}}{\toprule 
raised 3 times & 3 & 0 & 18 & 50 & 58 & 24 & 4 & 44 & 35 & 18 & 44 & 30 & \\
raised twice & 0 &  & 0 & 0 &  &  &  &  &  &  &  & 0 & 0\\
raised once & 47 &  &  & 4 & 55 & 18 & 34 & 57 & 14 & 18 & 33 & 13 & 37\\
units, cubits or farsakhs & 24 &  &  &  & 2 & 30 & 47 & 47 & 12 & 37 & 56 & 42 & 30\\
minutes & 7 &  &  &  &  & 0 & 43 & 58 & 56 & 16 & 11 & 4 & 2\\
seconds & 30 &  &  &  &  &  & 3 & 8 & 29 & 44 & 0 & 47 & 26\\
\midrule
The result, which is the circumference &  & 0 & 18 & 55 & 56 & 14 & 14 & 36 & 28 & 15 & 26 & 17 & 35\\
 &  & raised 4 times & raised 3 times & raised twice & raised once & cubits & min. & sec. & 3rds & 4ths & 5ths & 6ths & 7ths\\
\bottomrule}{}\hss}
\par\needspace{214pt}
\Pr{\AtKey{eP27}\Mk{mP27}{145}{149}{0}{0}}{\hyperlink{oP27}{\color{Ochre}27}}{The operation in Indian numerals:}
\TabRow{\hss \TabPiece{165.30mm}{}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{53.40mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{5.61mm}>{\raggedleft\arraybackslash}p{5.61mm}>{\raggedleft\arraybackslash}p{5.61mm}>{\raggedleft\arraybackslash}p{5.61mm}>{\raggedleft\arraybackslash}p{5.61mm}>{\raggedleft\arraybackslash}p{4.01mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{2.56mm}>{\raggedleft\arraybackslash}p{4.01mm}>{\raggedleft\arraybackslash}p{4.01mm}}{\toprule  &  & \TabHead{$10^6$} & \TabHead{$10^5$} & \TabHead{$10^4$} & \TabHead{$10^3$} & \TabHead{100} & \TabHead{10} & \TabHead{1} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11}\\[2pt]\midrule
100,000s & 6 & 3 & 7 & 6 & 9 & 9 & 1 & 1 & 1 & 8 & 4 & 3 & 0 & 7 & 7 & 5 & 1 & 9 & 0\\
10,000s & 5 & 0 & 3 & 1 & 4 & 1 & 5 & 9 & 2 & 6 & 5 & 3 & 5 & 8 & 9 & 7 & 9 & 3 & 2\\
1,000s & 0 &  &  & 0 & 0 &  &  &  &  &  &  &  &  &  &  &  &  &  & 0\\
100s & 8 & 0 & 0 & 0 & 5 & 0 & 2 & 6 & 5 & 4 & 8 & 2 & 4 & 5 & 7 & 4 & 3 & 6 & 7\\
10s & 4 & 0 & 0 & 0 & 0 & 2 & 5 & 1 & 3 & 2 & 7 & 4 & 1 & 2 & 2 & 8 & 7 & 1 & 8\\
1s & 4 & 0 & 0 & 0 & 0 & 0 & 2 & 5 & 1 & 3 & 2 & 7 & 4 & 1 & 2 & 2 & 8 & 7 & 2\\
tenths & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 6 & 2 & 8 & 3 & 1 & 8 & 5 & 3 & 0 & 7 & 2\\
second tenths & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 1 & 2 & 5 & 6 & 6 & 3 & 7 & 0 & 6 & 1 & 4\\
third tenths & 5 &  &  &  &  &  &  &  &  & 3 & 1 & 4 & 1 & 5 & 9 & 2 & 6 & 5 & 4\\
\midrule
The result, which is the circumference &  & 4 & 0 & 8 & 9 & 3 & 7 & 4 & 2 & 4 & 3 & 4 & 6 & 4 & 1 & 5 & 4 & 1 & 9\\
\bottomrule}{Columns: the seven places of the whole number, then the decimal places 1 to 11.}\hss}
\par\needspace{192pt}
\Pr{}{}{Another way, also in Indian numerals. Here we begin with the rightmost place and go up place by place from right to left, each one under the other:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{7.4}{9.5}{7.2}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{44.05mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{5.05mm}>{\raggedleft\arraybackslash}p{5.05mm}>{\raggedleft\arraybackslash}p{5.05mm}>{\raggedleft\arraybackslash}p{5.05mm}>{\raggedleft\arraybackslash}p{5.05mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{2.27mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}>{\raggedleft\arraybackslash}p{3.64mm}}{\toprule  &  & \TabHead{$10^6$} & \TabHead{$10^5$} & \TabHead{$10^4$} & \TabHead{$10^3$} & \TabHead{100} & \TabHead{10} & \TabHead{1} & \TabHead{1} & \TabHead{2} & \TabHead{3} & \TabHead{4} & \TabHead{5} & \TabHead{6} & \TabHead{7} & \TabHead{8} & \TabHead{9} & \TabHead{10} & \TabHead{11} & \TabHead{12} & \TabHead{13} & \TabHead{14} & \TabHead{15} & \TabHead{16} & \TabHead{17} & \TabHead{18} & \TabHead{19}\\[2pt]\midrule
third tenths & 5 &  &  &  &  &  &  &  &  & 3 & 1 & 4 & 1 & 5 & 9 & 2 & 6 & 5 & 3 & 5 & 8 & 9 & 7 & 9 & 3 & 2 & 5\\
second tenths & 2 &  &  &  &  &  &  &  & 1 & 2 & 5 & 6 & 6 & 3 & 7 & 0 & 6 & 1 & 4 & 3 & 5 & 9 & 1 & 7 & 3 & 0 & \\
tenths & 1 &  &  &  &  &  &  & 0 & 6 & 2 & 8 & 3 & 1 & 8 & 5 & 3 & 0 & 7 & 1 & 7 & 9 & 5 & 8 & 6 & 5 &  & \\
1s & 4 &  &  &  &  &  & 2 & 5 & 1 & 3 & 2 & 7 & 4 & 1 & 2 & 2 & 8 & 7 & 1 & 8 & 3 & 4 & 6 & 0 &  &  & \\
10s & 4 &  &  &  &  & 2 & 5 & 1 & 3 & 2 & 7 & 4 & 1 & 2 & 2 & 8 & 7 & 1 & 8 & 3 & 4 & 6 & 0 &  &  &  & \\
100s & 8 &  &  &  & 5 & 0 & 2 & 6 & 5 & 4 & 8 & 2 & 4 & 5 & 7 & 4 & 3 & 6 & 6 & 9 & 2 & 0 &  &  &  &  & \\
1,000s & 0 &  &  & 0 & 0 & 0 &  &  &  &  &  &  &  &  &  &  &  &  & 0 & 0 & 0 &  &  &  &  &  & \\
10,000s & 5 &  & 3 & 1 & 4 & 1 & 5 & 9 & 2 & 6 & 5 & 3 & 5 & 8 & 9 & 7 & 9 & 3 & 2 & 5 &  &  &  &  &  &  & \\
100,000s & 6 & 3 & 7 & 6 & 9 & 9 & 1 & 1 & 1 & 8 & 4 & 3 & 0 & 7 & 7 & 5 & 1 & 9 & 0 &  &  &  &  &  &  &  & \\
\midrule
The result, which is the circumference &  & 4 & 0 & 8 & 9 & 3 & 7 & 4 & 2 & 4 & 3 & 4 & 6 & 4 & 1 & 5 & 4 & 1 & 9 & 3 & 4 & 5 & 4 & 3 & 1 & 2 & 5\\
\bottomrule}{Columns: the seven places of the whole number, then the decimal places 1 to 19.}\hss}
\Pr{}{}{If we wish, we can express this fraction by saying that it is two thousand, the thousand six times repeated, and 434 thousand, five times repeated, and so on to its end, with the denominator ten thousand, six times repeated. Or, if we wish, we can say that it is 2 tenths, 4 second tenths, 3 [third tenths, 4] fourth tenths, and so on to its end. This is the utmost exactness in the operation.}
\PrWith{\ENset}{\AtKey{eP28}\Mk{mP28}{150}{152}{0}{0}}{\hyperlink{oP28}{\color{Ochre}28}}{It is easier to leave out some of the last places, and to keep what does not touch an amount that we do not want to neglect. For example, let the measure be a farsakh, and let us not want to neglect one finger in the result. A finger is three-quarters of a unit of the third place of a farsakh, and nearly a third of one of its fifth tenths. So if we calculate to the fourth place, or to the sixth tenths, and drop what comes after, we get what we seek. And if the circle is small, if for example its radius is 127 [and a half] cubits, it is enough to work with its digits in this way:}{76.90mm}{\TabPiece{76.90mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.07mm}>{\raggedleft\arraybackslash}p{2.72mm}>{\raggedleft\arraybackslash}p{9.57mm}>{\raggedleft\arraybackslash}p{7.05mm}>{\raggedleft\arraybackslash}p{5.37mm}>{\raggedleft\arraybackslash}p{3.69mm}>{\raggedleft\arraybackslash}p{8.93mm}>{\raggedleft\arraybackslash}p{9.90mm}}{\toprule  &  & \TabHead{1,000s} & \TabHead{100s} & \TabHead{10s} & \TabHead{1s} & \TabHead{tenths} & \TabHead{second}\\[2pt]\midrule
100s & 1 & 0 & 6 & 2 & 8 & 3 & 2\\
10s & 2 &  & 1 & 2 & 5 & 6 & 6\\
1s & 7 &  &  & 4 & 3 & 9 & 8\\
tenths & 5 &  &  &  & 3 & 1 & 4\\
\midrule
 &  & 0 & 8 & 0 & 1 & 1 & 0\\
\bottomrule}{}}
\Pr{}{}{Eight hundred and one cubits and a tenth of a cubit came out, and this is the circumference.}
\HeadC{s12}{How to find the radius from the circumference}{Passages 29–30}{How to find the radius from the circumference}{}{في معرفة القطر من المحيط}
\OrigHead{\SA{في معرفة القطر من المحيط}}
\Guide{The same tables used the other way round, for a long division without trial and error, again with an example in both kinds of numerals.}
\Pr{\AtKey{eP29}\Mk{mP29}{153}{157}{0}{0}}{\hyperlink{oP29}{\color{Ochre}29}}{If the circumference is known and we want to know the diameter [radius], we write it down and divide it by the ratio of the circumference. We look in the table for the greatest number that is less than it in its digits. When we have found it, and if it stands in a line whose highest place is a zero, we put a zero at the head of the circumference too, that is, to the right of letter numerals and to the left of Indian ones. We write what we found under it, so that the two zeros stand one under the other and the other digits follow in order. We take it away and write the rest underneath. What stood in the margin of the table beside that number, in the column of the numbers, we write in a place by itself, and we call this the line of the quotient. Its place is the one that follows the highest place of the circumference, even if that is the zero that we added.}
\Pr{}{}{Then we look for the greatest number that is less than the rest in its digits and take it away, and we write what stands beside it in the margin next to what we put first into the line of the quotient: to the left of it in letter numerals, to the right of it in Indian ones.}
\Pr{}{}{This is so if the highest place of the rest is one place below the highest place of what stands above it, be that a zero or a number. If it is lower by more than one place, we put next to what stands in the line of the quotient a zero, or as many zeros as the places by which it has gone down, less one. Under the rest we put a row of zeros, or as many rows as there are such zeros. The highest place of the first row stands under the highest place of the rest, even if that is a zero, the second row one place lower, the third two places, and so on until all are there. We put the zeros to keep off mistakes and to keep the places easily in order; they are not necessary. Under the zeros we write the rest once more, in line with the first. Then we look for the greatest number of the kind described, take it from the rest in the same manner, and go on like this as far as we wish.}
\Pr{}{}{What comes out in the line of the quotient is what we seek. If we wish, we put the digits of the quotient in the margin of the calculation, beside the numbers that we looked up.}
\par\needspace{249pt}
\Pr{\AtKey{eP30}\Mk{mP30}{158}{161}{0}{0}}{\hyperlink{oP30}{\color{Ochre}30}}{A problem. We want to know the diameter [radius] of a circle whose circumference has as many cubits as the number that we took before as a diameter [radius]. We worked on it thus:}
\TabRow{\TabPiece{164.00mm}{The operation in the reckoning by letters}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{18.80mm}>{\raggedleft\arraybackslash}p{12.66mm}>{\raggedright\arraybackslash\hangindent=2mm}p{36.19mm}>{\raggedleft\arraybackslash}p{19.43mm}>{\raggedleft\arraybackslash}p{16.83mm}>{\raggedleft\arraybackslash}p{15.99mm}>{\raggedleft\arraybackslash}p{8.80mm}>{\raggedleft\arraybackslash}p{6.99mm}>{\raggedleft\arraybackslash}p{5.92mm}}{\toprule  & \TabHead{Quotient} &  & \TabHead{raised 3 times} & \TabHead{raised twice} & \TabHead{raised once} & \TabHead{cubits} & \TabHead{min.} & \TabHead{sec.}\\[2pt]\midrule
 &  & The circumference & 3 & 0 & 47 & 24 & 7 & 30\\
raised twice & 28 & what we sought & 2 & 55 & 55 & 45 & 4 & 44\\
\midrule
 &  & the rest &  & 4 & 51 & 39 & 2 & 46\\
raised once & 46 & what we sought &  & 4 & 49 & 1 & 35 & 29\\
\midrule
 &  & the rest &  &  & 2 & 37 & 27 & 17\\
cubits & 25 & what we sought &  &  & 2 & 37 & 4 & 47\\
\midrule
 &  & the rest &  &  &  & 0 & 22 & 30\\
minutes & 3 & what we sought &  &  &  & 0 & 18 & 51\\
\midrule
 &  & the rest &  &  &  &  & 3 & 39\\
seconds & 35 & what we sought, nearly &  &  &  &  &  & \\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{In Indian numerals}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{19.71mm}>{\raggedleft\arraybackslash}p{12.58mm}>{\raggedright\arraybackslash\hangindent=2mm}p{33.78mm}>{\raggedleft\arraybackslash}p{3.26mm}>{\raggedleft\arraybackslash}p{13.07mm}>{\raggedleft\arraybackslash}p{11.47mm}>{\raggedleft\arraybackslash}p{9.86mm}>{\raggedleft\arraybackslash}p{7.46mm}>{\raggedleft\arraybackslash}p{5.86mm}>{\raggedleft\arraybackslash}p{4.25mm}>{\raggedleft\arraybackslash}p{3.26mm}>{\raggedleft\arraybackslash}p{5.92mm}>{\raggedleft\arraybackslash}p{5.92mm}}{\toprule  & \TabHead{Quotient} &  &  & \TabHead{100,000s} & \TabHead{10,000s} & \TabHead{1,000s} & \TabHead{100s} & \TabHead{10s} & \TabHead{1s} & \TabHead{1} & \TabHead{2} & \TabHead{3}\\[2pt]\midrule
 &  & The circumference & 0 & 6 & 5 & 0 & 8 & 4 & 4 & 1 & 2 & 5\\
100,000s & 1 & what we sought & 0 & 6 & 2 & 8 & 3 & 1 & 8 & 5 & 3 & 1\\
\midrule
 &  & the rest &  &  & 2 & 2 & 5 & 2 & 5 & 5 & 9 & 4\\
10,000s & 0 & what we sought &  &  & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
\midrule
 &  & the rest &  &  & 2 & 2 & 5 & 2 & 5 & 5 & 9 & 4\\
1,000s & 3 & what we sought &  &  & 1 & 8 & 8 & 4 & 9 & 5 & 5 & 6\\
\midrule
 &  & the rest &  &  &  & 3 & 6 & 7 & 6 & 0 & 3 & 8\\
100s & 5 & what we sought &  &  &  & 3 & 1 & 4 & 1 & 5 & 9 & 3\\
\midrule
 &  & the rest &  &  &  &  & 5 & 3 & 4 & 4 & 4 & 5\\
10s & 8 & what we sought &  &  &  &  & 5 & 0 & 2 & 6 & 5 & 5\\
\midrule
 &  & the rest &  &  &  &  &  & 3 & 1 & 7 & 9 & 0\\
1s & 5 & what we sought &  &  &  &  &  & 3 & 1 & 4 & 1 & 6\\
\midrule
 &  & the rest &  &  &  &  &  &  &  & 3 & 7 & 4\\
tenths & 0 & what we sought &  &  &  &  &  &  &  & 0 & 0 & 0\\
\midrule
 &  & the rest &  &  &  &  &  &  &  & 3 & 7 & 4\\
second tenths & 6 & what we sought, nearly &  &  &  &  &  &  &  & 3 & {}[7] & {}[7]\\
\bottomrule}{}\hss}
\HeadC{s13}{How wrong the common rule is}{Passage 31}{How wrong the common rule is}{}{الفصل العاشر في معرفة التفاوت بين ما هو المشهور والمستعمل عند القوم وبين ما حصلناه}
\OrigHead{\SA{الفصل العاشر في معرفة التفاوت بين ما هو المشهور والمستعمل عند القوم وبين ما حصلناه}}
\Guide{Everyone calculates with three and one-seventh. On the sphere of the fixed stars this makes an error of 177 Earth diameters.}
\par\needspace{105pt}
\Pr{\AtKey{eP31}\Mk{mP31}{162}{168}{0}{0}}{\hyperlink{oP31}{\color{Ochre}31}}{\textbf{Section 10. The difference between what is well known and in use among those who practice this art and what we have found.}}
\Pr{}{}{Know that the people of this art took the circumference as three times the diameter and a seventh of it. So it is six times the radius and two-sevenths of it. When we write this in letter numerals and take the difference between it and what we have found, this comes out:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{91.61mm}>{\raggedleft\arraybackslash}p{2.72mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}>{\raggedleft\arraybackslash}p{4.63mm}}{\toprule 
Ratio of the circumference to the radius in the well-known reckoning & 6 & 17 & 8 & 34 & 17 & 8 & 34 & 17 & 8 & 34\\
What we have found & 6 & 16 & 59 & 28 & 1 & 34 & 51 & 46 & 14 & 50\\
\midrule
The difference between the two & 0 & 0 & 9 & 6 & 15 & 33 & 42 & 30 & 53 & 44\\
\bottomrule}{}\hss}
\Pr{}{}{From this one knows that in a circle whose radius is 3,600 cubits the difference is about 9 cubits and a tenth of a cubit.}
\Pr{}{}{The author of \emph{The Royal Present}, may his secret be hallowed, says that the radius of the outer surface of the fixed stars is 70,073 and a half times the diameter of the Earth. He found the circumference from it as three times the diameter and a seventh of it, and that is 440,462 times the diameter of the Earth. When we calculate it with what we have found, thus:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{57.70mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}>{\raggedleft\arraybackslash}p{9.01mm}}{\toprule 
7 & 10,000s & 4 & 3 & 9 & 8 & 2 & 2 & 9 & 7\\
7 & 10s &  &  &  & 4 & 3 & 9 & 8 & 2\\
3 & 1s &  &  &  &  & 1 & 8 & 8 & 5\\
5 & tenths &  &  &  &  &  & 3 & 1 & 4\\
\midrule
 & The result & 4 & 4 & 0 & 2 & 8 & 4 & 7 & 8\\
 & What stands in \emph{The Royal Present} & 4 & 4 & 0 & 4 & 6 & 2 &  & \\
\midrule
 & The difference between the two &  &  &  & 1 & 7 & 7 & 2 & 2\\
\bottomrule}{}\hss}
\Pr{}{}{the difference between the two is 177 times the diameter of the Earth and a fraction less than a quarter. In one degree of the outer surface of the fixed stars it is about the radius of the Earth. God knows best.}
\Pr{}{}{From this one also knows: if the radius is multiplied by six and seventeen minutes, the circumference comes out nearer to what is right than if the diameter is multiplied by three and a seventh, and it is easier. God knows best.}
\HeadC{s14}{The chords that prove the mistakes}{Passages 32–33}{The chords that prove the mistakes}{}{الخاتمة في إثبات غلط أبي الوفاء وأبي الريحان}
\OrigHead{\SA{الخاتمة في إثبات غلط أبي الوفاء وأبي الريحان}}
\Guide{The rules that he needs for the test: the sides of the decagon and the pentagon, a chord that he adds himself, and Ptolemy’s rules for the sum and the difference of two arcs.}
\par\needspace{88pt}
\Pr{\AtKey{eP32}\Mk{mP32}{169}{174}{0}{0}}{\hyperlink{oP32}{\color{Ochre}32}}{\textbf{Conclusion. The proof that Abū al-Wafāʾ and Abū al-Rayḥān made a mistake.}}
\Pr{}{}{We take the first proposition from Book I of the \emph{Almagest}. Let \emph{ABG} be a semicircle on the diameter \emph{ADG} with the center \emph{D}, and \emph{BD} perpendicular to the diameter. We bisect \emph{DG} at \emph{E}, join \emph{BE}, make \emph{EZ} equal to \emph{BE}, and join \emph{BZ}. Then \emph{DZ} is the side of the decagon, and \emph{BZ} the side of the pentagon.}
\FigWith{\ENset}{}{}{For \emph{DG} is bisected at \emph{E}, and \emph{DZ} is added to it. So the product of \emph{GZ} and \emph{ZD}, with the square of \emph{ED}, is equal to the square of \emph{EZ}, by Proposition 6 of Book II of the \emph{Elements}. So it is equal to the square of \emph{EB}, that is, to the squares of \emph{ED} and \emph{DB}. We take away the square of \emph{ED}, which they have in common, and the product of \emph{GZ} and \emph{ZD} is left equal to the square of \emph{DB}, that is, of \emph{GD}, the radius. So the line \emph{GZ} is cut in extreme and mean ratio at the point \emph{D}, because the product of the whole line and its smaller part is equal to the square of its larger part. From this it follows that \emph{DZ} is to \emph{GD} as \emph{GD} to \emph{GZ}, by Proposition 17 of Book VI of the \emph{Elements}. The larger part, \emph{GD}, is the chord of a sixth of the circle, by Proposition 15 of Book IV of the \emph{Elements}. Therefore \emph{DZ} is the chord of a tenth of the circle, as Proposition 12 of Book XIII of the \emph{Elements} makes clear. And \emph{BZ}, whose square is equal to the squares of both, is the chord of a fifth of the circle, by Proposition 13 of Book XIII of the \emph{Elements}.}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (35,0) arc[start angle=0,end angle=180,radius=35];
\draw[line width=0.45pt] (-35,0) -- (35,0);
\draw[line width=0.45pt] (0,0) -- (0,35);
\draw[line width=0.45pt] (0,35) -- (17.5,0);
\draw[line width=0.45pt] (0,35) -- (-21.63,0);
\node[inner sep=0pt] at (-37.73,-0.99) {\FE{A}};
\node[inner sep=0pt] at (37.73,-0.99) {\FE{G}};
\node[inner sep=0pt] at (0,-2.9) {\FE{D}};
\node[inner sep=0pt] at (17.5,-2.9) {\FE{E}};
\node[inner sep=0pt] at (-21.63,-2.9) {\FE{Z}};
\node[inner sep=0pt] at (0,37.9) {\FE{B}};
\end{tikzpicture}}{\textbf{Figure 3.} \emph{DZ} is the side of the decagon, \emph{BZ} that of the pentagon, \emph{GZ} the chord of three-tenths of the circumference.\enspace{\color{Faint}Mashhad manuscript, p. 52}}{60}
\Pr{}{}{And I say: \emph{GZ} is equal to the chord of the supplement of the side of the pentagon, that is, to the chord of three-tenths of the circumference. For you know from what went before that the square of the chord of an arc and the square of the chord of its supplement are together equal to the square of the diameter. And the squares of \emph{BZ} and \emph{GZ} are together equal to the square of the diameter too. For the square of the diameter is four times the square of the radius. The square of \emph{GZ} is equal to the square of \emph{GD}, the radius, and the square of \emph{DZ}, and twice the product of \emph{GD} and \emph{DZ}. The square of \emph{BZ} is equal to the squares of \emph{BD}, the radius, and of \emph{DZ}. So the squares of \emph{GZ} and \emph{BZ} are together equal to twice the square of the radius, and twice the square of \emph{DZ}, and twice the product of \emph{GD} and \emph{DZ}. But you know from what went before that the square of the radius is equal to the product of \emph{GZ} and \emph{DZ}, and so to the product of \emph{GD} and \emph{DZ} and the square of \emph{DZ}. So twice the product of \emph{GD} and \emph{DZ} and twice the square of \emph{DZ} are together equal to twice the square of the radius. Therefore the squares of \emph{BZ} and \emph{GZ} are together four times the square of the radius, and so equal to the square of the diameter. Since \emph{BZ} is the side of the pentagon, \emph{GZ} is the chord of three-tenths. That is what we sought.}
\Pr{\AtKey{eP33}\Mk{mP33}{175}{177}{0}{0}}{\hyperlink{oP33}{\color{Ochre}33}}{Ptolemy has also shown, in the third proposition of Book I of the \emph{Almagest}: The product of the chord of one of two arcs and the chord of the supplement of the other, less the product of the chord of the supplement of the first and the chord of the other, is equal to the product of the diameter and the chord of the difference of the two arcs. And in the fourth proposition he has shown: The product of the chords of the two arcs, and the product of the diameter and the chord of [the supplement of] their sum, are together equal to the product of the chords of the supplements of the two arcs. So the square of the chord of an arc, and the product of the diameter and the chord of [the supplement of] its double, are together equal to the square of the chord of the supplement of that arc.}
\Pr{}{}{Now that these rules are clear, we go on to find the chord of a part and a half, to test what Abū al-Wafāʾ reckoned to be the chord of half a part, to show his mistake in the calculation, to give the chord of half a part, and to test that it is right. This is the calculation.}
\HeadC{s15}{The test of Ab\81\153 al-Waf\81\001\82\276 and al-B\81\053r\81\153n\81\053}{Passages 34–36}{The test of Abū al-Wafāʾ and al-Bīrūnī}{}{في استخراج وتر جزء ونصف وامتحان ما حسبه أبو الوفاء وامتحان وتر الجزئين}
\OrigHead{\SA{في استخراج وتر جزء ونصف وامتحان ما حسبه أبو الوفاء وامتحان وتر الجزئين}}
\Guide{The chord of one and a half degrees is found from the pentagon. The value of Abū al-Wafāʾ for half a degree does not lead to it, that of al-Kāshī does. The chord of two degrees shows the mistake of al-Bīrūnī. The book ends with the name of the author and the date.}
\par\needspace{446pt}
\Pr{\AtKey{eP34}\Mk{mP34}{178}{182}{0}{0}}{\hyperlink{oP34}{\color{Ochre}34}}{Table for finding the chord of a part and a half:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\ENset}{9.0}{11.8}{8.2}{1.15mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{65.97mm}>{\raggedleft\arraybackslash}p{8.37mm}>{\raggedleft\arraybackslash}p{8.37mm}>{\raggedleft\arraybackslash}p{7.07mm}>{\raggedleft\arraybackslash}p{6.48mm}>{\raggedleft\arraybackslash}p{5.45mm}>{\raggedleft\arraybackslash}p{6.29mm}>{\raggedleft\arraybackslash}p{6.14mm}>{\raggedleft\arraybackslash}p{6.14mm}>{\raggedleft\arraybackslash}p{6.14mm}>{\raggedleft\arraybackslash}p{6.14mm}>{\raggedleft\arraybackslash}p{6.14mm}}{\toprule \TabHead{Explanation of the operation} & \TabHead{raised twice} & \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths}\\[2pt]\midrule
Five times the square of a quarter of the diameter, that is, the sum of the squares of the radius and of that quarter & 1 & 15 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
Its root, which is the sum of the side of the decagon and a quarter of the diameter, that is, \emph{EZ} & 0 & 1 & 7 & 4 & 55 & 20 & 29 & 39 & 6 & 54 & 20\\
We took a quarter of the diameter from it; there remained the side of the decagon, that is, \emph{DZ} & 0 & 0 & 37 & 4 & 55 & 20 & 29 & 39 & 6 & 54 & 20\\
The sum of its square and the square of the radius, which is the square of the side of the pentagon & 1 & 22 & 55 & 4 & 39 & 30 & 20 & 53 & 5 & 40 & 0\\
Its root, which is the side of the pentagon, that is, \emph{BZ} & 0 & 1 & 10 & 32 & 3 & 13 & 44 & 21 & 54 & 54 & 55\\
The line \emph{GZ}, which is the chord of three tenths, that is, the chord of the supplement of a fifth of the circle to its half & 0 & 1 & 37 & 4 & 55 & 20 & 29 & 39 & 6 & 54 & 20\\
The chord of a third of the circle, that is, the supplement of the sixth, which came before in the fourth section & 0 & 1 & 43 & 55 & 22 & 58 & 27 & 57 & 56 & 0 & 44\\
The product of the chord of the sixth and the chord of the supplement of the fifth & 1 & 37 & 4 & 55 & 20 & 29 & 39 & 6 & 54 & 20 & 0\\
The product of the chord of the fifth and the chord of the supplement of the sixth & 2 & 2 & 10 & 7 & 56 & 1 & 47 & 58 & 39 & 33 & 50\\
The difference between the two & 0 & 25 & 5 & 12 & 35 & 32 & 8 & 51 & 45 & 13 & 50\\
We divided it by the diameter; there came out the chord of a third of a tenth of the circle, that is, the chord of twelve parts & 0 & 0 & 12 & 32 & 36 & 17 & 46 & 4 & 25 & 52 & 37\\
Its square & 0 & 2 & 37 & 20 & 14 & 11 & 20 & 19 & 37 & 39 & 52\\
We took it from the square of the diameter; there remained the square of the chord of 168 parts & 3 & 57 & 22 & 39 & 45 & 48 & 39 & 40 & 22 & 20 & 8\\
Its root & 0 & 1 & 59 & 20 & 33 & 27 & 31 & 40 & 36 & 15 & 34\\
Then we added to that root the measure of the diameter, raised it by one place, and took its root; the chord of 174 resulted & 0 & 1 & 59 & 50 & 7 & 57 & 32 & 27 & 1 & 7 & 40\\
We added the diameter to this root, raised it by one place, and took its root; the chord of 177 resulted & 0 & 1 & 59 & 57 & 31 & 57 & 51 & 48 & 7 & 9 & 7\\
In the same way we obtained the chord of 178;30 & 0 & 1 & 59 & 59 & 22 & 59 & 22 & 14 & 35 & 8 & 41\\
We took its square, that is, the raised sum of the diameter and the chord of 177 that came before, from the square of the diameter; there remained the square of the chord of a part and a half & 0 & 0 & 2 & 28 & 2 & 8 & 11 & 52 & 50 & 53 & \\
Its root, which is the chord of a part and a half & 0 & 0 & 1 & 34 & 14 & 42 & 19 & 1 & 57 & 12 & \\
\bottomrule}{}\hss}
\Pr{}{}{In the cells that have no number we have put zeros in red, to tell them from the zeros that come out of the calculation.}
\par\needspace{513pt}
\Pr{\AtKey{eP35}\Mk{mP35}{183}{190}{0}{0}}{\hyperlink{oP35}{\color{Ochre}35}}{Table for testing the chord of half a part:}
\TabRow{\hss \TabPiece{164.00mm}{First operation, testing what Abū al-Wafāʾ reckoned as the chord of half a part}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{62.55mm}>{\raggedleft\arraybackslash}p{8.74mm}>{\raggedleft\arraybackslash}p{8.74mm}>{\raggedleft\arraybackslash}p{7.37mm}>{\raggedleft\arraybackslash}p{6.75mm}>{\raggedleft\arraybackslash}p{5.68mm}>{\raggedleft\arraybackslash}p{6.55mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{10.40mm}}{\toprule \TabHead{Explanation of the operation} & \TabHead{raised twice} & \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths}\\[2pt]\midrule
When the chord of an arc is & 0 & 0 & 0 & 31 & 24 & 55 & 54 & 55 &  & \\
its square is & 0 & 0 & 0 & 16 & 26 & 56 & 8 & 20 & 52 & 31\\
We took it from the square of the diameter; there remained the square of the chord of its supplement & 3 & 59 & 59 & 43 & 33 & 3 & 51 & 39 & 7 & 29\\
The chord of its supplement & 0 & 1 & 59 & 59 & 55 & 53 & 15 & 53 & 41 & 11 [7]\\
We took the square of the chord of that arc from the square of the chord of its supplement; there remained the product of the diameter and the chord of the supplement of twice that arc & 3 & 59 & 59 & 27 & 6 & 7 & 43 & 18 & 14 & 58\\
We divided it by the diameter; there came out the chord of the supplement of twice that arc & 0 & 1 & 59 & 59 & 43 & 33 & 3 & 51 & 39 & 7\\
Its square & 3 & 59 & 58 & 54 & 12 & 19 & 57 & 10 & 29 & 59\\
We took it from the square of the diameter; there remained the square of the chord of twice that arc & 0 & 0 & 1 & 5 & 47 & 40 & 2 & 49 & 30 & 1\\
We took its root; the chord of twice that arc resulted & 0 & 0 & 1 & 2 & 49 & 49 & 40 & 38 & 42 & 4\\
The product of the chord of that arc and the chord of twice it & 0 & 0 & 0 & 32 & 53 & 51 & 9 & 3 & 13 & 51\\
The product of the chord of the supplement of the one and that of the supplement of the other & 3 & 59 & 59 & 18 & 52 & 40 & 38 & 19 & 7 & 39\\
The difference between the two & 3 & 59 & 58 & 45 & 58 & 49 & 29 & 15 & 53 & 48\\
We divided it by the diameter; there came out the chord of the supplement of three times that arc & 0 & 1 & 59 & 59 & 22 & 59 & 24 & 44 & 37 & 57\\
Its square & 3 & 59 & 57 & 31 & 58 & 1 & 48 & 15 & 17 & 18\\
We took it from the square of the diameter; there remained the square of the chord of three times that arc & 0 & 0 & 2 & 28 & 1 & 58 & 11 & 44 & 42 & 42\\
So the chord of three times that arc is & 0 & 0 & 1 & 34 & 14 & 39 & 7 & 59 & 49 & 35\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{Second operation, testing what we said is the chord of half a part}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{51.43mm}>{\raggedleft\arraybackslash}p{8.74mm}>{\raggedleft\arraybackslash}p{8.74mm}>{\raggedleft\arraybackslash}p{7.37mm}>{\raggedleft\arraybackslash}p{6.75mm}>{\raggedleft\arraybackslash}p{5.68mm}>{\raggedleft\arraybackslash}p{6.55mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{12.32mm}}{\toprule \TabHead{Explanation of the operation} & \TabHead{raised twice} & \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths}\\[2pt]\midrule
When the chord of an arc is & 0 & 0 & 0 & 31 & 24 & 56 & 58 & 35 & 58 & 41 & 17\\
its square is & 0 & 0 & 0 & 16 & 26 & 57 & 15 & 2 & 9 & 46 & \\
We took it from the square of the diameter; there remained the square of the chord of its supplement & 3 & 59 & 59 & 43 & 33 & 2 & 44 & 57 & 50 & 14 & \\
The chord of its supplement & 0 & 1 & 59 & 59 & 55 & 53 & 15 & 37 & 0 & 47 & 26\\
We took the square of the chord of that arc from the square of the chord of its supplement; there remained the product of the diameter and the chord of the supplement of twice that arc & 3 & 59 & 59 & 27 & 6 & 5 & 29 & 55 & 40 & 28 & \\
We divided it by the diameter; there came out the chord of the supplement of twice that arc & 0 & 1 & 59 & 59 & 43 & 33 & 2 & 44 & 57 & 50 & 14\\
Its square & 3 & 59 & 58 & 54 & 12 & 15 & 30 & 25 & 59 & 27 & \\
We took it from the square of the diameter; there remained the square of the chord of twice that arc & 0 & 0 & 1 & 5 & 47 & 44 & 29 & 34 & 0 & 33 & \\
We took its root; the chord of twice that arc resulted & 0 & 0 & 1 & 2 & 49 & 51 & 48 & 0 & 25 & 27 & 15\\
The product of the chord of that arc and the chord of twice it & 0 & 0 & 0 & 32 & 53 & 53 & 22 & 25 & 38 & 44 & 35 [43]\\
The product of the chord of the supplement of the one and that of the supplement of the other & 3 & 59 & 59 & 18 & 52 & 37 & 51 & 35 & 56 & 7 & 31 [45]\\
The difference between the two & 3 & 59 & 58 & 45 & 58 & 44 & 29 & 10 & 17 & 22 & 56\\
We divided it by the diameter; there came out the chord of the supplement of three times that arc & 0 & 1 & 59 & 59 & 22 & 59 & 22 & 14 & 35 & 8 & 41\\
Its square & 3 & 59 & 57 & 31 & 57 & 51 & 48 & 7 & 9 & 7 & \\
We took it from the square of the diameter; there remained the square of the chord of three times that arc & 0 & 0 & 2 & 28 & 2 & 8 & 11 & 52 & 50 & 53 & \\
So the chord of three times that arc is & 0 & 0 & 1 & 34 & 14 & 42 & 19 & 1 & 57 & 12 & \\
\bottomrule}{}\hss}
\Pr{}{}{From the chord that Abū al-Wafāʾ reckoned to be the chord of half a part we found the chord of three times its arc. It is 1;34,14,39,07,59, as it stands at the end of the first table. This is less than the chord of a part and a half that we found in the table before, 1;34,14,42,19,01, by 3 thirds, 11 fourths, and a fraction. So one knows that his chord is less than the chord of half a part by about a third of this difference, and the circumference that he got from it is not right. And since what came out at the end of the table of the second operation agrees exactly with the chord of a part and a half, one knows that what we gave as the chord of half a part is right. It stands at the beginning of the table of the second operation.}
\par\needspace{283pt}
\Pr{\AtKey{eP36}\Mk{mP36}{191}{195}{0}{0}}{\hyperlink{oP36}{\color{Ochre}36}}{The test of the chord of two parts:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\ENset}{9.8}{12.8}{8.6}{1.4mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{53.35mm}>{\raggedleft\arraybackslash}p{8.74mm}>{\raggedleft\arraybackslash}p{8.74mm}>{\raggedleft\arraybackslash}p{7.37mm}>{\raggedleft\arraybackslash}p{6.75mm}>{\raggedleft\arraybackslash}p{5.68mm}>{\raggedleft\arraybackslash}p{6.55mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{6.40mm}>{\raggedleft\arraybackslash}p{10.40mm}}{\toprule  & \TabHead{raised twice} & \TabHead{raised once} & \TabHead{parts} & \TabHead{min.} & \TabHead{sec.} & \TabHead{3rds} & \TabHead{4ths} & \TabHead{5ths} & \TabHead{6ths} & \TabHead{7ths} & \TabHead{8ths}\\[2pt]\midrule
What stands in the seventh line of the second operation is the square of the chord of the supplement of one part, namely & 3 & 59 & 58 & 54 & 12 & 15 & 30 & 25 & 59 & 27 & \\
When we take the diameter from it, lowered by one place, there remains the chord of the supplement of the two parts & 0 & 1 & 59 & 58 & 54 & 12 & 15 & 30 & 25 & 59 & 27\\
Then its square is & 3 & 59 & 55 & 36 & 50 & 14 & 10 & 48 & 21 & 7 & 51 [0]\\
When we take it from the square of the diameter, there remains the square of the chord of the two parts & 0 & 0 & 4 & 23 & 9 & 45 & 49 & 11 & 38 & 52 & 9\\
Then its root, which is the chord of the two parts more correctly, is thus & 0 & 0 & 2 & 5 & 39 & 26 & 22 & 29 & 28 & 32 & 25\\
\bottomrule}{}\hss}
\Pr{}{}{Since Abū al-Rayḥān, in finding the perimeter of the polygon, calculated this chord as 2;05,39,43,36, one knows that he made a mistake in it. It is 17 thirds and 14 fourths more than it ought to be, although he has the sine of one part, which is half the chord of two parts, right in the table.}
\Pr{}{}{This is the last of what we wanted to say. Praise be to God, Lord of the worlds; the good end belongs to those who fear God. Written by its author, the least of the servants of God the Exalted, Jamshīd ibn Masʿūd ibn Maḥmūd ibn Muḥammad, the physician from Kāshān, called Ghiyāth (may God make his circumstances good), in the middle third of the revered month of Shaʿbān of the year 827 of the Hijra [July 1424].}

\WideText
\Ptitle{notes}{Notes}{AFTER THE TEXT}{Notes}{}{}
\Full{All numbers of the book were calculated again. Formulas in today’s notation are ours; $R$ is the radius. A click on the number of a page leads back to the passage.}
\NtHead{s0}{Passages 1–3}{What was known and what is wanted}
\Nt{1}{eP01}{1: ratio of the diameter to the circumference}{The praise of God and of the Prophet is spoken in the words of the book itself: ratio, diameter, circumference, center, circle. The word for the regions, \emph{aqṭār}, is also the plural of “diameter.” Writers of the time liked to let the subject be heard in the first lines.}
\Nt{2}{eP01}{1: Jamshīd ibn Masʿūd ibn Maḥmūd}{The author, whom we call al-Kāshī after his town Kāshān. He calls himself a physician here and at the end of the book. \emph{Ghiyāth} is short for his title Ghiyāth al-Dīn. He died in Samarkand on 22 June 1429, five years after he had finished this book.}
\Nt{3}{eP01}{1: by less than a seventh of the diameter}{In his \emph{Measurement of the Circle} Archimedes proves a pair of bounds: $3+\tfrac{10}{71}<\pi<3+\tfrac{1}{7}$, in decimals $3.14085<\pi<3.14286$. The proof itself is described at the end of this passage.}
\Nt{4}{eP01}{1: one part in 497}{$\tfrac17-\tfrac{10}{71}=\tfrac{71-70}{7\cdot 71}=\tfrac{1}{497}$. So the two bounds of Archimedes lie one unit apart when the diameter has 497 units.}
\Nt{5}{eP01}{1: 497 cubits, or rods, or farsakhs}{Three measures of length. A rod has 6 cubits and a farsakh 12,000. In the third section al-Kāshī goes down from the farsakh to the breadth of a horsehair, and the numbers there show how he counts.}
\Nt{6}{eP01}{1: unknown within five farsakhs}{Al-Kāshī takes the circumference of the Earth as 8,000 farsakhs. The diameter is then about 2,546 farsakhs, and $2546/497\approx 5.1$.}
\Nt{7}{eP01}{1: the belt of the sphere of the zodiac}{The great circle in the sky along which the Sun moves through the twelve signs. He gives no size here. With the radius of the sphere of the fixed stars that he quotes in the tenth section the uncertainty would be about 718,000 farsakhs, and so indeed “much more.”}
\Nt{8}{eP01}{1: much more than a hundred thousand farsakhs}{The word “much” stands in the margin of the old manuscript in Mashhad, like many short additions, most of them signed \emph{ṣaḥḥa}, “correct.” In the manuscript in Istanbul nearly all of them stand in the text itself. They are therefore taken to be additions of al-Kāshī himself. In this book they stand in their places without a mark; the list of readings names them.}
\Nt{9}{eP01}{1: a polygon with ninety-six sides in the circle}{A triangle whose sides are doubled in number five times: $96=3\cdot 2^5$. Al-Kāshī goes the same road, but he doubles 28 times. He passes the polygon of Archimedes at his fifth operation.}
\Nt{10}{eP01}{1: the first proposition of the first book of his treatise}{The treatise is \emph{On the Sphere and the Cylinder}. That the inscribed polygon is shorter than the circle is plain, since a chord is shorter than its arc. That the circumscribed one is longer has to be proved, and for this he refers to Archimedes.}
\Nt{11}{eP02}{2: Abū al-Wafāʾ al-Būzjānī}{An astronomer and mathematician, 940–998. The value that al-Kāshī criticizes here is tested step by step at the end of the book.}
\Nt{12}{eP02}{2: the chord of half a part}{The circle is divided into 360 parts, our degrees. The chord of an arc is the straight line between its ends. With the diameter 120 we write $\mathrm{crd}\,\alpha = 120\sin(\alpha/2)$. A chord is therefore twice the sine of half the arc.}
\Nt{13}{eP02}{2: the parts of which the diameter has 120}{The old measure of the astronomers: the radius is 60 units, so that it is written as a one in the place of the sixties. To multiply or divide by the radius one only moves the number by one place.}
\Nt{14}{eP02}{2: multiplied it by 720}{Half a degree is the arc of one side of a regular polygon with 720 sides, and $720\times 0;31,24,55,54,55 = 376;59,10,59$ exactly.}
\Nt{15}{eP02}{2: 59 minutes, 10 seconds, 59 thirds}{Fractions are counted in sixtieths, sixtieths of sixtieths, and so on, called minutes, seconds, thirds, fourths. We write $376;59,10,59$ for $376+\tfrac{59}{60}+\tfrac{10}{60^2}+\tfrac{59}{60^3}$. The semicolon divides the whole number from the fraction.}
\Nt{16}{eP02}{2: comes close to a thousand cubits}{$0;00,12,55,12$ out of a circumference of about 377 is one part in 105,000. The circumference of the Earth has $8000\times 12000$ cubits, and this part of it is about 914 cubits. Calculated from the chord of Abū al-Wafāʾ, the last number of the outer bound is 8 and not 12 fourths.}
\Nt{17}{eP02}{2: The right value is 0;31,24,56,58,36}{Calculated today: $120\sin 15' = 0;31,24,56,58,35,58,41,\ldots$, so his value is rightly rounded. The error of Abū al-Wafāʾ makes both polygons too small. The true circumference, $376;59,28,01,\ldots$, lies outside his two bounds, above the larger one.}
\Nt{18}{eP02}{2: Abū al-Rayḥān al-Bīrūnī}{The author of the \emph{Canon of Masʿūd}, a great handbook of astronomy, written about 1030.}
\Nt{19}{eP02}{2: 6,16;59,10,48,00}{Whole numbers, too, are written in sixties: $6,16 = 6\cdot 60+16 = 376$. The number is 180 times his chord $2;05,39,43,36$, and its last place is empty. From the same chord the outer polygon would come out as $6,17;02,37,33$, not $6,17;01,58,19,06$.}
\Nt{20}{eP02}{2: took half their sum}{Half the sum, divided by 120, gives $\pi\approx 3.141747$. The true value is $3.141593$, so he has three decimals and is close in the fourth.}
\Nt{21}{eP02}{2: makes nearly a farsakh}{The two perimeters differ by $0;02,47,31,06$ out of about 377. On the circumference of the Earth, with its 8,000 farsakhs, this is 0.99 farsakh.}
\Nt{22}{eP02}{2: made the mistake in doubling it}{The sine of one degree is half the chord of two degrees. Twice $1;02,49,43$ is $2;05,39,26$, and not $2;05,39,43,36$. In the last table of the book al-Kāshī calculates the chord anew and finds $2;05,39,26,22,\ldots$}
\Nt{23}{eP03}{3: does not come to one hair}{This is a demand on the relative error. The circle he has in mind is $600000\times 8000$ farsakhs long, and a farsakh has 10,368,000 hair breadths. One hair in it is one part in $5\cdot 10^{16}$. Whoever fulfills the demand knows $\pi$ to 16 decimals.}
\Nt{24}{eP03}{3: six hundred thousand times the diameter of the Earth}{A circle greater than the visible world. For the sphere of the fixed stars al-Kāshī quotes, in the tenth section, a diameter of 140,147 Earth diameters. The circle of this demand is more than four times as wide.}
\Nt{25}{eP03}{3: The Treatise on the Circumference}{\emph{Al-Risāla al-muḥīṭiyya}, from \emph{muḥīṭ}, “that which goes around,” the word for the circumference in the whole book.}
\NtHead{s1}{Passage 4}{From one chord to the next}
\Nt{26}{eP04}{4}{The theorem of the whole book. If an arc $\alpha$ has the chord $c$, then the arc that is greater by half of what is missing to $180^\circ$ has the chord $c'$ with $c'^2=R\,(2R+c)$. It is our $2\cos^2\tfrac{\theta}{2}=1+\cos\theta$, when we put $c=2R\cos\theta$.}
\Nt{27}{eP04}{4: half its supplement to the semicircle}{The supplement is what is missing to the half circle. It is this rest that matters: it is halved each time, and its chord is the side of the polygon. Al-Kāshī does not follow the small chord itself but the large one opposite to it. So each doubling costs one addition and one square root.}
\Nt{28}{eP04}{4: we draw on the line \emph{AB} the semicircle}{The points are named in the old order of the Arabic letters, which is also that of the Greek ones: \emph{A}, \emph{B}, \emph{G}, \emph{D}, \emph{E}, \emph{Z}, \emph{H}, \emph{T}, I, \emph{K}, \emph{L}. The center is \emph{E}, the middle of the chord \emph{AG} is \emph{H}, and \emph{Z} is the foot of the perpendicular from \emph{D}.}
\Nt{29}{eP04}{4: Proposition 30 of Book III of the}{In our count it is Proposition 31: the angle in a half circle is a right angle. The Arabic versions of Euclid number some books a little differently.}
\Nt{30}{eP04}{4: the diameter \emph{AB} is to \emph{AD} as \emph{AD} to \emph{AZ}}{From the similar triangles follows $AB:AD=AD:AZ$, hence $AD^2=AB\cdot AZ$. It remains to express $AZ$ by the known chord $AG$.}
\Nt{31}{eP04}{4: Proposition 19 of Book VII}{If $a:b=c:d$, then $ad=bc$. Euclid proves it there for numbers. Al-Kāshī uses it for lines without a further word, since for him the lines are numbers with which he wants to calculate.}
\Nt{32}{eP04}{4: the side \emph{EZ} is equal to the side \emph{AH}}{This is the heart of the proof. The known chord now lies, halved, on the diameter. It gives $AZ=R+\tfrac12 AG$, and therefore $AD^2=2R\,(R+\tfrac12 AG)=R\,(2R+AG)$.}
\Nt{33}{eP04}{4: raise the sum by one place}{In a number written in sixties every digit moves one place to the left, and the number is multiplied by 60, the radius. For the arc of 60 degrees: $60+120=3,00$, moved up $3,00,00=10800$, and the root, $103;55,22,58,\ldots$, is the chord of 120 degrees.}
\NtHead{s2}{Passage 5}{The polygon inside the circle and the one around it}
\Nt{34}{eP05}{5: we let \emph{AG} be a sixth of the circumference}{The beginning is the hexagon, whose side is equal to the radius. The arcs from \emph{A} are 60, 120, 150, 165 degrees and so on. What is missing to 180 degrees is 120, 60, 30, 15, and these are the arcs of the sides of the polygons with 3, 6, 12, 24 sides.}
\Nt{35}{eP05}{5: We take the square of \emph{AH}}{$s^2=(2R)^2-c^2$, where $c$ is the large chord and $s$ the side of the polygon. This has to be done only once, at the end.}
\Nt{36}{eP05}{5: the Figure of the Bride}{The Arabic name for the theorem of Pythagoras, the forty-seventh proposition of the first book of Euclid.}
\Nt{37}{eP05}{5: the excess of the consequent over the antecedent}{From $a:b=c:d$ follows $a:(b-a)=c:(d-c)$. Here the ratio \emph{EI} to \emph{ET}, which is that of \emph{BH} to \emph{KL}, becomes the ratio \emph{EI} to \emph{IT}, which is that of \emph{BH} to \emph{KL} less \emph{BH}. On the right side stands what he needs, the difference between the sides of the two polygons.}
\Nt{38}{eP05}{5: The same ratio holds}{All sides are equal, so what holds for one holds for their sum. If $P$ is the perimeter of the inner polygon, $Q$ that of the outer one, and $a=EI$ the distance of a side from the center, then $P:(Q-P)=a:(R-a)$.}
\Nt{39}{eP05}{5: \emph{EI} is half of \emph{AH}}{The distance of the side from the center is half the chord that he has followed all the time, $a=c/2$. The outer polygon therefore costs no further root, only one multiplication and one division.}
\NtHead{s3}{Passages 6–8}{How many sides?}
\Nt{40}{eP06}{6: Into how many sides we divide}{Before he calculates, al-Kāshī settles how far he has to go. He turns the hair breadth into a fraction of the circumference, finds from it the number of sides, and from the number of sides the number of places for the roots.}
\Nt{41}{eP06}{6: six hundred thousand times that of the Earth}{$600000/360=1666\tfrac23$. Every further line is the sixtieth part of the line before, turned into a smaller measure as soon as the number becomes small. A minute and a second are units of the first and the second place after the degree, and so it goes on to the eighth.}
\Nt{42}{eP06}{6: This is when}{In the line for the seventh he makes a finger breadth and a third equal to 48 hairs. A finger is six grains of barley side by side, a grain is as wide as six hairs, so a finger has 36 hairs. A cubit has 24 fingers. Exactly the seventh is 1.37 fingers or 49.4 hairs. He goes on with the rounded number 48.}
\Nt{43}{eP06}{6: the circumference is 360}{For the eighth he takes $48/60=4/5$ of a hair. Calculated without rounding it is 0.82 of a hair, a little more and not less. It does no harm, since in the measure that he really uses, with the diameter 120, the eighth is only 0.79 of a hair.}
\Nt{44}{eP06}{6: When it is 366}{A slip for 376 and a fraction, which both manuscripts have. If the diameter is 120, the circumference is $120\pi=376.99\ldots$ In the introduction he gives the number correctly. The greater the number of units, the smaller each unit, and this is his argument here.}
\Nt{45}{eP06}{6: does not reach one unit of the eighth place}{The demand in its final form: $Q-P<60^{-8}$, where $P$ and $Q$ are the perimeters of the inner and the outer polygon and the diameter is 120. The circle lies between them, so its error is smaller still.}
\Nt{46}{eP07}{7: less than a sixth, by less than a third of a seventh}{$\dfrac{R}{C}=\dfrac1{2\pi}=0.15915\ldots$, and $\tfrac16\,(1-\tfrac1{21})=0.15873\ldots$ To know this one needs only the bound $3\tfrac17$ of Archimedes, so the argument is not circular.}
\Nt{47}{eP07}{7: the sagitta of the arc of each side}{\emph{Sagitta}, “arrow,” is the height of the arc above its chord, $h=R-a$. By the second section $\dfrac{Q-P}{P}=\dfrac{h}{R-h}$.}
\Nt{48}{eP07}{7: 8 units of the ninth place}{From $Q-P<60^{-8}$ follows $h<\dfrac{60}{2\pi}\cdot 60^{-8}$, which is 9.55 units of the ninth place. By “one” he means the radius, which is written as a one in the place of the sixties. He takes 8 to be on the safe side.}
\Nt{49}{eP07}{7: less than 16 units of the ninth place}{The large chord is $c=2a=2(R-h)$, so $2R-c=2h$, twice eight. He turns to the large chord because this is the one that his operations will give him.}
\Nt{50}{eP07}{7: about four times that, raised by one place}{$(2R)^2-c^2=(2R-c)(2R+c)\approx 4R\,(2R-c)$. With $4R=240=4\cdot 60$ and $2R-c=16\cdot 60^{-9}$ this is $64\cdot 60^{-8}$, that is, 1 unit of the seventh place and 4 of the eighth.}
\Nt{51}{eP07}{7: does not exceed 7 units of the fourth place}{The root of $64\cdot 60^{-8}$ is $8\cdot 60^{-4}$. The side is therefore smaller than 8 units of the fourth place, and we understand him to name the last whole number below it. The side that he finds in the end is a little more than 6.}
\Nt{52}{eP07}{7: we halve a third of the circumference twenty-eight times}{The number is just large enough. After 27 halvings the sagitta is still 18.4 units of the ninth place, and the two perimeters differ by almost two units of the eighth. After 28 the sagitta is 4.6 and the difference 29 units of the ninth place, less than half a unit of the eighth.}
\Nt{53}{eP08}{8: beginning with the triangle}{The last line has $1\cdot 60^5+2\cdot 60^4+8\cdot 60^3+16\cdot 60^2+12\cdot 60+48=805{,}306{,}368=3\cdot 2^{28}$ sides. The numbers are doubled in sixties from line to line, and all 29 lines are right.}
\Nt{54}{eP08}{8: a third of the circumference is halved}{Line $k$ of the table belongs to the polygon with $3\cdot 2^k$ sides, whose arcs are $120^\circ/2^k$. The $k$-th operation of the fourth section gives the chord of what is left of the half circle when one such arc is taken away.}
\Nt{55}{eP08}{8: is halved, one time after another}{The last arc is exact and not broken off: $120\cdot 60^{13}$ is divisible by $2^{28}$, while $120\cdot 60^{12}$ is not. The fraction therefore ends just at the thirteenth place.}
\NtHead{s4}{Passage 9}{How many places?}
\Nt{56}{eP09}{9: does not exceed the arc by as much}{The number of the chord divided by the number of the arc is at most $\tfrac{120\pi}{360}=\tfrac{\pi}{3}=1.0472$, and $1+\tfrac1{21}=1.0476$. The arc is $5;47,\ldots$ units of the fourth place, so the chord is at most 6;05, which is less than 7.}
\Nt{57}{eP09}{9: the number of its sides is 800,335,168}{A slip: the number is $3\cdot 2^{28}=805{,}306{,}368$. It is right in the sixties that follow, and with these he calculates. The wrong number, which both manuscripts have, comes back in the sixth section but is never used. How he came to it we do not know.}
\Nt{58}{eP09}{9: does not come to one unit of the thirteenth place}{The error of one side is multiplied by the number of sides, somewhat more than $60^5$. To keep the perimeter right to $60^{-8}$, the side must be right to about $60^{-13}$. In the fifth section he takes one place more for safety.}
\Nt{59}{eP09}{9: less than 7 of the seventeenth place}{If the side $s$ has an error $\delta$, its square has the error $2s\delta$. With $s<7\cdot 60^{-4}$ and $\delta<60^{-13}$ this is of the order of $60^{-17}$. He leaves out the factor 2; the extra place that he takes covers it.}
\Nt{60}{eP09}{9: back to the beginning of the work}{He asks for the same accuracy at every step. That is more than needed: an error in one root is divided by about four in the next, because $c'^2=60(120+c)$ gives $dc'=\tfrac{30}{c'}\,dc$. In our trial ten sexagesimal places at the beginning, and one more at every third step, gave the same perimeter.}
\Nt{61}{eP09}{9: to the eighteenth place}{The places are needed at the end. The large chord $c$ of the last polygon differs from 120 only in the ninth place. When $c^2$ is subtracted from $120^2$, the first ten digits cancel, and only the later ones are left for the side.}
\NtHead{s5}{Passage 10}{The plan of the 28 operations}
\Nt{62}{eP10}{10: took its root}{In formulas: $c_0=60$, and $c_k=\sqrt{60\,(120+c_{k-1})}$ for $k=1,\ldots,28$. Today we would write $c_k=120\cos\dfrac{180^\circ}{3\cdot 2^k}$. All 28 roots in the manuscript are right to the last place.}
\Nt{63}{eP10}{10: the balance of the operation}{The casting out of nines, for sixties. Since 60 leaves the remainder 1 when divided by 59, a number leaves the same remainder as the sum of its digits. Of a root, its square, and the remainder of the extraction one compares these small numbers and finds most slips at once.}
\Nt{64}{eP10}{10: multiplied the root that came out by itself}{The second test, slower but complete: the square of the root, together with what was left over in the extraction, must be the number with which he began, digit by digit. He does it two or three times before he goes on.}
\Nt{65}{eP10}{10: creep into what comes after}{Each root is made from the one before. A single wrong digit in the third operation would spoil all the 25 after it.}
\Nt{66}{eP10}{10: we did not use those that are not needed}{Products that fall below the eighteenth place are not written down, since they cannot change what is kept.}
\Nt{67}{eP10}{10: the things that we have found ourselves}{He claims as his own the layout of the tables in which the digits of the root and of the square stand, not the extraction of roots as such.}
\Nt{68}{eP10}{10: a model}{\emph{Dustūr}, a model that one can follow. He publishes the whole calculation and not only the result, so that everyone can repeat it.}
\NtHead{s6}{Passages 11–15}{The 28 square roots}
\Nt{69}{eP11}{11}{The first of 28 tables of the same kind, each filling a page of the manuscript. The first line is the root, one digit over every second place, and under it stands the number whose root is sought. The upper half finds the root, the lower half squares it again as a test. The chord that comes out here is that of 120 degrees; its supplement, 60 degrees, belongs to the hexagon.}
\Nt{70}{eP11}{11: The first operation}{The number whose root is to be found is $60\,(120+60)=10800$, in sixties 3,0,0. It is the first step of the scheme $c_k^2=60\,(120+c_{k-1})$.}
\Nt{71}{eP11}{11: the chord of a third of the circumference}{If $a$ is the part of the root already found, the next digit $d$ is the largest for which $(2a+d)\,d$ can still be taken from what is left. The lines go by twos: what is left, and what is taken away. The numbers $2a+d$ themselves climb up from below at the right: 1; then 2,43; then 3,26,55; and so on.}
\Nt{72}{eP11}{11: the chord of the supplement of the sixth}{After eleven digits the rest goes on in the left half of the page. The twelfth is found in the same way, the other eight by division. Write the root as $a+\delta$. Then $\delta=\dfrac{M-a^2}{2a}-\dfrac{\delta^2}{2a}$, and the last term is too small to be felt. So one long division by $2a$ gives all the digits that are missing.}
\Nt{73}{eP11}{11: the balance}{The figures of this column are what is left when 59 is taken from the sum of the digits as often as possible. Beside the line 3,20,55,3,28,4 stands 54, because $3+20+55+3+28+4=113$ and $113-59=54$. The same must come out from the digit and the doubled root whose product the line is.}
\Nt{74}{eP11}{11: degree}{The triangle holds all products of two different digits of the root. Added up they must be taken twice, and so their sum is written twice. The squares of the single digits follow, then what was left over in the extraction. The last line is the total, and it is the number with which he began.}
\Nt{75}{eP11}{11: eighteenth}{The small figures at the foot are those that are carried to the next column when the triangle is added. In the column of the seconds stand 0, 58, 41, 46, and 20; with 2 carried over they make $167=2\cdot 60+47$. So 47 is written in the sum and 2 at the foot. He writes these figures in the Indian way, as nowhere else in the tables.}
\Nt{76}{eP12}{12: The second operation}{One can see how little work lies between two operations. 120 is added to the last root, which only changes its first digits, and everything moves up one place: $1,43;55,22,\ldots$ becomes $3,43,55;22,\ldots$}
\Nt{77}{eP12}{12: From it comes}{The division gives 45;34, rounded up to 46. In the seventh section he counts back what this rounding and the one before it do together.}
\Nt{78}{eP12}{12: half a sixth of the circumference}{The chord found is that of 150 degrees. What is missing to 180 degrees is 30 degrees, a twelfth of the circle, and so the polygon with twelve sides belongs to it.}
\Nt{79}{eP13}{13}{Eight operations of the same form, for the polygons with 24, 48, 96, 192, 384, 768, 1,536, and 3,072 sides. Each has a page of its own. The printed edition of 1953 has only the first two of the 28 tables; the others are taken here from the manuscript in Mashhad.}
\Nt{80}{eP13}{13: one part in 96}{The polygon with 96 sides, at which Archimedes stopped. From this root one would find $3.14103<\pi<3.14271$, a little sharper than the bounds of Archimedes, who had to round his roots to simple fractions.}
\Nt{81}{eP13}{13: The sixth operation}{The column of the balance is empty in this table and in all tables from the twentieth on. In the nineteenth it has only a few figures. In the others the first lines and the last ones have none, since a glance is enough to check them.}
\Nt{82}{eP13}{13: one part in 192}{The root begins with 1,59;59, so its distance from 120 is now less than a sixtieth. It becomes about four times smaller with every operation, since $120-c$ is nearly $\tfrac{s^2}{240}$ and the side $s$ is halved each time.}
\Nt{83}{eP13}{13: The seventh operation}{Up to here the right half of the page ends with the eleventh digit. Now the rest begins further down, room is left over, and he goes on dividing there: for two more digits here, and for one more after every third operation. From the twenty-first on the left half is not needed at all.}
\Nt{84}{eP13}{13: The ninth operation}{From here on he saves work in the triangle. Each 59 after the second digit is multiplied by the whole row of digits that follow it, in one stroke. The figures of this product go down aslant from line to line, each under its own place.}
\Nt{85}{eP13}{13: The tenth operation}{Here and in seven later tables one or two of the last products are wrong by 7 to 42 units of the twentieth place. The right figures stand beside them in brackets. All 28 roots are nevertheless right, since these units lie far below what decides about the last digit.}
\Nt{86}{eP14}{14}{With every third operation one more 59 stands at the head of the root, because three steps divide the distance from 120 by about $4^3=64$. From the seventh operation on al-Kāshī can write down these digits without calculating, and the pages become easier and easier to fill.}
\Nt{87}{eP14}{14: one part in 6,144}{In this chain a polygon with 6,144 sides is only the eleventh step. The number is $3\cdot 2^{11}$.}
\Nt{88}{eP15}{15}{In the last operation the root begins with nine times the digit 59, one for the units and eight for the first eight places of the fraction. From there it is only one subtraction to the square of the side of the polygon with 805,306,368 sides.}
\Nt{89}{eP15}{15: The twentieth operation}{The digit 59 now stands six times in the root. In this one table he has added up the products of these 59s with one another beforehand. They fill a single line of the triangle: 1,0,59,0,59,0,57 and so on.}
\Nt{90}{eP15}{15: The twenty-first operation}{The divisor is twice the root, 3,59,59, and so on, nearly 4,0. For the last digits only the first figures of the rest count, and so he divides by 4 alone. In the later tables he also leaves out the figures in the middle of a line when they do not change.}
\Nt{91}{eP15}{15: The twenty-eighth operation}{Of the twenty digits the first ten have become zeros, and ten are left: 36,48,31,09,56,45,28,40,21,17. This loss was foreseen in the third section. It is the reason why the roots had to be carried to the eighteenth place.}
\Nt{92}{eP15}{15: one part in 1,02,08,16,12,48}{At the foot of the last table the square of the root is taken from the square of the diameter. No squaring is needed for this. The square is known as the number from which the root was drawn: $c_{28}^2=60\,(120+c_{27})$. Therefore $s^2=120^2-c_{28}^2=60\,(120-c_{27})$.}
\NtHead{s7}{Passage 16}{The side of the last polygon}
\Nt{93}{eP16}{16: one side of the polygon in the circle}{One more root, and the side is found: a little more than six units of the fourth place. In the great circle of the third section, 600,000 times as wide as the Earth, even this side would be six farsakhs long. Its middle would lie only about a sixteenth of a hair breadth inside the circle.}
\Nt{94}{eP16}{16: The square found in the twenty-eighth operation}{The exact quotient for the last digit is 24;57, rounded up to 25. A better value is 24;08, as al-Kāshī himself shows in the seventh section.}
\Nt{95}{eP16}{16: was this}{The square has ten digits that count, and its root can hardly be known to more. He takes eleven; the last is the one that he corrects later.}
\NtHead{s8}{Passages 17–20}{The two perimeters and the circle between them}
\Nt{96}{eP17}{17: each of which has 800,335,168}{The same slip as in the third section. The table below multiplies by the right number, $1,02,08,16,12,48=805{,}306{,}368$.}
\Nt{97}{eP17}{17: We multiplied the root}{The six digits of the number of sides stand at the left. For 1 and 2 the finished products are written. For 8, 16, 12, and 48 every product fills two places, as $8\times 59=7,52$. Neighboring products would get in each other’s way, and so they stand by turns in an upper and a lower line. Then the columns are added.}
\Nt{98}{eP17}{17: the perimeter of the polygon in the circle, in the parts}{The full product ends in 49,46;28. The 28 sixtieths are dropped. So $P=6,16;59,28,01,34,51,46,14,49,46$, in decimals $376.991118430775\ldots$}
\Nt{99}{eP17}{17: half the root that came out in the twenty-eighth operation}{The distance of the sides from the center, $a=c_{28}/2$. With this and with $R-a=h$, the sagitta, he can go over to the outer polygon by the ratio of the second section.}
\Nt{100}{eP17}{17: which is this}{The second line of the table is the sagitta, $h=60-a$: 4 units and 36 sixtieths of the ninth place. In the third section he had asked for no more than 8.}
\Nt{101}{eP18}{18: four numbers in proportion}{$P:x=a:h$, where $x=Q-P$ is sought. Since $a$ is almost 60, $x=\dfrac{377\times 4;36}{60}=28;54$ units of the ninth place, for which he writes 29. With a correction that begins only at the ninth place, one digit or two of every number are enough.}
\Nt{102}{eP18}{18: it is certainly less than 29}{If the same circle is divided into 360 parts and not into 377, each part is larger and the difference has fewer of them, by the ratio $360:377$. He needs this because in the third section he measured the hair with 360 parts.}
\Nt{103}{eP18}{18: two-fifths of the width of a hair}{A unit of the eighth place is less than four-fifths of a hair, and 29 units of the ninth are less than half of it, so the difference is less than two-fifths. Calculated without rounding it is 0.38 of a hair.}
\Nt{104}{eP18}{18: we add half the difference between the two polygons}{He takes the middle. We know that the circle does not lie in the middle but at one-third of the way: for a small angle $x=\pi/N$ the inner perimeter is $C\,(1-\tfrac{x^2}{6})$ and the outer $C\,(1+\tfrac{x^2}{3})$. The mean $\tfrac{2P+Q}{3}$, which was found in Europe only in the seventeenth century, would have given 34 decimals of $\pi$ from the same polygons, if enough places had been carried.}
\Nt{105}{eP18}{18: round up what stands in the ninth}{$49,46$ and $14$ more give $50,00$; $50,15$ less $15$ gives the same. So both perimeters lead to one number that ends with the eighth place. The true value would be $49,55;12$, so that he is off by not quite five units of the ninth place.}
\Nt{106}{eP19}{19: This differs from the truth}{$376;59,28,01,34,51,46,14,50 = 376.9911184307751891$, against the true $120\pi=376.9911184307751886$. The two agree to sixteen decimals but for a few units in the last.}
\Nt{107}{eP19}{19: less than a fifth of the width of a hair}{Half of the two-fifths, because he has taken the middle. In truth the result is still better: in the circle that is 600,000 times as wide as the Earth it errs by one-sixteenth of a hair breadth.}
\Nt{108}{eP19}{19: what we wanted to show}{For 172 years nobody is known to have come further. Ludolph van Ceulen published twenty decimals in Delft in 1596. He too calculated with polygons, by a somewhat longer way, and he knew nothing of al-Kāshī.}
\Nt{109}{eP19}{19: wa yaw naṭ kaḥ a lad nā mū}{The Arabic letters are also numbers. \emph{W} is 6, \emph{yw} 16, \emph{nṭ} 59, \emph{kḥ} 28, \emph{a} 1, \emph{ld} 34, \emph{nā} 51, \emph{mū} 46, then \emph{yd} 14 and \emph{n} 50. The \emph{f} before the last two is the word “then.” Read as a verse the letters mean nothing, but the meter, \emph{wāfir}, keeps them in order.}
\Nt{110}{eP19}{19: the circumference where the radius is 60}{The second half of the verse is plain Arabic and says what the number is. \emph{Sīn} is the name of the letter whose number is 60.}
\Nt{111}{eP19}{19: less than a quarter of one}{Half of 29 is 14½, and $14\tfrac12/60$ is a little less than a quarter. For $2\pi=6;16,59,28,01,34,51,46,14,50$ the real error is 0.08 of a unit of the last place: rounded to nine places the number is right.}
\Nt{112}{eP19}{19: only so that the chords should not differ}{With the radius 1 only the point would move. He keeps 60 because the tables of the astronomers, the \emph{zījes}, are made for it, and his chords can then be compared with theirs.}
\Nt{113}{eP20}{20}{The table spares every multiplication. Whatever digit stands in a radius, its product with $2\pi$ is found in one line. All 60 lines, 660 numbers, are right.}
\Nt{114}{eP20}{20: the radius being one}{Sixty times the first line is the first line moved by one place. The calculator has a test here: if he has added sixty times without a slip, the same digits come back.}
\NtHead{s9}{Passages 21–22}{What was neglected}
\Nt{115}{eP21}{21}{In every operation the last digit was rounded, and each error goes on into the next root. Al-Kāshī now follows all 28 errors one by one, with their signs. If $e_k$ is the true value less the written one, and $r_k$ what the $k$-th rounding adds, then $e_k=r_k+\tfrac{30}{c_k}\,e_{k-1}$, and $\tfrac{30}{c_k}$ is nearly $\tfrac14$.}
\Nt{116}{eP21}{21: less than this by 20 units}{The quotient was 56 and 40 sixtieths. He wrote 57, which is 20 sixtieths of a unit too much. In truth the division gives 56;42, and the error is only about 18. The slip is carried into the next line and then dies out.}
\Nt{117}{eP21}{21: the difference of the two squares}{If the last digit of a root $a$ grows by one unit $u$, the square grows by $(a+u)^2-a^2\approx 2au$. To divide the rest by this difference means to ask what part of a unit is still missing.}
\Nt{118}{eP21}{21: 45,28 came out}{The number under the second root was too large by 20 units of the eighteenth place, because the error of the first root had been multiplied by 60. Taken from the rest, this leaves 2,55,45, and the quotient is a little over 45;28. Since 46 was written, the true value is 32 sixtieths smaller.}
\Nt{119}{eP21}{21: in the sixteenth more by 9}{We find 23 instead of 9, and for the next operation 20 instead of his 16. Only the first is a slip: from 9 the 16 follows rightly. From the eighteenth operation on his numbers and ours agree again, because each step takes away three-quarters of an old error.}
\Nt{120}{eP21}{21: more by 10, but in the eighteenth place}{The square of the last root is $60\,(120+c_{27})$, and the root before it was too small by 10 units of the nineteenth place. Multiplied by 60 these are 10 units of the eighteenth.}
\Nt{121}{eP21}{21: less by 52 units of the fifteenth place}{The true side ends in 24;07,36 where he wrote 25, so it is smaller by 52 sixtieths of a unit. The largest part of this comes from the errors of the 28 roots; only 3 sixtieths come from rounding 24;57 up to 25.}
\Nt{122}{eP21}{21: less by 54 units of the tenth}{The error of the side times the number of sides: $0;52\times 1;02,08\approx 0;54$. The full product was 49,46;28 and the true one is 49,45;34. Measured from the written 46 the true value is thus only 26 sixtieths smaller.}
\Nt{123}{eP21}{21: what we add in rounding up is 15 units}{With the better numbers the inner perimeter ends in 49,45 and the outer in 50,14. The first needs 15 more, the second 14 less, to reach 50,00. The result of the sixth section stands unchanged.}
\Nt{124}{eP21}{21: so that it may be known}{He does not trust in the smallness of the errors but proves it. The result rests on two sides: the circle lies between two polygons, and the numbers of the polygons are wrong by less than one unit of the ninth place.}
\Nt{125}{eP22}{22}{We have calculated the 28 errors again with many more digits. In 23 lines his number is right to within one unit. The others are the first, second, and fourth, where he is two or three units off, and the sixteenth and seventeenth, where a slip of 14 units goes in.}
\Nt{126}{eP22}{22: neglected in the last places}{\emph{Zāʾid}, “more,” means that the true value is larger than the written one; \emph{nāqiṣ}, “less,” that it is smaller. The table repeats in short what the passage before it says in words. If a copyist slips in one of them, the other helps to correct it.}
\NtHead{s10}{Passages 23–24}{The circumference in decimal fractions}
\Nt{127}{eP23}{23: How to turn the circumference into Indian numerals}{The number is known in sixtieths. Now it is expressed in tenths, hundredths, and thousandths, with the Indian digits, which are ours in another shape. Fractions of this kind he explains in the next passage as something new.}
\Nt{128}{eP23}{23: ten thousand, the thousand five times repeated}{“Thousand repeated five times” is $1000^5=10^{15}$, and ten of these make $10^{16}$. He builds all large numbers by repeating the word thousand. In the head of the table the columns are named in the same way.}
\Nt{129}{eP23}{23: does not exceed one unit of the ninth place}{$60^9=10{,}077{,}696{,}000{,}000{,}000$, so that $10^{-16}=1.0078\cdot 60^{-9}$. Sixteen decimals are therefore just as fine as nine places in sixtieths: nothing is lost, and no digit is written that would mean nothing.}
\Nt{130}{eP23}{23: its product with each of the nine digits}{$2\pi = 6.28318530717958648\ldots$, so all sixteen decimals are right, the last one by rounding. For $\pi$ itself this is $3.14159265358979325$, where the true digits are $3.14159265358979324$}
\Nt{131}{eP23}{23: This is the table}{Above the first line each digit is also written as a word, zero, six, two, eight, and so on. A digit is easily miscopied, a word is not.}
\Nt{132}{eP24}{24: as minutes do}{He explains the new fractions by the old ones. In astronomy a degree is divided into 60 minutes, a minute into 60 seconds. Let the unit now be divided into ten “minutes,” each of these into ten “seconds,” and so on. Everything one knows about calculating with sixtieths then holds for tenths.}
\Nt{133}{eP24}{24: we call this place the tenths}{The names that he gives to the places: \emph{tenths}, \emph{second tenths}, \emph{third tenths}, for our $10^{-1}$, $10^{-2}$, $10^{-3}$. They follow the pattern of minutes, seconds, thirds. With place and name for every power of ten the decimal fraction is complete.}
\Nt{134}{eP24}{24: a simple denominator, which is one}{We understand this so: it is the unit itself that is divided, and each place takes its value from the place before it. One does not have to name a denominator any more.}
\Nt{135}{eP24}{24: among the things that we have found ourselves}{Al-Kāshī says that both the decimal fractions and the table of multiples are his invention. The book is of July 1424. Three years later he finished his great textbook, the \emph{Key to Arithmetic}.}
\Nt{136}{eP24}{24: wa-baḥjan ḥahaj ṣaz azun ṭah ḥawah}{The letters as digits: \emph{w} 6; \emph{b ḥ j a} 2, 8, 3, 1; \emph{ḥ h j} 8, 5, 3; \emph{ṣ z} 0, 7; \emph{a z} 1, 7; \emph{ṭ h} 9, 5; \emph{ḥ w h} 8, 6, 5. For zero he takes \emph{ṣ}, the first letter of \emph{ṣifr}, “zero,” though as a number it means 90. The meter is \emph{mutaqārib}.}
\Nt{137}{eP24}{24: the circumference for a diameter that is two}{With the radius 1 the diameter is 2, and the circumference is $2\pi$. So the verse tells the number and what it is the number of.}
\Nt{138}{eP24}{24: shash u du hasht u si yak}{Here the digits are simply the Persian number words: six, two, eight, three, one, eight, five, three, zero, seven, one, seven, nine, five, eight, six, five. For the second seven the verse says “of that”: another one like the seven just named. The meter is \emph{mujtathth}.}
\NtHead{s11}{Passages 25–28}{How to find the circumference from the radius}
\Nt{139}{eP25}{25}{If the radius is $r=\sum d_j\,b^j$ with the digits $d_j$ and the base $b=60$ or $10$, then $2\pi r=\sum (2\pi d_j)\,b^j$. The products $2\pi d_j$ stand in the table. One only has to copy them, each moved to its place, and add.}
\Nt{140}{eP25}{25: is one place above the highest place of the radius}{The product of a digit with $2\pi$ can be larger than 60, or than 10. The table therefore has a column more at the head, which often holds a zero. One must count this column even when it is empty.}
\Nt{141}{eP25}{25: from right to left}{Numbers in letters are written like Arabic words, the highest place at the right. The Indian digits are written from left to right, in Arabic too. So “downward” is to the left in one kind of number and to the right in the other.}
\Nt{142}{eP26}{26: whose diameter [radius]}{By the calculation it is the radius: the number is multiplied by $2\pi$. The word “half” has fallen out in both manuscripts.}
\Nt{143}{eP26}{26: in letter numerals}{The number in sixties: $3\cdot 60^3+0\cdot 60^2+47\cdot 60+24=650{,}844$, and the fraction, 7 minutes and 30 seconds, is an eighth.}
\Nt{144}{eP26}{26: in Indian numerals}{In decimals 4,089,374.24346\ldots{}, the same as in the next passage. The first line of the table is $3\times 2\pi$, the second is zero, the third $47\times 2\pi$, and so on, each one place further down.}
\Nt{145}{eP27}{27: The operation in Indian numerals}{The same product with the digits 6, 5, 0, 8, 4, 4, 1, 2, 5. Every line is a line of the table of the eighth section, moved by one place. This first table is broken off after the eleventh decimal.}
\Nt{146}{eP27}{27: Another way, also in Indian numerals}{Here one begins with the smallest place, and nothing is cut off. The lines run on to the last digit. The sum, 4,089,374.2434641541934543125, is the exact product of 650,844.125 and 6.2831853071795865.}
\Nt{147}{eP27}{27: two thousand, the thousand six times repeated}{The fraction has 19 decimals, so the denominator is $10^{19}$. Its first digit, 2, is $2\cdot 10^{18}$ of these parts; the next three, 434, are $434\cdot 10^{15}$. This is the old, laborious way to say what the new names say at once.}
\Nt{148}{eP27}{27: 3 [third tenths, 4] fourth tenths}{Some words are missing in both manuscripts. The digits are 2, 4, 3, 4, so it should be: 2 tenths, 4 second tenths, 3 third tenths, 4 fourth tenths.}
\Nt{149}{eP27}{27: the utmost exactness}{The precision of the multiplication, not of the circumference. Since $2\pi$ is rounded at the sixteenth decimal, the product is certain to ten decimals; the true value is 4,089,374.24346415417\ldots{}}
\Nt{150}{eP28}{28: not want to neglect one finger}{A farsakh has $12000\times 24=288000$ finger breadths. In sixtieths one finger is $\tfrac34\cdot 60^{-3}$, in tenths about $\tfrac13\cdot 10^{-5}$ of a farsakh. One place further than that is enough, and the rest may be left out.}
\Nt{151}{eP28}{28: its radius is 127}{The calculation is for the radius $127\tfrac12$. Between the lines the manuscript has “half,” so that the diameter becomes the radius, but “and a half” after the 127 is missing in the words. In the table the half is there, as the digit 5 of the tenths.}
\Nt{152}{eP28}{28: Eight hundred and one cubits and a tenth of a cubit}{With all digits it would be 801.106. Two decimals in every line are enough for a tenth of a cubit.}
\NtHead{s12}{Passages 29–30}{How to find the radius from the circumference}
\Nt{153}{eP29}{29: divide it by the ratio of the circumference}{The task turned around: $r=C/2\pi$. It is our long division. Instead of trying out digits one looks into the table for the largest multiple of $2\pi$ that can be taken away. Each step gives one digit of the radius.}
\Nt{154}{eP29}{29: the greatest number that is less than it}{Only the digits are compared, not the place where they stand. In the example of the next passage the circumference begins with 3,00,47. In the table one finds $28\times 2\pi=2,55;55,45,\ldots$ and $29\times 2\pi=3,02;12,\ldots$, so the first digit is 28.}
\Nt{155}{eP29}{29: we put a zero at the head}{Some lines of the table begin with an empty column. The number that is divided gets a zero in front, so that the columns stand under each other. It is a matter of order only and does not change the number.}
\Nt{156}{eP29}{29: a zero, or as many zeros as}{As in our long division: if the rest is too small for the next place, the quotient gets a zero there. The rows of zeros in the calculation only help the eye, as he says himself.}
\Nt{157}{eP29}{29: What comes out in the line of the quotient}{What is sought at first is the diameter, but $C/2\pi$ is the radius. In this whole section radius and diameter change places more than once; whoever wants the diameter has to double the result.}
\Nt{158}{eP30}{30: of a circle whose circumference}{The two calculations give the radius of a circle with this circumference: $650844.125/2\pi=103585.06$. The diameter is twice as much, 207,170.12 cubits.}
\Nt{159}{eP30}{30: took before as a diameter}{The number from the first example of this section. There it is called a diameter in the text and used as a radius.}
\Nt{160}{eP30}{30: We worked on it}{What is left at the end of the first table is 3,39, and 35 times $2\pi$ is 3,39;55, a little more. Calculated further the last digits of the quotient are 34,50, so that 35 is the nearest whole number of seconds. He writes “nearly” and leaves the line empty.}
\Nt{161}{eP30}{30: thus}{At the end of the second table the rest is 0.374 and six times $2\pi$ hundredths is 0.377, a little too much. He takes 6 all the same, since 5 would be further away: $103585.0597\ldots$ Of the 377 he writes only the 3.}
\NtHead{s13}{Passage 31}{How wrong the common rule is}
\Nt{162}{eP31}{31: three times the diameter and a seventh of it}{The upper bound of Archimedes, used everywhere as if it were the exact value: $\pi\approx\tfrac{22}{7}$.}
\Nt{163}{eP31}{31: we write this in letter numerals}{$6+\tfrac27$ in sixtieths has the period 17,08,34, because $60^3-1=215{,}999$ is divisible by 7. The difference from $2\pi$ is 0.00253.}
\Nt{164}{eP31}{31: about 9 cubits and a tenth of a cubit}{$3600\times 0;00,09,06,15=9;06,15$. The radius 3,600 is chosen so that the difference only has to be moved by two places.}
\Nt{165}{eP31}{31: The author of \emph{The Royal Present}}{Quṭb al-Dīn al-Shīrāzī, 1236–1311, whose handbook of astronomy \emph{al-Tuḥfa al-shāhiyya} is of 1285. “May his secret be hallowed” is a blessing on a revered man who has died.}
\Nt{166}{eP31}{31: 440,462 times the diameter of the Earth}{The diameter is $2\times 70{,}073\tfrac12=140{,}147=7\times 20{,}021$. Since it is divisible by 7, the rule $\tfrac{22}{7}$ gives a whole number: $22\times 20{,}021=440{,}462$.}
\Nt{167}{eP31}{31: about the radius of the Earth}{177.21 Earth diameters, divided by 360 degrees, are 0.49 of a diameter for each degree. The popular rule thus errs in the sky by half the width of the Earth at every degree.}
\Nt{168}{eP31}{31: by six and seventeen minutes}{$6;17=\tfrac{377}{60}$, so $\pi\approx\tfrac{377}{120}=3.14167$. This is the value of Ptolemy. Its error is 17 times smaller than that of $\tfrac{22}{7}$, and a calculator who works in sixtieths has less trouble.}
\NtHead{s14}{Passages 32–33}{The chords that prove the mistakes}
\Nt{169}{eP32}{32}{Here begins the proof that his predecessors were wrong. He needs a chord that he can trust, that of $1\tfrac12$ degrees. He gets it from the pentagon and the hexagon, whose sides can be constructed. This passage gives the side of the pentagon and, as a gift, a second chord.}
\Nt{170}{eP32}{32: \emph{EZ} equal to \emph{BE}}{With the radius $R$ we have $ED=\tfrac R2$ and $EB=\sqrt{R^2+\tfrac{R^2}{4}}=\tfrac{\sqrt5}{2}R$. So $DZ=\tfrac{\sqrt5-1}{2}R$, the side of the decagon, and $BZ=\sqrt{R^2+DZ^2}$, the side of the pentagon.}
\Nt{171}{eP32}{32: cut in extreme and mean ratio}{The golden section: the whole is to the larger part as the larger part to the smaller. When the larger part is the side of the hexagon, the smaller is the side of the decagon in the same circle.}
\Nt{172}{eP32}{32: Proposition 12 of Book XIII}{In our count these are the propositions 9 and 10 of the thirteenth book. The first joins hexagon and decagon by the golden section; the second says that the square on the side of the pentagon is the sum of the squares on those of the hexagon and the decagon.}
\Nt{173}{eP32}{32: And I say}{What follows is his own. $GZ=R+DZ=\tfrac{\sqrt5+1}{2}R$ is the chord of 108 degrees, which is the supplement of the 72 degrees of the pentagon. Otherwise he would have to find it by a subtraction and one more root.}
\Nt{174}{eP32}{32: twice the square of the radius, and twice}{With $d=DZ$: $GZ^2+BZ^2=(R+d)^2+(R^2+d^2)=2R^2+2d^2+2Rd$. Since $R^2=(R+d)\,d$, the last two terms are $2R^2$, and the sum is $(2R)^2$. By the theorem of Pythagoras $GZ$ then belongs to the supplement.}
\Nt{175}{eP33}{33: the chord of the difference of the two arcs}{$120\;\mathrm{crd}(\alpha-\beta)=\mathrm{crd}\,\alpha\;\mathrm{crd}(180^\circ-\beta)-\mathrm{crd}(180^\circ-\alpha)\;\mathrm{crd}\,\beta$. It is our formula $\sin(x-y)=\sin x\cos y-\cos x\sin y$, written for whole chords instead of half ones.}
\Nt{176}{eP33}{33: the chord of [the supplement of] their sum}{$\mathrm{crd}\,\alpha\;\mathrm{crd}\,\beta+120\;\mathrm{crd}(180^\circ-\alpha-\beta)=\mathrm{crd}(180^\circ-\alpha)\;\mathrm{crd}(180^\circ-\beta)$, our formula for the cosine of a sum. In both manuscripts the word “supplement” is missing here, but without it the rule is false.}
\Nt{177}{eP33}{33: the square of the chord of an arc}{The rule before it with two equal arcs: $(\mathrm{crd}\,\alpha)^2+120\;\mathrm{crd}(180^\circ-2\alpha)=(\mathrm{crd}(180^\circ-\alpha))^2$. It leads from an arc to its double.}
\NtHead{s15}{Passages 34–36}{The test of Abū al-Wafāʾ and al-Bīrūnī}
\Nt{178}{eP34}{34}{The way to the chord of $1\tfrac12$ degrees: $72^\circ-60^\circ=12^\circ$, and then by three halvings 6, 3, $1\tfrac12$ degrees. He halves with the theorem of the first section and works with the large chords, those of 168, 174, 177, and $178\tfrac12$ degrees. Only in the last two lines does he return to the small one.}
\Nt{179}{eP34}{34: finding the chord}{The step that carries the table is $\mathrm{crd}\,72^\circ\,\mathrm{crd}\,120^\circ-\mathrm{crd}\,60^\circ\,\mathrm{crd}\,108^\circ=120\,\mathrm{crd}\,12^\circ$, by the first of the two rules of Ptolemy. All four chords on the left are known from the lines before.}
\Nt{180}{eP34}{34: the chord of a part}{The theorem of the first section, $c'^2=60\,(120+c)$, gives the lines for 174, 177, and $178\tfrac12$ degrees: 168 with half of what it lacks to 180 is 174, and so on.}
\Nt{181}{eP34}{34: a part and a half}{The result in the last line, 1;34,14,42,19,01,57,12, is right in every digit: $120\sin 45'=1;34,14,42,19,01,57,11,51,\ldots$}
\Nt{182}{eP34}{34: we have put zeros in red}{Empty cells of the table get a red zero, so that no one thinks that a number has been forgotten. A black zero is a result of the calculation.}
\Nt{183}{eP35}{35}{A chord of half a degree cannot be found from known chords by square roots alone; one would have to divide an arc into three parts. Al-Kāshī turns the question around. He takes a value as given, goes up from it to the triple arc, and looks whether the known chord of $1\tfrac12$ degrees comes out.}
\Nt{184}{eP35}{35: Table for testing}{In one line, with $c=\mathrm{crd}\,\alpha$: $\mathrm{crd}\,3\alpha=3c-\dfrac{4c^3}{120^2}$. He reaches the same by steps: the supplement of $\alpha$, the double arc, its supplement, and then the rule for the sum of the arcs $\alpha$ and $2\alpha$.}
\Nt{185}{eP35}{35: half a part}{In the introduction his value for this chord is rounded to five places. In the second table he takes eight, and the exact chord begins $0;31,24,56,58,35,58,41,46$.}
\Nt{186}{eP35}{35: From the chord}{Three figures in the last column of the tables are slips. The right ones stand beside them in brackets. They stand in the last place and are so small that the result stays the same.}
\Nt{187}{eP35}{35: less than the chord of a part and a half}{$1;34,14,42,19,01-1;34,14,39,07,59=0;00,00,03,11,02$. Two values for the same chord, one from the pentagon and one from the number of Abū al-Wafāʾ, do not agree in the third place.}
\Nt{188}{eP35}{35: by about a third of this difference}{For small arcs the chord grows almost in proportion to the arc. A third of $0;00,00,03,11,02$ is $0;00,00,01,03,41$. And just this is missing in the number of Abū al-Wafāʾ: $0;31,24,56,58,36-0;31,24,55,54,55=0;00,00,01,03,41$.}
\Nt{189}{eP35}{35: the circumference that he got from it is not right}{The number is almost exactly the sine of half a degree, $0;31,24,55,54,00$. Franz Woepcke showed in the nineteenth century that Abū al-Wafāʾ himself has it as the sine in his great work on astronomy. Naṣīr al-Dīn al-Ṭūsī took it for the chord, in a remark on the \emph{Measurement of the Circle} of Archimedes, and from there it seems to have come to al-Kāshī. The mistake is then not in the calculation of Abū al-Wafāʾ but in the use that was made of it.}
\Nt{190}{eP35}{35: agrees exactly with the chord}{How he found his value for half a degree he does not say, and the test does not depend on it. One way leads down from the pentagon, the other up from the half degree, and they meet in all eight digits of the number.}
\Nt{191}{eP36}{36: The test}{The theorem of the first section read backward: from $c'^2=60\,(120+c)$ follows $c=\tfrac{c'^2}{60}-120$. So he comes from the chord of 179 degrees to that of 178 by one subtraction, without a root.}
\Nt{192}{eP36}{36: the chord of two parts}{$120\sin 1^\circ=2;05,39,26,22,29,28,32,52,\ldots$ Al-Kāshī has all digits right but the last, which should be 53, in part because 51 stands for 0 in the line for the square.}
\Nt{193}{eP36}{36: 17 thirds and 14 fourths}{$2;05,39,43,36-2;05,39,26,22=0;00,00,17,14$. With the right chord the inner perimeter of al-Bīrūnī would have been $6,16;58,19$ instead of $6,16;59,10$.}
\Nt{194}{eP36}{36: Written by its author}{These lines stand only in the manuscript of Mashhad, with the name of one more forefather. It was once taken for the hand of al-Kāshī himself. Jan Hogendijk has shown from slips of the pen and from the notes of owners that it is an old and careful copy. Two notes of people who checked the holdings of the library show that it was there in 1681 and in 1893.}
\Nt{195}{eP36}{36: the middle third of the revered month of Shaʿbān}{Shaʿbān is the eighth month of the Muslim year. The days from the 11th to the 20th of the year 827 are 9 to 18 July 1424.}

\Ptitle{words}{Glossary}{AFTER THE TEXT}{Glossary}{}{}
\Full{The words of the treatise, with the English of this book. The numbers in brackets are those of passages.}
\GGroup{The circle}
\GRow{\SA{محيط}}{muḥīṭ}{circumference}{“That which goes around.” It gives the book its name (3). Also the perimeter of a polygon.}
\GRow{\SA{قطر}}{quṭr}{diameter}{120 parts in the calculations. Its plural \emph{aqṭār} also means regions, and he plays with this in the praise of the Prophet (1).}
\GRow{\SA{نصف القطر}}{niṣf al-quṭr}{radius}{“Half the diameter”; there is no word of its own for it. It is 60 parts, and 1 from the end of the sixth section on (19).}
\GRow{\SA{قوس}}{qaws}{arc}{“Bow.” Measured in parts of which the whole circle has 360 (4, 7).}
\GRow{\SA{وتر}}{watar}{chord}{“Bowstring,” the straight line between the ends of an arc. With the diameter 120 it is 120 times the sine of half the arc (2, 4).}
\GRow{\SA{سهم}}{sahm}{arrow; sagitta}{“Arrow,” the height of an arc above its chord: the radius less the distance of the chord from the center (7).}
\GRow{\SA{تمام}}{tamām}{supplement; complement}{What is missing to the half circle, for an arc (4), or to the radius, for a line (7).}
\GRow{\SA{نصف الدور}}{niṣf al-dawr}{semicircle}{“Half the turn,” the arc of 180 degrees (4).}
\GRow{\SA{جيب}}{jayb}{sine}{Half the chord of twice the arc, a line and not a ratio. Al-Bīrūnī gives it correctly for one degree (2, 36).}
\GRow{\SA{مماس}}{mumāss}{tangent}{A line that touches the circle; it bears the side of the outer polygon (5).}
\GRow{\SA{مركز}}{markaz}{center}{Of the circle (4). In the praise of the Prophet he is the center of the circle of prophethood (1).}
\GGroup{Polygons}
\GRow{\SA{مضلع}}{muḍallaʿ}{polygon}{“That which has sides,” from \emph{ḍilʿ}, side. All polygons of the book are regular (5).}
\GRow{\SA{ضلع}}{ḍilʿ}{side}{Of a polygon, “rib” (5). The side of the last polygon is found in the fifth section (16).}
\GRow{\SA{الذي في الدائرة}}{alladhī fī l-dāʾira}{the one in the circle}{“The one in the circle,” whose corners lie on it. Its perimeter is smaller than the circumference (1, 5).}
\GRow{\SA{الذي عليها}}{alladhī ʿalayhā}{the one around it}{“The one upon it,” whose sides touch the circle. Its perimeter is larger than the circumference (1, 5).}
\GRow{\SA{مشابه}}{mushābih}{similar}{Of the same form; the outer polygon has as many sides as the inner one (5).}
\GRow{\SA{ضلع المعشر، ضلع المخمس}}{ḍilʿ al-muʿashshar, ḍilʿ al-mukhammas}{side of the decagon; side of the pentagon}{The chords of 36 and 72 degrees, the beginning of the proof against his predecessors (32).}
\GGroup{Proof}
\GRow{\SA{شكل}}{shakl}{proposition}{“Figure.” So the Arabic Euclid calls a theorem together with its drawing (4).}
\GRow{\SA{الأصول}}{al-Uṣūl}{\emph{Elements}}{“The principles,” the great work of Euclid. The Arabic versions number some propositions differently from ours (4, 32).}
\GRow{\SA{شكل العروس}}{shakl al-ʿarūs}{Figure of the Bride}{The Arabic name for the theorem of Pythagoras (5).}
\GRow{\SA{المجسطي}}{al-Majisṭī}{\emph{Almagest}}{The great astronomical work of Ptolemy. From its chapter on chords come the rules for the sum and the difference of two arcs (32, 33).}
\GRow{\SA{سطح، مسطح}}{saṭḥ, musaṭṭaḥ}{product}{The product of two lines, seen as the area of a rectangle (4, 33).}
\GRow{\SA{نسبة}}{nisba}{ratio}{Of two lines or numbers. The ratio of the circumference to the radius, our 2π, is what the tables contain (20).}
\GRow{\SA{المقدم، التالي}}{al-muqaddam, al-tālī}{antecedent; consequent}{The first and the second term of a ratio (5).}
\GRow{\SA{ذات الوسط والطرفين}}{dhāt al-wasaṭ wa-l-ṭarafayn}{extreme and mean ratio}{The golden section: the whole is to the larger part as this is to the smaller (32).}
\GRow{\SA{برهان}}{burhān}{proof}{It follows the claim and ends with “that is what we wanted” (4).}
\GRow{\SA{الدعوى}}{al-daʿwā}{claim}{What is to be proved, said once more for the lines of the drawing (4).}
\GGroup{Numbers in sixties}
\GRow{\SA{مرتبة}}{martaba}{place}{The rank of a digit in a number: units, sixties, sixtieths, or tenths. Each place is worth sixty, or ten, times the one after it (9, 25).}
\GRow{\SA{مرفوع}}{marfūʿ}{raised}{Sixties are raised once, sixties of sixties twice (8). To raise a number by one place is to multiply it by 60 (4, 10).}
\GRow{\SA{منحط}}{munḥaṭṭ}{lowered}{By one place: divided by 60 (9, 19).}
\GRow{\SA{جزء، درجة}}{juzʾ, daraja}{part; degree}{One of the 360 parts of the circle, or one of the 120 parts of the diameter (2, 6).}
\GRow{\SA{دقيقة، ثانية، ثالثة}}{daqīqa, thāniya, thālitha}{minute; second; third}{A sixtieth, a sixtieth of a sixtieth, and so on. He goes down to the eighteenths (6, 11).}
\GRow{\SA{أرقام الجمل}}{arqām al-jummal}{letter numerals}{Numbers written with letters in the old order of the alphabet, a 1, b 2, j 3, up to n 50; from right to left (25).}
\GRow{\SA{صفر}}{ṣifr}{zero}{“Empty.” A place without a digit. In one table he writes the zeros of empty cells in red (29, 34).}
\GGroup{Decimal fractions}
\GRow{\SA{الرقوم الهندية}}{al-ruqūm al-hindiyya}{Indian numerals}{The ten digits that came from India, written from left to right (25, 27).}
\GRow{\SA{الأعشار}}{al-aʿshār}{tenths}{The first place after the units, \Fr{1}{10}, in the fractions that he introduces (24).}
\GRow{\SA{ثاني الأعشار، ثالث الأعشار}}{thānī al-aʿshār, thālith al-aʿshār}{second tenths; third tenths}{Our hundredths and thousandths, named after the pattern of seconds and thirds (24).}
\GRow{\SA{الصحاح، الكسور}}{al-ṣiḥāḥ, al-kusūr}{whole ones; fractions}{The “sound” numbers and the “broken” ones, the two parts of a number in the tables (24, 26).}
\GRow{\SA{مخرج}}{makhraj}{denominator}{The number of parts into which the unit is divided, here 10 with 16 zeros (23).}
\GRow{\SA{مكرر}}{mukarrar}{repeated}{Of the word thousand: “thousand repeated five times” is a 1 with 15 zeros (23, 27).}
\GRow{\SA{حساب النجوم}}{ḥisāb al-nujūm}{the reckoning of the astronomers}{The calculating of the astronomers, in sixties. After its pattern he builds the decimal fractions (24).}
\GRow{\SA{استنبطناه}}{istanbaṭnāhu}{we have found ourselves}{“We have brought it to light.” Said of his layout for the roots (10) and of the decimal fractions (24).}
\GGroup{Calculating}
\GRow{\SA{عمل}}{ʿamal}{operation}{One of the 28 steps, each a square root with its test (10).}
\GRow{\SA{جذر}}{jadhr}{root}{Of a square. In each operation it is carried to the eighteenth place (9, 11).}
\GRow{\SA{سطر المجذور}}{saṭr al-majdhūr}{the number}{The line with the number whose root is drawn (11).}
\GRow{\SA{نستقصي}}{nastaqṣī}{carry the calculation}{“We follow it to its end,” that is, we calculate down to a given place (6, 9).}
\GRow{\SA{ميزان العمل}}{mīzān al-ʿamal}{balance of the operation}{The test with the sum of the digits, less all fifty-nines, as we cast out nines (10).}
\GRow{\SA{امتحان}}{imtiḥān}{test}{Squaring the root and adding what was left over must give the number again (10). At the end also the test of the predecessors (33).}
\GRow{\SA{جبر}}{jabr}{rounding up}{“Mending” a fraction so that it becomes a whole (18, 21). The same word gave algebra its name.}
\GRow{\SA{حذف}}{ḥadhf}{to drop}{Dropping what stands beyond a place, the opposite of rounding up (21).}
\GRow{\SA{تفاوت}}{tafāwut}{difference}{The difference between two values, or between a value and the truth. To make it smaller than a hair is the aim of the book (3).}
\GRow{\SA{إهمال}}{ihmāl}{neglecting}{Of fractions that are left out. The seventh section counts what this does to the result (21).}
\GRow{\SA{زائد، ناقص}}{zāʾid, nāqiṣ}{more; less}{The sign of an error: the true value is larger, or smaller, than the written one (21, 22).}
\GRow{\SA{دستور}}{dustūr}{model}{A model for other calculators; so he calls the tables of the operations (10).}
\GRow{\SA{جدول}}{jadwal}{table}{“Channel,” a sheet with ruled columns (8, 20).}
\GRow{\SA{سطر الخارج}}{saṭr al-khārij}{line of the quotient}{The line in which the result of a division is written digit by digit (29).}
\GRow{\SA{غلط}}{ghalaṭ}{mistake}{Of a mistake in a calculation. The book ends with the proof of two such mistakes (2, 32).}
\GGroup{Measures and the world}
\GRow{\SA{فرسخ}}{farsakh}{farsakh}{12,000 cubits. The circumference of the Earth has 8,000 of them (6).}
\GRow{\SA{ذراع}}{dhirāʿ}{cubit}{“Forearm,” 24 finger breadths (1).}
\GRow{\SA{قصبة}}{qaṣaba}{rod}{“Reed,” 6 cubits (1).}
\GRow{\SA{إصبع}}{iṣbaʿ}{finger}{The breadth of a finger, 6 grains of barley or 36 hairs (6, 28).}
\GRow{\SA{شعيرة معتدلة}}{shaʿīra muʿtadila}{medium-sized barleycorn}{A grain of barley of middle size, laid on its side; as wide as six hairs (3).}
\GRow{\SA{شعرة من عرف البرذون}}{shaʿra min ʿurf al-birdhawn}{hair from the mane of a packhorse}{The smallest measure. He wants the circumference more exact than its breadth (6).}
\GRow{\SA{فلك البروج}}{falak al-burūj}{sphere of the zodiac}{The sphere of the twelve signs through which the Sun moves in a year (1).}
\GRow{\SA{الثوابت}}{al-thawābit}{fixed stars}{The stars that keep their places among each other, all on one sphere. Its size he takes from al-Shīrāzī (31).}
\GRow{\SA{الزيجات}}{al-zījāt}{handbooks of astronomy}{Books of tables for the motions of the heavenly bodies. In them the radius is 60 (19).}
\GGroup{Verses}
\GRow{\SA{مصراع}}{miṣrāʿ}{half-line}{Half a line of verse. He puts the digits into one half and says in the other what they mean (19, 24).}
\GRow{\SA{بيت}}{bayt}{verse}{A line of two halves (19).}

\Ptitle{original}{The Arabic text}{THE ORIGINAL}{The Arabic text}{}{}\Full{The numbers are those of the passages. A click on one leads to the English. The numerals are the letters of the old alphabet, as in the manuscript, and in places Indian digits. Punctuation and paragraphs are ours; the headings of the sections are red in the manuscript too.}\Or{\AtKey{oP01}}{\hyperlink{eP01}{\color{Ochre}1}}{بسم الله الرحمن الرحيم.}
\Or{}{}{الحمد لله العالم بنسبة القطر إلى المحيط، العارف بمقدار كل المركب والبسيط، خالق الأرض والسموات، جاعل النور في الظلمات، والصلوة والسلام على محمد المصطفى مركز دائرة الرسالة ومحيط أقطار الهداية والعدالة، وعلى آله الطيبين وأصحابه الطاهرين.}
\Or{}{}{أما بعد، فيقول أحوج خلق الله تعالى إلى غفرانه جمشيد بن مسعود بن محمود الطبيب الكاشاني الملقب بغياث أحسن الله أحواله:}
\Or{}{}{إن أرشميدس أثبت أن المحيط أزيد من ثلثة أمثال القطر بأقل من سبع قطرها وأكثر من عشرة أجزاء من أحد وسبعين جزءا من القطر، فالتفاوت بين هذين المقدارين يكون جزءا واحدا من أربعمائة وسبعة وتسعين جزءا. ففي دائرة يكون قطرها أربعمائة وسبعة وتسعين ذراعا أو قصبا أو فرسخا يكون مقدار محيطها مجهولا أو مشكوكا فيما بين ذراع واحد أو قصبة أو فرسخ، ويكون في أعظم دائرة تقع في كرة الأرض مجهولا في خمسة فراسخ لأن قطرها خمسة أمثال ذلك المقدار بالفراسخ تقريبا، وفي منطقة فلك البروج مجهولا في أكثر من مائة ألف فرسخ بكثير. وهذه المقادير فاحشة في المحيطات، فكيف يكون في المساحة؟}
\Or{}{}{وذلك لأنه استخرج محيط ذي ستة وتسعين ضلعا في الدائرة، وهو أقل من محيط تلك الدائرة لأن كل ضلع منه أصغر من القوس التي هو وترها فجميع الأضلاع أصغر من المحيط الذي عليه، ومحيط مضلع آخر على الدائرة شبيها بالأول، وأثبت أنه أكثر من محيط تلك الدائرة بالشكل الأول من المقالة الأولى من كتابه، والتفاوت بينهما ما ذكر.}
\Or{\AtKey{oP02}}{\hyperlink{eP02}{\color{Ochre}2}}{وأما أبو الوفاء البوزجاني فإنه حصل وتر نصف جزء من أجزاء ثلثمائة وستين من المحيط بالأجزاء التي بها يكون القطر قك بحساب تقريبي، وضربه في سبعمائة وعشرين حصل محيط المضلع الذي في الدائرة، واستخرج محيط المضلع الذي عليها المشابه له، وقال: إذا كان القطر مائة وعشرين يكون المحيط \AN{376} وكسرا أكثر من نط ي نط ثوالث وأقل من نط كج ند يب روابع، والتفاوت بين المقدارين يب نه يب روابع، وهو في أعظم دائرة تقع في الأرض يكون قريبا بألف ذراع. ومع ذلك إنه غلط في مقدار وتر نصف الجزء، لأنه أخذه \AN{0} لا كد نه ند نه وما هو بصحيح، والصحيح \AN{0} لا كد نو نح لو، وسنورد تبيينه.}
\Or{}{}{وأما أبو الريحان البيروني فإنه حصل وتر جزئين من ثلثمائة وستين من المحيط، وحصل محيط ذي مائة وثمانين ضلعا في الدائرة و يو نط ي مح \AN{0}، ومحيط شبيهه عليها و يز ا نح يط و، وأخذ نصف مجموعهما محيط الدائرة وحوله إلى الرقوم الهندية عن مخرج كسر الأرقام على أن القطر واحد، وذلك يعتد في مثل أعظم دائرة تقع في الأرض قريبا بفرسخ. ومع ذلك غلط في وتر الجزئين، لأنه حسبه ب ه لط مج لو، وينبغي أن يكون ب ه لط كو كب، وقد وضع جيب جزء واحد الذي هو نصف وتر الجزئين في جدول الجيب في قانونه المسعودي ا ب مط مج وهو صحيح، وغلط في ضعفه.}
\Or{\AtKey{oP03}}{\hyperlink{eP03}{\color{Ochre}3}}{ولما كانت هذه الأعمال مختلة أردنا أن نستخرج محيط الدائرة بالأجزاء التي يكون بها القطر معلوما بحيث يتيقن لنا أن التفاوت بينه وبين ما هو الحق لا يعتد بشعرة واحدة التي هي سدس عرض شعيرة معتدلة في مثل دائرة يكون قطرها ستمائة ألف مثل لقطر الأرض فلا يعتد فيما كان أصغر منها بشيء.}
\Or{}{}{فحررت هذه الرسالة مشتملة على استخراجه، وسميتها المحيطية، وأوردتها في عشرة فصول وخاتمة، مستعينا بالله العزيز الوهاب، وهو الهادي إلى طريق الصواب.}
\par\needspace{112pt}
\Or{\AtKey{oP04}\color{Ochre}}{\hyperlink{eP04}{\color{Ochre}4}}{الفصل الأول في معرفة وتر قوس هي مجموع القوس المعلومة الوتر ونصف تمامها إلى نصف الدور.}
\Or{}{}{أقول: إن سطح مجموع القطر ووتر كل قوس كانت أقل من نصف المحيط في نصف القطر يساوي مربع وتر قوس كانت مساوية لمجموع القوس الأول ونصف تمامها إلى نصف الدور.}
\Or{}{}{ولبيانه نرسم على خط ا ب نصف دائرة ا ج ب على مركز ه، ونصل وتر ا ج كيف اتفق، وننصف ج ب تمامها إلى نصف الدور على نقطة د، ونصل ا د. والدعوى أن سطح نصف القطر في مجموع ا ب، ا ج يساوي مربع ا د.}
\Figure{58}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (35,0) arc[start angle=0,end angle=180,radius=35];
\draw[line width=0.45pt] (-35,0) -- (35,0);
\draw[line width=0.45pt] (-35,0) -- (-10.82,33.29);
\draw[line width=0.45pt] (-35,0) -- (20.57,28.32);
\draw[line width=0.45pt] (35,0) -- (20.57,28.32);
\draw[line width=0.45pt] (20.57,28.32) -- (20.57,0);
\draw[line width=0.45pt] (0,0) -- (-22.91,16.64);
\draw[line width=0.45pt] (0,0) -- (20.57,28.32);
\node[inner sep=0pt] at (-37.73,-0.99) {\FZ{ا}};
\node[inner sep=0pt] at (37.73,-0.99) {\FZ{ب}};
\node[inner sep=0pt] at (0,-2.9) {\FZ{ه}};
\node[inner sep=0pt] at (20.57,-2.9) {\FZ{ز}};
\node[inner sep=0pt] at (-11.71,36.05) {\FZ{ج}};
\node[inner sep=0pt] at (22.28,30.66) {\FZ{د}};
\node[inner sep=0pt] at (-24.69,18.93) {\FZ{ح}};
\end{tikzpicture}}{}
\Or{}{}{برهانه: نصل ب د فتكون زاوية ا د ب قائمة بالشكل الثلثين من ثالثة الأصول، ثم نخرج عن نقطة د عمود د ز على خط ا ب فيحدث مثلثا د ب ز، د ا ز متشابهين ومشابهين لمثلث ا د ب بالشكل الثامن من سادسة الأصول، فتكون نسبة ا ب القطر إلى ا د كنسبة ا د إلى ا ز، فبالشكل التاسع عشر من سابعة الأصول يكون مسطح ا ب القطر في ا ز يساوي مربع ا د.}
\Or{}{}{ثم نخرج من نقطة ه عمود ه ح على ا ج فتكون نقطة ح منتصف ا ج بالشكل الثالث من ثالثة الأصول، ونصل ه د؛ ولأن زاوية ب ا ج المحيطية بقدر نصف قوس ج ب وهو مقدار زاوية ب ه د فالزاويتان متساويتان، فيكون مثلثا ا ح ه، ه ز د متساويين لقيام زاويتي ح، ز وتساوي زاويتي ه، ا وضلعي ا ه، ه د، فيكون ضلع ه ز مساويا لضلع ا ح الذي هو نصف ا ج.}
\Or{}{}{وكان مسطح ا ز أعني مجموع نصف القطر وه ز بل نصف ا ج في القطر مساويا لمربع ا د؛ ولأن سطح أحد الخطين في نصف الآخر يساوي سطح نصف الأول في جميع الآخر يكون مسطح مجموع القطر وضعف ه ز أعني مجموع القطر وا ج في نصف القطر يساوي مربع ا د، وذلك ما أردناه.}
\Or{}{}{فإذا كان ا ج معلوما بالأجزاء التي يكون بها نصف القطر ستين ونزيد عليه القطر ونجعل المجموع مرفوعا بمرتبة يكون الحاصل مربع ا د.}
\par\needspace{112pt}
\Or{\AtKey{oP05}\color{Ochre}}{\hyperlink{eP05}{\color{Ochre}5}}{الفصل الثاني في معرفة محيط أي مضلع يكون في الدائرة ومحيط المضلع الذي عليها المشابه له.}
\Or{}{}{نرسم على قطر ا ب نصف دائرة ا ج ب على مركز ه، ونفرض ا ج سدس المحيط، فيكون وتر ا ج مساويا لـ ا ه نصف القطر بالشكل الخامس عشر من رابعة الأصول. ثم ننصف ج ب تمام ا ج إلى نصف الدور على د، ود ب على ز، وز ب على ح، وهكذا إلى حيث شئنا؛ فعلى ما ذكرنا في الفصل المتقدم يصير من ا ج ا د معلوما، ومنه يصير ا ز معلوما، ويصير منه ا ح معلوما، وهكذا إلى حيث أردنا.}
\Or{}{}{فإذا حصل لنا ا ح مثلا ونريد معرفة وتر ب ح ننقص مربع ا ح عن مربع القطر يبقى مربع وتر ب ح، لأن زاوية ا ح ب قائمة بالشكل الثلثين من ثالثة الأصول فيكون مربع ا ب مساويا لمربعي ا ح، ح ب بالشكل العروس.}
\Figure{60}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (40,0) arc[start angle=0,end angle=180,radius=40];
\draw[line width=0.45pt] (-40,0) -- (40,0);
\draw[line width=0.45pt] (-40,0) -- (-20,34.64);
\draw[line width=0.45pt] (-40,0) -- (20,34.64);
\draw[line width=0.45pt] (-40,0) -- (34.64,20);
\draw[line width=0.45pt] (-40,0) -- (38.64,10.35);
\draw[line width=0.45pt] (0,0) -- (38.64,10.35);
\draw[line width=0.45pt] (40,0) -- (38.64,10.35);
\draw[line width=0.45pt] (106,0) arc[start angle=0,end angle=38,radius=44];
\draw[line width=0.45pt] (62,0) -- (108.54,0);
\draw[line width=0.45pt] (62,0) -- (98.67,28.65);
\draw[line width=0.45pt] (62,0) -- (103.6,14.32);
\draw[line width=0.45pt] (106,0) -- (96.67,27.09);
\draw[line width=0.45pt] (108.54,0) -- (98.67,28.65);
\node[inner sep=0pt] at (-42.73,-0.99) {\FZ{ا}};
\node[inner sep=0pt] at (42.51,-1.45) {\FZ{ب}};
\node[inner sep=0pt] at (0,-2.9) {\FZ{ه}};
\node[inner sep=0pt] at (-21.45,37.15) {\FZ{ج}};
\node[inner sep=0pt] at (21.45,37.15) {\FZ{د}};
\node[inner sep=0pt] at (37.15,21.45) {\FZ{ز}};
\node[inner sep=0pt] at (41.44,11.1) {\FZ{ح}};
\node[inner sep=0pt] at (59.27,-0.99) {\FZ{ه}};
\node[inner sep=0pt] at (105.22,-2.9) {\FZ{ب}};
\node[inner sep=0pt] at (94.37,29.02) {\FZ{ح}};
\node[inner sep=0pt] at (106.5,15.1) {\FZ{ط}};
\node[inner sep=0pt] at (98.52,14.57) {\FZ{ي}};
\node[inner sep=0pt] at (110.91,-1.66) {\FZ{ك}};
\node[inner sep=0pt] at (100.61,30.81) {\FZ{ل}};
\end{tikzpicture}}{}
\Or{}{}{ثم ننصف قوس ب ح على ط ونصل ه ط فينصف الوتر على ى، ونجعل ك ل مماسا للدائرة على نقطة ط بأن نخرج من نقطة ط على ط ه في الجهتين عمودي ط ك، ط ل، ونصل ه ح ونخرجه إلى ل وكذا ه ب إلى ك، فيكون ك ل موازيا لـ ب ح. وكما أن ب ح ضلع من المضلع الذي في الدائرة يكون ك ل ضلعا من المضلع الذي عليها مشابها له،}
\Or{}{}{فيكون مثلثا ه ك ط، ه ل ط متساويين ومشابهين لمثلثي ه ب ى، ه ح ى المتساويين؛ فتكون نسبة ه ى إلى ه ط نصف القطر كنسبة ب ى إلى ك ط، ونسبة ب ح إلى ك ل كذلك، فتكون نسبة ه ى إلى ى ط فضل التالي على المقدم كنسبة وتر ب ح إلى فضل ك ل على ب ح، وكذا تكون النسبة بين جميع أضلاع المضلع الذي في الدائرة وأحد أضلاعه ب ح وبين جميع فضلات أضلاع المضلع الذي عليها وأحد أضلاعه ك ل على الأضلاع الأولى.}
\Or{}{}{ويكون ه ى نصف ا ح لأن مثلثي ا ح ب، ه ى ب متشابهان لقيام زاويتي ح، ى وتساوي زاويتي ا المحيطية التي يوترها قوس ب ح وهـ المركزية التي يوترها نصف قوس ب ح الذي هو ب ط، وهـ ب نصف ا ب فيكون ه ى نصف ا ح.}
\Or{}{}{فإذا صار ه ى معلوما وب ح معلوما والنسب المذكورة معلومة يصير المضلع الذي في الدائرة والذي عليها معلومين، وذلك ما أردناه.}
\par\needspace{295pt}
\Or{\AtKey{oP06}\color{Ochre}}{\hyperlink{eP06}{\color{Ochre}6}}{الفصل الثالث في أنا نقسم المحيط بكم ضلعا ونستقصي في العمل إلى أية مرتبة ليحصل لنا المحيط بحيث لا يعتد بشعرة في مثل الدائرة المذكورة.}
\par\needspace{244pt}
\Or{}{}{اعلم أن الدائرة التي يكون قطرها ستمائة ألف مثل لقطر الأرض يكون محيطها أيضا ستمائة ألف مثل لمحيطها، فيكون:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{138.47mm}>{\raggedleft\arraybackslash}p{23.33mm}}{\toprule 
\SA{ألفا وستمائة وستة وستين مثلا وثلثي مثل لمحيط الأرض} & \SA{درجة واحدة منه}\\
\SA{سبعة وعشرين مثلا له وثلثة أرباع تقريبا} & \SA{ودقيقة منه}\\
\SA{ثلثة آلاف وسبعمائة وأربعة فراسخ تقريبا على أن محيط الأرض ثمانية آلاف فرسخ} & \SA{وثانية منه}\\
\SA{اثنين وستين فرسخا تقريبا} & \SA{وثالثة منه}\\
\SA{فرسخا وثلث عشر تقريبا} & \SA{ورابعة منه}\\
\SA{مائتين وستة أذرع تقريبا} & \SA{وخامسة منه}\\
\SA{ثلثة أذرع وثلثا تقريبا} & \SA{وسادسة منه}\\
\SA{إصبعا وثلث إصبع وهو ثمان وأربعون شعرة} & \SA{وسابعة منه}\\
\SA{أربعة أخماس غلظ شعرة من عرف البرذون بل أقل منها} & \SA{وثامنة منه}\\
\bottomrule}{}\hss}
\Or{}{}{وهذا إذا كان المحيط ثلثمائة وستين؛ أما إذا كان ثلثمائة وستة وستين ]\AN{376}[ وكسرا يكون ثامنة منه أقل من أربعة أخماس غلظ شعرة بكثير. فإذا استخرجنا محيطي مضلعين بحيث لا يبلغ التفاوت بين المحيطين بثامنة واحدة، فلا يبلغ التفاوت بينهما بشعرة واحدة البتة، ولا بين كل واحد منهما وبين المحيط الحقيقي للدائرة تحقيقا.}
\Or{\AtKey{oP07}}{\hyperlink{eP07}{\color{Ochre}7}}{ولما عرفت أن نسبة المضلع الداخل إلى فضل المضلع الخارج عليه كنسبة بعد مركز الدائرة عن منتصف الضلع إلى تمامه إلى نصف القطر أعني بعد منتصف الضلع عن منتصف القوس التي يكون الضلع وترها وهو سهمها، وأن نسبة نصف القطر إلى المحيط أقل من السدس بأقل من ثلث سبعه،}
\Or{}{}{فينبغي أن نفرض في الدائرة مضلعا كثير الأضلاع بحيث يكون نسبة سهم قوس كل ضلع إلى تمام السهم إلى نصف القطر أقل من نسبة سدس ثامنة إلى الواحد بثلث سبعه أو أكثر، أعني ثمان تواسع أو أقل منه. فيكون وتر تمام قوس كل ضلع منه ناقصا عن القطر بأقل من ست عشر تاسعة لأن الوتر المذكور يساوي ضعف البعد المذكور، فيكون فضل مربع القطر على مربعه أقل من أربعة أمثاله مرفوعا بمرتبة تقريبا، أعني أقل من سابعة واحدة وأربع ثوامن، فلا يجاوز جذره أعني وتر كل ضلع منه عن سبع روابع.}
\Or{}{}{فإذا نصفنا ثلث المحيط ثمانية وعشرين مرة تحصل قوس هي خمس روابع وسبع وأربعون خامسة وكسر بالأجزاء التي يكون بها المحيط ثلثمائة وستين جزءا، كما هو ظاهر عن هذا الجدول.}
\par\needspace{474pt}
\Or{\AtKey{oP08}}{\hyperlink{eP08}{\color{Ochre}8}}{جدول تضعيف عدد الأضلاع مرة بعد أخرى مبتدئا من المثلث وتنصيف ثلث المحيط مرة بعد أخرى:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{5.37mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.82mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.19mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.95mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.19mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.80mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.08mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.04mm}}{\toprule \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ثوا}} & \TabHead{\SA{دقا}} & \TabHead{\SA{أجزا}} & \TabHead{\SA{أضلاع}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{ع ج}} & \TabHead{\SA{ع د}} & \TabHead{\SA{ع ه}} & \TabHead{\SA{العدد}}\\[2pt]\midrule
 &  &  &  &  &  &  &  &  &  &  &  &  & \SA{قك} & \SA{ج} &  &  &  &  &  & \SA{\AN{0}}\\
 &  &  &  &  &  &  &  &  &  &  &  &  & \SA{س} & \SA{و} &  &  &  &  &  & \SA{ا}\\
 &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ل} & \SA{يب} &  &  &  &  &  & \SA{ب}\\
 &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يه} & \SA{كد} &  &  &  &  &  & \SA{ج}\\
 &  &  &  &  &  &  &  &  &  &  &  & \SA{ل} & \SA{ز} & \SA{مح} &  &  &  &  &  & \SA{د}\\
 &  &  &  &  &  &  &  &  &  &  &  & \SA{مه} & \SA{ج} & \SA{لو} & \SA{ا} &  &  &  &  & \SA{ه}\\
 &  &  &  &  &  &  &  &  &  &  & \SA{ل} & \SA{نب} & \SA{ا} & \SA{يب} & \SA{ج} &  &  &  &  & \SA{و}\\
 &  &  &  &  &  &  &  &  &  &  & \SA{يه} & \SA{نو} & \SA{\AN{0}} & \SA{كد} & \SA{و} &  &  &  &  & \SA{ز}\\
 &  &  &  &  &  &  &  &  &  & \SA{ل} & \SA{ز} & \SA{كح} & \SA{\AN{0}} & \SA{مح} & \SA{يب} &  &  &  &  & \SA{ح}\\
 &  &  &  &  &  &  &  &  &  & \SA{مه} & \SA{ج} & \SA{يد} & \SA{\AN{0}} & \SA{لو} & \SA{كه} &  &  &  &  & \SA{ط}\\
 &  &  &  &  &  &  &  &  & \SA{ل} & \SA{نب} & \SA{ا} & \SA{ز} & \SA{\AN{0}} & \SA{يب} & \SA{نا} &  &  &  &  & \SA{ي}\\
 &  &  &  &  &  &  &  &  & \SA{يه} & \SA{نو} & \SA{ل} & \SA{ج} & \SA{\AN{0}} & \SA{كد} & \SA{مب} & \SA{ا} &  &  &  & \SA{يا}\\
 &  &  &  &  &  &  &  & \SA{ل} & \SA{ز} & \SA{كح} & \SA{مه} & \SA{ا} & \SA{\AN{0}} & \SA{مح} & \SA{كد} & \SA{ج} &  &  &  & \SA{يب}\\
 &  &  &  &  &  &  &  & \SA{مه} & \SA{ج} & \SA{مد} & \SA{نب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لو} & \SA{مط} & \SA{و} &  &  &  & \SA{يج}\\
 &  &  &  &  &  &  & \SA{ل} & \SA{نب} & \SA{ا} & \SA{كب} & \SA{كو} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{لط} & \SA{يج} &  &  &  & \SA{يد}\\
 &  &  &  &  &  &  & \SA{يه} & \SA{نو} & \SA{\AN{0}} & \SA{يا} & \SA{يج} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كد} & \SA{يح} & \SA{كز} &  &  &  & \SA{يه}\\
 &  &  &  &  &  & \SA{ل} & \SA{ز} & \SA{كح} & \SA{ل} & \SA{له} & \SA{و} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مح} & \SA{لو} & \SA{ند} &  &  &  & \SA{يو}\\
 &  &  &  &  &  & \SA{مه} & \SA{ج} & \SA{يد} & \SA{مه} & \SA{يز} & \SA{ج} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لو} & \SA{يج} & \SA{مط} & \SA{ا} &  &  & \SA{يز}\\
 &  &  &  &  & \SA{ل} & \SA{نب} & \SA{ا} & \SA{لز} & \SA{نب} & \SA{لح} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{كز} & \SA{لح} & \SA{ج} &  &  & \SA{يح}\\
 &  &  &  &  & \SA{يه} & \SA{نو} & \SA{ل} & \SA{يح} & \SA{كو} & \SA{مط} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كد} & \SA{ند} & \SA{يو} & \SA{ز} &  &  & \SA{يط}\\
 &  &  &  & \SA{ل} & \SA{ز} & \SA{كح} & \SA{يه} & \SA{ط} & \SA{مج} & \SA{كد} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مح} & \SA{مح} & \SA{لج} & \SA{يد} &  &  & \SA{ك}\\
 &  &  &  & \SA{مه} & \SA{ج} & \SA{مد} & \SA{لز} & \SA{لد} & \SA{كا} & \SA{يب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لو} & \SA{لز} & \SA{ز} & \SA{كط} &  &  & \SA{كا}\\
 &  &  & \SA{ل} & \SA{نب} & \SA{ا} & \SA{نب} & \SA{يح} & \SA{مز} & \SA{ي} & \SA{و} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{يه} & \SA{يه} & \SA{نح} &  &  & \SA{كب}\\
 &  &  & \SA{يه} & \SA{نو} & \SA{\AN{0}} & \SA{كو} & \SA{لط} & \SA{كج} & \SA{ه} & \SA{ج} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كد} & \SA{ل} & \SA{ل} & \SA{نو} & \SA{ا} &  & \SA{كج}\\
 &  & \SA{ل} & \SA{ز} & \SA{كح} & \SA{\AN{0}} & \SA{مج} & \SA{مط} & \SA{ما} & \SA{لب} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مح} & \SA{\AN{0}} & \SA{ا} & \SA{نج} & \SA{ج} &  & \SA{كد}\\
 &  & \SA{مه} & \SA{ج} & \SA{يد} & \SA{ل} & \SA{نا} & \SA{ند} & \SA{ك} & \SA{مو} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لو} & \SA{ا} & \SA{ب} & \SA{مو} & \SA{ز} &  & \SA{كه}\\
 & \SA{ل} & \SA{نب} & \SA{ا} & \SA{ز} & \SA{مه} & \SA{كه} & \SA{كز} & \SA{ي} & \SA{كج} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{ج} & \SA{د} & \SA{لب} & \SA{يه} &  & \SA{كو}\\
 & \SA{يه} & \SA{نو} & \SA{ل} & \SA{لج} & \SA{نب} & \SA{مب} & \SA{يج} & \SA{له} & \SA{يا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كد} & \SA{و} & \SA{ح} & \SA{د} & \SA{لا} &  & \SA{كز}\\
\SA{ل} & \SA{ز} & \SA{كح} & \SA{مه} & \SA{يو} & \SA{كو} & \SA{نا} & \SA{لو} & \SA{مز} & \SA{ه} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مح} & \SA{يب} & \SA{يو} & \SA{ح} & \SA{ب} & \SA{ا} & \SA{كح}\\
\bottomrule}{}\hss}
\Or{\AtKey{oP09}}{\hyperlink{eP09}{\color{Ochre}9}}{ولا محالة يكون وترها أقل من سبع روابع، لأن وتر كل قوس على أن المحيط ثلثمائة وستون والقطر مائة وعشرون لا يزيد على القوس بمثل ثلث سبعها. فإذا جعلنا في الدائرة مضلعا يكون ذلك أحد أضلاعه فيكون عدد أضلاعه ثمانمائة ألف ألف وثلثمائة وخمسة وثلثين ألفا ومائة وثمانية وستين ]\AN{805306368}[، ومرفوعه كان ا ب ح يو يب مح.}
\Or{}{}{ولما كان أول مراتب هذا العدد مخامسا فينبغي أن نستخرج مقدار الضلع الواحد بحيث لا يعتد إهمال الكسور بواحدة من المرتبة الثالثة عشرة، لأنا إذا ضربناه في ذلك العدد لا يعتد في المحيط بثامنة واحدة، لأن ضرب المخامس في الثالثة عشرة يحصل الثامنة.}
\Or{}{}{ولأن كان أول مراتب مقدار ضلع واحد أقل من سبع روابع وآخره إلى الثالثة عشرة، وضرب أقل من سبع روابع في الثالثة عشرة يكون أقل من سبعة من المرتبة السابعة عشرة، فينبغي أن لا يبلغ التفاوت في مربعه بذلك المقدار، وكذا في تمامه، وكذا في منحطه بمرتبة، وهكذا إلى أول العمل.}
\Or{}{}{فإذا استخرجنا الأوتار كما ذكرنا في الفصلين المتقدمين حتى يحصل محيط مضلع عدد أضلاعه ا ب ح يو يب مح واستقصيناه في العمل إلى المرتبة الثامنة عشرة يحصل المطلوب.}
\par\needspace{92pt}
\Or{\AtKey{oP10}\color{Ochre}}{\hyperlink{eP10}{\color{Ochre}10}}{الفصل الرابع في الأعمال.}
\Or{}{}{زدنا القطر وهو ب \AN{0} على ضلع المسدس وهو ا \AN{0} بلغ ج \AN{0}، رفعناه بمرتبة صار ج \AN{0} \AN{0} أخذنا جذره، وزدنا عليه ب \AN{0} ورفعنا المجموع بمرتبة وأخذنا جذره، وهكذا عملنا ثمانية وعشرين عملا.}
\Or{}{}{وما جاوزنا عن عمل بثانية إلا بعد استئناف العمل مرتين ثلثة مع احتياط ميزان العمل، وضرب الجذر الحاصل في نفسه واستئنافه مرتين ثلثة وزيادة باقي العمل على الحاصل الثاني المجموع مساويا للعدد إن صح العمل امتحانا وتيقنا لصحته، لئلا يقع سهو ويسري فيما بعده.}
\Or{}{}{ولما كانت الأرقام كثيرة لم نستعمل الأرقام التي لا يحتاج إلى استعمالها؛ وطريق استخراج الجذر وتحصيل المربع عن الجذر بهذا الوجه مما استنبطناه، وذلك أسهل طريق في هذا الباب. وأوردنا جداول الأعمال في هذا الفصل ليكون دستورا للمحاسبين ومنهاجا لمن أراد الوقوف على صحته، وجداول الأعمال هذه.}
\Or{\AtKey{oP11}}{\hyperlink{eP11}{\color{Ochre}11}}{بسم الله الرحمن الرحيم.}
\Or{}{}{العمل الأول ويحصل منه وتر ثلث المحيط وهو وتر تمام السدس.}
\par\needspace{60pt}
\Or{}{}{]رؤوس الأعمدة:[ الميزان، المرفوع مرتين، المرفوع مرة، الدرجة، الدقيقة، الثانية، الثالثة، الرابعة، الخامسة، السادسة، السابعة، الثامنة، التاسعة، العاشرة، الحادية عشر، الثانية عشر، الثالثة عشر، الرابعة عشر، الخامسة عشر، السادسة عشر، السابعة عشر، الثامنة عشر.}
\TabRow{\TabPiece{164.00mm}{\SA{ا | و}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{3.02mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{8.29mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.57mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.22mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.57mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{4.38mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.22mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{كه} &  & \SA{مد} &  & \SA{\AN{0}} &  & \SA{نو} &  & \SA{نز} &  & \SA{كز} &  & \SA{نح} &  & \SA{كب} &  & \SA{نه} &  & \SA{مج} &  & \SA{ا} & \\
\midrule
\SA{لا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{ج} & \\
\SA{مب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\SA{ا} &  &  & \SA{له} & \SA{ط} & \SA{ز} & \SA{مز} & \SA{لد} & \SA{مج} & \SA{نط} & \SA{مط} & \SA{مح} & \SA{مط} & \SA{ا} &  &  &  &  &  &  &  &  &  & \SA{ب} & \\
\SA{نو} &  &  & \SA{ند} & \SA{مه} & \SA{نب} & \SA{نا} & \SA{نج} & \SA{كد} & \SA{مد} & \SA{يج} & \SA{كج} & \SA{مز} & \SA{ا} &  &  &  &  &  &  &  & \SA{مط} & \SA{نو} & \SA{ا} & \\
\SA{كب} &  &  & \SA{ما} & \SA{كج} & \SA{يد} & \SA{نه} & \SA{م} & \SA{يح} & \SA{يه} & \SA{لو} & \SA{كه} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{يا} & \SA{ج} &  & \\
\SA{مب} &  &  & \SA{ب} & \SA{كه} & \SA{و} & \SA{ط} & \SA{نا} & \SA{ط} & \SA{لب} & \SA{كط} & \SA{كه} & \SA{ب} &  &  &  &  &  &  & \SA{كه} & \SA{م} & \SA{ط} & \SA{ج} &  & \\
\SA{مح} &  &  & \SA{لط} & \SA{نح} & \SA{ز} & \SA{مو} & \SA{مط} & \SA{ح} & \SA{مج} & \SA{و} &  &  &  &  &  &  &  &  & \SA{له} & \SA{يط} & \SA{ا} &  &  & \\
\SA{نح} &  &  & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  & \SA{د} & \SA{كح} & \SA{يب} & \SA{يو} & \SA{ا} &  &  & \\
\SA{نز} &  &  & \SA{مز} & \SA{ج ]ب[} & \SA{يب} & \SA{مط} & \SA{ج} & \SA{يح} & \SA{يه} & \SA{ج} &  &  &  &  &  &  & \SA{نو} & \SA{لا} & \SA{كب} & \SA{ج} &  &  &  & \\
 &  &  & \SA{ح} & \SA{يب} & \SA{ح} & \SA{نج} & \SA{كب} & \SA{نط} & \SA{يج} & \SA{ج} &  &  &  &  & \SA{د} & \SA{كح} & \SA{ج} & \SA{نه} & \SA{ك} & \SA{ج} &  &  &  & \SA{ند}\\
 &  &  & \SA{لط} & \SA{ن} & \SA{ج} & \SA{نو} & \SA{م} & \SA{يح} & \SA{ا} &  &  &  &  &  & \SA{نو} & \SA{لا} & \SA{نب} & \SA{لو} & \SA{ا} &  &  &  &  & \\
 &  &  & \SA{ل} & \SA{نب} & \SA{ن} & \SA{لو} & \SA{يب} & \SA{يو} & \SA{ا} &  &  &  & \SA{ط} & \SA{كد} & \SA{م} & \SA{ن} & \SA{لا} & \SA{لج} & \SA{ا} &  &  &  &  & \SA{يا}\\
 &  &  & \SA{ط} & \SA{نح} & \SA{يب} & \SA{يط} & \SA{كح} & \SA{ب} &  &  &  &  & \SA{نا} & \SA{له} & \SA{يه} & \SA{ما} & \SA{ك} & \SA{ج} &  &  &  &  &  & \\
 &  &  & \SA{نب} & \SA{ط} & \SA{لب} & \SA{كط} & \SA{كه} & \SA{ب} &  &  & \SA{ط} & \SA{يب} & \SA{د} & \SA{لط} & \SA{يج} & \SA{كز} & \SA{يز} & \SA{ج} &  &  &  &  &  & \SA{و}\\
 &  &  & \SA{يز} & \SA{مح} & \SA{م} & \SA{مط} & \SA{ب} &  &  &  & \SA{نا} & \SA{مز} & \SA{مو} & \SA{نو} & \SA{ا} & \SA{يد} & \SA{ج} &  &  &  &  &  &  & \\
 &  &  & \SA{مو} & \SA{لو} & \SA{يو} & \SA{مو} & \SA{ب} &  & \SA{يو} & \SA{يو} & \SA{يا} & \SA{ح} & \SA{نج} & \SA{كب} & \SA{نط} & \SA{يج} & \SA{ج} &  &  &  &  &  &  & \SA{كد}\\
 &  &  & \SA{لا} & \SA{يا} & \SA{كد} & \SA{ج} &  &  & \SA{مد} & \SA{مج} & \SA{لط} & \SA{لط} & \SA{نج} & \SA{لج} & \SA{ب} &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{نه} & \SA{ك} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{يو} & \SA{لب} & \SA{ح} & \SA{نح} & \SA{\AN{0}} & \SA{مه} & \SA{ما} & \SA{يج} & \SA{كه} & \SA{لب} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{لو}\\
 &  &  & \SA{كز} & \SA{يو} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{مد} & \SA{كز} & \SA{نا} & \SA{ا} & \SA{مج} & \SA{نح} & \SA{نز} & \SA{كه} & \SA{كح} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كه} & \SA{ن} & \SA{لو} & \SA{م} & \SA{يو} & \SA{يح} & \SA{مج} & \SA{ح} & \SA{ط} & \SA{لو} & \SA{كو} & \SA{ا} &  &  &  &  &  &  &  &  &  & \SA{يج}\\
 &  &  & \SA{له} & \SA{ط} & \SA{ز} & \SA{مز} & \SA{لد} & \SA{مج} & \SA{نط} & \SA{مط} & \SA{مح} & \SA{مط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كه} & \SA{كح} & \SA{ا} & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{مج}\\
 &  &  &  &  & \SA{مد} & \SA{\AN{0}} & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{لج}\\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  & \SA{نو} & \SA{ند} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  & \SA{نا}\\
 &  & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  & \SA{نز} & \SA{ند} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  & \SA{نو}\\
 &  & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  & \SA{كز} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  & \SA{لا}\\
 &  & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  & \SA{نح} & \SA{مد} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  & \SA{ه}\\
 &  & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  & \SA{كب} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  & \SA{مج}\\
 &  & \SA{ا} & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نه} & \SA{كو} & \SA{ج} &  &  & \SA{كه}\\
 &  & \SA{كح} & \SA{ا} & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{مج} & \SA{ب} &  & \\
 &  & \SA{ن} & \SA{كح} & \SA{ا} & \SA{نب} & \SA{نه} & \SA{نه} & \SA{نو} & \SA{مه} & \SA{ن} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\midrule
\multicolumn{25}{@{}p{164.00mm}@{}}{\raggedleft\arraybackslash \rule{0pt}{11.3pt}\SA{امتحانه بتحصيل مربعه}}\\[3pt]
 &  &  &  &  & \SA{نح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{لد} & \SA{ما} & \SA{مح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ي} & \SA{نج} & \SA{كد} & \SA{لد} & \SA{مب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{كا} & \SA{\AN{0}} & \SA{مد} & \SA{و} & \SA{ل} & \SA{كب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نو} & \SA{لو} & \SA{يز} & \SA{ل} & \SA{لح} & \SA{مو} & \SA{يه} & \SA{نو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{مو} & \SA{كد} & \SA{يه} & \SA{ي} & \SA{ك} & \SA{ح} & \SA{م} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{لو} & \SA{م} & \SA{د} & \SA{ح} & \SA{ك} & \SA{نا} & \SA{مج} & \SA{\AN{0}} & \SA{مب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ند} & \SA{يح} & \SA{يو} & \SA{كا} & \SA{لب} & \SA{ك} & \SA{نه} & \SA{\AN{0}} & \SA{و} & \SA{ل} & \SA{لا} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{ند} & \SA{ط} & \SA{ح} & \SA{ند} & \SA{كب} & \SA{\AN{0}} & \SA{ل} & \SA{لح} & \SA{يج} & \SA{كب} & \SA{كه} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ند} & \SA{ك} & \SA{يب} & \SA{كه} & \SA{نح} & \SA{\AN{0}} & \SA{كد} & \SA{يه} & \SA{كه} & \SA{كح} & \SA{نه} & \SA{يز} & \SA{مد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{يب} & \SA{نج} & \SA{كز} & \SA{\AN{0}} & \SA{لو} & \SA{م} & \SA{كب} & \SA{يا} & \SA{نه} & \SA{كب} & \SA{لب} & \SA{لا} & \SA{\AN{0}} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{نب} & \SA{نز} & \SA{\AN{0}} & \SA{ند} & \SA{يح} & \SA{نح} & \SA{كط} & \SA{ي} & \SA{ط} & \SA{ك} & \SA{م} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{نو} & \SA{\AN{0}} & \SA{ند} & \SA{لط} & \SA{نز} & \SA{يج} & \SA{ي} & \SA{كد} & \SA{ح} & \SA{يو} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ح} & \SA{م} & \SA{نز} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{لط} & \SA{كز} & \SA{كط} & \SA{يه} & \SA{يا} & \SA{لب} & \SA{مب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ك} & \SA{نا} & \SA{نا} & \SA{م} & \SA{كز} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{كح} & \SA{مه} & \SA{كج} & \SA{مح} & \SA{يط} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لب} & \SA{ك} & \SA{يه} & \SA{نب} & \SA{كا} & \SA{يط} & \SA{نح} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{مح} & \SA{ل} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ك} & \SA{كج} & \SA{مح} & \SA{ما} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ح} & \SA{ند} & \SA{ند} & \SA{ك} & \SA{مه} & \SA{كد} & \SA{لد} & \SA{ما} & \SA{كب} & \SA{\AN{0}} &  &  & \\
 &  & \SA{يز} & \SA{مد} & \SA{كب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{د} & \SA{ما} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{كه} & \SA{و} & \SA{نه} & \SA{ند} & \SA{ط} & \SA{ي} & \SA{نج} & \SA{مو} & \SA{يه} & \SA{نه} & \SA{\AN{0}} &  & \\
 &  & \SA{نه} & \SA{يب} & \SA{ك} & \SA{يح} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} & \SA{نج} & \SA{لط} & \SA{كه} & \SA{و} & \SA{كو} & \SA{يو} & \SA{كا} & \SA{ي} & \SA{ك} & \SA{كه} & \SA{لط} & \SA{مج} & \SA{\AN{0}} & \\
\midrule
 &  &  & \SA{لد} & \SA{يو} & \SA{ن} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{نا} & \SA{ج} & \SA{نه} & \SA{ب} & \SA{نه} & \SA{نج} & \SA{نز} & \SA{لا} & \SA{نز} & \SA{كه} & \SA{مز} & \SA{د} & \SA{له} & \SA{مد} &  & \\
 &  &  & \SA{لد} & \SA{يو} & \SA{ن} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{نا} & \SA{ج} & \SA{نه} & \SA{ب} & \SA{نه} & \SA{نج} & \SA{نز} & \SA{لا} & \SA{نز} & \SA{كه} & \SA{مز} & \SA{د} & \SA{له} & \SA{مد} &  & \\
 &  &  & \SA{كه} & \SA{ي} & \SA{يو} & \SA{لب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يو} & \SA{نب} & \SA{ط} & \SA{ند} & \SA{ط} & \SA{يب} & \SA{د} & \SA{نو} & \SA{د} & \SA{ح} & \SA{كه} & \SA{ن} & \SA{مط} & \SA{ل} & \SA{ا} & \\
 &  &  & \SA{كز} & \SA{يو} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ج} & \\
 &  &  &  &  & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{2}} &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{\AtKey{oP12}}{\hyperlink{eP12}{\color{Ochre}12}}{العمل الثاني ويحصل منه وتر تمام نصف سدس المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ب | يب}}{\TabType{\SAset}{6.7}{9.65}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.54mm}>{\centering\arraybackslash}p{5.54mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{4.70mm}>{\centering\arraybackslash}p{4.35mm}>{\centering\arraybackslash}p{5.61mm}>{\centering\arraybackslash}p{5.90mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{لح} &  & \SA{نو} &  & \SA{ز} &  & \SA{ما} &  & \SA{ب} &  & \SA{كه} &  & \SA{نز} &  & \SA{لط} &  & \SA{ند} &  & \SA{نه} &  & \SA{ا} & \\
\midrule
\SA{ج} &  &  &  & \SA{نز} & \SA{نح} & \SA{مح} & \SA{مب} & \SA{كب} & \SA{نو} & \SA{ا} & \SA{مب} & \SA{لا} & \SA{كه} & \SA{مد} & \SA{\AN{0}} & \SA{نو} & \SA{نز} & \SA{كز} & \SA{نح} & \SA{كب} & \SA{نه} & \SA{مج} & \SA{ج} & \\
\SA{ط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\SA{يد} &  &  & \SA{نو} & \SA{لو} & \SA{لط} & \SA{مو} & \SA{مج} & \SA{ج} & \SA{مط} & \SA{يا} & \SA{يا} & \SA{يب} &  &  &  &  &  &  &  &  &  &  & \SA{ب} & \\
\SA{نا} &  & \SA{مح} & \SA{لط} & \SA{مز} & \SA{و} & \SA{يو} & \SA{ل} & \SA{مد} & \SA{نط} & \SA{كز} & \SA{له} & \SA{يا} &  &  &  &  &  &  &  &  & \SA{كه} & \SA{م} & \SA{ب} & \\
\SA{مج} &  & \SA{يب} & \SA{يو} & \SA{مط} & \SA{لب} & \SA{ل} & \SA{يج} & \SA{يط} & \SA{مط} & \SA{مج} & \SA{له} &  &  &  &  &  &  &  &  &  & \SA{ل} & \SA{ج} &  & \\
\SA{د} &  & \SA{نط} & \SA{كب} & \SA{ك} & \SA{مح} & \SA{ل} & \SA{يج} & \SA{نط} & \SA{كج} & \SA{مو} & \SA{لد} &  &  &  &  &  &  &  & \SA{لو} & \SA{مح} & \SA{كز} & \SA{ج} &  & \SA{نه}\\
\SA{كب} &  & \SA{يج} & \SA{نج} & \SA{كح} & \SA{مد} & \SA{نط} & \SA{نط} & \SA{يط} & \SA{كه} & \SA{نز} &  &  &  &  &  &  &  &  & \SA{كب} & \SA{لد} & \SA{ب} &  &  & \\
\SA{مد} &  & \SA{مب} & \SA{يا} & \SA{يه} & \SA{ما} & \SA{مز} & \SA{لح} & \SA{ل} & \SA{ه} & \SA{ند} &  &  &  &  &  &  & \SA{كا} & \SA{لز} & \SA{م} & \SA{ل} & \SA{ب} &  &  & \SA{يب}\\
\SA{مو} &  & \SA{لا} & \SA{ما} & \SA{يج} & \SA{ج} & \SA{يب} & \SA{كا} & \SA{مط} & \SA{يط} & \SA{ج} &  &  &  &  &  &  & \SA{لو} & \SA{ن} & \SA{ما} & \SA{ج} &  &  &  & \\
 &  & \SA{نه} & \SA{لج} & \SA{لد} & \SA{لو} & \SA{نه} & \SA{نه} & \SA{ب} & \SA{يز} & \SA{ج} &  &  &  &  & \SA{ط} & \SA{\AN{0}} & \SA{نا} & \SA{يج} & \SA{م} & \SA{ج} &  &  &  & \SA{نز}\\
 &  & \SA{لو} & \SA{ز} & \SA{لط} & \SA{كو} & \SA{يو} & \SA{كه} & \SA{مو} & \SA{ب} &  &  &  &  &  & \SA{نا} & \SA{نه} & \SA{مه} & \SA{لو} & \SA{ا} &  &  &  &  & \\
 &  & \SA{نا} & \SA{نج} & \SA{يز} & \SA{يو} & \SA{كا} & \SA{ح} & \SA{مو} & \SA{ب} &  &  &  & \SA{كه} & \SA{م} & \SA{يز} & \SA{لج} & \SA{له} & \SA{لو} & \SA{ا} &  &  &  &  & \SA{ي}\\
 &  & \SA{مه} & \SA{يج} & \SA{كا} & \SA{ي} & \SA{نه} & \SA{يو} &  &  &  &  &  & \SA{\AN{0}} & \SA{د} & \SA{لد} & \SA{كب} & \SA{ي} &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{لط} & \SA{يط} & \SA{يز} & \SA{كز} & \SA{يه} &  &  &  & \SA{د} & \SA{م} & \SA{مط} & \SA{لط} & \SA{لح} & \SA{مج} & \SA{ز} &  &  &  &  &  &  & \SA{مج}\\
 &  & \SA{كه} & \SA{لد} & \SA{ا} & \SA{نج} & \SA{كز} & \SA{ا} &  &  &  & \SA{لح} & \SA{نا} & \SA{ي} & \SA{كد} & \SA{نه} & \SA{لح} & \SA{ب} &  &  &  &  &  &  & \\
 &  & \SA{و} & \SA{يح} & \SA{ه} & \SA{\AN{0}} & \SA{كه} & \SA{ا} &  & \SA{ا} & \SA{يب} & \SA{يج} & \SA{كح} & \SA{لو} & \SA{مب} & \SA{كد} & \SA{لح} & \SA{ب} &  &  &  &  &  &  & \SA{يط}\\
 &  & \SA{يط} & \SA{يو} & \SA{نو} & \SA{نب} & \SA{ب} &  &  & \SA{نه} & \SA{مط} & \SA{كد} & \SA{كج} & \SA{لد} & \SA{ما} & \SA{ل} &  &  &  &  &  &  &  &  & \\
 &  & \SA{له} & \SA{ي} & \SA{\AN{0}} & \SA{ن} & \SA{ب} & \SA{مط} & \SA{لد} & \SA{لز} & \SA{ن} & \SA{كج} & \SA{يط} & \SA{مه} & \SA{ب} & \SA{كز} &  &  &  &  &  &  &  &  & \SA{ن}\\
 &  & \SA{مد} & \SA{ه} & \SA{نو} & \SA{ب} &  & \SA{نج} & \SA{مز} & \SA{يز} & \SA{نط} & \SA{\AN{0}} & \SA{د} & \SA{مط} & \SA{لح} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{يو} & \SA{نو} & \SA{مه} & \SA{\AN{0}} & \SA{مه} & \SA{ي} & \SA{له} & \SA{ب} & \SA{كب} & \SA{لو} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{لد}\\
 &  &  &  &  & \SA{مب} & \SA{نب} & \SA{ز} & \SA{مز} & \SA{لب} & \SA{مح} & \SA{كه} & \SA{ا} & \SA{كز} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{ك} & \SA{ج} & \SA{و} & \SA{كد} & \SA{مج} & \SA{مج} & \SA{لو} & \SA{يد} & \SA{مط} & \SA{كو} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{لد}\\
 &  &  & \SA{نو} & \SA{لو} & \SA{لط} & \SA{مو} & \SA{مج} & \SA{ج} & \SA{مط} & \SA{يا} & \SA{يا} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لح} & \SA{نب} & \SA{يه} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{د}\\
 &  &  &  &  & \SA{نو} & \SA{يد} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{كح}\\
 &  &  &  &  &  &  & \SA{ز} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{كد}\\
 & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  & \SA{ما} & \SA{د} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  & \SA{له}\\
 & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  & \SA{ب} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  & \SA{نا}\\
 & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  & \SA{كه} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  & \SA{كد}\\
 & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  & \SA{نز} & \SA{يح} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  & \SA{ا}\\
 & \SA{يه} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  & \SA{لط} & \SA{مح} & \SA{نا} & \SA{ج} &  &  &  & \SA{كج}\\
 & \SA{نج} & \SA{يه} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ند} & \SA{ن} & \SA{ج} &  &  & \SA{مح}\\
 & \SA{يو} & \SA{نج} & \SA{يه} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نه} & \SA{ب} &  & \\
 & \SA{ج} & \SA{يو} & \SA{نج} & \SA{يه} & \SA{كب} & \SA{ه} & \SA{ن} & \SA{ند} & \SA{يط} & \SA{مط} & \SA{نا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\midrule
\multicolumn{25}{@{}p{164.00mm}@{}}{\raggedleft\arraybackslash \rule{0pt}{11.1pt}\SA{امتحانه بتحصيل مربعه}}\\[3pt]
 &  &  &  &  & \SA{مد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{ك} & \SA{م} & \SA{كب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لو} & \SA{لط} & \SA{ي} & \SA{ك} & \SA{د} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{كح} & \SA{مح} & \SA{يط} & \SA{م} & \SA{ج} & \SA{مج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مب} & \SA{يح} & \SA{يد} & \SA{لو} & \SA{ج} & \SA{كه} & \SA{لط} & \SA{نا} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ند} & \SA{ك} & \SA{لو} & \SA{ب} & \SA{مب} & \SA{لح} & \SA{مه} & \SA{مو} & \SA{يد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{مح} & \SA{ج} & \SA{نز} & \SA{كز} & \SA{ند} & \SA{مه} & \SA{ن} & \SA{يب} & \SA{ط} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{ا} & \SA{نا} & \SA{م} & \SA{ط} & \SA{لج} & \SA{لو} & \SA{يب} & \SA{يه} & \SA{ح} & \SA{ج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{نه} & \SA{يز} & \SA{كز} & \SA{مح} & \SA{و} & \SA{ط} & \SA{و} & \SA{ح} & \SA{مه} & \SA{ب} & \SA{لح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كو} & \SA{ا} & \SA{يه} & \SA{كا} & \SA{يح} & \SA{يج} & \SA{نا} & \SA{ه} & \SA{مب} & \SA{ب} & \SA{ن} & \SA{لد} & \SA{نو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{كط} & \SA{مب} & \SA{ا} & \SA{ن} & \SA{ه} & \SA{لج} & \SA{ح} & \SA{نز} & \SA{ا} & \SA{يب} & \SA{لد} & \SA{ك} & \SA{نا} & \SA{ز} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{نا} & \SA{لد} & \SA{كح} & \SA{\AN{0}} & \SA{مه} & \SA{ج} & \SA{نا} & \SA{ب} & \SA{مب} & \SA{كد} & \SA{كد} & \SA{ن} & \SA{كه} & \SA{و} & \SA{ما} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{و} & \SA{لد} & \SA{ط} & \SA{يح} & \SA{\AN{0}} & \SA{يه} & \SA{ا} & \SA{و} & \SA{لو} & \SA{كد} & \SA{لو} & \SA{يح} & \SA{و} & \SA{له} & \SA{لز} & \SA{ب} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{لح} & \SA{ا} & \SA{ط} & \SA{و} & \SA{و} & \SA{\AN{0}} & \SA{ن} & \SA{يه} & \SA{يب} & \SA{نج} & \SA{لج} & \SA{د} & \SA{ند} & \SA{لو} & \SA{ن} & \SA{ا} & \SA{كه} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{يج} & \SA{ج} & \SA{ا} & \SA{ج} & \SA{ب} & \SA{يو} & \SA{ا} & \SA{ك} & \SA{كج} & \SA{لط} & \SA{و} & \SA{لط} & \SA{كو} & \SA{مح} & \SA{ا} & \SA{نه} & \SA{كب} & \SA{نز} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{كد} & \SA{ح} & \SA{كا} & \SA{\AN{0}} & \SA{نح} & \SA{كه} & \SA{نب} & \SA{ا} & \SA{نه} & \SA{ب} & \SA{نز} & \SA{لح} & \SA{يح} & \SA{ا} & \SA{ل} & \SA{كب} & \SA{يه} & \SA{نب} & \SA{لط} & \SA{\AN{0}} &  &  & \\
 &  & \SA{و} & \SA{مح} & \SA{ب} & \SA{كو} & \SA{د} & \SA{يو} & \SA{لح} & \SA{يد} & \SA{\AN{0}} & \SA{ه} & \SA{يز} & \SA{ند} & \SA{ا} & \SA{يه} & \SA{يو} & \SA{يح} & \SA{نا} & \SA{مه} & \SA{له} & \SA{ند} & \SA{\AN{0}} &  & \\
 &  & \SA{ند} & \SA{ا} & \SA{كح} & \SA{له} & \SA{لب} & \SA{و} & \SA{مز} & \SA{د} & \SA{كب} & \SA{ا} & \SA{ن} & \SA{\AN{0}} & \SA{مه} & \SA{كج} & \SA{ج} & \SA{لز} & \SA{و} & \SA{له} & \SA{ل} & \SA{مط} & \SA{نه} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{ح} & \SA{كه} & \SA{مح} & \SA{يط} & \SA{كح} & \SA{نو} & \SA{م} & \SA{نز} & \SA{مو} & \SA{مح} & \SA{يه} & \SA{\AN{0}} & \SA{مز} & \SA{نه} & \SA{\AN{0}} & \SA{يح} & \SA{ا} & \SA{يا} & \SA{مز} & \SA{مد} & \SA{نو} & \SA{\AN{0}} & \\
 &  & \SA{ح} & \SA{كه} & \SA{مح} & \SA{يط} & \SA{كح} & \SA{نو} & \SA{م} & \SA{نز} & \SA{مو} & \SA{مح} & \SA{يه} & \SA{\AN{0}} & \SA{مز} & \SA{نه} & \SA{\AN{0}} & \SA{يح} & \SA{ا} & \SA{يا} & \SA{مز} & \SA{مد} & \SA{نو} & \SA{\AN{0}} & \\
 &  & \SA{\AN{0}} & \SA{د} & \SA{كد} & \SA{يو} & \SA{نب} & \SA{مط} & \SA{\AN{0}} & \SA{ا} & \SA{كح} & \SA{د} & \SA{\AN{0}} & \SA{كه} & \SA{ي} & \SA{ط} & \SA{ند} & \SA{كا} & \SA{كه} & \SA{لو} & \SA{مح} & \SA{كه} & \SA{ن} & \SA{ا} & \\
 &  & \SA{مد} & \SA{ه} & \SA{نو} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نز} & \SA{نح} & \SA{مح} & \SA{مب} & \SA{كب} & \SA{نو} & \SA{ا} & \SA{مب} & \SA{لا} & \SA{كه} & \SA{مد} & \SA{\AN{0}} & \SA{نو} & \SA{نز} & \SA{كز} & \SA{نح} & \SA{كب} & \SA{نه} & \SA{مج} & \SA{ج} & \\
 &  &  & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{3}} &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{\AtKey{oP13}}{\hyperlink{eP13}{\color{Ochre}13}}{العمل الثالث ويحصل منه وتر تمام ربع سدس المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ج | كد}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.18mm}>{\centering\arraybackslash}p{5.18mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.53mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{4.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.10mm}>{\centering\arraybackslash}p{4.69mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{كب} &  & \SA{مز} &  & \SA{مو} &  & \SA{ل} &  & \SA{كد} &  & \SA{مح} &  & \SA{ي} &  & \SA{كد} &  & \SA{نح} &  & \SA{نح} &  & \SA{ا} & \\
\midrule
\SA{يج} &  &  &  & \SA{مو} & \SA{مد} & \SA{كب} & \SA{د} & \SA{مج} & \SA{نا} & \SA{يد} & \SA{ط} & \SA{ج} & \SA{لح} & \SA{نو} & \SA{ز} & \SA{ما} & \SA{ب} & \SA{كه} & \SA{نز} & \SA{لط} & \SA{ند} & \SA{نه} & \SA{ج} & \\
\SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\SA{مد} &  &  & \SA{نو} & \SA{ط} & \SA{لز} & \SA{ز} & \SA{لز} & \SA{يج} & \SA{لا} & \SA{و} & \SA{نب} & \SA{نا} &  &  &  &  &  &  &  &  &  &  & \SA{ب} & \\
\SA{كو} &  & \SA{له} & \SA{لا} & \SA{يو} & \SA{ك} & \SA{لز} & \SA{نح} & \SA{م} & \SA{كح} & \SA{يح} & \SA{لج} & \SA{نا} &  &  &  &  &  &  &  &  & \SA{د} & \SA{نب} & \SA{ب} & \\
\SA{لح} &  & \SA{كه} & \SA{كد} & \SA{نج} & \SA{يو} & \SA{ل} & \SA{لح} & \SA{لب} & \SA{ب} & \SA{مح} & \SA{يح} &  &  &  &  &  &  &  &  &  & \SA{ن} & \SA{ج} &  & \\
\SA{لو} &  & \SA{يط} & \SA{يد} & \SA{و} & \SA{يو} & \SA{كز} & \SA{كو} & \SA{يج} & \SA{مز} & \SA{نا} & \SA{يه} &  &  &  &  &  &  &  & \SA{د} & \SA{د} & \SA{مط} & \SA{ج} &  & \SA{ا}\\
\SA{لز} &  & \SA{و} & \SA{ي} & \SA{مز} & \SA{\AN{0}} & \SA{ج} & \SA{يب} & \SA{يط} & \SA{يه} & \SA{نو} & \SA{ب} &  &  &  &  &  &  &  & \SA{نج} & \SA{له} & \SA{ا} &  &  & \\
\SA{مح} &  & \SA{لز} & \SA{ح} & \SA{نز} & \SA{نط} & \SA{ن} & \SA{كز} & \SA{لط} & \SA{كط} & \SA{ند} & \SA{ب} &  &  &  &  &  & \SA{لو} & \SA{لج} & \SA{ي} & \SA{له} & \SA{ا} &  &  & \SA{نو}\\
\SA{كز} &  & \SA{كط} & \SA{ا} & \SA{ن} & \SA{\AN{0}} & \SA{يب} & \SA{مد} & \SA{لط} & \SA{مه} & \SA{ا} &  &  &  &  &  &  & \SA{كو} & \SA{نا} & \SA{مب} &  &  &  &  & \\
 &  & \SA{م} & \SA{يد} & \SA{نز} & \SA{كا} & \SA{نز} & \SA{لو} & \SA{و} & \SA{مج} & \SA{ا} &  &  &  &  & \SA{م} & \SA{ا} & \SA{كح} & \SA{لط} & \SA{لط} &  &  &  &  & \SA{كط}\\
 &  & \SA{مط} & \SA{مو} & \SA{نب} & \SA{لح} & \SA{يد} & \SA{ز} & \SA{لج} & \SA{ب} &  &  &  &  &  & \SA{كز} & \SA{لط} & \SA{نح} & \SA{يا} & \SA{ج} &  &  &  &  & \\
 &  & \SA{ج} & \SA{يط} & \SA{ما} & \SA{لز} & \SA{نح} & \SA{ما} & \SA{ل} & \SA{ب} &  &  &  & \SA{كد} & \SA{لح} & \SA{م} & \SA{كو} & \SA{كا} & \SA{ي} & \SA{ج} &  &  &  &  & \SA{مد}\\
 &  & \SA{مو} & \SA{كز} & \SA{يا} & \SA{ا} & \SA{يو} & \SA{كه} & \SA{ب} &  &  &  &  & \SA{يد} & \SA{يح} & \SA{مز} & \SA{يب} & \SA{لز} & \SA{ا} &  &  &  &  &  & \\
 &  & \SA{ه} & \SA{نح} & \SA{\AN{0}} & \SA{ه} & \SA{مو} & \SA{كب} & \SA{ب} &  &  & \SA{لو} & \SA{لج} & \SA{لح} & \SA{ك} & \SA{مج} & \SA{ي} & \SA{له} & \SA{ا} &  &  &  &  &  & \SA{لط}\\
 &  & \SA{ما} & \SA{كط} & \SA{ي} & \SA{نو} & \SA{كط} & \SA{ب} &  &  &  & \SA{لج} & \SA{كط} & \SA{له} & \SA{نز} & \SA{ج} & \SA{ب} & \SA{ب} &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{مط} & \SA{ا} & \SA{مد} & \SA{كو} & \SA{ب} &  & \SA{\AN{0}} & \SA{يه} & \SA{كد} & \SA{مح} & \SA{ي} & \SA{كد} & \SA{نح} & \SA{نح} & \SA{ا} &  &  &  &  &  &  & \SA{ب}\\
 &  & \SA{كب} & \SA{م} & \SA{ح} & \SA{يب} & \SA{ج} &  &  & \SA{نا} & \SA{نط} & \SA{ح} & \SA{ما} & \SA{كد} & \SA{لج} & \SA{ه} & \SA{ج} &  &  &  &  &  &  &  & \\
 &  & \SA{ما} & \SA{كو} & \SA{كا} & \SA{ي} & \SA{ج} & \SA{يو} & \SA{له} & \SA{لد} & \SA{يج} & \SA{لد} & \SA{د} & \SA{لج} & \SA{كه} & \SA{ب} & \SA{ج} &  &  &  &  &  &  &  & \SA{كب}\\
 &  & \SA{ما} & \SA{يج} & \SA{مز} & \SA{ا} &  & \SA{مح} & \SA{ز} & \SA{يز} & \SA{مو} & \SA{لد} & \SA{لو} & \SA{نا} & \SA{ز} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{مط} & \SA{م} & \SA{يب} & \SA{كد} & \SA{ن} & \SA{نه} & \SA{نب} & \SA{كط} & \SA{كج} & \SA{و} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{مح}\\
 &  &  &  &  & \SA{نه} & \SA{ما} & \SA{له} & \SA{مج} & \SA{كو} & \SA{ن} & \SA{ما} & \SA{و} & \SA{كح} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{لو} & \SA{يح} & \SA{لد} & \SA{نح} & \SA{كط} & \SA{نه} & \SA{مج} & \SA{مط} & \SA{يد} & \SA{كز} & \SA{ا} &  &  &  &  &  &  &  &  &  & \SA{يد}\\
 &  &  & \SA{كب} & \SA{لد} & \SA{لج} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{و}\\
 &  &  &  &  & \SA{مز} & \SA{لب} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نه}\\
 &  &  &  &  &  &  & \SA{مو} & \SA{\AN{0}} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{كا}\\
 & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  & \SA{ل} & \SA{مح} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  & \SA{د}\\
 & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  & \SA{كد} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  & \SA{ط}\\
 & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  & \SA{مح} & \SA{ك} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  & \SA{نه}\\
 & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  & \SA{ي} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  & \SA{نو}\\
 & \SA{لج} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  & \SA{كد} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  & \SA{كب}\\
 & \SA{لد} & \SA{لج} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نح} & \SA{نو} & \SA{ج} &  &  & \SA{نح}\\
 & \SA{مد} & \SA{لد} & \SA{لج} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نح} & \SA{ب} &  & \\
 & \SA{يج} & \SA{مد} & \SA{لد} & \SA{لج} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{كا} & \SA{مح} & \SA{نو} & \SA{نز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\midrule
 &  &  &  &  & \SA{مح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{كد} & \SA{مو} & \SA{لز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كد} & \SA{مو} & \SA{مو} & \SA{له} & \SA{لو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{يط} & \SA{مو} & \SA{له} & \SA{مح} & \SA{لد} & \SA{لح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} & \SA{مح} & \SA{يد} & \SA{مح} & \SA{لد} & \SA{مد} & \SA{لو} & \SA{كو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ي} & \SA{و} & \SA{كد} & \SA{يد} & \SA{مد} & \SA{لو} & \SA{ح} & \SA{كه} & \SA{مد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{\AN{0}} & \SA{و} & \SA{يب} & \SA{يه} & \SA{ح} & \SA{كه} & \SA{لب} & \SA{مب} & \SA{د} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مح} & \SA{كح} & \SA{ك} & \SA{و} & \SA{كد} & \SA{ي} & \SA{لب} & \SA{مب} & \SA{نب} & \SA{ج} & \SA{يج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{كد} & \SA{ل} & \SA{ك} & \SA{د} & \SA{لو} & \SA{يز} & \SA{نب} & \SA{ج} & \SA{لد} & \SA{يب} & \SA{كب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{يه} & \SA{مح} & \SA{ك} & \SA{ك} & \SA{ز} & \SA{لو} & \SA{ا} & \SA{لد} & \SA{يب} & \SA{يو} & \SA{كا} & \SA{مز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{كد} & \SA{ي} & \SA{يب} & \SA{له} & \SA{م} & \SA{\AN{0}} & \SA{يب} & \SA{ه} & \SA{يو} & \SA{كا} & \SA{كو} & \SA{مه} & \SA{مو} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{يج} & \SA{لو} & \SA{يز} & \SA{يب} & \SA{ج} & \SA{ي} & \SA{ب} & \SA{مح} & \SA{ح} & \SA{كو} & \SA{مه} & \SA{كح} & \SA{مد} & \SA{ل} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{\AN{0}} & \SA{كب} & \SA{لو} & \SA{ا} & \SA{كد} & \SA{ي} & \SA{م} & \SA{ج} & \SA{مح} & \SA{يح} & \SA{كح} & \SA{مد} & \SA{\AN{0}} & \SA{كط} & \SA{كد} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{مد} & \SA{لج} & \SA{\AN{0}} & \SA{ب} & \SA{يب} & \SA{ه} & \SA{لو} & \SA{يز} & \SA{ن} & \SA{ز} & \SA{كد} & \SA{يح} & \SA{\AN{0}} & \SA{كط} & \SA{يب} & \SA{كج} & \SA{مح} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{لد} & \SA{د} & \SA{ج} & \SA{ل} & \SA{و} & \SA{مح} & \SA{ح} & \SA{لو} & \SA{لز} & \SA{م} & \SA{ز} & \SA{\AN{0}} & \SA{يب} & \SA{يب} & \SA{كج} & \SA{كد} & \SA{مو} & \SA{ي} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{ح} & \SA{ج} & \SA{نح} & \SA{ط} & \SA{\AN{0}} & \SA{يا} & \SA{مح} & \SA{يح} & \SA{مح} & \SA{لو} & \SA{\AN{0}} & \SA{ه} & \SA{لو} & \SA{ط} & \SA{كد} & \SA{مو} & \SA{م} & \SA{ط} & \SA{كد} & \SA{\AN{0}} &  &  & \\
 &  & \SA{ا} & \SA{يا} & \SA{ي} & \SA{نب} & \SA{يو} & \SA{ل} & \SA{كج} & \SA{كد} & \SA{يح} & \SA{\AN{0}} & \SA{كد} & \SA{\AN{0}} & \SA{د} & \SA{يب} & \SA{يط} & \SA{م} & \SA{ط} & \SA{يب} & \SA{كج} & \SA{نح} & \SA{\AN{0}} &  & \\
 &  & \SA{مو} & \SA{د} & \SA{يد} & \SA{يز} & \SA{ب} & \SA{لو} & \SA{\AN{0}} & \SA{كج} & \SA{\AN{0}} & \SA{يب} & \SA{يب} & \SA{يط} & \SA{\AN{0}} & \SA{ح} & \SA{\AN{0}} & \SA{د} & \SA{يب} & \SA{كج} & \SA{د} & \SA{نو} & \SA{نح} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{ح} & \SA{كا} & \SA{نه} & \SA{نو} & \SA{نب} & \SA{نج} & \SA{لج} & \SA{نه} & \SA{كط} & \SA{مو} & \SA{نو} & \SA{و} & \SA{لط} & \SA{مج} & \SA{يط} & \SA{مج} & \SA{لز} & \SA{نو} & \SA{نا} & \SA{ند} & \SA{نط} &  & \\
 &  & \SA{ح} & \SA{كا} & \SA{نه} & \SA{نو} & \SA{نب} & \SA{نج} & \SA{لج} & \SA{نه} & \SA{كط} & \SA{مو} & \SA{نو} & \SA{و} & \SA{لط} & \SA{مج} & \SA{يط} & \SA{مج} & \SA{لز} & \SA{نو} & \SA{نا} & \SA{ند} & \SA{نط} &  & \\
 &  & \SA{ج} & \SA{د} & \SA{ح} & \SA{مط} & \SA{لو} & \SA{يو} & \SA{له} & \SA{\AN{0}} & \SA{يه} & \SA{لو} & \SA{ط} & \SA{كد} & \SA{لح} & \SA{م} & \SA{ا} & \SA{لو} & \SA{ط} & \SA{د} & \SA{نو} & \SA{د} & \SA{نو} & \SA{ا} & \\
 &  & \SA{ما} & \SA{يج} & \SA{مز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مو} & \SA{مد} & \SA{كب} & \SA{د} & \SA{مج} & \SA{نا} & \SA{يد} & \SA{ط} & \SA{ج} & \SA{لح} & \SA{نو} & \SA{ز} & \SA{ما} & \SA{ب} & \SA{كه} & \SA{نز} & \SA{لط} & \SA{ند} & \SA{نه} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الرابع ويحصل منه وتر تمام قوس هي جزء من ثمانية وأربعين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{د | مح}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{5.42mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.57mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.57mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.42mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.93mm}>{\centering\arraybackslash}p{5.22mm}>{\centering\arraybackslash}p{5.22mm}>{\centering\arraybackslash}p{5.57mm}>{\centering\arraybackslash}p{5.06mm}>{\centering\arraybackslash}p{5.06mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.22mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{يب} &  & \SA{ج} &  & \SA{كو} &  & \SA{يد} &  & \SA{كه} &  & \SA{يز} &  & \SA{ج} &  & \SA{له} &  & \SA{مد} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{لط} &  &  &  & \SA{كز} & \SA{مح} & \SA{لز} & \SA{لو} & \SA{لح} & \SA{كو} & \SA{مد} & \SA{د} & \SA{يج} & \SA{كب} & \SA{مز} & \SA{مو} & \SA{ل} & \SA{كد} & \SA{مح} & \SA{ي} & \SA{كد} & \SA{نح} & \SA{نح} & \SA{ج} & \\
\SA{ي} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\SA{ي} &  &  & \SA{لو} & \SA{يب} & \SA{يد} & \SA{يه} & \SA{مح} & \SA{مط} & \SA{يد} & \SA{لد} & \SA{ك} & \SA{لو} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{ب} & \\
\SA{كح} &  & \SA{ا} & \SA{ي} & \SA{نب} & \SA{مه} & \SA{مح} & \SA{لح} & \SA{يو} & \SA{لد} & \SA{نز} & \SA{لط} & \SA{له} & \SA{ب} &  &  &  &  &  &  &  & \SA{ا} & \SA{نو} & \SA{ب} & \\
\SA{لج} &  & \SA{نط} & \SA{كه} & \SA{ك} & \SA{كح} & \SA{كو} & \SA{ط} & \SA{لج} & \SA{م} & \SA{لو} & \SA{م} &  &  &  &  &  &  &  &  &  & \SA{نز} & \SA{ب} &  & \\
\SA{مه} &  & \SA{د} & \SA{ما} & \SA{مح} & \SA{كد} & \SA{مح} & \SA{ه} & \SA{ما} & \SA{نا} & \SA{ند} & \SA{لط} &  &  &  &  &  &  &  & \SA{يو} & \SA{د} & \SA{نه} & \SA{ب} &  & \SA{يح}\\
\SA{مز} &  & \SA{نه} & \SA{مد} & \SA{لا} & \SA{ج} & \SA{لح} & \SA{ج} & \SA{نب} & \SA{مح} & \SA{ما} &  &  &  &  &  &  &  &  & \SA{ند} & \SA{يط} & \SA{ب} &  &  & \\
\SA{لب} &  & \SA{ما} & \SA{مح} & \SA{كد} & \SA{مح} & \SA{ه} & \SA{ما} & \SA{نا} & \SA{ند} & \SA{لط} &  &  &  &  &  &  & \SA{كه} & \SA{م} & \SA{ما} & \SA{يط} & \SA{ب} &  &  & \SA{ط}\\
\SA{يو} &  & \SA{يد} & \SA{نو} & \SA{و} & \SA{يه} & \SA{لب} & \SA{كب} & \SA{\AN{0}} & \SA{ند} & \SA{ا} &  &  &  &  &  &  & \SA{نط} & \SA{ز} & \SA{يج} &  &  &  &  & \\
 &  & \SA{كح} & \SA{لج} & \SA{يه} & \SA{د} & \SA{مج} & \SA{لو} & \SA{مه} & \SA{نا} & \SA{ا} &  &  &  &  & \SA{ط} & \SA{ل} & \SA{كز} & \SA{نح} & \SA{يا} &  &  &  &  & \SA{يز}\\
 &  & \SA{مو} & \SA{كب} & \SA{نا} & \SA{ي} & \SA{مط} & \SA{مه} & \SA{يد} & \SA{ب} &  &  &  &  &  & \SA{لز} & \SA{\AN{0}} & \SA{لب} & \SA{ط} & \SA{ا} &  &  &  &  & \\
 &  & \SA{مو} & \SA{ط} & \SA{لز} & \SA{لج} & \SA{ب} & \SA{مج} & \SA{يا} & \SA{ب} &  &  &  & \SA{مط} & \SA{مو} & \SA{نا} & \SA{يه} & \SA{نا} & \SA{ز} & \SA{ا} &  &  &  &  & \SA{مج}\\
 &  & \SA{\AN{0}} & \SA{يج} & \SA{يد} & \SA{لز} & \SA{مو} & \SA{ب} & \SA{ج} &  &  &  &  & \SA{لج} & \SA{\AN{0}} & \SA{مو} & \SA{مد} & \SA{م} & \SA{ا} &  &  &  &  &  & \\
 &  & \SA{ز} & \SA{نو} & \SA{لد} & \SA{نب} & \SA{لو} & \SA{نط} & \SA{ب} &  &  & \SA{كه} & \SA{ك} & \SA{مد} & \SA{يب} & \SA{ط} & \SA{مز} & \SA{لط} & \SA{ا} &  &  &  &  &  & \SA{ك}\\
 &  & \SA{نج} & \SA{يو} & \SA{لط} & \SA{مد} & \SA{ط} & \SA{ج} &  &  &  & \SA{لط} & \SA{نب} & \SA{مح} & \SA{مز} & \SA{لو} & \SA{نز} &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{نه} & \SA{ن} & \SA{له} & \SA{ز} & \SA{ج} &  & \SA{يو} & \SA{مج} & \SA{ز} & \SA{لب} & \SA{كا} & \SA{مح} & \SA{نب} & \SA{نه} &  &  &  &  &  &  &  & \SA{لح}\\
 &  & \SA{مد} & \SA{كا} & \SA{مح} & \SA{ح} & \SA{ب} &  &  & \SA{ي} & \SA{ا} & \SA{لب} & \SA{ك} & \SA{كز} & \SA{نط} & \SA{مج} & \SA{ا} &  &  &  &  &  &  &  & \\
 &  & \SA{كج} & \SA{لج} & \SA{مج} & \SA{ز} & \SA{ب} & \SA{يو} & \SA{يط} & \SA{نب} & \SA{ه} & \SA{نا} & \SA{كب} & \SA{لح} & \SA{مو} & \SA{مج} & \SA{ا} &  &  &  &  &  &  &  & \SA{نز}\\
 &  & \SA{كا} & \SA{مح} & \SA{د} & \SA{ا} &  & \SA{ك} & \SA{يط} & \SA{يح} & \SA{نه} & \SA{م} & \SA{نز} & \SA{مح} & \SA{يب} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ط} & \SA{لو} & \SA{كو} & \SA{لا} & \SA{مد} & \SA{يط} & \SA{ل} & \SA{كز} & \SA{نح} & \SA{يا} &  &  &  &  &  &  &  &  &  & \SA{نه}\\
 &  &  &  &  & \SA{لط} & \SA{ا} & \SA{ند} & \SA{مز} & \SA{لج} & \SA{له} & \SA{ي} & \SA{ل} & \SA{ن} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كد} & \SA{يد} & \SA{كه} & \SA{مو} & \SA{ه} & \SA{نح} & \SA{يح} & \SA{ا} & \SA{ن} & \SA{نج} & \SA{مز} &  &  &  &  &  &  &  &  &  &  & \SA{مو}\\
 &  &  & \SA{لو} & \SA{يب} & \SA{يد} & \SA{يه} & \SA{مح} & \SA{مط} & \SA{يد} & \SA{لد} & \SA{ك} & \SA{لو} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يب} & \SA{و} & \SA{نب} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{نج}\\
 &  &  &  &  & \SA{ج} & \SA{نب} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{لح}\\
 &  &  &  &  &  &  & \SA{كو} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ط}\\
 & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  & \SA{يد} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{كح}\\
 & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{كه} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{مح}\\
 & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{يز} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{و}\\
 & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{ج} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{مه}\\
 & \SA{نب} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{له} & \SA{كح} & \SA{نط} & \SA{ج} &  &  &  & \SA{ز}\\
 & \SA{و} & \SA{نب} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{مد} & \SA{نح} & \SA{ج} &  &  & \SA{مو}\\
 & \SA{كد} & \SA{و} & \SA{نب} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نط} & \SA{ب} &  & \\
 & \SA{لط} & \SA{كد} & \SA{و} & \SA{نب} & \SA{كح} & \SA{ن} & \SA{لد} & \SA{و} & \SA{ي} & \SA{كط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\midrule
 &  &  &  &  & \SA{لب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{كح} & \SA{لا} & \SA{مز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كح} & \SA{كج} & \SA{يج} & \SA{مو} & \SA{مه} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{يح} & \SA{كح} & \SA{لد} & \SA{يه} & \SA{مد} & \SA{لج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{كه} & \SA{كز} & \SA{\AN{0}} & \SA{لج} & \SA{كز} & \SA{لب} & \SA{كح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{ب} & \SA{يه} & \SA{كو} & \SA{يب} & \SA{كد} & \SA{لب} & \SA{كز} & \SA{ي} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يج} & \SA{يه} & \SA{ب} & \SA{يه} & \SA{يط} & \SA{لب} & \SA{ك} & \SA{ن} & \SA{ط} & \SA{ي} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مه} & \SA{يب} & \SA{لط} & \SA{ا} & \SA{ك} & \SA{يو} & \SA{ك} & \SA{ز} & \SA{ن} & \SA{ط} & \SA{لط} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{كا} & \SA{ط} & \SA{كد} & \SA{ا} & \SA{ن} & \SA{ه} & \SA{ك} & \SA{ز} & \SA{كا} & \SA{لح} & \SA{يب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مه} & \SA{يج} & \SA{نو} & \SA{ز} & \SA{ل} & \SA{\AN{0}} & \SA{ن} & \SA{ه} & \SA{لو} & \SA{كح} & \SA{مح} & \SA{يا} & \SA{ج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} & \SA{م} & \SA{يا} & \SA{ن} & \SA{ب} & \SA{ل} & \SA{\AN{0}} & \SA{مه} & \SA{كب} & \SA{مح} & \SA{ح} & \SA{نز} & \SA{ب} & \SA{كو} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{لب} & \SA{و} & \SA{ي} & \SA{د} & \SA{ن} & \SA{ب} & \SA{نز} & \SA{ا} & \SA{\AN{0}} & \SA{ز} & \SA{يب} & \SA{ب} & \SA{لد} & \SA{كه} & \SA{يد} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{ك} & \SA{ب} & \SA{ي} & \SA{د} & \SA{ج} & \SA{يا} & \SA{لو} & \SA{\AN{0}} & \SA{مه} & \SA{ا} & \SA{د} & \SA{يط} & \SA{مو} & \SA{يج} & \SA{كه} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{د} & \SA{ك} & \SA{ب} & \SA{يه} & \SA{يو} & \SA{كد} & \SA{ج} & \SA{ط} & \SA{\AN{0}} & \SA{ي} & \SA{يه} & \SA{يو} & \SA{ي} & \SA{له} & \SA{كد} & \SA{يز} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{ك} & \SA{د} & \SA{و} & \SA{ط} & \SA{\AN{0}} & \SA{ه} & \SA{نا} & \SA{\AN{0}} & \SA{يح} & \SA{ا} & \SA{ي} & \SA{ح} & \SA{ك} & \SA{يح} & \SA{مج} & \SA{يو} & \SA{ج} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{ل} & \SA{\AN{0}} & \SA{ند} & \SA{يو} & \SA{مح} & \SA{ب} & \SA{يه} & \SA{ا} & \SA{كب} & \SA{ز} & \SA{مب} & \SA{\AN{0}} & \SA{له} & \SA{يد} & \SA{كح} & \SA{يب} & \SA{نز} & \SA{ب} & \SA{له} & \SA{\AN{0}} &  &  & \\
 &  & \SA{ب} & \SA{نز} & \SA{ا} & \SA{يب} & \SA{ه} & \SA{مب} & \SA{\AN{0}} & \SA{ن} & \SA{ي} & \SA{نح} & \SA{ج} & \SA{يه} & \SA{ا} & \SA{نه} & \SA{ط} & \SA{يب} & \SA{ب} & \SA{كه} & \SA{لد} & \SA{مد} & \SA{\AN{0}} &  & \\
 &  & \SA{مح} & \SA{ز} & \SA{لو} & \SA{\AN{0}} & \SA{يح} & \SA{ا} & \SA{د} & \SA{و} & \SA{ن} & \SA{ه} & \SA{ه} & \SA{ز} & \SA{نا} & \SA{\AN{0}} & \SA{مه} & \SA{ا} & \SA{م} & \SA{كه} & \SA{يو} & \SA{مج} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{لز} & \SA{نج} & \SA{ط} & \SA{مط} & \SA{يح} & \SA{م} & \SA{يج} & \SA{له} & \SA{ن} & \SA{يط} & \SA{لا} & \SA{يو} & \SA{نا} & \SA{يح} & \SA{مه} & \SA{نط} & \SA{يج} & \SA{نز} & \SA{كه} & \SA{كح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{لز} & \SA{نج} & \SA{ط} & \SA{مط} & \SA{يح} & \SA{م} & \SA{يج} & \SA{له} & \SA{ن} & \SA{يط} & \SA{لا} & \SA{يو} & \SA{نا} & \SA{يح} & \SA{مه} & \SA{نط} & \SA{يج} & \SA{نز} & \SA{كه} & \SA{كح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كه} & \SA{كد} & \SA{ب} & \SA{ط} & \SA{\AN{0}} & \SA{يو} & \SA{يا} & \SA{يو} & \SA{ج} & \SA{كه} & \SA{ي} & \SA{مط} & \SA{د} & \SA{ط} & \SA{\AN{0}} & \SA{كه} & \SA{ك} & \SA{يو} & \SA{لب} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{كا} & \SA{مح} & \SA{د} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كز} & \SA{مح} & \SA{لز} & \SA{لو} & \SA{لح} & \SA{كو} & \SA{مد} & \SA{د} & \SA{يج} & \SA{كب} & \SA{مز} & \SA{مو} & \SA{ل} & \SA{كد} & \SA{مح} & \SA{ي} & \SA{كد} & \SA{نح} & \SA{نح} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{1}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الخامس ويحصل منه وتر تمام قوس هي جزء من ستة وتسعين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ه | ا لو}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.44mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.51mm}>{\centering\arraybackslash}p{5.80mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{4.92mm}>{\centering\arraybackslash}p{4.92mm}>{\centering\arraybackslash}p{5.51mm}>{\centering\arraybackslash}p{5.51mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{يز} &  & \SA{م} &  & \SA{م} &  & \SA{له} &  & \SA{كو} &  & \SA{و} &  & \SA{مب} &  & \SA{ح} &  & \SA{نو} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{نه} &  &  &  & \SA{يو} & \SA{لب} & \SA{مز} & \SA{مه} & \SA{لج} & \SA{كح} & \SA{ي} & \SA{ي} & \SA{لط} & \SA{يب} & \SA{ج} & \SA{كو} & \SA{يد} & \SA{كه} & \SA{يز} & \SA{ج} & \SA{له} & \SA{مد} & \SA{نط} & \SA{ج} & \\
\SA{مد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\SA{يد} &  &  & \SA{يا} & \SA{لا} & \SA{مط} & \SA{مز} & \SA{كز} & \SA{ك} & \SA{ط} & \SA{ن} & \SA{مط} & \SA{مب} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{ب} & \\
\SA{نح} &  & \SA{\AN{0}} & \SA{نب} & \SA{لج} & \SA{كد} & \SA{مه} & \SA{مح} & \SA{يا} & \SA{نز} & \SA{نه} & \SA{نب} & \SA{لط} & \SA{ج} &  &  &  &  &  &  &  & \SA{ا} & \SA{نو} & \SA{ب} & \\
\SA{يط} &  & \SA{\AN{0}} & \SA{يط} & \SA{نز} & \SA{كد} & \SA{ب} & \SA{لط} & \SA{ح} & \SA{يب} & \SA{ند} & \SA{نو} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{مج} & \SA{ج} &  & \\
\SA{لد} &  & \SA{ه} & \SA{لط} & \SA{يط} & \SA{\AN{0}} & \SA{كز} & \SA{مه} & \SA{مه} & \SA{ك} & \SA{ند} & \SA{نه} & \SA{ب} &  &  &  &  &  &  & \SA{يو} & \SA{\AN{0}} & \SA{مج} & \SA{ج} &  & \\
\SA{ند} &  & \SA{نه} & \SA{لط} & \SA{لز} & \SA{كد} & \SA{له} & \SA{نج} & \SA{كب} & \SA{نا} & \SA{نط} &  &  &  &  &  &  &  &  & \SA{مز} & \SA{لد} &  &  &  & \\
\SA{كط} &  & \SA{نط} & \SA{لح} & \SA{كد} & \SA{\AN{0}} & \SA{لط} & \SA{ج} & \SA{يب} & \SA{نح} & \SA{نه} &  &  &  &  &  &  & \SA{د} & \SA{نز} & \SA{نح} & \SA{لا} &  &  &  & \SA{لب}\\
\SA{لد} &  & \SA{نو} & \SA{\AN{0}} & \SA{يج} & \SA{كد} & \SA{نو} & \SA{مط} & \SA{ي} & \SA{نج} & \SA{ج} &  &  &  &  &  &  & \SA{كا} & \SA{ك} & \SA{مح} & \SA{ب} &  &  &  & \\
 &  & \SA{نح} & \SA{كد} & \SA{كز} & \SA{كد} & \SA{مط} & \SA{لب} & \SA{نب} & \SA{نا} & \SA{ج} &  &  &  &  & \SA{كد} & \SA{ما} & \SA{له} & \SA{ند} & \SA{مز} & \SA{ب} &  &  &  & \SA{كو}\\
 &  & \SA{نح} & \SA{له} & \SA{مه} & \SA{نط} & \SA{و} & \SA{يز} & \SA{يح} & \SA{ا} &  &  &  &  &  & \SA{ب} & \SA{لج} & \SA{مه} & \SA{كه} &  &  &  &  &  & \\
 &  & \SA{ن} & \SA{د} & \SA{م} & \SA{ل} & \SA{لج} & \SA{نز} & \SA{يه} & \SA{ا} &  &  &  & \SA{لو} & \SA{كد} & \SA{مد} & \SA{يج} & \SA{نط} & \SA{كج} &  &  &  &  &  & \SA{كب}\\
 &  & \SA{ح} & \SA{لا} & \SA{ه} & \SA{كط} & \SA{لج} & \SA{يط} & \SA{ب} &  &  &  &  & \SA{لو} & \SA{لح} & \SA{يز} & \SA{يط} & \SA{مو} & \SA{ا} &  &  &  &  &  & \\
 &  & \SA{يح} & \SA{مج} & \SA{نا} & \SA{لز} & \SA{نه} & \SA{يه} & \SA{ب} &  &  & \SA{يو} & \SA{كج} & \SA{كط} & \SA{لب} & \SA{لط} & \SA{نو} & \SA{مج} & \SA{ا} &  &  &  &  &  & \SA{ج}\\
 &  & \SA{ن} & \SA{مز} & \SA{يج} & \SA{نا} & \SA{لز} & \SA{ج} &  &  &  & \SA{ند} & \SA{يه} & \SA{ز} & \SA{و} & \SA{لح} & \SA{كب} & \SA{ب} &  &  &  &  &  &  & \\
 &  & \SA{مز} & \SA{لط} & \SA{ج} & \SA{نج} & \SA{له} & \SA{ج} &  & \SA{كه} & \SA{م} & \SA{ل} & \SA{ز} & \SA{ط} & \SA{ل} & \SA{نه} & \SA{يط} & \SA{ب} &  &  &  &  &  &  & \SA{م}\\
 &  & \SA{ج} & \SA{ح} & \SA{ي} & \SA{نح} & \SA{ا} &  &  & \SA{ج} & \SA{ل} & \SA{كج} & \SA{ح} & \SA{نح} & \SA{له} & \SA{مب} & \SA{ب} &  &  &  &  &  &  &  & \\
 &  & \SA{كه} & \SA{يو} & \SA{نو} & \SA{نه} & \SA{ا} & \SA{م} & \SA{و} & \SA{كز} & \SA{له} & \SA{ح} & \SA{لو} & \SA{نا} & \SA{ند} & \SA{لط} & \SA{ب} &  &  &  &  &  &  &  & \SA{ج}\\
 &  & \SA{لح} & \SA{نا} & \SA{يج} & \SA{ب} &  & \SA{ه} & \SA{كز} & \SA{لو} & \SA{ند} & \SA{يد} & \SA{لب} & \SA{و} & \SA{ما} & \SA{ب} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{م} & \SA{مو} & \SA{لج} & \SA{كز} & \SA{له} & \SA{ح} & \SA{لو} & \SA{نا} & \SA{ند} & \SA{لط} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{يز}\\
 &  &  &  &  & \SA{نب} & \SA{\AN{0}} & \SA{لب} & \SA{نط} & \SA{\AN{0}} & \SA{مو} & \SA{لح} & \SA{م} & \SA{يا} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مط} & \SA{مد} & \SA{ب} & \SA{يج} & \SA{د} & \SA{لط} & \SA{نا} & \SA{نه} & \SA{مح} & \SA{نز} & \SA{ز} & \SA{ا} &  &  &  &  &  &  &  &  &  & \SA{يو}\\
 &  &  & \SA{يا} & \SA{لا} & \SA{مط} & \SA{مز} & \SA{كز} & \SA{ك} & \SA{ط} & \SA{ن} & \SA{مط} & \SA{مب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يز} & \SA{ك} & \SA{كا} & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{نج}\\
 &  &  &  &  & \SA{م} & \SA{ك} & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نه}\\
 &  &  &  &  &  &  & \SA{م} & \SA{ي} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{لد}\\
 & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  & \SA{له} & \SA{نب} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{يح}\\
 & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{كو} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{يو}\\
 & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{و} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{مج}\\
 & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{مب} & \SA{يو} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{ند}\\
 & \SA{كا} & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{ح} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  & \SA{د}\\
 & \SA{ك} & \SA{كا} & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نو} & \SA{نح} & \SA{ج} &  &  & \\
 & \SA{لد} & \SA{ك} & \SA{كا} & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نط} & \SA{ب} &  & \\
 & \SA{نه} & \SA{لد} & \SA{ك} & \SA{كا} & \SA{يا} & \SA{نج} & \SA{يب} & \SA{كد} & \SA{يز} & \SA{نب} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\midrule
 &  &  &  &  & \SA{كط} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{لا} & \SA{كح} & \SA{ند} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{كز} & \SA{و} & \SA{نج} & \SA{لد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نب} & \SA{ج} & \SA{كد} & \SA{ن} & \SA{كو} & \SA{لج} & \SA{يط} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{يب} & \SA{ز} & \SA{مد} & \SA{لا} & \SA{ما} & \SA{يح} & \SA{نح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مح} & \SA{لز} & \SA{لب} & \SA{د} & \SA{مد} & \SA{يز} & \SA{ب} & \SA{نز} & \SA{يد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ه} & \SA{مح} & \SA{كج} & \SA{لب} & \SA{ب} & \SA{ح} & \SA{ند} & \SA{مو} & \SA{يج} & \SA{مد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{ج} & \SA{يح} & \SA{يج} & \SA{مد} & \SA{ز} & \SA{د} & \SA{يج} & \SA{يو} & \SA{مج} & \SA{نه} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{ند} & \SA{ا} & \SA{لو} & \SA{م} & \SA{نب} & \SA{ا} & \SA{د} & \SA{ما} & \SA{ه} & \SA{ند} & \SA{يز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{ح} & \SA{مح} & \SA{ه} & \SA{مح} & \SA{ط} & \SA{نب} & \SA{ه} & \SA{ك} & \SA{نا} & \SA{مج} & \SA{يو} & \SA{م} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{يا} & \SA{ح} & \SA{كه} & \SA{كد} & \SA{ا} & \SA{مح} & \SA{ل} & \SA{ك} & \SA{ز} & \SA{نب} & \SA{يه} & \SA{ك} & \SA{لط} & \SA{م} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{ن} & \SA{لج} & \SA{د} & \SA{و} & \SA{كد} & \SA{د} & \SA{ل} & \SA{لح} & \SA{يو} & \SA{ب} & \SA{ك} & \SA{لز} & \SA{ك} & \SA{لط} & \SA{له} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{ي} & \SA{ح} & \SA{د} & \SA{يط} & \SA{ل} & \SA{ه} & \SA{ند} & \SA{يا} & \SA{ك} & \SA{ه} & \SA{ك} & \SA{لز} & \SA{كه} & \SA{لد} & \SA{كو} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{ط} & \SA{م} & \SA{كه} & \SA{ن} & \SA{كج} & \SA{مب} & \SA{ا} & \SA{\AN{0}} & \SA{كح} & \SA{ك} & \SA{ه} & \SA{م} & \SA{لب} & \SA{لد} & \SA{كه} & \SA{و} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{ط} & \SA{ك} & \SA{كط} & \SA{ه} & \SA{لب} & \SA{كب} & \SA{ز} & \SA{\AN{0}} & \SA{د} & \SA{\AN{0}} & \SA{كح} & \SA{م} & \SA{د} & \SA{يو} & \SA{كد} & \SA{ند} & \SA{ه} & \SA{مب} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{ك} & \SA{كط} & \SA{م} & \SA{لو} & \SA{نه} & \SA{ط} & \SA{ك} & \SA{يز} & \SA{\AN{0}} & \SA{د} & \SA{ل} & \SA{كد} & \SA{كح} & \SA{ج} & \SA{لو} & \SA{ه} & \SA{يح} & \SA{ما} & \SA{ح} & \SA{\AN{0}} &  &  & \\
 &  & \SA{يج} & \SA{م} & \SA{لو} & \SA{ك} & \SA{يا} & \SA{ك} & \SA{كج} & \SA{ك} & \SA{يز} & \SA{ل} & \SA{ج} & \SA{يب} & \SA{يح} & \SA{مح} & \SA{\AN{0}} & \SA{يب} & \SA{لط} & \SA{نب} & \SA{ز} & \SA{نو} & \SA{\AN{0}} &  & \\
 &  & \SA{له} & \SA{يه} & \SA{ك} & \SA{يا} & \SA{م} & \SA{كو} & \SA{ك} & \SA{كج} & \SA{ي} & \SA{يه} & \SA{لو} & \SA{ب} & \SA{يب} & \SA{د} & \SA{لو} & \SA{ه} & \SA{كح} & \SA{ز} & \SA{د} & \SA{نه} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{يو} & \SA{لط} & \SA{نح} & \SA{كد} & \SA{م} & \SA{لب} & \SA{لج} & \SA{ا} & \SA{نه} & \SA{نو} & \SA{يج} & \SA{يح} & \SA{ا} & \SA{لا} & \SA{كب} & \SA{ي} & \SA{لح} & \SA{كج} & \SA{كا} & \SA{نا} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يو} & \SA{لط} & \SA{نح} & \SA{كد} & \SA{م} & \SA{لب} & \SA{لج} & \SA{ا} & \SA{نه} & \SA{نو} & \SA{يج} & \SA{يح} & \SA{ا} & \SA{لا} & \SA{كب} & \SA{ي} & \SA{لح} & \SA{كج} & \SA{كا} & \SA{نا} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ن} & \SA{مط} & \SA{د} & \SA{م} & \SA{كو} & \SA{م} & \SA{كو} & \SA{كه} & \SA{ك} & \SA{يو} & \SA{يا} & \SA{لو} & \SA{\AN{0}} & \SA{كد} & \SA{كط} & \SA{د} & \SA{ا} & \SA{يو} & \SA{نب} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لح} & \SA{نا} & \SA{يج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يو} & \SA{لب} & \SA{مز} & \SA{مه} & \SA{لج} & \SA{كح} & \SA{ي} & \SA{ي} & \SA{لط} & \SA{يب} & \SA{ج} & \SA{كو} & \SA{يد} & \SA{كه} & \SA{يز} & \SA{ج} & \SA{له} & \SA{مد} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{9}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل السادس ويحصل منه وتر تمام قوس هي جزء من مائة واثنين وتسعين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{و | ج يب}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.76mm}>{\centering\arraybackslash}p{5.76mm}>{\centering\arraybackslash}p{6.19mm}>{\centering\arraybackslash}p{6.19mm}>{\centering\arraybackslash}p{5.83mm}>{\centering\arraybackslash}p{6.19mm}>{\centering\arraybackslash}p{6.19mm}>{\centering\arraybackslash}p{6.19mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{6.19mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.76mm}>{\centering\arraybackslash}p{5.35mm}>{\centering\arraybackslash}p{5.35mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.40mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.32mm}>{\centering\arraybackslash}p{5.40mm}>{\centering\arraybackslash}p{4.96mm}>{\centering\arraybackslash}p{5.32mm}>{\centering\arraybackslash}p{5.32mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{2.78mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{يو} &  & \SA{يح} &  & \SA{ا} &  & \SA{لز} &  & \SA{م} &  & \SA{يز} &  & \SA{ي} &  & \SA{ب} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ند} &  &  &  & \SA{لد} & \SA{كط} & \SA{ند} & \SA{لد} & \SA{يط} & \SA{نح} & \SA{يد} & \SA{مد} & \SA{نه} & \SA{يز} & \SA{م} & \SA{م} & \SA{له} & \SA{كو} & \SA{و} & \SA{مب} & \SA{ح} & \SA{نو} & \SA{نط} & \SA{ج} & \\
\SA{لب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\SA{له} &  &  & \SA{مد} & \SA{نج} & \SA{كج} & \SA{كح} & \SA{ما} & \SA{يز} & \SA{مب} & \SA{لو} & \SA{ح} & \SA{لح} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{ب} & \\
\SA{كز} &  & \SA{لز} & \SA{نج} & \SA{ك} & \SA{لح} & \SA{و} & \SA{مط} & \SA{لا} & \SA{ند} & \SA{يه} & \SA{نح} & \SA{له} & \SA{ج} &  &  &  &  &  &  &  & \SA{ا} & \SA{نو} & \SA{ب} & \\
\SA{لح} &  & \SA{كج} & \SA{ن} & \SA{لب} & \SA{مه} & \SA{كا} & \SA{نب} & \SA{مه} & \SA{مز} & \SA{ك} & \SA{ي} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{نه} & \SA{ج} &  & \\
\SA{مح} &  & \SA{ل} & \SA{كج} & \SA{كط} & \SA{يط} & \SA{نا} & \SA{نح} & \SA{يح} & \SA{نح} & \SA{نح} & \SA{ز} & \SA{ب} &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نه} & \SA{ج} &  & \\
\SA{ما} &  & \SA{نج} & \SA{كو} & \SA{ج} & \SA{كو} & \SA{ل} & \SA{نج} & \SA{كو} & \SA{مط} & \SA{كا} & \SA{ب} &  &  &  &  &  &  &  & \SA{ما} & \SA{ح} &  &  &  & \\
\SA{ن} &  & \SA{لا} & \SA{يا} & \SA{كج} & \SA{لز} & \SA{\AN{0}} & \SA{لب} & \SA{نب} & \SA{نح} & \SA{يط} & \SA{ب} &  &  &  &  &  & \SA{د} & \SA{نو} & \SA{نط} & \SA{ز} &  &  &  & \\
\SA{كد} &  & \SA{كب} & \SA{يه} & \SA{م} & \SA{مح} & \SA{كط} & \SA{كا} & \SA{لد} & \SA{ن} & \SA{ا} &  &  &  &  &  &  & \SA{كب} & \SA{ي} & \SA{ما} &  &  &  &  & \\
 &  & \SA{يط} & \SA{لج} & \SA{ند} & \SA{يه} & \SA{نز} & \SA{ز} & \SA{نط} & \SA{مز} & \SA{ا} &  &  &  &  & \SA{م} & \SA{ما} & \SA{م} & \SA{نط} & \SA{لط} &  &  &  &  & \\
 &  & \SA{ج} & \SA{مب} & \SA{مه} & \SA{لب} & \SA{لب} & \SA{يج} & \SA{له} & \SA{ب} &  &  &  &  &  & \SA{\AN{0}} & \SA{ند} & \SA{ما} & \SA{ي} & \SA{ا} &  &  &  &  & \\
 &  & \SA{كز} & \SA{كج} & \SA{ب} & \SA{مه} & \SA{مو} & \SA{نح} & \SA{لا} & \SA{ب} &  &  &  & \SA{مط} & \SA{مد} & \SA{يج} & \SA{كز} & \SA{نط} & \SA{ز} & \SA{ا} &  &  &  &  & \\
 &  & \SA{لو} & \SA{يح} & \SA{مج} & \SA{مز} & \SA{مه} & \SA{يد} & \SA{ج} &  &  &  &  & \SA{كح} & \SA{نه} & \SA{مو} & \SA{كو} & \SA{مب} & \SA{ب} &  &  &  &  &  & \\
 &  & \SA{يز} & \SA{كح} & \SA{كح} & \SA{كز} & \SA{نح} & \SA{يا} & \SA{ج} &  &  & \SA{م} & \SA{و} & \SA{مج} & \SA{نج} & \SA{مب} & \SA{نح} & \SA{لط} & \SA{ب} &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{ن} & \SA{يد} & \SA{ك} & \SA{مز} & \SA{ب} &  &  &  & \SA{د} & \SA{مط} & \SA{مه} & \SA{ا} & \SA{د} & \SA{كح} & \SA{ب} &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{نح} & \SA{م} & \SA{نح} & \SA{مج} & \SA{ب} &  & \SA{مط} & \SA{مب} & \SA{مز} & \SA{ما} & \SA{م} & \SA{مح} & \SA{نح} & \SA{كز} & \SA{ب} &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{نب} & \SA{لج} & \SA{كا} & \SA{ج} &  &  & \SA{ط} & \SA{لب} & \SA{يو} & \SA{ز} & \SA{ه} & \SA{يج} & \SA{ه} &  &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{كج} & \SA{نح} & \SA{يط} & \SA{ج} & \SA{ا} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{كح} & \SA{له} & \SA{ا} &  & \SA{لج} & \SA{ه} & \SA{مح} & \SA{نو} & \SA{نه} & \SA{ب} & \SA{ز} & \SA{يج} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كد} & \SA{ما} & \SA{يب} & \SA{كب} & \SA{لو} & \SA{ي} & \SA{يح} & \SA{كه} & \SA{نط} & \SA{يا} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ه} & \SA{يج} & \SA{كا} & \SA{مج} & \SA{يا} & \SA{مو} & \SA{لز} & \SA{لز} & \SA{ز} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} & \SA{م} & \SA{ما} & \SA{مد} & \SA{لط} & \SA{كه} & \SA{كط} & \SA{ط} & \SA{كط} & \SA{نط} & \SA{ج} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مد} & \SA{نج} & \SA{كج} & \SA{كح} & \SA{ما} & \SA{يز} & \SA{مب} & \SA{لو} & \SA{ح} & \SA{لح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} & \SA{لو} & \SA{ب} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{يح} & \SA{ب} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  & \SA{ا} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  & \SA{لز} & \SA{ك} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
 & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \SA{م} & \SA{لد} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \\
 & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{يز} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  & \\
 & \SA{ب} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{ي} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  & \\
 & \SA{لو} & \SA{ب} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{ب} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \\
 & \SA{لب} & \SA{لو} & \SA{ب} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{ج} &  &  & \\
 & \SA{ند} & \SA{لب} & \SA{لو} & \SA{ب} & \SA{يد} & \SA{كا} & \SA{له} & \SA{ك} & \SA{د} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نط} & \SA{ب} &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \\
\midrule
 &  &  &  &  & \SA{ن} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{ي} & \SA{مط} & \SA{ما} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ي} & \SA{مط} & \SA{يط} & \SA{م} & \SA{مح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{ا} & \SA{يط} & \SA{م} & \SA{يب} & \SA{مز} & \SA{لح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} & \SA{كب} & \SA{ا} & \SA{يب} & \SA{مز} & \SA{كب} & \SA{لز} & \SA{كز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ن} & \SA{و} & \SA{لو} & \SA{ا} & \SA{كب} & \SA{لز} & \SA{لج} & \SA{كو} & \SA{له} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{\AN{0}} & \SA{ح} & \SA{يو} & \SA{ا} & \SA{لج} & \SA{كو} & \SA{كه} & \SA{لد} & \SA{لب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{يج} & \SA{ك} & \SA{و} & \SA{ند} & \SA{\AN{0}} & \SA{كه} & \SA{لد} & \SA{كح} & \SA{لا} & \SA{ند} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لب} & \SA{مو} & \SA{ي} & \SA{ل} & \SA{د} & \SA{ي} & \SA{ا} & \SA{كح} & \SA{لا} & \SA{و} & \SA{نج} & \SA{يو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{كه} & \SA{لط} & \SA{ز} & \SA{ن} & \SA{ه} & \SA{د} & \SA{ا} & \SA{و} & \SA{نج} & \SA{مد} & \SA{يه} & \SA{يح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{كج} & \SA{\AN{0}} & \SA{يح} & \SA{نه} & \SA{ط} & \SA{ك} & \SA{ه} & \SA{مح} & \SA{ا} & \SA{مد} & \SA{يه} & \SA{مب} & \SA{يز} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{يو} & \SA{ك} & \SA{كج} & \SA{د} & \SA{ط} & \SA{\AN{0}} & \SA{ط} & \SA{لب} & \SA{\AN{0}} & \SA{مب} & \SA{يز} & \SA{نط} & \SA{\AN{0}} & \SA{لز} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{ا} & \SA{له} & \SA{كا} & \SA{ك} & \SA{كا} & \SA{يح} & \SA{يه} & \SA{م} & \SA{ب} & \SA{لو} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{كج} & \SA{لو} & \SA{م} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{له} & \SA{\AN{0}} & \SA{مد} & \SA{يط} & \SA{\AN{0}} & \SA{لو} & \SA{لب} & \SA{د} & \SA{\AN{0}} & \SA{ج} & \SA{ب} & \SA{\AN{0}} & \SA{كج} & \SA{لو} & \SA{ك} & \SA{لط} & \SA{يز} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{يا} & \SA{لب} & \SA{\AN{0}} & \SA{يح} & \SA{لج} & \SA{م} & \SA{ي} & \SA{و} & \SA{ه} & \SA{ي} & \SA{\AN{0}} & \SA{يد} & \SA{ا} & \SA{ك} & \SA{لط} & \SA{مج} & \SA{يو} & \SA{ي} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{لو} & \SA{ط} & \SA{ند} & \SA{\AN{0}} & \SA{نب} & \SA{ط} & \SA{\AN{0}} & \SA{يب} & \SA{يز} & \SA{\AN{0}} & \SA{ي} & \SA{و} & \SA{ك} & \SA{ا} & \SA{مج} & \SA{يو} & \SA{ن} & \SA{ط} & \SA{ب} & \SA{\AN{0}} &  &  & \\
 &  & \SA{ط} & \SA{يب} & \SA{يو} & \SA{يو} & \SA{\AN{0}} & \SA{و} & \SA{يا} & \SA{م} & \SA{\AN{0}} & \SA{كط} & \SA{ي} & \SA{م} & \SA{و} & \SA{لد} & \SA{\AN{0}} & \SA{ن} & \SA{ط} & \SA{نح} & \SA{ا} & \SA{نط} & \SA{\AN{0}} &  & \\
 &  & \SA{كد} & \SA{يد} & \SA{مح} & \SA{د} & \SA{يح} & \SA{\AN{0}} & \SA{لز} & \SA{\AN{0}} & \SA{م} & \SA{كد} & \SA{ك} & \SA{يا} & \SA{ن} & \SA{ب} & \SA{ك} & \SA{\AN{0}} & \SA{نح} & \SA{ا} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{يو} & \SA{ز} & \SA{نز} & \SA{لا} & \SA{ند} & \SA{مو} & \SA{لط} & \SA{د} & \SA{نو} & \SA{لا} & \SA{يد} & \SA{مد} & \SA{يز} & \SA{\AN{0}} & \SA{يز} & \SA{يا} & \SA{لج} & \SA{ك} & \SA{ه} & \SA{نز} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يو} & \SA{ز} & \SA{نز} & \SA{لا} & \SA{ند} & \SA{مو} & \SA{لط} & \SA{د} & \SA{نو} & \SA{لا} & \SA{يد} & \SA{مد} & \SA{يز} & \SA{\AN{0}} & \SA{يز} & \SA{يا} & \SA{لج} & \SA{ك} & \SA{ه} & \SA{نز} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{مط} & \SA{يو} & \SA{د} & \SA{كد} & \SA{ه} & \SA{ا} & \SA{\AN{0}} & \SA{مط} & \SA{كب} & \SA{م} & \SA{كو} & \SA{مط} & \SA{د} & \SA{م} & \SA{ا} & \SA{د} & \SA{\AN{0}} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لط} & \SA{كح} & \SA{له} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لد} & \SA{كط} & \SA{ند} & \SA{لد} & \SA{يط} & \SA{نح} & \SA{يد} & \SA{مد} & \SA{نه} & \SA{يز} & \SA{م} & \SA{م} & \SA{له} & \SA{كو} & \SA{و} & \SA{مب} & \SA{ح} & \SA{نو} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل السابع ويحصل منه وتر تمام قوس هي جزء من ثلثمائة وأربعة وثمانين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ز | و كد}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{4.88mm}>{\centering\arraybackslash}p{5.32mm}>{\centering\arraybackslash}p{6.03mm}>{\centering\arraybackslash}p{5.74mm}>{\centering\arraybackslash}p{5.74mm}>{\centering\arraybackslash}p{6.03mm}>{\centering\arraybackslash}p{5.51mm}>{\centering\arraybackslash}p{6.03mm}>{\centering\arraybackslash}p{5.74mm}>{\centering\arraybackslash}p{6.03mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.74mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.15mm}>{\centering\arraybackslash}p{5.32mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.15mm}>{\centering\arraybackslash}p{5.15mm}>{\centering\arraybackslash}p{5.74mm}>{\centering\arraybackslash}p{6.03mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{نا} &  & \SA{ند} &  & \SA{ا} &  & \SA{ند} &  & \SA{لب} &  & \SA{لج} &  & \SA{لب} &  & \SA{مه} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ما} &  &  &  & \SA{كد} & \SA{ن} & \SA{ما} & \SA{مح} & \SA{لح} & \SA{كز} & \SA{له} & \SA{لب} & \SA{ند} & \SA{يو} & \SA{يح} & \SA{ا} & \SA{لز} & \SA{م} & \SA{يز} & \SA{ي} & \SA{ب} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{و} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{ج} & \\
\SA{ن} &  & \SA{نا} & \SA{يز} & \SA{كز} & \SA{لد} & \SA{لج} & \SA{يه} & \SA{نط} & \SA{مط} & \SA{كا} & \SA{ج} &  &  &  &  &  &  &  & \SA{ط} & \SA{ب} & \SA{ج} &  &  & \\
\SA{كز} &  & \SA{يا} & \SA{ج} & \SA{ن} & \SA{ند} & \SA{يه} & \SA{ند} & \SA{له} & \SA{نط} & \SA{يط} & \SA{ج} &  &  &  &  &  & \SA{مه} & \SA{ج} & \SA{نط} & \SA{نط} & \SA{ب} &  &  & \SA{ن}\\
\SA{له} &  & \SA{م} & \SA{يد} & \SA{لز} & \SA{لط} & \SA{يز} & \SA{كا} & \SA{كج} & \SA{ن} & \SA{ا} &  &  &  &  &  &  & \SA{نه} & \SA{يج} & \SA{ي} & \SA{ب} &  &  &  & \\
\SA{نج} &  & \SA{لح} & \SA{لو} & \SA{يا} & \SA{يح} & \SA{نط} & \SA{مو} & \SA{نط} & \SA{مز} & \SA{ا} &  &  &  &  & \SA{د} & \SA{يز} & \SA{مد} & \SA{نط} & \SA{ز} & \SA{ب} &  &  &  & \SA{يه}\\
\SA{لح} &  & \SA{ب} & \SA{لح} & \SA{كه} & \SA{كا} & \SA{يح} & \SA{لد} & \SA{كج} & \SA{ب} &  &  &  &  &  & \SA{نز} & \SA{يط} & \SA{يا} & \SA{يد} & \SA{ب} &  &  &  &  & \\
\SA{ند} &  & \SA{كج} & \SA{ح} & \SA{نط} & \SA{ز} & \SA{مج} & \SA{نط} & \SA{يط} & \SA{ب} &  &  &  & \SA{ط} & \SA{ل} & \SA{ه} & \SA{مد} & \SA{نط} & \SA{يا} & \SA{ب} &  &  &  &  & \SA{مب}\\
\SA{مط} &  & \SA{لط} & \SA{كط} & \SA{كو} & \SA{يج} & \SA{له} & \SA{لد} & \SA{ج} &  &  &  &  & \SA{ز} & \SA{مح} & \SA{نا} & \SA{له} & \SA{يا} & \SA{ب} &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{لا} & \SA{كز} & \SA{لد} & \SA{نط} & \SA{لا} & \SA{ج} &  &  & \SA{د} & \SA{كط} & \SA{مج} & \SA{لد} & \SA{مد} & \SA{نط} & \SA{ز} & \SA{ب} &  &  &  &  &  & \SA{مه}\\
 &  & \SA{كد} & \SA{نح} & \SA{نح} & \SA{لح} & \SA{له} & \SA{ب} &  &  &  & \SA{كح} & \SA{كه} & \SA{كد} & \SA{يج} & \SA{ز} & \SA{لو} & \SA{ج} &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{ما} & \SA{ما} & \SA{نط} & \SA{لا} & \SA{ب} &  & \SA{لو} & \SA{كد} & \SA{كب} & \SA{لو} & \SA{نح} & \SA{لج} & \SA{نط} & \SA{له} & \SA{ج} &  &  &  &  &  &  & \SA{يا}\\
 &  & \SA{ي} & \SA{يز} & \SA{يز} & \SA{لط} & \SA{ج} &  &  & \SA{نا} & \SA{ي} & \SA{و} & \SA{مط} & \SA{كه} & \SA{لط} & \SA{ز} &  &  &  &  &  &  &  &  & \\
 &  & \SA{نح} & \SA{لج} & \SA{نط} & \SA{له} & \SA{ج} & \SA{ا} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ما}\\
 &  & \SA{يب} & \SA{مج} & \SA{يز} & \SA{ج} &  & \SA{مز} & \SA{ن} & \SA{مه} & \SA{ج} & \SA{ا} & \SA{يح} & \SA{كو} & \SA{لط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{لو} & \SA{لو} & \SA{يد} & \SA{يج} & \SA{كج} & \SA{لو} & \SA{نح} & \SA{لج} & \SA{نط} & \SA{له} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نا}\\
 &  &  &  &  & \SA{يد} & \SA{ه} & \SA{لج} & \SA{لز} & \SA{كب} & \SA{كز} & \SA{ب} & \SA{مد} & \SA{كو} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كا} & \SA{لا} & \SA{يد} & \SA{نا} & \SA{نه} & \SA{ا} & \SA{كا} & \SA{كه} & \SA{له} & \SA{نط} & \SA{كج} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{مد}\\
 &  &  & \SA{لط} & \SA{نب} & \SA{نط} & \SA{يج} & \SA{لز} & \SA{له} & \SA{ا} & \SA{ب} & \SA{كز} & \SA{مد} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ا} & \SA{ي} & \SA{نح} & \SA{لو} & \SA{ن} & \SA{نز} & \SA{ن} & \SA{كط} & \SA{يد} & \SA{م} & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \SA{لو}\\
 & \SA{نط} & \SA{مط} & \SA{م} & \SA{يه} & \SA{ط} & \SA{يو} & \SA{مو} & \SA{ه} & \SA{مز} & \SA{كا} & \SA{كز} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يح} & \SA{نح} & \SA{كب} & \SA{مح} & \SA{لد} & \SA{مب} & \SA{ل} & \SA{و} & \SA{نز} & \SA{نط} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{مج}\\
 & \SA{ما} & \SA{نا} & \SA{يز} & \SA{كز} & \SA{لد} & \SA{لج} & \SA{يه} & \SA{نط} & \SA{مط} & \SA{كا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مج} & \SA{مط} & \SA{ج} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يز}\\
 & \SA{ما} & \SA{مب} & \SA{مط} & \SA{ج} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{نز}\\
 &  &  & \SA{نا} & \SA{مح} & \SA{ج} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{كد}\\
 &  &  &  &  & \SA{ند} & \SA{ب} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{لز}\\
 &  &  &  &  &  &  & \SA{ا} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ما}\\
 & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{ند} & \SA{د} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{مه}\\
 & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{لب} & \SA{و} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{يح}\\
 & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{لج} & \SA{د} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{يب}\\
 & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{لب} & \SA{ل} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{و}\\
 & \SA{ج} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{مه} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \SA{مز}\\
 & \SA{مط} & \SA{ج} & \SA{مح} & \SA{ه} & \SA{ز} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{ج} &  &  & \\
\midrule
 &  &  &  &  & \SA{ند} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{و} & \SA{نج} & \SA{لح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{و} & \SA{نج} & \SA{كب} & \SA{لز} & \SA{نج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{م} & \SA{كب} & \SA{لز} & \SA{ز} & \SA{نب} & \SA{له} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كط} & \SA{ل} & \SA{كح} & \SA{ز} & \SA{نب} & \SA{كه} & \SA{لد} & \SA{كز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{ك} & \SA{مه} & \SA{لط} & \SA{كه} & \SA{لد} & \SA{لج} & \SA{كو} & \SA{ن} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{يو} & \SA{كح} & \SA{يه} & \SA{كو} & \SA{لج} & \SA{كو} & \SA{ي} & \SA{مط} & \SA{و} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{كط} & \SA{م} & \SA{يح} & \SA{يه} & \SA{ك} & \SA{ي} & \SA{مط} & \SA{ند} & \SA{ه} & \SA{ما} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كح} & \SA{يه} & \SA{يط} & \SA{كد} & \SA{يد} & \SA{ل} & \SA{لز} & \SA{ند} & \SA{ه} & \SA{يط} & \SA{م} & \SA{نا} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{يح} & \SA{نا} & \SA{يد} & \SA{م} & \SA{كو} & \SA{ل} & \SA{د} & \SA{يط} & \SA{م} & \SA{ط} & \SA{ن} & \SA{ند} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{لب} & \SA{كد} & \SA{يد} & \SA{ل} & \SA{كز} & \SA{يب} & \SA{ج} & \SA{مه} & \SA{ل} & \SA{ط} & \SA{ن} & \SA{و} & \SA{نج} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{يح} & \SA{كد} & \SA{م} & \SA{كو} & \SA{يح} & \SA{ج} & \SA{نب} & \SA{كا} & \SA{يه} & \SA{لح} & \SA{و} & \SA{نج} & \SA{نط} & \SA{\AN{0}} & \SA{ند} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{ا} & \SA{\AN{0}} & \SA{مه} & \SA{يب} & \SA{ج} & \SA{لج} & \SA{كب} & \SA{يب} & \SA{كز} & \SA{ل} & \SA{م} & \SA{نط} & \SA{\AN{0}} & \SA{و} & \SA{نج} & \SA{لب} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{ن} & \SA{\AN{0}} & \SA{كد} & \SA{ه} & \SA{نب} & \SA{كا} & \SA{ج} & \SA{كح} & \SA{مح} & \SA{كح} & \SA{مه} & \SA{\AN{0}} & \SA{و} & \SA{نج} & \SA{كح} & \SA{لا} & \SA{لج} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{مو} & \SA{و} & \SA{\AN{0}} & \SA{ند} & \SA{لو} & \SA{يب} & \SA{كز} & \SA{مب} & \SA{كط} & \SA{لب} & \SA{\AN{0}} & \SA{ل} & \SA{م} & \SA{كح} & \SA{لا} & \SA{كز} & \SA{لب} & \SA{لب} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{كد} & \SA{ه} & \SA{ما} & \SA{\AN{0}} & \SA{ند} & \SA{مه} & \SA{مح} & \SA{كح} & \SA{لج} & \SA{\AN{0}} & \SA{مح} & \SA{كح} & \SA{\AN{0}} & \SA{كد} & \SA{كز} & \SA{لب} & \SA{كح} & \SA{لا} & \SA{مه} & \SA{\AN{0}} &  &  & \\
 &  & \SA{ه} & \SA{ند} & \SA{لو} & \SA{نا} & \SA{\AN{0}} & \SA{لو} & \SA{مح} & \SA{لب} & \SA{\AN{0}} & \SA{مب} & \SA{كط} & \SA{د} & \SA{يز} & \SA{مه} & \SA{كد} & \SA{كح} & \SA{لا} & \SA{يه} & \SA{مد} & \SA{نط} & \SA{\AN{0}} &  & \\
 &  & \SA{نا} & \SA{لد} & \SA{ند} & \SA{مه} & \SA{ند} & \SA{\AN{0}} & \SA{ند} & \SA{\AN{0}} & \SA{مح} & \SA{كح} & \SA{لو} & \SA{يز} & \SA{لو} & \SA{يز} & \SA{\AN{0}} & \SA{كد} & \SA{يه} & \SA{مد} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{م} & \SA{كز} & \SA{يا} & \SA{له} & \SA{كو} & \SA{كج} & \SA{مط} & \SA{كه} & \SA{نج} & \SA{مج} & \SA{مح} & \SA{ج} & \SA{ل} & \SA{نح} & \SA{لط} & \SA{نز} & \SA{كا} & \SA{د} & \SA{لب} & \SA{نح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{م} & \SA{كز} & \SA{يا} & \SA{له} & \SA{كو} & \SA{كج} & \SA{مط} & \SA{كه} & \SA{نج} & \SA{مج} & \SA{مح} & \SA{ج} & \SA{ل} & \SA{نح} & \SA{لط} & \SA{نز} & \SA{كا} & \SA{د} & \SA{لب} & \SA{نح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كح} & \SA{كا} & \SA{مج} & \SA{لو} & \SA{مح} & \SA{ا} & \SA{\AN{0}} & \SA{لو} & \SA{مح} & \SA{د} & \SA{يز} & \SA{ط} & \SA{يح} & \SA{د} & \SA{يز} & \SA{مه} & \SA{لج} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{يب} & \SA{مج} & \SA{يز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كد} & \SA{ن} & \SA{ما} & \SA{مح} & \SA{لح} & \SA{كز} & \SA{له} & \SA{لب} & \SA{ند} & \SA{يو} & \SA{يح} & \SA{ا} & \SA{لز} & \SA{م} & \SA{يز} & \SA{ي} & \SA{ب} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{8}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{4}} &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الثامن ويحصل منه وتر تمام قوس هي جزء من سبعمائة وثمانية وستين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ح | يب مح}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.52mm}>{\centering\arraybackslash}p{5.16mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.44mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.62mm}>{\centering\arraybackslash}p{5.44mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.52mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{5.08mm}>{\centering\arraybackslash}p{5.08mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.60mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{لا} &  & \SA{يز} &  & \SA{لج} &  & \SA{نز} &  & \SA{يط} &  & \SA{ح} &  & \SA{كج} &  & \SA{نو} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ح} &  &  &  & \SA{مط} & \SA{ند} & \SA{لح} & \SA{نج} & \SA{له} & \SA{كز} & \SA{ن} & \SA{و} & \SA{ما} & \SA{نا} & \SA{ند} & \SA{ا} & \SA{ند} & \SA{لب} & \SA{لج} & \SA{لب} & \SA{مه} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{ج} & \\
\SA{د} &  & \SA{مز} & \SA{ز} & \SA{كح} & \SA{ج} & \SA{ا} & \SA{نه} & \SA{نط} & \SA{مد} & \SA{يح} &  &  &  &  &  &  &  &  & \SA{لا} & \SA{مه} & \SA{ج} &  &  & \\
\SA{ما} &  & \SA{كو} & \SA{م} & \SA{لط} & \SA{و} & \SA{ه} & \SA{لا} & \SA{نط} & \SA{نط} & \SA{يه} &  &  &  &  &  &  & \SA{يو} & \SA{\AN{0}} & \SA{نط} & \SA{مج} & \SA{ج} &  &  & \SA{ج}\\
\SA{يه} &  & \SA{كا} & \SA{كز} & \SA{مح} & \SA{نو} & \SA{نه} & \SA{كج} & \SA{\AN{0}} & \SA{مه} & \SA{ب} &  &  &  &  &  &  & \SA{يو} & \SA{لج} & \SA{لب} & \SA{ا} &  &  &  & \\
\SA{ز} &  & \SA{لط} & \SA{يو} & \SA{كج} & \SA{لز} & \SA{ج} & \SA{نه} & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  & \SA{مط} & \SA{د} & \SA{نز} & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  & \SA{كد}\\
\SA{يج} &  & \SA{مب} & \SA{ي} & \SA{كه} & \SA{يط} & \SA{نب} & \SA{كح} & \SA{\AN{0}} & \SA{ا} &  &  &  &  &  & \SA{يب} & \SA{مط} & \SA{يط} & \SA{لج} &  &  &  &  &  & \\
\SA{لب} &  & \SA{نط} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} &  &  &  &  & \SA{د} & \SA{ط} & \SA{ب} & \SA{نط} & \SA{نط} & \SA{لا} &  &  &  &  &  & \SA{مو}\\
\SA{يا} &  & \SA{مج} & \SA{\AN{0}} & \SA{نا} & \SA{ز} & \SA{ند} & \SA{كح} &  &  &  &  &  & \SA{مز} & \SA{مه} & \SA{ي} & \SA{ن} & \SA{يط} & \SA{ا} &  &  &  &  &  & \\
 &  & \SA{نز} & \SA{كج} & \SA{ط} & \SA{نط} & \SA{نط} & \SA{كز} &  &  &  & \SA{ا} & \SA{ي} & \SA{لط} & \SA{مب} & \SA{نز} & \SA{نط} & \SA{يه} & \SA{ا} &  &  &  &  &  & \SA{مز}\\
 &  & \SA{مو} & \SA{لو} & \SA{ما} & \SA{ح} & \SA{ند} &  &  &  &  & \SA{ه} & \SA{لا} & \SA{ح} & \SA{ج} & \SA{يج} & \SA{ن} & \SA{ج} &  &  &  &  &  &  & \\
 &  & \SA{ا} & \SA{كو} & \SA{نح} & \SA{نط} & \SA{نا} &  &  & \SA{ط} & \SA{\AN{0}} & \SA{مط} & \SA{نز} & \SA{ز} & \SA{نج} & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  & \SA{مح}\\
 &  & \SA{مه} & \SA{ي} & \SA{مج} & \SA{ح} & \SA{ب} &  &  & \SA{يح} & \SA{ن} & \SA{يو} & \SA{لج} & \SA{\AN{0}} & \SA{ي} & \SA{يج} & \SA{ب} &  &  &  &  &  &  &  & \\
 &  & \SA{ح} & \SA{نو} & \SA{نط} & \SA{ز} & \SA{ب} & \SA{ط} & \SA{\AN{0}} & \SA{نز} & \SA{ط} & \SA{كز} & \SA{ا} & \SA{نو} & \SA{نط} & \SA{يا} & \SA{ب} &  &  &  &  &  &  &  & \SA{ند}\\
 &  & \SA{لز} & \SA{يد} & \SA{مج} &  &  & \SA{مد} & \SA{له} & \SA{كا} & \SA{م} & \SA{مط} & \SA{لا} & \SA{د} & \SA{ي} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{مط} & \SA{مو} & \SA{لو} & \SA{يح} & \SA{مج} & \SA{و} & \SA{نز} & \SA{نز} & \SA{نط} & \SA{ز} & \SA{ا} &  &  &  &  &  &  &  &  & \SA{كه}\\
 &  &  &  &  & \SA{ه} & \SA{نب} & \SA{ز} & \SA{يز} & \SA{لح} & \SA{لج} & \SA{نب} & \SA{لج} & \SA{د} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ا} & \SA{ن} & \SA{كج} & \SA{كح} & \SA{لز} & \SA{لو} & \SA{ند} & \SA{يه} & \SA{نو} & \SA{نط} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{ي}\\
 &  &  & \SA{نط} & \SA{نح} & \SA{ما} & \SA{كج} & \SA{ل} & \SA{م} & \SA{مج} & \SA{يز} & \SA{نو} & \SA{لج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{د} & \SA{يز} & \SA{م} & \SA{نب} & \SA{ك} & \SA{يط} & \SA{يج} & \SA{ي} & \SA{ب} & \SA{نط} & \SA{نط} & \SA{لا} &  &  &  &  &  &  &  &  &  &  &  & \SA{لا}\\
 & \SA{نو} & \SA{مب} & \SA{يح} & \SA{و} & \SA{كا} & \SA{د} & \SA{يز} & \SA{ل} & \SA{ما} & \SA{يح} & \SA{نو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{نه} & \SA{ي} & \SA{لح} & \SA{يز} & \SA{ج} & \SA{كب} & \SA{ل} & \SA{نو} & \SA{نط} & \SA{نه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \SA{ن}\\
 & \SA{نح} & \SA{مو} & \SA{ز} & \SA{كح} & \SA{ج} & \SA{ا} & \SA{نه} & \SA{نط} & \SA{مد} & \SA{يح} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ب} & \SA{له} & \SA{و} & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يح}\\
 & \SA{ح} & \SA{ب} & \SA{له} & \SA{و} & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{كو}\\
 &  &  & \SA{لا} & \SA{لد} & \SA{و} & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{مو}\\
 &  &  &  &  & \SA{يز} & \SA{و} & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نز}\\
 & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  & \SA{لج} & \SA{ند} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ز}\\
 & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  & \SA{نز} & \SA{لح} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{له}\\
 & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{يط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{يح}\\
 & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{ح} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{ن}\\
 & \SA{و} & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{كج} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{يط}\\
 & \SA{له} & \SA{و} & \SA{نه} & \SA{لط} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نو} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \SA{نح}\\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{ج} &  &  & \\
\midrule
 &  &  &  &  & \SA{لب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{كح} & \SA{لا} & \SA{يج} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كح} & \SA{لا} & \SA{مز} & \SA{يب} & \SA{ز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نب} & \SA{كط} & \SA{مز} & \SA{يب} & \SA{نج} & \SA{و} & \SA{يه} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{ح} & \SA{يب} & \SA{نج} & \SA{و} & \SA{مه} & \SA{يد} & \SA{ما} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نط} & \SA{د} & \SA{لب} & \SA{و} & \SA{مه} & \SA{يد} & \SA{يط} & \SA{م} & \SA{د} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{ما} & \SA{ب} & \SA{\AN{0}} & \SA{يد} & \SA{يط} & \SA{م} & \SA{نو} & \SA{ج} & \SA{كط} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نو} & \SA{\AN{0}} & \SA{مه} & \SA{ه} & \SA{يو} & \SA{لح} & \SA{نو} & \SA{ج} & \SA{لا} & \SA{كح} & \SA{ح} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{\AN{0}} & \SA{ب} & \SA{مج} & \SA{يه} & \SA{مد} & \SA{ج} & \SA{لا} & \SA{كح} & \SA{نب} & \SA{ز} & \SA{لا} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مه} & \SA{د} & \SA{كح} & \SA{ه} & \SA{لب} & \SA{ا} & \SA{د} & \SA{كز} & \SA{نب} & \SA{ز} & \SA{كط} & \SA{ل} & \SA{يز} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{نط} & \SA{يب} & \SA{لب} & \SA{\AN{0}} & \SA{ز} & \SA{يا} & \SA{كح} & \SA{ز} & \SA{كط} & \SA{ل} & \SA{مج} & \SA{يو} & \SA{لج} & \SA{\AN{0}} &  &  &  &  &  &  &  & \\
 &  & \SA{نز} & \SA{لح} & \SA{يو} & \SA{ا} & \SA{نب} & \SA{ج} & \SA{د} & \SA{ج} & \SA{نو} & \SA{كح} & \SA{مج} & \SA{يو} & \SA{كز} & \SA{لب} & \SA{نز} & \SA{\AN{0}} &  &  &  &  &  &  & \\
 &  & \SA{كج} & \SA{مح} & \SA{ج} & \SA{يا} & \SA{ط} & \SA{د} & \SA{ا} & \SA{نج} & \SA{يا} & \SA{نب} & \SA{يه} & \SA{كز} & \SA{لب} & \SA{ج} & \SA{نو} & \SA{يط} & \SA{\AN{0}} &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{ب} & \SA{لج} & \SA{كز} & \SA{لب} & \SA{ب} & \SA{ح} & \SA{د} & \SA{لا} & \SA{و} & \SA{مح} & \SA{ل} & \SA{ج} & \SA{نو} & \SA{ما} & \SA{يح} & \SA{ح} & \SA{\AN{0}} &  &  &  &  & \\
 &  & \SA{ا} & \SA{نز} & \SA{يه} & \SA{لو} & \SA{ز} & \SA{مط} & \SA{ط} & \SA{يو} & \SA{ب} & \SA{لط} & \SA{يب} & \SA{يب} & \SA{نج} & \SA{ما} & \SA{يح} & \SA{نب} & \SA{ز} & \SA{كج} & \SA{\AN{0}} &  &  &  & \\
 &  & \SA{يج} & \SA{ح} & \SA{كد} & \SA{د} & \SA{كز} & \SA{كط} & \SA{كج} & \SA{ه} & \SA{كد} & \SA{د} & \SA{نا} & \SA{كا} & \SA{مد} & \SA{يز} & \SA{نب} & \SA{ز} & \SA{لز} & \SA{كب} & \SA{نو} & \SA{\AN{0}} &  &  & \\
 &  & \SA{يه} & \SA{يو} & \SA{ب} & \SA{ج} & \SA{يز} & \SA{ط} & \SA{يو} & \SA{كز} & \SA{ي} & \SA{لو} & \SA{ز} & \SA{يز} & \SA{ز} & \SA{كح} & \SA{ز} & \SA{لز} & \SA{كب} & \SA{د} & \SA{نه} & \SA{نط} & \SA{\AN{0}} &  & \\
 &  & \SA{ح} & \SA{د} & \SA{مز} & \SA{ح} & \SA{كا} & \SA{ط} & \SA{كا} & \SA{لا} & \SA{ج} & \SA{يح} & \SA{لب} & \SA{ب} & \SA{د} & \SA{ج} & \SA{كح} & \SA{كا} & \SA{د} & \SA{نه} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{يا} & \SA{نب} & \SA{كد} & \SA{ب} & \SA{يز} & \SA{نب} & \SA{ح} & \SA{ط} & \SA{كح} & \SA{لب} & \SA{مز} & \SA{نج} & \SA{كو} & \SA{لو} & \SA{كب} & \SA{لح} & \SA{ك} & \SA{مه} & \SA{نج} & \SA{نح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يا} & \SA{نب} & \SA{كد} & \SA{ب} & \SA{يز} & \SA{نب} & \SA{ح} & \SA{ط} & \SA{كح} & \SA{لب} & \SA{مز} & \SA{نج} & \SA{كو} & \SA{لو} & \SA{كب} & \SA{لح} & \SA{ك} & \SA{مه} & \SA{نج} & \SA{نح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ا} & \SA{ا} & \SA{يو} & \SA{مط} & \SA{د} & \SA{ط} & \SA{يح} & \SA{ط} & \SA{ند} & \SA{ا} & \SA{و} & \SA{د} & \SA{ا} & \SA{مط} & \SA{ح} & \SA{يو} & \SA{نب} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لز} & \SA{يد} & \SA{مج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مط} & \SA{ند} & \SA{لح} & \SA{نج} & \SA{له} & \SA{كز} & \SA{ن} & \SA{و} & \SA{ما} & \SA{نا} & \SA{ند} & \SA{ا} & \SA{ند} & \SA{لب} & \SA{لج} & \SA{لب} & \SA{مه} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{2}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل التاسع ويحصل منه وتر تمام قوس هي جزء من ألف وخمسمائة وستة وثلثين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ط | كه لو}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.71mm}>{\centering\arraybackslash}p{5.20mm}>{\centering\arraybackslash}p{6.07mm}>{\centering\arraybackslash}p{6.07mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{6.07mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.56mm}>{\centering\arraybackslash}p{5.71mm}>{\centering\arraybackslash}p{5.56mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.20mm}>{\centering\arraybackslash}p{5.71mm}>{\centering\arraybackslash}p{5.20mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.20mm}>{\centering\arraybackslash}p{5.20mm}>{\centering\arraybackslash}p{5.20mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.28mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{ن} &  & \SA{كط} &  & \SA{ح} &  & \SA{مز} &  & \SA{د} &  & \SA{مز} &  & \SA{ه} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{يه} &  &  &  & \SA{يا} & \SA{لب} & \SA{يج} & \SA{ز} & \SA{يه} & \SA{ما} & \SA{د} & \SA{كط} & \SA{ح} & \SA{لا} & \SA{يز} & \SA{لج} & \SA{نز} & \SA{يط} & \SA{ح} & \SA{كج} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{نز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{ج} & \\
\SA{كج} &  & \SA{يه} & \SA{يو} & \SA{ك} & \SA{مب} & \SA{ن} & \SA{نح} & \SA{كه} & \SA{نه} & \SA{لج} & \SA{ا} &  &  &  &  &  &  &  & \SA{كب} & \SA{نو} & \SA{ج} &  &  & \\
\SA{كح} &  & \SA{لا} & \SA{ح} & \SA{م} & \SA{ه} & \SA{كو} & \SA{يح} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نط} & \SA{نه} & \SA{ج} &  &  & \\
\SA{نا} &  & \SA{مد} & \SA{ز} & \SA{م} & \SA{لو} & \SA{كد} & \SA{م} & \SA{كو} & \SA{نه} & \SA{ا} &  &  &  &  &  &  & \SA{يح} & \SA{ح} & \SA{كج} &  &  &  &  & \\
\SA{م} &  & \SA{نط} & \SA{كز} & \SA{نو} & \SA{كج} & \SA{ط} & \SA{نط} & \SA{نط} & \SA{نا} & \SA{ا} &  &  &  &  & \SA{كه} & \SA{ن} & \SA{نط} & \SA{نط} & \SA{يط} &  &  &  &  & \SA{له}\\
\SA{يط} &  & \SA{مه} & \SA{لط} & \SA{مج} & \SA{يب} & \SA{يه} & \SA{ما} & \SA{كو} & \SA{ج} &  &  &  &  &  & \SA{ح} & \SA{ز} & \SA{يط} & \SA{ح} & \SA{ج} &  &  &  &  & \\
\SA{يا} &  & \SA{ح} & \SA{ب} & \SA{ن} & \SA{كز} & \SA{نح} & \SA{نط} & \SA{كج} & \SA{ج} &  &  &  & \SA{مط} & \SA{كو} & \SA{لد} & \SA{نح} & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  &  & \SA{\AN{0}}\\
\SA{لب} &  & \SA{لز} & \SA{لز} & \SA{نج} & \SA{مد} & \SA{يو} & \SA{ما} & \SA{ب} &  &  &  &  & \SA{مب} & \SA{ن} & \SA{لج} & \SA{ح} & \SA{يط} &  &  &  &  &  &  & \\
 &  & \SA{مو} & \SA{مب} & \SA{مز} & \SA{نح} & \SA{نط} & \SA{لط} & \SA{ب} &  &  & \SA{يو} & \SA{يو} & \SA{مو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{يه} &  &  &  &  &  &  & \SA{كز}\\
 &  & \SA{نا} & \SA{ند} & \SA{ه} & \SA{مو} & \SA{يو} & \SA{ا} &  &  &  & \SA{يج} & \SA{نب} & \SA{نه} & \SA{نز} & \SA{لج} & \SA{ح} & \SA{ج} &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{كه} & \SA{نط} & \SA{نط} & \SA{يه} & \SA{ا} &  & \SA{مط} & \SA{نب} & \SA{مد} & \SA{ج} & \SA{له} & \SA{نح} & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  &  &  &  & \SA{يه}\\
 &  & \SA{يب} & \SA{كط} & \SA{و} & \SA{مو} &  &  &  & \SA{نب} & \SA{يا} & \SA{كح} & \SA{مح} & \SA{ك} & \SA{نط} & \SA{لج} &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{نط} & \SA{نط} & \SA{مج} &  & \SA{د} & \SA{لج} & \SA{يو} & \SA{لج} & \SA{لب} & \SA{مه} & \SA{نط} & \SA{نط} & \SA{لا} &  &  &  &  &  &  &  &  & \SA{يز}\\
 &  & \SA{لب} & \SA{كط} & \SA{و} & \SA{ب} &  & \SA{ج} & \SA{مب} & \SA{له} & \SA{لح} & \SA{نه} & \SA{ب} & \SA{كا} & \SA{نط} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ا} & \SA{نح} & \SA{لج} & \SA{لز} & \SA{ل} & \SA{له} & \SA{ز} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ا} &  &  &  &  &  &  &  &  & \SA{كا}\\
 &  &  &  &  & \SA{لا} & \SA{يه} & \SA{كط} & \SA{د} & \SA{ه} & \SA{ج} & \SA{مح} & \SA{ج} & \SA{كا} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{م} & \SA{ا} & \SA{ط} & \SA{لد} & \SA{نح} & \SA{كز} & \SA{لح} & \SA{كط} & \SA{نح} & \SA{نط} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{كا}\\
 &  &  & \SA{ك} & \SA{ط} & \SA{كب} & \SA{ما} & \SA{ل} & \SA{لو} & \SA{كو} & \SA{لج} & \SA{مط} & \SA{ج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه} & \SA{ج} & \SA{نه} & \SA{يد} & \SA{لد} & \SA{كج} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  & \SA{نه}\\
 & \SA{يه} & \SA{نو} & \SA{كد} & \SA{ند} & \SA{مز} & \SA{يز} & \SA{نح} & \SA{مب} & \SA{نج} & \SA{لج} & \SA{مط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{\AN{0}} & \SA{ما} & \SA{ح} & \SA{لد} & \SA{ه} & \SA{كز} & \SA{نط} & \SA{يو} & \SA{نح} & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يه} & \SA{يه} & \SA{يو} & \SA{ك} & \SA{مب} & \SA{ن} & \SA{نح} & \SA{كه} & \SA{نه} & \SA{لج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{م} & \SA{نط} & \SA{يو} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يه} & \SA{م} & \SA{نط} & \SA{يو} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{مج}\\
 &  &  & \SA{ن} & \SA{نح} & \SA{يو} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{لز}\\
 &  &  &  &  & \SA{كط} & \SA{يو} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{يز}\\
 & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  & \SA{ح} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{لط}\\
 & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  & \SA{مز} & \SA{ح} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{مج}\\
 & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{د} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نا}\\
 & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{مز} & \SA{ي} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نط}\\
 & \SA{يو} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{ه} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{ز}\\
 & \SA{نط} & \SA{يو} & \SA{لد} & \SA{ط} & \SA{لد} & \SA{يا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \\
 &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{ج} &  &  & \\
\midrule
 &  &  &  &  & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{مط} & \SA{ي} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مط} &  & \SA{ما} & \SA{يح} & \SA{م} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مط} &  & \SA{نا} &  & \SA{ك} & \SA{لط} & \SA{نا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ا} & \SA{نا} &  & \SA{لح} &  & \SA{ط} & \SA{ن} & \SA{كح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{له} & \SA{ا} & \SA{لح} &  & \SA{مح} &  & \SA{لب} & \SA{كز} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{ك} & \SA{ج} & \SA{مح} &  & \SA{كب} &  & \SA{لز} & \SA{كب} & \SA{نز} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{لا} & \SA{يه} & \SA{د} & \SA{كب} &  & \SA{ه} &  & \SA{ج} & \SA{نو} & \SA{يه} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{نز} & \SA{لط} & \SA{ك} & \SA{ب} & \SA{ه} &  & \SA{كو} &  & \SA{مه} & \SA{يد} & \SA{ن} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{ج} & \SA{نو} & \SA{كا} & \SA{نه} & \SA{ا} & \SA{كو} &  & \SA{ما} &  & \SA{ي} & \SA{مط} & \SA{كط} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{نب} & \SA{ا} & \SA{ا} & \SA{يح} & \SA{مه} & \SA{د} & \SA{ما} &  & \SA{كه} &  & \SA{لا} & \SA{كح} & \SA{ح} &  &  &  &  &  &  &  &  & \\
 &  & \SA{نو} & \SA{كا} & \SA{لب} & \SA{ا} & \SA{لط} & \SA{مد} & \SA{يه} & \SA{ا} & \SA{كه} &  & \SA{ك} &  & \SA{نب} & \SA{ز} & \SA{مز} &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{ا} & \SA{يح} & \SA{مح} & \SA{ج} & \SA{مه} & \SA{يا} & \SA{ي} & \SA{د} & \SA{ك} &  & \SA{كا} &  & \SA{يج} & \SA{مو} & \SA{د} &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{ج} & \SA{لط} & \SA{مد} & \SA{\AN{0}} & \SA{ا} & \SA{ي} & \SA{لط} & \SA{كه} & \SA{ب} & \SA{كا} &  & \SA{كا} &  & \SA{نو} & \SA{ج} & \SA{مز} &  &  &  &  &  & \\
 &  & \SA{يا} & \SA{لو} & \SA{ز} & \SA{مه} & \SA{يا} & \SA{ك} & \SA{ج} & \SA{مج} & \SA{كب} & \SA{م} & \SA{\AN{0}} & \SA{كا} &  & \SA{مب} &  & \SA{يج} & \SA{مو} & \SA{ه} &  &  &  &  & \\
 &  & \SA{لج} & \SA{كز} & \SA{\AN{0}} & \SA{ب} & \SA{ي} & \SA{لط} & \SA{نو} & \SA{ا} & \SA{يو} & \SA{و} & \SA{نه} & \SA{ج} & \SA{مب} &  & \SA{يز} &  & \SA{نه} & \SA{د} & \SA{نط} &  &  &  & \\
 &  & \SA{مز} & \SA{يه} & \SA{ز} & \SA{م} & \SA{و} & \SA{مج} & \SA{كب} & \SA{لب} & \SA{\AN{0}} & \SA{مط} & \SA{لو} & \SA{ك} & \SA{\AN{0}} & \SA{يز} &  & \SA{ما} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{ل} & \SA{يب} & \SA{ي} & \SA{كد} & \SA{نب} & \SA{ج} & \SA{يو} & \SA{و} & \SA{ح} & \SA{ج} & \SA{ح} & \SA{ج} & \SA{نه} & \SA{ج} & \SA{ما} & \SA{ه} & \SA{و} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{يب} & \SA{كه} & \SA{يا} & \SA{مد} & \SA{كط} & \SA{ا} & \SA{ز} & \SA{نو} & \SA{يج} & \SA{و} & \SA{د} & \SA{كا} & \SA{ن} & \SA{لج} & \SA{كح} & \SA{ط} & \SA{له} & \SA{ي} & \SA{نط} & \SA{نح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يب} & \SA{كه} & \SA{يا} & \SA{مد} & \SA{كط} & \SA{ا} & \SA{ز} & \SA{نو} & \SA{يج} & \SA{و} & \SA{د} & \SA{كا} & \SA{ن} & \SA{لج} & \SA{كح} & \SA{ط} & \SA{له} & \SA{ي} & \SA{نط} & \SA{نح} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{د} & \SA{م} & \SA{ما} & \SA{ا} & \SA{يد} & \SA{د} & \SA{ا} & \SA{مط} & \SA{لو} & \SA{يو} & \SA{\AN{0}} & \SA{مط} & \SA{لو} & \SA{كه} & \SA{\AN{0}} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لب} & \SA{كط} & \SA{و} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يا} & \SA{لب} & \SA{يج} & \SA{ز} & \SA{يه} & \SA{ما} & \SA{د} & \SA{كط} & \SA{ح} & \SA{لا} & \SA{يز} & \SA{لج} & \SA{نز} & \SA{يط} & \SA{ح} & \SA{كج} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{1}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل العاشر ويحصل منه وتر تمام قوس هي جزء من ثلثة آلاف واثنين وسبعين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ي | نا يب}}{\TabType{\SAset}{6.7}{9.65}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{12.23mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.77mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.34mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.34mm}>{\centering\arraybackslash}p{5.77mm}>{\centering\arraybackslash}p{5.34mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{5.48mm}>{\centering\arraybackslash}p{5.26mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{نا} &  & \SA{يا} &  & \SA{ا} &  & \SA{يا} &  & \SA{مو} &  & \SA{كو} &  & \SA{مو} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ما} &  &  &  & \SA{لب} & \SA{يا} & \SA{يط} & \SA{م} & \SA{نا} & \SA{كح} & \SA{كج} & \SA{نز} & \SA{يه} & \SA{ن} & \SA{كط} & \SA{ح} & \SA{مز} & \SA{د} & \SA{مز} & \SA{ه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{نا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{يد} &  & \SA{ز} & \SA{يو} & \SA{يا} & \SA{ه} & \SA{نج} & \SA{لط} & \SA{نز} & \SA{كز} & \SA{ا} &  &  &  &  &  &  & \SA{ج} & \SA{مز} & \SA{ه} & \SA{ج} &  &  &  & \\
\SA{كا} &  & \SA{مج} & \SA{يط} & \SA{مد} & \SA{ل} & \SA{ن} & \SA{نط} & \SA{نط} & \SA{كج} & \SA{ا} &  &  &  &  & \SA{يو} & \SA{ج} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{ج} &  &  &  & \\
\SA{نط} &  & \SA{كد} & \SA{نو} & \SA{كو} & \SA{لد} & \SA{ب} & \SA{م} & \SA{نز} & \SA{ج} &  &  &  &  &  & \SA{نب} & \SA{مج} & \SA{د} & \SA{مز} & \SA{ا} &  &  &  &  & \\
\SA{كه} &  & \SA{ن} & \SA{لح} & \SA{ك} & \SA{لج} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ج} &  &  &  & \SA{يو} & \SA{ج} & \SA{مح} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ا} &  &  &  &  & \SA{نب}\\
\SA{\AN{0}} &  & \SA{لد} & \SA{يز} & \SA{و} & \SA{ا} & \SA{ج} & \SA{م} & \SA{ا} &  &  &  &  & \SA{لد} & \SA{كو} & \SA{د} & \SA{مد} & \SA{د} & \SA{ج} &  &  &  &  &  & \\
\SA{مه} &  & \SA{يط} & \SA{مب} & \SA{مح} & \SA{نط} & \SA{نط} & \SA{لط} & \SA{ا} &  &  & \SA{يو} & \SA{كز} & \SA{يب} & \SA{لط} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{ج} &  &  &  &  &  & \SA{ما}\\
\SA{يط} &  & \SA{يه} & \SA{له} & \SA{يز} & \SA{ا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{له} & \SA{يز} & \SA{ا} & \SA{ج} &  &  &  &  & \SA{ما} & \SA{مح} & \SA{كا} & \SA{مز} & \SA{د} & \SA{مد} &  &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ب} &  &  & \SA{ا} & \SA{ند} & \SA{مح} & \SA{ا} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{مج} &  &  &  &  &  &  &  & \SA{كه}\\
 &  & \SA{لو} & \SA{له} & \SA{يز} & \SA{ا} &  &  &  & \SA{كز} & \SA{كط} & \SA{نب} & \SA{مو} & \SA{كو} & \SA{مز} & \SA{د} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ا} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{كه}\\
 &  &  &  &  &  &  & \SA{لط} & \SA{كط} & \SA{نه} & \SA{له} & \SA{يط} & \SA{مز} & \SA{كو} & \SA{مز} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ا} & \SA{كد} & \SA{ب} & \SA{نو} & \SA{مح} & \SA{ا} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{مج} &  &  &  &  &  &  &  &  &  & \SA{نج}\\
 &  &  &  &  & \SA{ي} & \SA{نه} & \SA{لو} & \SA{لج} & \SA{و} & \SA{لد} & \SA{كد} & \SA{مز} & \SA{كو} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كا} & \SA{كه} & \SA{ا} & \SA{مد} & \SA{ل} & \SA{ل} & \SA{نز} & \SA{لو} & \SA{نط} & \SA{نط} & \SA{كج} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{لد}\\
 &  &  & \SA{لط} & \SA{و} & \SA{ط} & \SA{يا} & \SA{و} & \SA{ج} & \SA{ط} & \SA{نز} & \SA{كد} & \SA{مز} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ا} & \SA{ي} & \SA{يب} & \SA{لح} & \SA{ج} & \SA{ز} & \SA{له} & \SA{كح} & \SA{ما} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \SA{مج}\\
 & \SA{نط} & \SA{مط} & \SA{كو} & \SA{كح} & \SA{ه} & \SA{د} & \SA{لا} & \SA{لد} & \SA{كز} & \SA{نز} & \SA{كد} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لج} & \SA{ط} & \SA{ب} & \SA{مد} & \SA{ل} & \SA{ل} & \SA{نز} & \SA{لو} & \SA{نط} & \SA{نط} & \SA{كج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{لا}\\
 & \SA{كو} & \SA{م} & \SA{كد} & \SA{مد} & \SA{لد} & \SA{لج} & \SA{لج} & \SA{نز} & \SA{كز} & \SA{نز} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كب ]لب[} & \SA{لج} & \SA{ح} & \SA{لج} & \SA{كط} & \SA{م} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نه} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لز}\\
 & \SA{د} & \SA{ز} & \SA{يو} & \SA{يا} & \SA{ه} & \SA{نج} & \SA{لط} & \SA{نز} & \SA{كز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كج} & \SA{ب} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{مط}\\
 & \SA{مج} & \SA{كج} & \SA{ب} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لج}\\
 & \SA{ما} & \SA{مب} & \SA{كج} & \SA{ب} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{يد}\\
 &  &  & \SA{نا} & \SA{كب} & \SA{ب} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{م}\\
 &  &  &  &  & \SA{يا} & \SA{ب} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{لز}\\
 &  &  &  &  &  &  & \SA{ا} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{كه}\\
 & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{يا} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{يج}\\
 & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{مو} & \SA{نب} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{يه}\\
 & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{كو} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{ب}\\
 & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{مو} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \\
 & \SA{ب} & \SA{كب} & \SA{لب} & \SA{نج} & \SA{لب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \\
\midrule
 &  &  &  &  & \SA{مه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{يه} & \SA{مد} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يه} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} &  & \SA{مد} &  & \SA{له} & \SA{كد} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{له} & \SA{مد} &  & \SA{له} &  & \SA{ا} & \SA{نح} & \SA{كا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{له} &  & \SA{كه} &  & \SA{لط} & \SA{ك} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{ي} & \SA{يط} & \SA{كه} &  & \SA{لز} &  & \SA{مو} & \SA{يج} & \SA{نا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ن} & \SA{ي} & \SA{يد} & \SA{مه} & \SA{لز} &  & \SA{ز} &  & \SA{ط} & \SA{ن} & \SA{ما} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{لد} & \SA{كه} & \SA{و} & \SA{يو} & \SA{ز} &  & \SA{كج} &  & \SA{يط} & \SA{م} & \SA{نا} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{مه} & \SA{و} & \SA{ط} & \SA{مد} & \SA{ي} & \SA{كج} &  & \SA{ط} &  & \SA{ط} & \SA{ن} & \SA{يا} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يا} & \SA{و} & \SA{يو} & \SA{د} & \SA{و} & \SA{و} & \SA{لط} & \SA{ط} &  & \SA{ن} &  & \SA{مط} & \SA{ي} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  & \SA{نا} & \SA{ج} & \SA{مد} & \SA{ي} & \SA{و} & \SA{كب} & \SA{كو} & \SA{لا} & \SA{ن} &  & \SA{لط} &  & \SA{نط} & \SA{\AN{0}} & \SA{يا} &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{لد} & \SA{ب} & \SA{و} & \SA{لط} & \SA{مو} & \SA{يز} & \SA{و} & \SA{لط} & \SA{لط} &  & \SA{ي} &  & \SA{مط} & \SA{ي} & \SA{مو} &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{\AN{0}} & \SA{كا} & \SA{ط} & \SA{كو} & \SA{لا} & \SA{و} & \SA{كب} & \SA{كو} & \SA{ح} & \SA{ي} &  & \SA{ن} &  & \SA{يد} & \SA{مه} & \SA{كو} &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{نا} & \SA{\AN{0}} & \SA{لا} & \SA{ز} & \SA{و} & \SA{لط} & \SA{مو} & \SA{د} & \SA{مو} & \SA{\AN{0}} & \SA{ن} &  & \SA{كد} &  & \SA{لد} & \SA{كه} & \SA{مو} &  &  &  &  & \\
 &  & \SA{كا} & \SA{ط} & \SA{ما} & \SA{\AN{0}} & \SA{كا} & \SA{ط} & \SA{كو} & \SA{ح} & \SA{كو} & \SA{\AN{0}} & \SA{كو} & \SA{ح} & \SA{كد} &  & \SA{يط} &  & \SA{يد} & \SA{مه} & \SA{نط} &  &  &  & \\
 &  & \SA{مد} & \SA{لا} & \SA{ز} & \SA{نا} & \SA{\AN{0}} & \SA{ا} & \SA{ب} & \SA{مو} & \SA{\AN{0}} & \SA{مو} & \SA{د} & \SA{يو} & \SA{له} & \SA{يط} &  & \SA{م} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{نا} & \SA{لد} & \SA{كا} & \SA{ط} & \SA{يا} & \SA{\AN{0}} & \SA{يا} & \SA{\AN{0}} & \SA{كو} & \SA{ح} & \SA{نو} & \SA{يط} & \SA{نو} & \SA{يط} & \SA{م} & \SA{مه} & \SA{مو} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} &  & \\
\midrule
 &  & \SA{كح} & \SA{لا} & \SA{يه} & \SA{لد} & \SA{لح} & \SA{مط} & \SA{نه} & \SA{مج} & \SA{م} & \SA{ك} & \SA{ن} & \SA{يو} & \SA{ط} & \SA{نو} & \SA{له} & \SA{لا} & \SA{ند} & \SA{لا} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كح} & \SA{لا} & \SA{يه} & \SA{لد} & \SA{لح} & \SA{مط} & \SA{نه} & \SA{مج} & \SA{م} & \SA{ك} & \SA{ن} & \SA{يو} & \SA{ط} & \SA{نو} & \SA{له} & \SA{لا} & \SA{ند} & \SA{لا} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كح} & \SA{كا} & \SA{مج} & \SA{ا} & \SA{ب} & \SA{ا} & \SA{\AN{0}} & \SA{ا} & \SA{ب} & \SA{يو} & \SA{له} & \SA{يو} & \SA{يا} & \SA{يو} & \SA{له} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لو} & \SA{له} & \SA{يز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لب} & \SA{يا} & \SA{يط} & \SA{م} & \SA{نا} & \SA{كح} & \SA{كج} & \SA{نز} & \SA{يه} & \SA{ن} & \SA{كط} & \SA{ح} & \SA{مز} & \SA{د} & \SA{مز} & \SA{ه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{3}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{\AtKey{oP14}}{\hyperlink{eP14}{\color{Ochre}14}}{العمل الحادي عشر يحصل منه وتر تمام قوس هي جزء من ستة آلاف ومائة وأربعة وأربعين من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يا | ا مب كد}}{\TabType{\SAset}{6.7}{9.47}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.46mm}>{\centering\arraybackslash}p{5.62mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.55mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.55mm}>{\centering\arraybackslash}p{5.33mm}>{\centering\arraybackslash}p{5.69mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.98mm}>{\centering\arraybackslash}p{5.33mm}>{\centering\arraybackslash}p{5.46mm}>{\centering\arraybackslash}p{5.69mm}>{\centering\arraybackslash}p{5.62mm}>{\centering\arraybackslash}p{5.69mm}>{\centering\arraybackslash}p{5.11mm}>{\centering\arraybackslash}p{5.46mm}>{\centering\arraybackslash}p{5.11mm}>{\centering\arraybackslash}p{5.11mm}>{\centering\arraybackslash}p{5.11mm}>{\centering\arraybackslash}p{5.69mm}>{\centering\arraybackslash}p{5.55mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{مد} &  & \SA{كه} &  & \SA{مب} &  & \SA{لب} &  & \SA{ما} &  & \SA{لو} &  & \SA{نو} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{كه} &  &  &  & \SA{يط} & \SA{مه} & \SA{\AN{0}} & \SA{كه} & \SA{نط} & \SA{كا} & \SA{يد} & \SA{نا} & \SA{ما} & \SA{نا} & \SA{يا} & \SA{ا} & \SA{يا} & \SA{مو} & \SA{كو} & \SA{مو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{نب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كو} &  & \SA{مز} & \SA{كج} & \SA{ج} & \SA{ج} & \SA{له} & \SA{ي} & \SA{يا} & \SA{له} & \SA{ا} &  &  &  &  &  &  & \SA{مه} & \SA{كو} & \SA{مو} & \SA{ج} &  &  &  & \\
\SA{كج} &  & \SA{د} & \SA{نا} & \SA{ز} & \SA{كد} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  & \SA{يو} & \SA{\AN{0}} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ج} &  &  &  & \SA{ج}\\
\SA{مز} &  & \SA{مج} & \SA{لب} & \SA{نه} & \SA{لح} & \SA{لز} & \SA{ي} & \SA{يا} & \SA{ج} &  &  &  &  &  & \SA{مه} & \SA{ي} & \SA{مو} & \SA{كو} & \SA{ب} &  &  &  &  & \\
\SA{مز} &  & \SA{ه} & \SA{كط} & \SA{ما} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  & \SA{لو} & \SA{لج} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{كج} & \SA{ب} &  &  &  &  & \SA{لا}\\
\SA{لط} &  & \SA{لح} & \SA{ج} & \SA{يد} & \SA{مد} & \SA{لز} & \SA{ي} & \SA{ج} &  &  &  &  & \SA{يه} & \SA{لح} & \SA{مط} & \SA{ي} & \SA{مو} & \SA{ب} &  &  &  &  &  & \\
\SA{كو} &  & \SA{كط} & \SA{ما} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ج} &  &  & \SA{ا} & \SA{م} & \SA{كا} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  &  & \SA{مد}\\
\SA{ه} &  & \SA{ط} & \SA{كب} & \SA{يط} & \SA{مد} & \SA{لز} & \SA{ب} &  &  &  & \SA{ن} & \SA{ا} & \SA{ند} & \SA{مب} & \SA{مط} & \SA{ي} & \SA{ب} &  &  &  &  &  &  & \\
 &  & \SA{له} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{له} & \SA{ب} &  & \SA{د} & \SA{ا} & \SA{ح} & \SA{كج} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ب} &  &  &  &  &  &  & \SA{مب}\\
 &  & \SA{لد} & \SA{كو} & \SA{يط} & \SA{مد} & \SA{ا} &  &  & \SA{يز} & \SA{يج} & \SA{مب} & \SA{لح} & \SA{نز} & \SA{مب} & \SA{مط} & \SA{ب} &  &  &  &  &  &  &  & \\
 &  & \SA{نو} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ا} & \SA{كد} & \SA{يز} & \SA{ط} & \SA{كب} & \SA{يه} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{مز} & \SA{ب} &  &  &  &  &  &  &  & \SA{يد}\\
 &  & \SA{لح} & \SA{كو} & \SA{يط} &  &  & \SA{ا} & \SA{مب} & \SA{ح} & \SA{نا} & \SA{كو} & \SA{مج} & \SA{نز} & \SA{مب} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كه} & \SA{ي} & \SA{يه} & \SA{لز} & \SA{لد} & \SA{ي} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  & \SA{نا}\\
 &  &  &  &  & \SA{ك} & \SA{ن} & \SA{مه} & \SA{د} & \SA{لد} & \SA{م} & \SA{كط} & \SA{مج} & \SA{نز} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} & \SA{يب} & \SA{يج} & \SA{نح} & \SA{نه} & \SA{مح} & \SA{ا} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{ك}\\
 &  &  & \SA{مد} & \SA{و} & \SA{ز} & \SA{نب} & \SA{مط} & \SA{يه} & \SA{لب} & \SA{مه} & \SA{كط} & \SA{مج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كه} & \SA{ن} & \SA{كو} & \SA{كا} & \SA{يه} & \SA{لز} & \SA{لد} & \SA{ي} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \SA{ك}\\
 & \SA{له} & \SA{ط} & \SA{يز} & \SA{مه} & \SA{نا} & \SA{يد} & \SA{يه} & \SA{ه} & \SA{له} & \SA{مه} & \SA{كط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يو} & \SA{لو} & \SA{لب} & \SA{ما} & \SA{\AN{0}} & \SA{لو} & \SA{ز} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{يو}\\
 & \SA{يط} & \SA{لج} & \SA{مد} & \SA{ج} & \SA{نا} & \SA{لح} & \SA{ز} & \SA{يا} & \SA{له} & \SA{مه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{\AN{0}} & \SA{مو} & \SA{ك} & \SA{\AN{0}} & \SA{مح} & \SA{ج} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يط} & \SA{مز} & \SA{كج} & \SA{ج} & \SA{ج} & \SA{له} & \SA{ي} & \SA{يا} & \SA{له} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نا} & \SA{كد} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كح} & \SA{نا} & \SA{كد} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{كج}\\
 & \SA{كه} & \SA{كح} & \SA{نا} & \SA{كد} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{مح}\\
 &  &  & \SA{مد} & \SA{ن} & \SA{كد} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{لح}\\
 &  &  &  &  & \SA{كه} & \SA{كد} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{كح}\\
 &  &  &  &  &  &  & \SA{مب} & \SA{د} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ك}\\
 & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{لب} & \SA{كب} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{ه}\\
 & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{ما} & \SA{يب} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{ن}\\
 & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{لو} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{لب}\\
 & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نو} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{نح}\\
 & \SA{كد} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \\
\midrule
 &  &  &  &  & \SA{كو} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{لد} & \SA{كه} & \SA{لط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لد} &  & \SA{كا} & \SA{لح} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد} &  & \SA{مو} &  & \SA{يج} & \SA{مو} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{مو} &  & \SA{نا} &  & \SA{يج} & \SA{مو} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{لو} & \SA{نا} &  & \SA{نط} &  & \SA{لز} & \SA{كب} & \SA{كو} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{نب} & \SA{مج} & \SA{نط} &  & \SA{كج} &  & \SA{لد} & \SA{كه} & \SA{نب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{كح} & \SA{نب} & \SA{مج} & \SA{كج} &  & \SA{نز} &  & \SA{ح} & \SA{نا} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لب} & \SA{يب} & \SA{كح} & \SA{كح} & \SA{كا} & \SA{نز} &  & \SA{لج} &  & \SA{له} & \SA{كد} & \SA{مد} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ز} & \SA{لب} & \SA{مح} & \SA{يج} & \SA{يو} & \SA{كد} & \SA{لج} &  & \SA{كو} &  & \SA{يو} & \SA{مج} & \SA{كه} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كو} & \SA{مج} & \SA{يه} & \SA{لو} & \SA{يه} & \SA{لب} & \SA{مح} & \SA{كو} &  & \SA{ما} &  & \SA{له} & \SA{كد} & \SA{مب} &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{يب} & \SA{مو} & \SA{يز} & \SA{يب} & \SA{لا} & \SA{ك} & \SA{كج} & \SA{ما} &  & \SA{يح} &  & \SA{يح} & \SA{ما} & \SA{لب} &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{نب} & \SA{يج} & \SA{لب} & \SA{له} & \SA{\AN{0}} & \SA{يه} & \SA{د} & \SA{ما} & \SA{يح} &  & \SA{مج} &  & \SA{كح} & \SA{لا} & \SA{ما} &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{يح} & \SA{مد} & \SA{كز} & \SA{ه} & \SA{يز} & \SA{كد} & \SA{كو} & \SA{ك} & \SA{كج} & \SA{مج} &  & \SA{ط} &  & \SA{يط} & \SA{م} & \SA{لو} &  &  &  &  &  & \\
 &  & \SA{يا} & \SA{كد} & \SA{لو} & \SA{ك} & \SA{يج} & \SA{د} & \SA{ل} & \SA{\AN{0}} & \SA{يه} & \SA{يب} & \SA{لط} & \SA{ط} &  & \SA{نا} &  & \SA{كد} & \SA{له} & \SA{نو} &  &  &  &  & \\
 &  & \SA{م} & \SA{كا} & \SA{ل} & \SA{يز} & \SA{كح} & \SA{كج} & \SA{ه} & \SA{يز} & \SA{يب} & \SA{كه} & \SA{نب} & \SA{كط} & \SA{نا} &  & \SA{د} &  & \SA{د} & \SA{نه} & \SA{نط} &  &  &  & \\
 &  & \SA{لح} & \SA{كه} & \SA{ي} & \SA{مح} & \SA{ل} & \SA{ك} & \SA{يج} & \SA{مب} & \SA{كح} & \SA{يب} & \SA{يط} & \SA{يو} & \SA{لح} & \SA{د} &  & \SA{م} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{ك} & \SA{يح} & \SA{ك} & \SA{يح} & \SA{ل} & \SA{يز} & \SA{كد} & \SA{كب} & \SA{نب} & \SA{كا} & \SA{لو} & \SA{كد} & \SA{لو} & \SA{لج} & \SA{م} & \SA{نه} & \SA{نو} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} &  & \\
\midrule
 &  & \SA{لو} & \SA{لح} & \SA{مج} & \SA{ط} & \SA{كه} & \SA{\AN{0}} & \SA{مه} & \SA{لح} & \SA{نح} & \SA{ند} & \SA{لو} & \SA{ز} & \SA{كه} & \SA{كب} & \SA{ط} & \SA{كب} & \SA{يد} & \SA{نب} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{لو} & \SA{لح} & \SA{مج} & \SA{ط} & \SA{كه} & \SA{\AN{0}} & \SA{مه} & \SA{لح} & \SA{نح} & \SA{ند} & \SA{لو} & \SA{ز} & \SA{كه} & \SA{كب} & \SA{ط} & \SA{كب} & \SA{يد} & \SA{نب} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ي} & \SA{يو} & \SA{لب} & \SA{كه} & \SA{ي} & \SA{كد} & \SA{كط} & \SA{د} & \SA{يز} & \SA{ا} & \SA{كح} & \SA{لو} & \SA{كا} & \SA{يو} & \SA{نب} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لح} & \SA{كو} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يط} & \SA{مه} & \SA{\AN{0}} & \SA{كه} & \SA{نط} & \SA{كا} & \SA{يد} & \SA{نا} & \SA{ما} & \SA{نا} & \SA{يا} & \SA{ا} & \SA{يا} & \SA{مو} & \SA{كو} & \SA{مو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{8}} & \SA{\AN{8}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الثاني عشر يحصل منه وتر تمام قوس هي جزء من ج كد مح من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يب | ج كد مح}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.07mm}>{\centering\arraybackslash}p{10.11mm}>{\centering\arraybackslash}p{5.35mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.43mm}>{\centering\arraybackslash}p{5.43mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.07mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.07mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{5.43mm}>{\centering\arraybackslash}p{5.43mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{4.91mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{5.43mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{م} &  & \SA{كه} &  & \SA{ي} &  & \SA{كج} &  & \SA{ي} &  & \SA{ط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{يه} &  &  &  & \SA{ه} & \SA{كو} & \SA{لط} & \SA{مز} & \SA{مز} & \SA{كج} & \SA{كو} & \SA{نب} & \SA{كه} & \SA{مد} & \SA{كه} & \SA{مب} & \SA{لب} & \SA{ما} & \SA{لو} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{نب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{د} &  & \SA{ج} & \SA{ك} & \SA{لب} & \SA{يح} & \SA{يو} & \SA{نا} & \SA{لط} & \SA{لو} & \SA{ا} &  &  &  &  &  &  & \SA{م} & \SA{لو} & \SA{نو} & \SA{ج} &  &  &  & \\
\SA{كد} &  & \SA{لب} & \SA{يح} & \SA{ك} & \SA{يط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{له} & \SA{ا} &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ج} &  &  &  & \\
\SA{ط} &  & \SA{لا} & \SA{ا} & \SA{يب} & \SA{نط} & \SA{يو} & \SA{نا} & \SA{لط} &  &  &  &  &  &  & \SA{ما} & \SA{لب} & \SA{ما} & \SA{لو} &  &  &  &  &  & \\
\SA{نز} &  & \SA{ز} & \SA{مه} & \SA{مد} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{له} &  &  &  &  & \SA{كا} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{له} &  &  &  &  &  & \\
\SA{مط} &  & \SA{كد} & \SA{يو} & \SA{كز} & \SA{نط} & \SA{يو} & \SA{نا} & \SA{ج} &  &  &  &  & \SA{كج} & \SA{مب} & \SA{ما} & \SA{لب} & \SA{ما} &  &  &  &  &  &  & \\
\SA{يد} &  & \SA{كه} & \SA{كج} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{مز} & \SA{ج} &  &  & \SA{م} & \SA{ا} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لط} &  &  &  &  &  &  & \SA{ه}\\
\SA{نب} &  & \SA{نط} & \SA{نب} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{ج} &  &  &  & \SA{يب} & \SA{كد} & \SA{م} & \SA{مب} & \SA{ما} & \SA{لب} & \SA{ا} &  &  &  &  &  &  & \\
 &  & \SA{لز} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{يه} & \SA{ج} &  & \SA{مط} & \SA{مح} & \SA{ا} & \SA{كا} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  &  &  & \SA{لج}\\
 &  & \SA{كب} & \SA{ند} & \SA{كح} & \SA{نط} &  &  &  & \SA{لد} & \SA{لز} & \SA{ي} & \SA{ج} & \SA{ما} & \SA{مب} & \SA{ما} &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} &  & \SA{م} & \SA{ما} & \SA{كز} & \SA{ج} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لط} &  &  &  &  &  &  &  &  & \SA{يو}\\
 &  & \SA{كب} & \SA{ند} & \SA{كح} & \SA{ج} &  & \SA{ز} & \SA{و} & \SA{ز} & \SA{لد} & \SA{كز} & \SA{ج} & \SA{ما} & \SA{مب} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كه} & \SA{ل} & \SA{يح} & \SA{لط} & \SA{لح} & \SA{يز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  & \SA{ل}\\
 &  &  &  &  & \SA{ا} & \SA{ط} & \SA{مط} & \SA{كو} & \SA{كح} & \SA{يو} & \SA{كح} & \SA{ج} & \SA{ما} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{م} & \SA{مو} & \SA{نج} & \SA{نج} & \SA{ن} & \SA{يج} & \SA{نب} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{لط} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{نب}\\
 &  &  & \SA{ك} & \SA{يح} & \SA{ز} & \SA{يه} & \SA{نح} & \SA{يب} & \SA{لو} & \SA{يز} & \SA{كح} & \SA{ج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه} & \SA{ج} & \SA{ن} & \SA{يب} & \SA{له} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  & \SA{مح}\\
 & \SA{يه} & \SA{نو} & \SA{كط} & \SA{ه} & \SA{لب} & \SA{ج} & \SA{كج} & \SA{لح} & \SA{لو} & \SA{يز} & \SA{كح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ك} & \SA{كط} & \SA{د} & \SA{ي} & \SA{\AN{0}} & \SA{ند} & \SA{لا} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 & \SA{نه} & \SA{كو} & \SA{كه} & \SA{نه} & \SA{لا} & \SA{ط} & \SA{نا} & \SA{لط} & \SA{لو} & \SA{يز} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كد} & \SA{كج} & \SA{ه} & \SA{كج} & \SA{يج} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يه} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لح}\\
 & \SA{لا} & \SA{ج} & \SA{ك} & \SA{لب} & \SA{يح} & \SA{يو} & \SA{نا} & \SA{لط} & \SA{لو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نا} & \SA{ك} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لط}\\
 & \SA{ك} & \SA{نا} & \SA{ك} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 & \SA{يه} & \SA{ك} & \SA{نا} & \SA{ك} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{يه}\\
 &  &  & \SA{م} & \SA{ن} & \SA{ك} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{يط}\\
 &  &  &  &  & \SA{كه} & \SA{ك} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{يج}\\
 &  &  &  &  &  &  & \SA{ي} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{لز}\\
 & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  & \SA{كج} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{د}\\
 & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{ي} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{ل}\\
 & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{ط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \\
 & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \\
 & \SA{ك} & \SA{مو} & \SA{ك} & \SA{يح} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{ج} &  &  &  & \\
\midrule
 &  &  &  &  & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{مو} & \SA{يج} & \SA{مط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مو} &  & \SA{يا} & \SA{مح} & \SA{نز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مو} &  & \SA{كد} &  & \SA{ج} & \SA{نو} & \SA{ط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كد} &  & \SA{نا} &  & \SA{نا} & \SA{ح} & \SA{كد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كه} &  & \SA{نا} &  & \SA{مز} &  & \SA{لو} & \SA{كج} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ز} & \SA{نا} &  & \SA{مز} &  & \SA{مه} &  & \SA{نو} & \SA{ج} & \SA{نب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد ]لج[} & \SA{ح} & \SA{مز} &  & \SA{مه} &  & \SA{يط} &  & \SA{ح} & \SA{نا} & \SA{يه} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{كا} & \SA{ا} & \SA{مه} &  & \SA{يط} &  & \SA{يب} &  & \SA{مه} & \SA{يد} & \SA{م} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{ا} & \SA{لو} & \SA{ج} & \SA{يط} &  & \SA{يب} &  & \SA{لو} &  & \SA{ك} & \SA{لط} & \SA{كه} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{\AN{0}} & \SA{د} & \SA{لو} & \SA{\AN{0}} & \SA{يب} &  & \SA{لو} &  & \SA{له} &  & \SA{له} & \SA{كد} & \SA{ي} &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{ط} & \SA{م} & \SA{\AN{0}} & \SA{مح} & \SA{ز} & \SA{لو} &  & \SA{له} &  & \SA{يد} &  & \SA{ن} & \SA{ط} & \SA{كج} &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{لب} & \SA{ا} & \SA{م} & \SA{ح} & \SA{يه} & \SA{ب} & \SA{له} &  & \SA{يد} &  & \SA{يه} &  & \SA{لز} & \SA{كب} & \SA{ي} &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{\AN{0}} & \SA{نو} & \SA{يط} & \SA{ل} & \SA{ب} & \SA{\AN{0}} & \SA{و} & \SA{يد} &  & \SA{يه} &  & \SA{مز} &  & \SA{ن} & \SA{ط} & \SA{ط} &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{م} & \SA{ح} & \SA{مه} & \SA{ه} & \SA{م} & \SA{و} & \SA{مه} & \SA{ج} & \SA{يه} &  & \SA{مز} &  & \SA{يب} &  & \SA{نا} & \SA{ح} & \SA{نط} &  &  &  &  & \\
 &  & \SA{م} & \SA{كا} & \SA{ل} & \SA{ب} & \SA{ك} & \SA{يه} & \SA{ي} & \SA{د} & \SA{ل} & \SA{ا} & \SA{مز} &  & \SA{يب} &  & \SA{ا} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{له} & \SA{يه} & \SA{و} & \SA{م} & \SA{و} & \SA{له} & \SA{ط} & \SA{م} & \SA{ا} & \SA{كز} & \SA{ج} & \SA{يب} &  & \SA{ا} &  & \SA{ي} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{\AN{0}} & \SA{ي} & \SA{م} & \SA{يو} & \SA{ي} & \SA{د} & \SA{ن} & \SA{ج} & \SA{ن} & \SA{ج} & \SA{ل} & \SA{ا} & \SA{ا} & \SA{ط} & \SA{ي} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{مز} & \SA{مب} & \SA{لد} & \SA{كح} & \SA{مد} & \SA{ج} & \SA{كج} & \SA{مز} & \SA{ح} & \SA{و} & \SA{مب} & \SA{يا} & \SA{مب} & \SA{ك} & \SA{مز} & \SA{يط} & \SA{يط} & \SA{نز} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{مز} & \SA{مب} & \SA{لد} & \SA{كح} & \SA{مد} & \SA{ج} & \SA{كج} & \SA{مز} & \SA{ح} & \SA{و} & \SA{مب} & \SA{يا} & \SA{مب} & \SA{ك} & \SA{مز} & \SA{يط} & \SA{يط} & \SA{نز} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{د} & \SA{م} & \SA{كو} & \SA{كه} & \SA{ي} & \SA{م} & \SA{ا} & \SA{مط} & \SA{ح} & \SA{م} & \SA{ا} & \SA{كا} & \SA{ا} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{كب} & \SA{ند} & \SA{كح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ه} & \SA{كو} & \SA{لط} & \SA{مز} & \SA{مز} & \SA{كج} & \SA{كو} & \SA{نب} & \SA{كه} & \SA{مد} & \SA{كه} & \SA{مب} & \SA{لب} & \SA{ما} & \SA{لو} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{2}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الثالث عشر يحصل منه وتر تمام قوس هي جزء من و مط لو من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يج | و مط لو}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{4.81mm}>{\centering\arraybackslash}p{9.97mm}>{\centering\arraybackslash}p{10.83mm}>{\centering\arraybackslash}p{5.21mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{4.93mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{5.28mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{4.93mm}>{\centering\arraybackslash}p{5.64mm}>{\centering\arraybackslash}p{4.93mm}>{\centering\arraybackslash}p{4.77mm}>{\centering\arraybackslash}p{4.77mm}>{\centering\arraybackslash}p{4.77mm}>{\centering\arraybackslash}p{4.77mm}>{\centering\arraybackslash}p{4.77mm}>{\centering\arraybackslash}p{5.35mm}>{\centering\arraybackslash}p{5.36mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{مد} &  & \SA{له} &  & \SA{مز} &  & \SA{له} &  & \SA{يز} &  & \SA{مز} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{مب} &  &  &  & \SA{نب} & \SA{يد} & \SA{مط} & \SA{نز} & \SA{ط} & \SA{كد} & \SA{د} & \SA{نب} & \SA{يه} & \SA{م} & \SA{كه} & \SA{ي} & \SA{كج} & \SA{ي} & \SA{ط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{يه} &  & \SA{يح} & \SA{نز} & \SA{كه} & \SA{نج} & \SA{نج} & \SA{كج} & \SA{ز} & \SA{ب} &  &  &  &  &  & \SA{ط} & \SA{كج} & \SA{ي} & \SA{ط} & \SA{ج} &  &  &  &  & \\
\SA{نج} &  & \SA{يا} & \SA{نب} & \SA{مو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{ب} &  &  &  & \SA{مط} & \SA{ب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  &  & \SA{ب}\\
\SA{لا} &  & \SA{ز} & \SA{ه} & \SA{لط} & \SA{نج} & \SA{نج} & \SA{كج} & \SA{ج} &  &  &  &  & \SA{نا} & \SA{كب} & \SA{ي} & \SA{كج} & \SA{ي} & \SA{ا} &  &  &  &  &  & \\
\SA{ن} &  & \SA{مط} & \SA{لح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يط} & \SA{ج} &  &  & \SA{مط} & \SA{مب} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ا} &  &  &  &  &  & \SA{لج}\\
\SA{نح} &  & \SA{يح} & \SA{كو} & \SA{لط} & \SA{نج} & \SA{نج} & \SA{ج} &  &  &  & \SA{ج} & \SA{لج} & \SA{نح} & \SA{كب} & \SA{ي} & \SA{كج} & \SA{ب} &  &  &  &  &  &  & \\
\SA{كح} &  & \SA{له} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نا} & \SA{ج} &  & \SA{كه} & \SA{ي} & \SA{ي} & \SA{مه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يط} & \SA{ب} &  &  &  &  &  &  & \SA{نب}\\
\SA{كه} &  & \SA{مج} & \SA{كو} & \SA{لط} & \SA{نج} & \SA{ا} &  &  & \SA{نط} & \SA{نج} & \SA{نب} & \SA{مز} & \SA{نح} & \SA{كب} & \SA{ي} & \SA{ج} &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نب} & \SA{ا} & \SA{مط} & \SA{كو} & \SA{لج} & \SA{ه} & \SA{م} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  &  &  &  &  & \SA{مه}\\
 &  & \SA{مج} & \SA{كو} & \SA{لط} & \SA{ا} &  & \SA{ح} & \SA{مج} & \SA{كه} & \SA{مح} & \SA{يب} & \SA{مح} & \SA{نح} & \SA{كب} & \SA{ب} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كه} & \SA{ي} & \SA{مه} & \SA{لا} & \SA{ي} & \SA{مه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يط} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{ي}\\
 &  &  &  &  & \SA{مط} & \SA{لح} & \SA{كج} & \SA{يا} & \SA{يه} & \SA{ج} & \SA{يج} & \SA{مح} & \SA{نح} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} & \SA{نب} & \SA{مز} & \SA{كط} & \SA{مح} & \SA{كا} & \SA{ما} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{يو}\\
 &  &  & \SA{مد} & \SA{نط} & \SA{ا} & \SA{ط} & \SA{له} & \SA{مط} & \SA{لج} & \SA{ج} & \SA{يج} & \SA{مح} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كد} & \SA{ه} & \SA{ب} & \SA{لح} & \SA{و} & \SA{لح} & \SA{يب} & \SA{مب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{مز} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \SA{لط}\\
 & \SA{لو} & \SA{ند} & \SA{ما} & \SA{كا} & \SA{نه} & \SA{ل} & \SA{كب} & \SA{ز} & \SA{لد} & \SA{ج} & \SA{يج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كز} & \SA{لد} & \SA{مه} & \SA{لد} & \SA{مه} & \SA{مج} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ب}\\
 & \SA{ط} & \SA{ك} & \SA{نو} & \SA{مو} & \SA{ط} & \SA{مز} & \SA{كج} & \SA{ز} & \SA{لد} & \SA{ج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه ]نب[} & \SA{مز} & \SA{نج} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{مز}\\
 & \SA{كد} & \SA{لب} & \SA{ب} & \SA{نط} & \SA{ل} & \SA{نج} & \SA{كج} & \SA{ز} & \SA{لد} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نه ]ه[} & \SA{يج ]يد[} & \SA{ه} & \SA{لج} & \SA{لز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 & \SA{كط} & \SA{يح} & \SA{نز} & \SA{كه} & \SA{نج} & \SA{نج} & \SA{كج} & \SA{ز} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{له} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 & \SA{يا} & \SA{له} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يا}\\
 & \SA{كط} & \SA{يا} & \SA{له} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{م}\\
 & \SA{مب} & \SA{كح} & \SA{يا} & \SA{له} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{كب}\\
 &  &  & \SA{مد} & \SA{ي} & \SA{له} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ند}\\
 &  &  &  &  & \SA{له} & \SA{لد} & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{لد}\\
 &  &  &  &  &  &  & \SA{مز} & \SA{ي} & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{يا}\\
 & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{له} & \SA{لد} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{مز}\\
 & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{يز} & \SA{لد} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{ند}\\
 & \SA{له} & \SA{لد} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{مز} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{مط}\\
 & \SA{يا} & \SA{له} & \SA{لد} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{كح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{لب} & \SA{كز} & \SA{نح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لب} &  & \SA{ب} & \SA{نز} & \SA{ن} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لب} &  & \SA{كط} &  & \SA{ي} & \SA{مط} & \SA{لا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كط} &  & \SA{ز} &  & \SA{كط} & \SA{ل} & \SA{نج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كط} &  & \SA{ز} &  & \SA{يط} &  & \SA{ز} & \SA{نب} & \SA{يه} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مو} & \SA{ز} &  & \SA{يط} &  & \SA{لح} &  & \SA{مه} & \SA{يد} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ي} & \SA{لط} & \SA{يط} &  & \SA{لح} &  & \SA{لز} &  & \SA{نز} & \SA{ب} & \SA{مب} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{يز} & \SA{كد} & \SA{لح} &  & \SA{لز} &  & \SA{يب} &  & \SA{يح} & \SA{ما} & \SA{مد} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مز} & \SA{ح} & \SA{لا} & \SA{ما} & \SA{لز} &  & \SA{يب} &  & \SA{كا} &  & \SA{يو} & \SA{مج} & \SA{له} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{ا} & \SA{يه} & \SA{مه} & \SA{يا} & \SA{يب} &  & \SA{كا} &  & \SA{نز} &  & \SA{كه} & \SA{لد} & \SA{مز} &  &  &  &  &  &  &  &  & \\
 &  & \SA{نه} & \SA{ل} & \SA{يه} & \SA{د} & \SA{كا} & \SA{ب} & \SA{كا} &  & \SA{نز} &  & \SA{ح} &  & \SA{يج} & \SA{مو} & \SA{له} &  &  &  &  &  &  &  & \\
 &  & \SA{مب} & \SA{مه} & \SA{ح} & \SA{نا} & \SA{\AN{0}} & \SA{ند} & \SA{لب} & \SA{نز} &  & \SA{ح} &  & \SA{مح} &  & \SA{كه} & \SA{لد} & \SA{يز} &  &  &  &  &  &  & \\
 &  & \SA{مه} & \SA{يا} & \SA{مه} & \SA{ا} & \SA{ند} & \SA{يا} & \SA{كح} & \SA{لد} & \SA{ح} &  & \SA{مح} &  & \SA{يا} &  & \SA{مج} & \SA{يو} & \SA{مز} &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{كا} & \SA{ب} & \SA{ل} & \SA{كد} & \SA{كح} & \SA{يب} & \SA{كه} & \SA{كز} & \SA{مح} &  & \SA{يا} &  & \SA{يح} &  & \SA{يج} & \SA{مو} & \SA{نط} &  &  &  &  & \\
 &  & \SA{مه} & \SA{ا} & \SA{ند} & \SA{لب} & \SA{م} & \SA{كه} & \SA{نه} & \SA{ط} & \SA{مط} & \SA{لو} & \SA{يا} &  & \SA{يح} &  & \SA{ل} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{ج} & \SA{ل} & \SA{كد} & \SA{كح} & \SA{لد} & \SA{كه} & \SA{ك} & \SA{يط} & \SA{يج} & \SA{كه} & \SA{كز} & \SA{يح} &  & \SA{ل} &  & \SA{مز} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{مح} & \SA{ل} & \SA{م} & \SA{كه} & \SA{كه} & \SA{كز} & \SA{كه} & \SA{كز} & \SA{نه} & \SA{ط} & \SA{يط} & \SA{يج} & \SA{ل} & \SA{مو} & \SA{مز} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{كد} & \SA{ح} & \SA{ن} & \SA{كج} & \SA{يد} & \SA{لد} & \SA{يو} & \SA{نط} & \SA{كا} & \SA{لا} & \SA{له} & \SA{كه} & \SA{كد} & \SA{لد} & \SA{يب} & \SA{لد} & \SA{له} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كد} & \SA{ح} & \SA{ن} & \SA{كج} & \SA{يد} & \SA{لد} & \SA{يو} & \SA{نط} & \SA{كا} & \SA{لا} & \SA{له} & \SA{كه} & \SA{كد} & \SA{لد} & \SA{يب} & \SA{لد} & \SA{له} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كط} & \SA{يو} & \SA{لب} & \SA{كه} & \SA{ك} & \SA{مط} & \SA{لو} & \SA{كه} & \SA{ك} & \SA{مط} & \SA{د} & \SA{مط} & \SA{لو} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{مج} & \SA{كو} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نب} & \SA{يد} & \SA{مط} & \SA{نز} & \SA{ط} & \SA{كد} & \SA{د} & \SA{نب} & \SA{يه} & \SA{م} & \SA{كه} & \SA{ي} & \SA{كج} & \SA{ي} & \SA{ط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{2}} &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الرابع عشر يحصل منه وتر تمام قوس هي جزء من يج لط يب من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يد | يج لط يب}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.09mm}>{\centering\arraybackslash}p{9.39mm}>{\centering\arraybackslash}p{6.96mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.52mm}>{\centering\arraybackslash}p{5.52mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.01mm}>{\centering\arraybackslash}p{5.01mm}>{\centering\arraybackslash}p{5.01mm}>{\centering\arraybackslash}p{5.01mm}>{\centering\arraybackslash}p{5.01mm}>{\centering\arraybackslash}p{5.01mm}>{\centering\arraybackslash}p{5.59mm}>{\centering\arraybackslash}p{5.88mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{نج} &  & \SA{نج} &  & \SA{نو} &  & \SA{كج} &  & \SA{مط} &  & \SA{نو} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{لط} &  &  &  & \SA{كه} & \SA{كح} & \SA{نح} & \SA{ن} & \SA{لا} & \SA{نج} & \SA{يه} & \SA{ج} & \SA{مب} & \SA{مد} & \SA{له} & \SA{مز} & \SA{له} & \SA{يز} & \SA{مز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{ح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{لح} &  & \SA{نه} & \SA{ب} & \SA{و} & \SA{نو} & \SA{لح} & \SA{ط} & \SA{ح} & \SA{ج} &  &  &  &  &  & \SA{مو} & \SA{له} & \SA{يز} & \SA{مز} & \SA{ج} &  &  &  &  & \\
\SA{لح} &  & \SA{كج} & \SA{ا} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  & \SA{يو} & \SA{\AN{0}} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ج} &  &  &  &  & \SA{ج}\\
\SA{مز} &  & \SA{لب} & \SA{ا} & \SA{يا} & \SA{نو} & \SA{لح} & \SA{ط} &  &  &  &  &  & \SA{كح} & \SA{له} & \SA{مز} & \SA{له} & \SA{يز} & \SA{ج} &  &  &  &  &  & \\
\SA{ب} &  & \SA{مز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ز} &  &  &  & \SA{ا} & \SA{ح} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يه} & \SA{ج} &  &  &  &  &  & \SA{كب}\\
\SA{كد} &  & \SA{مه} & \SA{ا} & \SA{يا} & \SA{نو} & \SA{لح} & \SA{ا} &  &  &  & \SA{ب} & \SA{لد} & \SA{لد} & \SA{له} & \SA{مز} & \SA{له} & \SA{ا} &  &  &  &  &  &  & \\
\SA{مد} &  & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{له} & \SA{ا} &  & \SA{مط} & \SA{مب} & \SA{لج} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  &  &  & \SA{لو}\\
\SA{ج} &  & \SA{مح} & \SA{ا} & \SA{يا} & \SA{نو} & \SA{ب} &  &  & \SA{د} & \SA{لج} & \SA{كح} & \SA{لو} & \SA{لد} & \SA{له} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  & \\
 &  & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ب} & \SA{يو} & \SA{مح} & \SA{يا} & \SA{د} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ج} &  &  &  &  &  &  &  & \SA{ب}\\
 &  & \SA{مط} & \SA{ا} & \SA{يا} &  &  & \SA{لد} & \SA{مج} & \SA{نب} & \SA{كح} & \SA{لد} & \SA{لو} & \SA{لد} & \SA{له} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{مط} & \SA{مب} & \SA{يز} & \SA{يو} & \SA{كج} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نح}\\
 &  &  &  &  & \SA{لط} & \SA{يه} & \SA{يز} & \SA{كز} & \SA{كط} & \SA{لد} & \SA{لد} & \SA{لو} & \SA{لد} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مط} & \SA{كد} & \SA{ل} & \SA{يح} & \SA{يو} & \SA{كج} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{يب}\\
 &  &  & \SA{يا} & \SA{\AN{0}} & \SA{ط} & \SA{نز} & \SA{\AN{0}} & \SA{د} & \SA{له} & \SA{لد} & \SA{لد} & \SA{لو} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كا} & \SA{يط} & \SA{ج} & \SA{نح} & \SA{ز} & \SA{يج} & \SA{نب} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{له} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \SA{كط}\\
 & \SA{لط} & \SA{م} & \SA{ز} & \SA{ب} & \SA{ا} & \SA{مد} & \SA{ح} & \SA{ح} & \SA{له} & \SA{لد} & \SA{لد} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يو} & \SA{كب} & \SA{ي} & \SA{كج} & \SA{ي} & \SA{ط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ج}\\
 & \SA{كج} & \SA{يح} & \SA{نز} & \SA{لح} & \SA{ن} & \SA{لد} & \SA{ط} & \SA{ح} & \SA{له} & \SA{لد} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مو ]يو[} & \SA{ج ]د[} & \SA{ك} & \SA{لد} & \SA{نح} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يج}\\
 & \SA{لز} & \SA{يد} & \SA{لز} & \SA{د} & \SA{نب} & \SA{لح} & \SA{ط} & \SA{ح} & \SA{له} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ج} & \SA{ك} & \SA{لد} & \SA{نح} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لد} & \SA{ند} & \SA{ب} & \SA{و} & \SA{نو} & \SA{لح} & \SA{ط} & \SA{ح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نج} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مز} & \SA{نج} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ه}\\
 & \SA{مز} & \SA{مز} & \SA{نج} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{نب}\\
 & \SA{لط} & \SA{مو} & \SA{مز} & \SA{نج} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{لا}\\
 &  &  & \SA{نج} & \SA{مو} & \SA{نج} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{نز}\\
 &  &  &  &  & \SA{نج} & \SA{نب} & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{ي}\\
 &  &  &  &  &  &  & \SA{نو} & \SA{مو} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{يط}\\
 & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  & \SA{كج} & \SA{لح} & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{نح}\\
 & \SA{نج} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{مط} & \SA{نب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{مه}\\
 & \SA{لح} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نو} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نح}\\
 & \SA{مز} & \SA{لح} & \SA{نج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{مد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{يو} & \SA{مج} & \SA{كد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} &  & \SA{لو} & \SA{كج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} &  & \SA{يط} &  & \SA{نح} & \SA{ا} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يط} &  & \SA{كب} &  & \SA{يج} & \SA{مو} & \SA{لح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} &  & \SA{كب} &  & \SA{يه} &  & \SA{كب} & \SA{لز} & \SA{لح} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كب} & \SA{كب} &  & \SA{يه} &  & \SA{ح} &  & \SA{كب} & \SA{لز} & \SA{ح} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نب} & \SA{ا} & \SA{يه} &  & \SA{ح} &  & \SA{\AN{0}} &  & \SA{نب} & \SA{ز} & \SA{لط} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{نب} & \SA{مج} & \SA{ح} &  & \SA{\AN{0}} &  & \SA{ل} &  & \SA{كا} & \SA{لح} & \SA{نج} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كج} & \SA{لح} & \SA{كح} & \SA{له} & \SA{\AN{0}} &  & \SA{ل} &  & \SA{كط} &  & \SA{ز} & \SA{نب} & \SA{نج} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{ب} & \SA{لا} & \SA{كح} & \SA{له} & \SA{ل} &  & \SA{كط} &  & \SA{مه} &  & \SA{ز} & \SA{نب} & \SA{نو} &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد} & \SA{يد} & \SA{ب} & \SA{لا} & \SA{كح} & \SA{ز} & \SA{كط} &  & \SA{مه} &  & \SA{نط} &  & \SA{د} & \SA{نه} & \SA{كج} &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{لد} & \SA{يد} & \SA{لب} & \SA{و} & \SA{كد} & \SA{لو} & \SA{مه} &  & \SA{نط} &  & \SA{نو} &  & \SA{لز} & \SA{كب} & \SA{مط} &  &  &  &  &  &  & \\
 &  & \SA{كح} & \SA{له} & \SA{د} & \SA{ج} & \SA{نا} & \SA{لا} & \SA{كح} & \SA{مط} & \SA{نط} &  & \SA{نو} &  & \SA{لب} &  & \SA{يا} & \SA{مح} & \SA{نو} &  &  &  &  &  & \\
 &  & \SA{لد} & \SA{كح} & \SA{ز} & \SA{نز} & \SA{يد} & \SA{يز} & \SA{مج} & \SA{كح} & \SA{مط} & \SA{نو} &  & \SA{لب} &  & \SA{لد} &  & \SA{د} & \SA{نه} & \SA{نط} &  &  &  &  & \\
 &  & \SA{د} & \SA{ز} & \SA{كد} & \SA{لو} & \SA{يط} & \SA{ك} & \SA{يز} & \SA{مج} & \SA{يو} & \SA{نب} & \SA{لب} &  & \SA{لد} &  & \SA{نب} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{ز} & \SA{كز} & \SA{لد} & \SA{كح} & \SA{مط} & \SA{يط} & \SA{ك} & \SA{مد} & \SA{مه} & \SA{كح} & \SA{كا} & \SA{لد} &  & \SA{نب} &  & \SA{نو} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{كز} & \SA{لد} & \SA{مط} & \SA{مو} & \SA{كح} & \SA{مط} & \SA{كح} & \SA{كا} & \SA{مز} & \SA{يح} & \SA{مد} & \SA{مه} & \SA{نب} & \SA{نه} & \SA{نو} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{كج} & \SA{لد} & \SA{يج} & \SA{مط} & \SA{ه} & \SA{مز} & \SA{مط} & \SA{لا} & \SA{ج} & \SA{ا} & \SA{ا} & \SA{مد} & \SA{نا} & \SA{نب} & \SA{مح} & \SA{لز} & \SA{ند} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كج} & \SA{لد} & \SA{يج} & \SA{مط} & \SA{ه} & \SA{مز} & \SA{مط} & \SA{لا} & \SA{ج} & \SA{ا} & \SA{ا} & \SA{مد} & \SA{نا} & \SA{نب} & \SA{مح} & \SA{لز} & \SA{ند} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{كه} & \SA{مط} & \SA{مو} & \SA{مط} & \SA{مو} & \SA{يو} & \SA{نب} & \SA{مط} & \SA{ح} & \SA{ا} & \SA{م} & \SA{يو} & \SA{نب} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{مط} & \SA{ا} & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كه} & \SA{كح} & \SA{نح} & \SA{ن} & \SA{لا} & \SA{نج} & \SA{يه} & \SA{ج} & \SA{مب} & \SA{مد} & \SA{له} & \SA{مز} & \SA{له} & \SA{يز} & \SA{مز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الخامس عشر يحصل منه وتر تمام قوس هي جزء من كز يح كد من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يه | كز يح كد}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{9.31mm}>{\centering\arraybackslash}p{5.56mm}>{\centering\arraybackslash}p{5.56mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.33mm}>{\centering\arraybackslash}p{5.51mm}>{\centering\arraybackslash}p{4.97mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{4.97mm}>{\centering\arraybackslash}p{4.97mm}>{\centering\arraybackslash}p{4.97mm}>{\centering\arraybackslash}p{4.97mm}>{\centering\arraybackslash}p{4.97mm}>{\centering\arraybackslash}p{5.56mm}>{\centering\arraybackslash}p{5.05mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{كح} &  & \SA{يج} &  & \SA{نط} &  & \SA{ك} &  & \SA{يب} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{يه} &  &  &  & \SA{ج} & \SA{مد} & \SA{كد} & \SA{ب} & \SA{مز} & \SA{لح} & \SA{لح} & \SA{ح} & \SA{لط} & \SA{نج} & \SA{نج} & \SA{نو} & \SA{كج} & \SA{مط} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{لا} &  & \SA{يد} & \SA{لط} & \SA{مط} & \SA{ط} & \SA{لج} & \SA{مح} & \SA{نب} & \SA{ج} &  &  &  &  &  & \SA{نه} & \SA{كج} & \SA{مط} & \SA{نو} & \SA{ج} &  &  &  &  & \\
\SA{ل} &  & \SA{نب} & \SA{كز} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نا} & \SA{ج} &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ج} &  &  &  &  & \SA{\AN{0}}\\
\SA{نح} &  & \SA{كب} & \SA{يا} & \SA{نا} & \SA{ط} & \SA{لج} & \SA{مح} &  &  &  &  &  & \SA{نب} & \SA{نج} & \SA{نو} & \SA{كج} & \SA{مط} &  &  &  &  &  &  & \\
\SA{يب} &  & \SA{م} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{مز} &  &  &  & \SA{كد} & \SA{لح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{مز} &  &  &  &  &  &  & \SA{ن}\\
\SA{ح} &  & \SA{مب} & \SA{يا} & \SA{نا} & \SA{ط} & \SA{لج} &  &  &  &  & \SA{مد} & \SA{\AN{0}} & \SA{نج} & \SA{نج} & \SA{نو} & \SA{كج} & \SA{ا} &  &  &  &  &  &  & \\
\SA{يز} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لب} &  &  & \SA{م} & \SA{و} & \SA{كح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يط} & \SA{ا} &  &  &  &  &  &  & \SA{له}\\
\SA{كح} &  & \SA{مب} & \SA{يا} & \SA{نا} & \SA{ط} & \SA{ا} &  &  & \SA{نح} & \SA{لا} & \SA{يو} & \SA{ا} & \SA{نج} & \SA{نج} & \SA{نو} & \SA{ج} &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ح} & \SA{ا} & \SA{ا} & \SA{يح} & \SA{يو} & \SA{كو} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ج} &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 &  & \SA{مب} & \SA{يا} & \SA{نا} & \SA{ا} &  & \SA{ا} & \SA{كط} & \SA{مب} & \SA{ه} & \SA{يح} & \SA{ا} & \SA{نج} & \SA{نج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{مط} & \SA{لو} & \SA{ه} & \SA{كا} & \SA{لط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نا} &  &  &  &  &  &  &  &  &  & \SA{كد}\\
 &  &  &  &  & \SA{نه} & \SA{مز} & \SA{نه} & \SA{ز} & \SA{ج} & \SA{و} & \SA{يح} & \SA{ا} & \SA{نج} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{كا} & \SA{يو} & \SA{له} & \SA{لا} & \SA{يه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نا} & \SA{ا} &  &  &  &  &  &  &  &  &  & \SA{نو}\\
 &  &  & \SA{نو} & \SA{ما} & \SA{لح} & \SA{يب} & \SA{كد} & \SA{نب} & \SA{ج} & \SA{و} & \SA{يح} & \SA{ا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه} & \SA{ج} & \SA{مد} & \SA{لو} & \SA{كط} & \SA{ي} & \SA{لو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  & \SA{كو}\\
 & \SA{يه} & \SA{نو} & \SA{يا} & \SA{ه} & \SA{ط} & \SA{ب} & \SA{مح} & \SA{نب} & \SA{ج} & \SA{و} & \SA{يح} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مد} & \SA{لا} & \SA{ل} & \SA{يز} & \SA{مط} & \SA{كط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \SA{لط}\\
 & \SA{لا} & \SA{كد} & \SA{ما} & \SA{مز} & \SA{يط} & \SA{لب} & \SA{مح} & \SA{نب} & \SA{ج} & \SA{و} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كو ]نه[} & \SA{يا} & \SA{ما} & \SA{مه} & \SA{ي} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ك}\\
 & \SA{ه} & \SA{يج} & \SA{\AN{0}} & \SA{ب} & \SA{ط} & \SA{لج} & \SA{مح} & \SA{نب} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{\AN{0}} & \SA{نط} & \SA{ك} & \SA{يب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لج}\\
 & \SA{ه} & \SA{يد} & \SA{لط} & \SA{مط} & \SA{ط} & \SA{لج} & \SA{مح} & \SA{نب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ز}\\
 & \SA{كو} & \SA{نح} & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لج}\\
 & \SA{نو} & \SA{كو} & \SA{نح} & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ل}\\
 & \SA{يه} & \SA{نو} & \SA{كو} & \SA{نح} & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{مه}\\
 &  &  & \SA{كح} & \SA{كو} & \SA{نح} & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ب}\\
 &  &  &  &  & \SA{يج} & \SA{نح} & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{ك}\\
 &  &  &  &  &  &  & \SA{نط} & \SA{م} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ز}\\
 & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  & \SA{ك} & \SA{كد} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{مو}\\
 & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{يب} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{يد}\\
 & \SA{كد} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{ب}\\
 & \SA{ما} & \SA{كد} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{يز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{مج} & \SA{يو} & \SA{ح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مج} &  & \SA{نب} & \SA{ز} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مج} &  & \SA{ح} &  & \SA{مح} & \SA{يا} & \SA{نح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ح} &  & \SA{نو} &  & \SA{ب} & \SA{نز} & \SA{ل} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} &  & \SA{نو} &  & \SA{يج} &  & \SA{ل} & \SA{كط} & \SA{لا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{نو} &  & \SA{يج} &  & \SA{كز} &  & \SA{كط} & \SA{ل} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نو} &  & \SA{يج} &  & \SA{كز} &  & \SA{نط} &  & \SA{ما} & \SA{يح} & \SA{يه} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{يج} &  & \SA{كز} &  & \SA{نط} &  & \SA{يا} &  & \SA{مه} & \SA{يد} & \SA{كح} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{يا} & \SA{كز} &  & \SA{نط} &  & \SA{يا} &  & \SA{د} &  & \SA{لب} & \SA{كز} & \SA{يج} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{\AN{0}} & \SA{و} & \SA{نط} &  & \SA{يا} &  & \SA{د} &  & \SA{مز} &  & \SA{مز} & \SA{يب} & \SA{نط} &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{ي} & \SA{يب} & \SA{و} & \SA{يا} &  & \SA{د} &  & \SA{مز} &  & \SA{يد} &  & \SA{ا} & \SA{نح} & \SA{ك} &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{ك} & \SA{ي} & \SA{مح} & \SA{ج} & \SA{د} &  & \SA{مز} &  & \SA{يد} &  & \SA{يد} &  & \SA{م} & \SA{يط} & \SA{يب} &  &  &  &  &  &  & \\
 &  & \SA{كط} & \SA{ل} & \SA{ك} & \SA{و} & \SA{\AN{0}} & \SA{ج} & \SA{مز} &  & \SA{يد} &  & \SA{يد} &  & \SA{لح} &  & \SA{مح} & \SA{يا} & \SA{نط} &  &  &  &  &  & \\
 &  & \SA{ز} & \SA{ما} & \SA{يح} & \SA{\AN{0}} & \SA{ه} & \SA{لو} & \SA{ه} & \SA{يد} &  & \SA{يد} &  & \SA{لح} &  & \SA{ح} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  & \\
 &  & \SA{ز} & \SA{د} & \SA{مه} & \SA{يد} & \SA{ك} & \SA{ط} & \SA{لو} & \SA{ب} & \SA{يد} &  & \SA{لح} &  & \SA{ح} &  & \SA{يج} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{ط} & \SA{يه} & \SA{ج} & \SA{لب} & \SA{كز} & \SA{ك} & \SA{د} & \SA{مح} & \SA{يا} & \SA{لح} &  & \SA{ح} &  & \SA{يج} &  & \SA{نط} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  &  & \SA{ز} & \SA{د} & \SA{و} & \SA{مز} & \SA{يب} & \SA{م} & \SA{يط} & \SA{\AN{0}} & \SA{د} & \SA{ح} & \SA{يب} & \SA{يج} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{ز} & \SA{كب} & \SA{كط} & \SA{نو} & \SA{م} & \SA{ل} & \SA{ند} & \SA{نح} & \SA{يه} & \SA{كب} & \SA{يح} & \SA{نو} & \SA{كز} & \SA{نز} & \SA{مب} & \SA{كج} & \SA{نط} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ز} & \SA{كب} & \SA{كط} & \SA{نو} & \SA{م} & \SA{ل} & \SA{ند} & \SA{نح} & \SA{يه} & \SA{كب} & \SA{يح} & \SA{نو} & \SA{كز} & \SA{نز} & \SA{مب} & \SA{كج} & \SA{نط} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{د} & \SA{د} & \SA{يج} & \SA{مط} & \SA{ب} & \SA{ا} & \SA{نح} & \SA{م} & \SA{و} & \SA{كد} & \SA{ب} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{مب} & \SA{يا} & \SA{نا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ج} & \SA{مد} & \SA{كد} & \SA{ب} & \SA{مز} & \SA{لح} & \SA{لح} & \SA{ح} & \SA{لط} & \SA{نج} & \SA{نج} & \SA{نو} & \SA{كج} & \SA{مط} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{2}} &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل السادس عشر يحصل منه وتر تمام قوس هي جزء من ند لو مح من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يو | ند لو مح}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{4.46mm}>{\centering\arraybackslash}p{10.37mm}>{\centering\arraybackslash}p{10.39mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{5.24mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{4.89mm}>{\centering\arraybackslash}p{4.89mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{5.60mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{4.73mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.32mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{كب} &  & \SA{مح} &  & \SA{يد} &  & \SA{ه} &  & \SA{مح} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ج} &  &  &  & \SA{كح} & \SA{يز} & \SA{ح} & \SA{يب} & \SA{نح} & \SA{ل} & \SA{لا} & \SA{يط} & \SA{يه} & \SA{كح} & \SA{يج} & \SA{نط} & \SA{ك} & \SA{يب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كد} &  & \SA{يج} & \SA{مط} & \SA{مط} & \SA{يج} & \SA{لب} & \SA{يح} & \SA{ج} &  &  &  &  & \SA{كز} & \SA{يج} & \SA{نط} & \SA{ك} & \SA{يب} & \SA{ج} &  &  &  &  &  & \\
\SA{يد} &  & \SA{م} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يه} & \SA{ج} &  &  & \SA{كد} & \SA{ب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يا} & \SA{ج} &  &  &  &  &  & \SA{م}\\
\SA{ما} &  & \SA{لج} & \SA{مط} & \SA{مط} & \SA{يج} & \SA{لب} & \SA{ب} &  &  &  & \SA{نه} & \SA{يب} & \SA{كح} & \SA{يج} & \SA{نط} & \SA{ك} &  &  &  &  &  &  &  & \\
\SA{مط} &  & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لا} & \SA{ب} &  & \SA{كه} & \SA{\AN{0}} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يط} &  &  &  &  &  &  &  & \SA{مج}\\
\SA{لح} &  & \SA{لد} & \SA{مط} & \SA{مط} & \SA{يج} &  &  &  & \SA{ه} & \SA{لا} & \SA{نز} & \SA{يب} & \SA{كح} & \SA{يج} & \SA{نط} &  &  &  &  &  &  &  &  & \\
\SA{ج} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} &  & \SA{يو} & \SA{كج} & \SA{كو} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} &  &  &  &  &  &  &  &  & \SA{نو}\\
\SA{كز} &  & \SA{لد} & \SA{مط} & \SA{مط} & \SA{ا} &  & \SA{نو} & \SA{لد} & \SA{لط} & \SA{لو} & \SA{نز} & \SA{يب} & \SA{كح} & \SA{يج} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كد} & \SA{ب} & \SA{كج} & \SA{نو} & \SA{م} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يا} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{ما}\\
 &  &  &  &  & \SA{نج} & \SA{ه} & \SA{لج} & \SA{لح} & \SA{نح} & \SA{لو} & \SA{نز} & \SA{يب} & \SA{كح} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{ك} & \SA{نا} & \SA{ن} & \SA{يه} & \SA{نا} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{كز} & \SA{ا} &  &  &  &  &  &  &  &  &  & \SA{مب}\\
 &  &  & \SA{نو} & \SA{ز} & \SA{ب} & \SA{يه} & \SA{يز} & \SA{مز} & \SA{نح} & \SA{لو} & \SA{نز} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ط} & \SA{يب} & \SA{ن} & \SA{كح} & \SA{لا} & \SA{مح} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  & \SA{يا}\\
 & \SA{نا} & \SA{مز} & \SA{ه} & \SA{لط} & \SA{ل} & \SA{كو} & \SA{يح} & \SA{مز} & \SA{نح} & \SA{لو} & \SA{نز} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يو} & \SA{لد} & \SA{ند} & \SA{كو} & \SA{كو} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{كط}\\
 & \SA{له} & \SA{يج} & \SA{يا} & \SA{يب} & \SA{د} & \SA{لب} & \SA{يح} & \SA{مز} & \SA{نح} & \SA{لو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كد ]مب[} & \SA{ن} & \SA{يا} & \SA{كح} & \SA{ن} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{له} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{كب}\\
 & \SA{يا} & \SA{كج} & \SA{نط} & \SA{مج} & \SA{يج} & \SA{لب} & \SA{يح} & \SA{مز} & \SA{نح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{كو} & \SA{كو} & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يز} & \SA{نو} & \SA{لب} & \SA{مط} & \SA{يج} & \SA{لب} & \SA{يح} & \SA{مز} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ن ]ي[} & \SA{مب ]مج[} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كز} & \SA{يج} & \SA{مط} & \SA{مط} & \SA{يج} & \SA{لب} & \SA{يح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كط} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يط}\\
 & \SA{لو} & \SA{كط} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{نه}\\
 & \SA{مد} & \SA{لو} & \SA{كط} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{م}\\
 & \SA{ج} & \SA{مد} & \SA{لو} & \SA{كط} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{مج}\\
 &  &  & \SA{كب} & \SA{لو} & \SA{كط} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{يح}\\
 &  &  &  &  & \SA{مح} & \SA{كح} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{ز}\\
 &  &  &  &  &  &  & \SA{يد} & \SA{ي} & \SA{لو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{د}\\
 &  &  &  & \SA{نط} & \SA{ج} &  &  &  & \SA{ه} & \SA{لو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{مد}\\
 & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{مح} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \SA{ن}\\
 & \SA{لو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{نز} & \SA{ب} & \SA{لح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{نز} &  & \SA{كب} & \SA{لز} & \SA{مط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نز} &  & \SA{كد} &  & \SA{يا} & \SA{مح} & \SA{ما} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كد} &  & \SA{مح} &  & \SA{يط} & \SA{م} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كه} &  & \SA{مح} &  & \SA{ز} &  & \SA{مو} & \SA{يج} & \SA{كد} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مح} &  & \SA{ز} &  & \SA{كز} &  & \SA{لو} & \SA{كج} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مط} &  & \SA{ز} &  & \SA{كز} &  & \SA{ن} &  & \SA{مو} & \SA{يج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{ز} &  & \SA{كز} &  & \SA{ن} &  & \SA{ط} &  & \SA{نز} & \SA{ب} & \SA{كب} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مح} & \SA{لب} & \SA{كز} &  & \SA{ن} &  & \SA{ط} &  & \SA{يا} &  & \SA{لح} & \SA{كا} & \SA{مح} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{يب} & \SA{يا} & \SA{ن} &  & \SA{ط} &  & \SA{يا} &  & \SA{ما} &  & \SA{يب} & \SA{مز} & \SA{يد} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ي} & \SA{ا} & \SA{يب} & \SA{يط} & \SA{ط} &  & \SA{يا} &  & \SA{ما} &  & \SA{لج} &  & \SA{مو} & \SA{يج} & \SA{ه} &  &  &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{\AN{0}} & \SA{ب} & \SA{يب} & \SA{يا} & \SA{يا} &  & \SA{ما} &  & \SA{لج} &  & \SA{لج} &  & \SA{نه} & \SA{د} & \SA{مح} &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{ه} & \SA{ي} & \SA{ا} & \SA{كد} & \SA{ب} & \SA{ما} &  & \SA{لج} &  & \SA{لج} &  & \SA{ط} &  & \SA{يب} & \SA{مز} & \SA{نط} &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{يو} & \SA{ج} & \SA{يه} & \SA{\AN{0}} & \SA{لو} & \SA{يز} & \SA{لج} &  & \SA{لج} &  & \SA{ط} &  & \SA{يز} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  & \\
 &  & \SA{يب} & \SA{يا} & \SA{مب} & \SA{\AN{0}} & \SA{ن} & \SA{ا} & \SA{كد} & \SA{لح} & \SA{لج} &  & \SA{ط} &  & \SA{يز} &  & \SA{مح} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{ه} & \SA{كد} & \SA{ب} & \SA{ح} & \SA{ه} & \SA{\AN{0}} & \SA{د} & \SA{يب} & \SA{يا} & \SA{ط} &  & \SA{يز} &  & \SA{مح} &  & \SA{نط} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{و} & \SA{ا} & \SA{لو} & \SA{يز} & \SA{يب} & \SA{يا} & \SA{ي} & \SA{ا} & \SA{\AN{0}} & \SA{د} & \SA{يز} & \SA{مز} & \SA{مح} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{يج} & \SA{ج} & \SA{مه} & \SA{نه} & \SA{مد} & \SA{كز} & \SA{نز} & \SA{لب} & \SA{مه} & \SA{كز} & \SA{يح} & \SA{مج} & \SA{لز} & \SA{كح} & \SA{يا} & \SA{له} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يج} & \SA{ج} & \SA{مه} & \SA{نه} & \SA{مد} & \SA{كز} & \SA{نز} & \SA{لب} & \SA{مه} & \SA{كز} & \SA{يح} & \SA{مج} & \SA{لز} & \SA{كح} & \SA{يا} & \SA{له} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{\AN{0}} & \SA{د} & \SA{ح} & \SA{كد} & \SA{لح} & \SA{يو} & \SA{ج} & \SA{كه} & \SA{\AN{0}} & \SA{كد} & \SA{لح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لد} & \SA{مط} & \SA{مط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كح} & \SA{يز} & \SA{ح} & \SA{يب} & \SA{نح} & \SA{ل} & \SA{لا} & \SA{يط} & \SA{يه} & \SA{كح} & \SA{يج} & \SA{نط} & \SA{ك} & \SA{يب} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل السابع عشر يحصل منه وتر تمام قوس هي جزء من ا مط يج لو من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يز | ا مط يج لو}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{6.01mm}>{\centering\arraybackslash}p{9.49mm}>{\centering\arraybackslash}p{5.58mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.58mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{6.01mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{6.01mm}>{\centering\arraybackslash}p{5.72mm}>{\centering\arraybackslash}p{5.58mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.72mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.13mm}>{\centering\arraybackslash}p{5.72mm}>{\centering\arraybackslash}p{5.65mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{ه} &  & \SA{مب} &  & \SA{يح} &  & \SA{ا} &  & \SA{نز} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ل} &  &  &  & \SA{كز} & \SA{ج} & \SA{لح} & \SA{مط} & \SA{ما} & \SA{يد} & \SA{كد} & \SA{يد} & \SA{ج} & \SA{كب} & \SA{مح} & \SA{يد} & \SA{ه} & \SA{مح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{مو} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كج} &  & \SA{لا} & \SA{نو} & \SA{\AN{0}} & \SA{ن} & \SA{مو} & \SA{ح} & \SA{ج} &  &  &  &  & \SA{كا} & \SA{مح} & \SA{يد} & \SA{ه} & \SA{مح} & \SA{ج} &  &  &  &  &  & \\
\SA{ا} &  & \SA{نه} & \SA{نط} &  &  & \SA{نط} & \SA{ز} & \SA{ج} &  &  & \SA{ط} & \SA{\AN{0}} & \SA{نط} &  &  & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  & \\
\SA{يز} &  & \SA{لو} & \SA{نو} & \SA{\AN{0}} & \SA{ن} & \SA{مو} &  &  &  &  & \SA{ه} & \SA{ج} & \SA{كب} & \SA{مح} & \SA{يد} & \SA{ه} &  &  &  &  &  &  &  & \\
\SA{مز} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مد} &  &  & \SA{ا} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
\SA{يا} &  & \SA{لو} & \SA{نو} & \SA{\AN{0}} & \SA{ن} & \SA{ب} &  &  & \SA{يج} & \SA{ل} & \SA{ه} & \SA{ج} & \SA{كب} & \SA{مح} & \SA{يد} & \SA{ا} &  &  &  &  &  &  &  & \\
\SA{مب} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مح} & \SA{ب} & \SA{كد} & \SA{ما} & \SA{يب} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{يا} & \SA{ا} &  &  &  &  &  &  &  & \\
\SA{ل} &  & \SA{لو} & \SA{نو} & \SA{\AN{0}} & \SA{ب} &  & \SA{كه} & \SA{\AN{0}} & \SA{ا} & \SA{لب} & \SA{ه} & \SA{ج} & \SA{كب} & \SA{مح} & \SA{ب} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كد} & \SA{ما} & \SA{مط} & \SA{مط} & \SA{نه} & \SA{نط} &  &  & \SA{نط} & \SA{مز} & \SA{ب} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{لط} & \SA{نو} & \SA{له} & \SA{ي} & \SA{ه} & \SA{لب} & \SA{ه} & \SA{ج} & \SA{كب} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كه} & \SA{\AN{0}} & \SA{ز} & \SA{يج} & \SA{ل} & \SA{نط} &  &  &  & \SA{نط} & \SA{يط} &  &  &  &  &  &  &  &  &  &  & \SA{له}\\
 &  &  & \SA{له} & \SA{كو} & \SA{لب} & \SA{مج} & \SA{ه} & \SA{يا} & \SA{ه} & \SA{لب} & \SA{ه} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{\AN{0}} & \SA{يه} & \SA{ه} & \SA{مب} & \SA{يح} & \SA{ا} & \SA{نز} & \SA{نط} &  &  &  & \SA{نط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \SA{كا}\\
 &  & \SA{مه} & \SA{كط} & \SA{مد} & \SA{يج} & \SA{مب} & \SA{ح} & \SA{يا} & \SA{ه} & \SA{لب} & \SA{ه} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كو} & \SA{لب} & \SA{م} & \SA{\AN{0}} & \SA{كو} & \SA{نه} & \SA{نط} &  &  & \SA{نط} & \SA{ج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{ح}\\
 & \SA{لد} & \SA{يب} & \SA{مط} & \SA{مج} & \SA{مز} & \SA{مو} & \SA{ح} & \SA{يا} & \SA{ه} & \SA{لب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يب} & \SA{ك} & \SA{\AN{0}} & \SA{مج} & \SA{نز} & \SA{نط} &  &  & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{مو}\\
 & \SA{كب} & \SA{نب} & \SA{مح} & \SA{\AN{0}} & \SA{ن} & \SA{مو} & \SA{ح} & \SA{يا} & \SA{ه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لز} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لز}\\
 & \SA{مه} & \SA{مط} & \SA{ند} & \SA{\AN{0}} & \SA{ن} & \SA{مو} & \SA{ح} & \SA{يا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مد} & \SA{يح} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{ز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 & \SA{ا} & \SA{لا} & \SA{نو} & \SA{\AN{0}} & \SA{ن} & \SA{مو} & \SA{ح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}}\\
 & \SA{لز} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لز}\\
 & \SA{كد} & \SA{لز} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ب}\\
 & \SA{يا} & \SA{كد} & \SA{لز} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يج}\\
 & \SA{ل} & \SA{ي} & \SA{كد} & \SA{لز} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{مب}\\
 &  &  & \SA{ه} & \SA{كد} & \SA{لز} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{ز}\\
 &  &  &  &  & \SA{مب} & \SA{لو} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{يط}\\
 &  &  &  &  &  &  & \SA{يح} & \SA{ب} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{يح}\\
 &  &  &  & \SA{نط} & \SA{ج} &  &  &  & \SA{ا} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{نز} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{مب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{يح} & \SA{ما} & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يح} &  & \SA{مط} & \SA{ي} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يح} &  & \SA{ل} &  & \SA{يج} & \SA{مو} & \SA{يز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ل} &  & \SA{كد} &  & \SA{مج} & \SA{يو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} &  & \SA{كد} &  & \SA{كط} &  & \SA{نط} & \SA{\AN{0}} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كد} &  & \SA{كط} &  & \SA{يو} &  & \SA{لز} & \SA{كب} & \SA{مو} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كه} &  & \SA{كط} &  & \SA{يو} &  & \SA{لح} &  & \SA{يد} & \SA{مه} & \SA{ل} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مه} & \SA{كط} &  & \SA{يو} &  & \SA{لح} &  & \SA{لو} &  & \SA{ل} & \SA{كط} & \SA{ه} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{يو} & \SA{يو} &  & \SA{لح} &  & \SA{لو} &  & \SA{يه} &  & \SA{نه} & \SA{د} & \SA{مب} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{نز} & \SA{\AN{0}} & \SA{لح} &  & \SA{لو} &  & \SA{يه} &  & \SA{كه} &  & \SA{يح} & \SA{ما} & \SA{يح} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ا} & \SA{\AN{0}} & \SA{نا} & \SA{كا} & \SA{لو} &  & \SA{يه} &  & \SA{كه} &  & \SA{كج} &  & \SA{مب} & \SA{يز} & \SA{ا} &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{كج} & \SA{\AN{0}} & \SA{مب} & \SA{مج} & \SA{يه} &  & \SA{كه} &  & \SA{كج} &  & \SA{كج} &  & \SA{نط} & \SA{\AN{0}} & \SA{نز} &  &  &  &  &  &  & \\
 &  & \SA{ند} & \SA{و} & \SA{مو} & \SA{\AN{0}} & \SA{ل} & \SA{كح} & \SA{كه} &  & \SA{كج} &  & \SA{كج} &  & \SA{يز} &  & \SA{ج} & \SA{نو} & \SA{نط} &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{مح} & \SA{يج} & \SA{ل} & \SA{\AN{0}} & \SA{مه} & \SA{د} & \SA{كج} &  & \SA{كج} &  & \SA{يز} &  & \SA{د} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  & \\
 &  & \SA{يب} & \SA{لب} & \SA{\AN{0}} & \SA{ط} & \SA{ه} & \SA{\AN{0}} & \SA{ند} & \SA{لط} & \SA{كج} &  & \SA{يز} &  & \SA{د} &  & \SA{نز} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{د} & \SA{\AN{0}} & \SA{كا} & \SA{ل} & \SA{ا} & \SA{مب} & \SA{\AN{0}} & \SA{و} & \SA{يز} & \SA{يز} &  & \SA{د} &  & \SA{نز} &  & \SA{نط} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{ل} & \SA{ب} & \SA{ل} & \SA{ج} & \SA{لو} & \SA{يب} & \SA{يح} & \SA{\AN{0}} & \SA{نز} & \SA{\AN{0}} & \SA{د} & \SA{نو} & \SA{نز} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{د} & \SA{مط} & \SA{مب} & \SA{يح} & \SA{لد} & \SA{يب} & \SA{مح} & \SA{و} & \SA{مب} & \SA{لب} & \SA{د} & \SA{ي} & \SA{كه} & \SA{لو} & \SA{ج} & \SA{نج} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{د} & \SA{مط} & \SA{مب} & \SA{يح} & \SA{لد} & \SA{يب} & \SA{مح} & \SA{و} & \SA{مب} & \SA{لب} & \SA{د} & \SA{ي} & \SA{كه} & \SA{لو} & \SA{ج} & \SA{نج} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يه} & \SA{كه} & \SA{\AN{0}} & \SA{كد} & \SA{كط} & \SA{كد} & \SA{ه} & \SA{ا} & \SA{\AN{0}} & \SA{ط} & \SA{ند} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{لو ]لز[} & \SA{نو} & \SA{\AN{0}} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كز} & \SA{ج} & \SA{لح} & \SA{مط} & \SA{ما} & \SA{يد} & \SA{كد} & \SA{يد} & \SA{ج} & \SA{كب} & \SA{مح} & \SA{يد} & \SA{ه} & \SA{مح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الثامن عشر يحصل منه وتر تمام قوس هي جزء من ج لح كز يب من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يح | ج لح كز يب}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{8.40mm}>{\centering\arraybackslash}p{10.12mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.42mm}>{\centering\arraybackslash}p{5.26mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{5.06mm}>{\centering\arraybackslash}p{5.44mm}>{\centering\arraybackslash}p{5.42mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.42mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{4.90mm}>{\centering\arraybackslash}p{5.49mm}>{\centering\arraybackslash}p{5.78mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{لا} &  & \SA{م} &  & \SA{يط} &  & \SA{يه} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{كب} &  &  &  & \SA{ل} & \SA{مب} & \SA{يا} & \SA{مز} & \SA{يز} & \SA{ا} & \SA{كج} & \SA{مو} & \SA{ل} & \SA{ه} & \SA{مب} & \SA{يح} & \SA{ا} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{ما} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كز} &  & \SA{كج} & \SA{يد} & \SA{يب} & \SA{ل} & \SA{ح} & \SA{ز} & \SA{ب} &  &  &  &  & \SA{د} & \SA{مب} & \SA{يح} & \SA{ا} & \SA{نز} & \SA{ج} &  &  &  &  &  & \\
\SA{كو} &  & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} & \SA{ب} &  &  & \SA{ا} & \SA{\AN{0}} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نه} & \SA{ج} &  &  &  &  &  & \\
\SA{كه} &  & \SA{كد} & \SA{يد} & \SA{يب} & \SA{ل} & \SA{ح} & \SA{ج} &  &  &  & \SA{مه} & \SA{ل} & \SA{ه} & \SA{مب} & \SA{يح} & \SA{ا} & \SA{ا} &  &  &  &  &  &  & \\
\SA{لا} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ح} & \SA{ج} &  & \SA{مه} & \SA{لج} & \SA{نط} &  &  &  &  & \SA{نط} &  &  &  &  &  &  &  & \SA{يط}\\
\SA{مز} &  & \SA{كد} & \SA{يد} & \SA{يب} & \SA{ل} &  &  &  & \SA{يو} & \SA{مط} & \SA{مه} & \SA{ل} & \SA{ه} & \SA{مب} & \SA{يح} & \SA{ا} &  &  &  &  &  &  &  & \\
\SA{ز} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{كح} &  & \SA{ا} & \SA{لو} & \SA{لا} & \SA{نط} &  &  &  & \SA{نط} & \SA{يه} & \SA{ا} &  &  &  &  &  &  &  & \SA{كه}\\
\SA{لج} &  & \SA{كد} & \SA{يد} & \SA{يب} & \SA{ب} &  & \SA{مو} & \SA{ما} & \SA{مد} & \SA{مط} & \SA{مه} & \SA{ل} & \SA{ه} & \SA{مب} & \SA{ب} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{م} & \SA{مو} & \SA{كه} & \SA{\AN{0}} & \SA{نط} &  &  &  & \SA{نط} & \SA{لط} & \SA{ب} &  &  &  &  &  &  &  &  & \SA{لد}\\
 &  &  &  &  & \SA{ب} & \SA{كه} & \SA{ك} & \SA{ما} & \SA{مه} & \SA{مط} & \SA{مه} & \SA{ل} & \SA{ه} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ا} & \SA{لو} & \SA{يط} & \SA{ن} & \SA{يج} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  &  & \SA{و}\\
 &  &  & \SA{نط} & \SA{نج} & \SA{مب} & \SA{لد} & \SA{و} & \SA{مب} & \SA{مه} & \SA{مط} & \SA{مه} & \SA{ل} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{د} & \SA{نب} & \SA{مب} & \SA{كه} & \SA{يد} & \SA{كز} & \SA{نط} &  &  &  & \SA{نط} & \SA{كز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  & \SA{يه}\\
 & \SA{نو} & \SA{ز} & \SA{يو} & \SA{كح} & \SA{كح} & \SA{ز} & \SA{ز} & \SA{مب} & \SA{مه} & \SA{مط} & \SA{مه} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كب} & \SA{كب} & \SA{نج} & \SA{نو} & \SA{نح} & \SA{نح} & \SA{نط} &  &  & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \SA{يط}\\
 & \SA{لد} & \SA{مه} & \SA{كب} & \SA{لا} & \SA{كط} & \SA{ح} & \SA{ز} & \SA{مب} & \SA{مه} & \SA{مط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كز} & \SA{مب} & \SA{مز} & \SA{يط} & \SA{نط} &  &  &  & \SA{نط} & \SA{مز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{و}\\
 & \SA{ز} & \SA{ج} & \SA{له} & \SA{يا} & \SA{ل} & \SA{ح} & \SA{ز} & \SA{مب} & \SA{مه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند ]ج[} & \SA{يو ]يز[} & \SA{كا} & \SA{نط} &  &  &  & \SA{نط} & \SA{مج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يز}\\
 & \SA{يج} & \SA{مو} & \SA{يج} & \SA{يب} & \SA{ل} & \SA{ح} & \SA{ز} & \SA{مب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مو} & \SA{كب} & \SA{نط} &  &  &  & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كز} & \SA{كج} & \SA{يد} & \SA{يب} & \SA{ل} & \SA{ح} & \SA{ز} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لط} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{يب}\\
 & \SA{كا} & \SA{لط} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{لج}\\
 & \SA{ب} & \SA{كا} & \SA{لط} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{له}\\
 & \SA{كب} & \SA{ب} & \SA{كا} & \SA{لط} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{نز}\\
 &  &  & \SA{لا} & \SA{ك} & \SA{لط} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{د}\\
 &  &  &  &  & \SA{م} & \SA{لح} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{نا}\\
 &  &  &  &  &  &  & \SA{يط} & \SA{ل} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نا}\\
 &  &  &  & \SA{نط} & \SA{ج} &  &  &  & \SA{يه} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \SA{يز}\\
 &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{ز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{نج} & \SA{و} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{نج} &  & \SA{يج} & \SA{مو} & \SA{لا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نج} &  & \SA{يط} &  & \SA{كط} & \SA{ل} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يط} &  & \SA{يه} &  & \SA{له} & \SA{كد} & \SA{كو} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} &  & \SA{يه} &  & \SA{و} &  & \SA{لد} & \SA{كه} & \SA{كز} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يه} &  & \SA{و} &  & \SA{نط} &  & \SA{لج} & \SA{كو} & \SA{ما} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} &  & \SA{و} &  & \SA{نط} &  & \SA{نح} &  & \SA{يط} & \SA{م} & \SA{كب} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{و} &  & \SA{نط} &  & \SA{نح} &  & \SA{مه} &  & \SA{لح} & \SA{كا} & \SA{لا} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{و} &  & \SA{نط} &  & \SA{نح} &  & \SA{مه} &  & \SA{يح} &  & \SA{كط} & \SA{ل} & \SA{م} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ز} & \SA{نط} &  & \SA{نح} &  & \SA{مه} &  & \SA{يح} &  & \SA{نا} &  & \SA{ك} & \SA{لط} & \SA{يط} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{و} & \SA{نح} &  & \SA{مه} &  & \SA{يح} &  & \SA{نا} &  & \SA{ن} &  & \SA{ما} & \SA{يح} & \SA{يه} &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{مه} & \SA{و} & \SA{مه} &  & \SA{يح} &  & \SA{نا} &  & \SA{ن} &  & \SA{ك} &  & \SA{مه} & \SA{يد} & \SA{نط} &  &  &  &  &  &  & \\
 &  & \SA{لج} & \SA{ح} & \SA{يه} & \SA{ي} & \SA{يح} &  & \SA{نا} &  & \SA{ن} &  & \SA{ك} &  & \SA{د} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  &  & \\
 &  & \SA{يح} & \SA{نط} & \SA{يب} & \SA{ل} & \SA{ه} & \SA{نا} &  & \SA{ن} &  & \SA{ك} &  & \SA{د} &  & \SA{يو} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  & \\
 &  & \SA{ك} & \SA{كز} & \SA{نح} & \SA{و} & \SA{مه} & \SA{ز} & \SA{ن} &  & \SA{ك} &  & \SA{د} &  & \SA{يو} &  & \SA{نط} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{كا} & \SA{م} & \SA{يد} & \SA{مط} & \SA{ط} & \SA{\AN{0}} & \SA{ي} & \SA{ك} &  & \SA{د} &  & \SA{يو} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{كب} & \SA{يا} & \SA{م} & \SA{ك} & \SA{م} & \SA{يب} & \SA{مه} & \SA{د} & \SA{د} & \SA{يه} & \SA{يو} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} &  & \\
\midrule
 &  & \SA{يد} & \SA{نب} & \SA{\AN{0}} & \SA{ل} & \SA{نب} & \SA{نب} & \SA{ه} & \SA{لح} & \SA{لط} & \SA{كب} & \SA{مو} & \SA{ا} & \SA{كب} & \SA{لح} & \SA{لا} & \SA{نز} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يد} & \SA{نب} & \SA{\AN{0}} & \SA{ل} & \SA{نب} & \SA{نب} & \SA{ه} & \SA{لح} & \SA{لط} & \SA{كب} & \SA{مو} & \SA{ا} & \SA{كب} & \SA{لح} & \SA{لا} & \SA{نز} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ح} & \SA{ا} & \SA{يو} & \SA{م} & \SA{كو} & \SA{ا} & \SA{و} & \SA{مه} & \SA{ج} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{كد} & \SA{يد} & \SA{يب} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ل} & \SA{مب} & \SA{يا} & \SA{مز} & \SA{يز} & \SA{ا} & \SA{كج} & \SA{مو} & \SA{ل} & \SA{ه} & \SA{مب} & \SA{يح} & \SA{ا} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل التاسع عشر يحصل منه وتر تمام قوس هي جزء من ز يو ند كد من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{يط | ز يو ند كد}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.15mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.72mm}>{\centering\arraybackslash}p{5.72mm}>{\centering\arraybackslash}p{5.79mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{6.15mm}>{\centering\arraybackslash}p{6.15mm}>{\centering\arraybackslash}p{6.15mm}>{\centering\arraybackslash}p{6.15mm}>{\centering\arraybackslash}p{6.15mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.36mm}>{\centering\arraybackslash}p{6.15mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.86mm}>{\centering\arraybackslash}p{5.44mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{ز} &  & \SA{نه} &  & \SA{مط} &  & \SA{مح} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ن} &  &  &  & \SA{لج} & \SA{ز} & \SA{مز} & \SA{لا} & \SA{كه} & \SA{كو} & \SA{كز} & \SA{ما} & \SA{كب} & \SA{لا} & \SA{م} & \SA{يط} & \SA{يه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{م} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كا} &  & \SA{مح} & \SA{ما} & \SA{لا} & \SA{نه} & \SA{ا} & \SA{ج} &  &  &  & \SA{م} & \SA{كب} & \SA{لا} & \SA{م} & \SA{يط} & \SA{يه} & \SA{ج} &  &  &  &  &  &  & \\
\SA{ك} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ج} &  & \SA{كد} & \SA{ب} & \SA{نط} &  &  &  & \SA{نط} & \SA{يا} & \SA{ج} &  &  &  &  &  &  & \\
\SA{كه} &  & \SA{مح} & \SA{ما} & \SA{لا} & \SA{نه} & \SA{ا} &  &  & \SA{ب} & \SA{كه} & \SA{ما} & \SA{كب} & \SA{لا} & \SA{م} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  & \\
\SA{ل} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نب} & \SA{ا} & \SA{ا} & \SA{د} & \SA{ما} & \SA{نط} &  &  &  & \SA{نط} & \SA{يه} & \SA{ج} &  &  &  &  &  &  &  & \SA{ه}\\
\SA{مه} &  & \SA{مح} & \SA{ما} & \SA{لا} & \SA{ج} &  & \SA{ل} & \SA{كا} & \SA{كا} & \SA{كه} & \SA{ما} & \SA{كب} & \SA{لا} & \SA{م} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{كح} &  &  &  &  & \SA{كه} & \SA{م} & \SA{ل} & \SA{لط} & \SA{نط} &  &  &  & \SA{نط} & \SA{لط} & \SA{ج} &  &  &  &  &  &  &  &  & \SA{نح}\\
\SA{نج} &  &  &  &  & \SA{مب} & \SA{و} & \SA{\AN{0}} & \SA{مب} & \SA{كا} & \SA{كه} & \SA{ما} & \SA{كب} & \SA{لا} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مط} & \SA{ن} & \SA{لح} & \SA{كج} & \SA{نز} & \SA{نط} &  &  &  & \SA{نط} & \SA{كز} &  &  &  &  &  &  &  &  &  &  & \SA{ح}\\
 &  &  & \SA{يا} & \SA{مب} & \SA{ج} & \SA{مج} & \SA{ب} & \SA{مب} & \SA{كا} & \SA{كه} & \SA{ما} & \SA{كب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{م} & \SA{كا} & \SA{نب} & \SA{يا} & \SA{كج} & \SA{ما} & \SA{نط} &  &  &  & \SA{نط} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{لج}\\
 & \SA{ك} & \SA{لح} & \SA{يح} & \SA{ل} & \SA{م} & \SA{ا} & \SA{ج} & \SA{مب} & \SA{كا} & \SA{كه} & \SA{ما} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كو} & \SA{ل} & \SA{لج} & \SA{و} & \SA{مه} & \SA{نط} &  &  &  & \SA{نط} & \SA{لط} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{ز} & \SA{مه} & \SA{كج} & \SA{نه} & \SA{ا} & \SA{ج} & \SA{مب} & \SA{كا} & \SA{كه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ل} & \SA{نو} & \SA{ي} & \SA{نب} & \SA{نط} &  &  &  & \SA{نط} & \SA{كج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كد} & \SA{يا} & \SA{لد} & \SA{لا} & \SA{نه} & \SA{ا} & \SA{ج} & \SA{مب} & \SA{كا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يز} & \SA{لج} & \SA{نب} & \SA{نط} &  &  &  & \SA{نط} & \SA{يط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ز} & \SA{لح} & \SA{ما} & \SA{لا} & \SA{نه} & \SA{ا} & \SA{ج} & \SA{مب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ما} & \SA{ن} & \SA{نط} &  &  &  & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كو} & \SA{مز} & \SA{ما} & \SA{لا} & \SA{نه} & \SA{ا} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لح} & \SA{مز} & \SA{ما} & \SA{لا} & \SA{نه} & \SA{ا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لط} & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ن} & \SA{لط} & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يه} & \SA{ن} & \SA{لط} & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ن} & \SA{يد} & \SA{ن} & \SA{لط} & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \SA{يو}\\
 &  &  & \SA{ز} & \SA{ن} & \SA{لط} & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \SA{يح}\\
 &  &  &  &  & \SA{نه} & \SA{لح} & \SA{لز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \SA{يه}\\
 &  &  &  &  &  &  & \SA{مط} & \SA{لو} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{نط} & \SA{ج} &  &  &  & \SA{مح} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
 & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{كح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لج} & \SA{لب} & \SA{لب} & \SA{كز} & \SA{مه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مج} & \SA{مب} & \SA{مب} & \SA{يه} & \SA{مد} & \SA{ل} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يد} & \SA{يد} & \SA{يد} & \SA{يد} & \SA{ل} & \SA{كط} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{له} & \SA{كد} & \SA{ك} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{م} & \SA{يط} & \SA{كا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{لط} & \SA{ك} & \SA{م} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{م} & \SA{م} & \SA{م} & \SA{م} & \SA{م} & \SA{ك} & \SA{لط} & \SA{ن} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{ي} & \SA{مط} & \SA{ز} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{نج} & \SA{و} & \SA{نه} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} &  &  &  &  &  & \SA{يب} & \SA{يب} & \SA{يب} & \SA{يب} & \SA{يب} & \SA{ه} & \SA{ند} & \SA{مط} &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{يو} &  &  &  &  &  & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{يا} & \SA{مح} & \SA{مح} &  &  &  &  &  &  &  & \\
 &  & \SA{يز} & \SA{مح} & \SA{يو} &  &  &  &  &  & \SA{ا} & \SA{ا} & \SA{ا} & \SA{ا} & \SA{ا} & \SA{يب} & \SA{مز} & \SA{نط} &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{يز} & \SA{\AN{0}} & \SA{لب} &  &  &  &  &  & \SA{مح} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{م} & \SA{لب} & \SA{\AN{0}} & \SA{م} &  &  &  &  &  &  & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  &  & \\
 &  & \SA{م} & \SA{لو} & \SA{ن} & \SA{م} & \SA{لو} & \SA{ه} &  &  &  &  &  &  &  & \SA{نح} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{نح} & \SA{نط} &  &  &  & \\
 &  & \SA{ه} & \SA{ن} & \SA{مه} & \SA{مج} & \SA{ه} & \SA{\AN{0}} & \SA{مد} &  &  &  &  &  &  &  &  & \SA{نح} & \SA{نط} & \SA{ا} & \SA{نح} & \SA{نط} &  &  & \\
 &  & \SA{ن} & \SA{ه} & \SA{كه} & \SA{و} & \SA{نه} & \SA{مد} & \SA{يب} & \SA{لط} &  &  &  &  &  &  &  &  &  & \SA{نح} & \SA{ا} & \SA{نح} & \SA{نط} & \SA{\AN{0}} & \\
\midrule
 &  & \SA{يه} & \SA{يد} & \SA{ل} & \SA{يط} & \SA{نح} & \SA{مد} & \SA{نب} & \SA{ل} & \SA{ند} & \SA{يط} & \SA{مب} & \SA{يد} & \SA{نا} & \SA{لح} & \SA{لح} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{يه} & \SA{يد} & \SA{ل} & \SA{يط} & \SA{نح} & \SA{مد} & \SA{نب} & \SA{ل} & \SA{ند} & \SA{يط} & \SA{مب} & \SA{يد} & \SA{نا} & \SA{لح} & \SA{لح} & \SA{نح} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
 &  & \SA{مب} & \SA{مط} & \SA{\AN{0}} & \SA{كه} & \SA{ن} & \SA{ا} & \SA{م} & \SA{كد} & \SA{لح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{مح} & \SA{ما} & \SA{لا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لج} & \SA{ز} & \SA{مز} & \SA{لا} & \SA{كه} & \SA{كو} & \SA{كز} & \SA{ما} & \SA{كب} & \SA{لا} & \SA{م} & \SA{يط} & \SA{يه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{\AtKey{oP15}}{\hyperlink{eP15}{\color{Ochre}15}}{العمل العشرون يحصل منه وتر تمام قوس هي جزء من يد لج مح مح من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{ك | يد لج مح مح}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.47mm}>{\centering\arraybackslash}p{5.67mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.75mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{5.82mm}>{\centering\arraybackslash}p{5.82mm}>{\centering\arraybackslash}p{5.47mm}>{\centering\arraybackslash}p{5.75mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{6.18mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.31mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{2.77mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{مو} &  & \SA{كح} &  & \SA{يب} &  & \SA{نز} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{نز} &  &  &  & \SA{نج} & \SA{كح} & \SA{مه} & \SA{ل} & \SA{كه} & \SA{ك} & \SA{كا} & \SA{م} & \SA{ن} & \SA{ز} & \SA{نه} & \SA{مط} & \SA{مح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{م} &  &  &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{ه} &  & \SA{نو} & \SA{ند} & \SA{كب} & \SA{لط} & \SA{مب} & \SA{ج} &  &  &  & \SA{لط} & \SA{ن} & \SA{ز} & \SA{نه} & \SA{مط} & \SA{مح} & \SA{ج} &  &  &  &  &  &  & \\
\SA{يح} &  & \SA{\AN{0}} &  &  & \SA{\AN{0}} & \SA{م} & \SA{ج} &  & \SA{ط} & \SA{\AN{0}} & \SA{نط} &  &  &  & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  & \\
\SA{ط} &  & \SA{نو} & \SA{ند} & \SA{كب} & \SA{لط} & \SA{ب} &  &  & \SA{يا} & \SA{كا} & \SA{م} & \SA{ن} & \SA{ز} & \SA{نه} & \SA{مط} &  &  &  &  &  &  &  &  & \\
\SA{كو} &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لو} & \SA{ب} & \SA{كد} & \SA{ن} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{مز} &  &  &  &  &  &  &  &  & \\
\SA{نه} &  & \SA{نو} & \SA{ند} & \SA{كب} & \SA{ج} &  & \SA{و} & \SA{له} & \SA{يب} & \SA{كا} & \SA{م} & \SA{ن} & \SA{ز} & \SA{نه} & \SA{ا} &  &  &  &  &  &  &  &  & \\
\SA{لط} &  &  &  &  & \SA{د} & \SA{كه} & \SA{كج} & \SA{نز} & \SA{نط} &  &  &  & \SA{نط} & \SA{نا} & \SA{ا} &  &  &  &  &  &  &  &  & \\
\SA{نا} &  &  &  &  & \SA{كد} & \SA{ك} & \SA{مج} & \SA{لز} & \SA{يب} & \SA{كا} & \SA{م} & \SA{ن} & \SA{ز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} & \SA{لا} & \SA{ز} & \SA{مج} & \SA{نه} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مد} & \SA{كا} & \SA{يز} & \SA{لز} & \SA{مز} & \SA{لز} & \SA{يب} & \SA{كا} & \SA{م} & \SA{ن} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ط} & \SA{يح} & \SA{م} & \SA{مب} & \SA{ما} & \SA{ند} & \SA{نط} &  &  &  & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نا} & \SA{ما} & \SA{ج} & \SA{لط} & \SA{له} & \SA{مب} & \SA{مز} & \SA{لز} & \SA{يب} & \SA{كا} & \SA{م} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لو} & \SA{كب} & \SA{لح} & \SA{يو} & \SA{نو} & \SA{نط} &  &  &  & \SA{نط} & \SA{لط} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يه} & \SA{يط} & \SA{كه} & \SA{كب} & \SA{لط} & \SA{مب} & \SA{مز} & \SA{لز} & \SA{يب} & \SA{كا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه} & \SA{د} & \SA{لب} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ل} & \SA{يد} & \SA{نج} & \SA{كب} & \SA{لط} & \SA{مب} & \SA{مز} & \SA{لز} & \SA{يب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كط} & \SA{يط} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{يا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ا} & \SA{نه} & \SA{ند} & \SA{كب} & \SA{لط} & \SA{مب} & \SA{مز} & \SA{لز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ط} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{له} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نب} & \SA{نه} & \SA{ند} & \SA{كب} & \SA{لط} & \SA{مب} & \SA{مز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نز} & \SA{نط} &  &  &  & \SA{نط} & \SA{مج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نه} & \SA{نه} & \SA{ند} & \SA{كب} & \SA{لط} & \SA{مب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كد} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نز} & \SA{كد} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لج} & \SA{نز} & \SA{كد} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نز} & \SA{لب} & \SA{نز} & \SA{كد} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مو} & \SA{نو} & \SA{كد} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كح} & \SA{كد} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{يب} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{نط} & \SA{ج} &  &  &  & \SA{نز} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{لط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{كا} & \SA{كا} & \SA{لح} & \SA{نه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مد} & \SA{مج} & \SA{مج} & \SA{ه} & \SA{ند} & \SA{كو} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كح} & \SA{كح} & \SA{كح} & \SA{كح} & \SA{لد} & \SA{كه} & \SA{ط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{نا} & \SA{ح} & \SA{يح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{نا} & \SA{نا} & \SA{نا} & \SA{نا} & \SA{نا} & \SA{مب} & \SA{يز} & \SA{ه} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{يب} & \SA{يب} & \SA{يب} & \SA{يب} & \SA{يب} & \SA{نه} & \SA{د} & \SA{م} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كه} & \SA{كه} & \SA{كه} & \SA{كه} & \SA{كه} & \SA{ك} & \SA{لط} & \SA{نز} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{ج} & \SA{نو} & \SA{مو} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ي} & \SA{ي} & \SA{ي} & \SA{ي} & \SA{ي} & \SA{يد} & \SA{مه} & \SA{كح} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ط} &  &  &  &  &  & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{لب} & \SA{كز} & \SA{يب} &  &  &  &  &  &  &  &  & \\
 &  & \SA{و} & \SA{يز} &  &  &  &  &  & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{مح} & \SA{يا} & \SA{نز} &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{مه} & \SA{د} &  &  &  &  &  & \SA{يه} & \SA{يه} & \SA{يه} & \SA{يه} & \SA{يه} & \SA{ج} & \SA{نو} &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{ا} & \SA{\AN{0}} & \SA{لح} &  &  &  &  &  & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{\AN{0}} & \SA{ح} & \SA{ط} & \SA{ند} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{م} & \SA{يح} & \SA{كد} & \SA{يا} & \SA{مب} & \SA{مج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لا} & \SA{لو} & \SA{كو} & \SA{يب} & \SA{ط} & \SA{لو} & \SA{كو} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مب} & \SA{مج} & \SA{كح} & \SA{كا} & \SA{لو} & \SA{ه} & \SA{كد} & \SA{يا} &  &  & \SA{ا} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نز} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
\midrule
 &  & \SA{ه} & \SA{كد} & \SA{كز} & \SA{ي} & \SA{يو} & \SA{لج} & \SA{ما} & \SA{له} & \SA{يج} & \SA{يط} & \SA{نو} & \SA{لب} & \SA{نح} & \SA{كج} & \SA{نه} & \SA{نح} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ه} & \SA{كد} & \SA{كز} & \SA{ي} & \SA{يو} & \SA{لج} & \SA{ما} & \SA{له} & \SA{يج} & \SA{يط} & \SA{نو} & \SA{لب} & \SA{نح} & \SA{كج} & \SA{نه} & \SA{نح} &  & \SA{نط} &  & \SA{نط} & \SA{\AN{0}} & \SA{ا} & \\
 &  & \SA{ند} & \SA{يو} & \SA{له} & \SA{د} & \SA{يج} & \SA{كد} & \SA{ب} & \SA{ط} & \SA{ند} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \SA{نح} & \SA{ا} & \\
 &  & \SA{نو} & \SA{ند} & \SA{كب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نج} & \SA{كح} & \SA{مه} & \SA{ل} & \SA{كه} & \SA{ك} & \SA{كا} & \SA{م} & \SA{ن} & \SA{ز} & \SA{نه} & \SA{مط} & \SA{مح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{2}} &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الحادي والعشرون يحصل منه وتر تمام قوس هي جزء من كط ز لز لو من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كا | كط ز لز لو}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{5.82mm}>{\centering\arraybackslash}p{5.92mm}>{\centering\arraybackslash}p{5.82mm}>{\centering\arraybackslash}p{5.82mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.42mm}>{\centering\arraybackslash}p{6.25mm}>{\centering\arraybackslash}p{4.33mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.38mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{2.84mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{يا} &  & \SA{ز} &  & \SA{يح} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{مد} &  &  &  & \SA{نا} & \SA{لط} & \SA{نه} & \SA{كو} & \SA{ط} & \SA{يح} & \SA{ه} & \SA{م} & \SA{نز} & \SA{مو} & \SA{كح} & \SA{يب} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كه} &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{ا} &  &  &  &  &  &  &  &  & \SA{يز} & \SA{ه} & \SA{م} & \SA{نز} & \SA{مو} & \SA{كح} & \SA{يب} & \SA{ا} &  &  &  &  &  &  &  & \\
\SA{يط} &  &  &  &  &  &  & \SA{كد} & \SA{كط} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يا} & \SA{ا} &  &  &  &  &  &  &  & \\
\SA{كه} &  &  &  &  &  &  & \SA{ب} & \SA{م} & \SA{يز} & \SA{ه} & \SA{م} & \SA{نز} & \SA{مو} & \SA{كح} &  &  &  &  &  &  &  &  &  & \\
\SA{ج} &  &  &  &  & \SA{مط} & \SA{يب} & \SA{ن} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{كز} &  &  &  &  &  &  &  &  &  & \\
\SA{يد} &  &  &  &  & \SA{ن} & \SA{مب} & \SA{يب} & \SA{م} & \SA{يز} & \SA{ه} & \SA{م} & \SA{نز} & \SA{مو} &  &  &  &  &  &  &  &  &  &  & \\
\SA{مح} &  &  & \SA{ا} & \SA{لو} & \SA{لح} & \SA{مد} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{مج} &  &  &  &  &  &  &  &  &  &  & \\
\SA{لد} &  &  & \SA{نط} & \SA{يد} & \SA{يب} & \SA{نح} & \SA{يب} & \SA{م} & \SA{يز} & \SA{ه} & \SA{م} & \SA{نز} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يو} & \SA{م} & \SA{لب} & \SA{لد} & \SA{نح} & \SA{نح} & \SA{نط} &  &  &  & \SA{نط} & \SA{نه} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مد} & \SA{يط} & \SA{كو} & \SA{م} & \SA{يج} & \SA{نط} & \SA{يب} & \SA{م} & \SA{يز} & \SA{ه} & \SA{م} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مز} & \SA{نط} & \SA{ه} & \SA{كه} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نز} & \SA{يط} & \SA{ك} & \SA{يه} & \SA{يد} & \SA{نط} & \SA{يب} & \SA{م} & \SA{يز} & \SA{ه} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يد} & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مج} & \SA{مج} & \SA{كا} & \SA{يه} & \SA{يد} & \SA{نط} & \SA{يب} & \SA{م} & \SA{يز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كح} & \SA{لج} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يه} & \SA{ي} & \SA{كب} & \SA{يه} & \SA{يد} & \SA{نط} & \SA{يب} & \SA{م} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كه} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ن} & \SA{ي} & \SA{كب} & \SA{يه} & \SA{يد} & \SA{نط} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{نو} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{يب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يد} & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كج} & \SA{يد} & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مد} & \SA{كب} & \SA{يد} & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يا} & \SA{يد} & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ز} & \SA{لو} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{يح} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{مح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{يب} & \SA{يب} & \SA{مز} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد} & \SA{لج} & \SA{لج} & \SA{مو} & \SA{يج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يا} & \SA{يا} & \SA{يا} & \SA{يا} & \SA{نز} & \SA{ب} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{لح} & \SA{لح} & \SA{لح} & \SA{لح} & \SA{له} & \SA{كد} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ه} & \SA{ما} & \SA{يح} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{نط} & \SA{\AN{0}} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{و} &  & \SA{لو} & \SA{لو} & \SA{لو} & \SA{لو} & \SA{لو} & \SA{لو} & \SA{له} & \SA{كد} & \SA{مد} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يح} & \SA{\AN{0}} &  & \SA{م} & \SA{م} & \SA{م} & \SA{م} & \SA{م} & \SA{م} & \SA{يو} & \SA{مج} & \SA{يا} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{ل} & \SA{ز} &  & \SA{لب} & \SA{لب} & \SA{لب} & \SA{لب} & \SA{لب} & \SA{لب} & \SA{مط} & \SA{ي} & \SA{ز} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نه} & \SA{ب} & \SA{يب} & \SA{يج} &  & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{نج} & \SA{و} & \SA{يح} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ه} & \SA{ح} & \SA{ه} & \SA{يح} & \SA{ج} &  & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مب} & \SA{يز} &  &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{ح} & \SA{يز} & \SA{ا} & \SA{و} & \SA{ب} &  & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{ط} & \SA{مح} & \SA{يو} & \SA{كد} & \SA{كز} & \SA{ا} & \SA{لب} & \SA{لح} & \SA{ب} & \SA{ن} & \SA{كح} & \SA{كج} & \SA{يد} & \SA{لو} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ط} & \SA{مح} & \SA{يو} & \SA{كد} & \SA{كز} & \SA{ا} & \SA{لب} & \SA{لح} & \SA{ب} & \SA{ن} & \SA{كح} & \SA{كج} & \SA{يد} & \SA{لو} &  &  &  &  &  &  &  &  & \\
 &  & \SA{لب} & \SA{ا} & \SA{ب} & \SA{مط} & \SA{\AN{0}} & \SA{كد} & \SA{ه} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نو} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  & \SA{ي} & \SA{كب} & \SA{يه} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نا} & \SA{لط} & \SA{نه} & \SA{كو} & \SA{ط} & \SA{يح} & \SA{ه} & \SA{م} & \SA{نز} & \SA{مو} & \SA{كح} & \SA{يب} & \SA{نز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الثاني والعشرون يحصل منه وتر تمام قوس هي جزء من نح يه يه يب من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كب | نح يه يه يب}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.76mm}>{\centering\arraybackslash}p{5.26mm}>{\centering\arraybackslash}p{10.66mm}>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{5.40mm}>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{5.69mm}>{\centering\arraybackslash}p{5.71mm}>{\centering\arraybackslash}p{5.21mm}>{\centering\arraybackslash}p{6.05mm}>{\centering\arraybackslash}p{5.53mm}>{\centering\arraybackslash}p{5.40mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.34mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{5.76mm}>{\centering\arraybackslash}p{2.63mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{مز} &  & \SA{لا} &  & \SA{مط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{نو} &  &  &  & \SA{لد} & \SA{مح} & \SA{يد} & \SA{ج} & \SA{كه} & \SA{يط} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{يا} & \SA{ز} & \SA{يح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{و} &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{يه} &  &  &  &  &  &  &  &  & \SA{يح} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{يا} & \SA{ز} & \SA{يح} & \SA{ج} &  &  &  &  &  &  &  & \\
\SA{يط} &  &  &  &  &  &  & \SA{ا} & \SA{ب} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يه} & \SA{ج} &  &  &  &  &  &  &  & \\
\SA{ن} &  &  &  &  &  &  & \SA{ب} & \SA{كج} & \SA{يط} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{يا} & \SA{ز} & \SA{ب} &  &  &  &  &  &  &  &  & \\
\SA{مح} &  &  &  &  & \SA{ا} & \SA{ند} & \SA{مح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \SA{ب} &  &  &  &  &  &  &  &  & \\
\SA{كد} &  &  &  &  & \SA{مز} & \SA{ك} & \SA{يج} & \SA{كج} & \SA{يط} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{يا} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\SA{كب} &  &  & \SA{مط} & \SA{ي} & \SA{له} & \SA{مج} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\SA{نط} &  &  & \SA{يا} & \SA{كج} & \SA{يب} & \SA{لز} & \SA{يج} & \SA{كج} & \SA{يط} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يو} & \SA{لو} & \SA{ك} & \SA{كز} & \SA{م} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{مج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مد} & \SA{كج} & \SA{ن} & \SA{نه} & \SA{لا} & \SA{لز} & \SA{يج} & \SA{كج} & \SA{يط} & \SA{ا} & \SA{كه} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لو} & \SA{كا} & \SA{ند} & \SA{نز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ح} & \SA{ب} & \SA{نو} & \SA{نز} & \SA{لا} & \SA{لز} & \SA{يج} & \SA{كج} & \SA{يط} & \SA{ا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{مه} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يد} & \SA{يو} & \SA{ا} & \SA{نح} & \SA{لا} & \SA{لز} & \SA{يج} & \SA{كج} & \SA{يط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كا} & \SA{نج} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يه} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نج} & \SA{كب} & \SA{ا} & \SA{نح} & \SA{لا} & \SA{لز} & \SA{يج} & \SA{كج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مج} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{يب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{لو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كح} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ج} & \SA{لط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{له} & \SA{ج} & \SA{لط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نو} & \SA{لد} & \SA{ج} & \SA{لط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مز} & \SA{ب} & \SA{لط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{لا} & \SA{لح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{مط} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{كب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لط} & \SA{لح} & \SA{لح} & \SA{كا} & \SA{كد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نح} & \SA{نز} & \SA{نز} & \SA{لو} & \SA{كج} & \SA{مح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{له} & \SA{له} & \SA{له} & \SA{يب} & \SA{مز} & \SA{ن} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{ي} & \SA{مط} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ما} & \SA{يح} & \SA{يه} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{مه} & \SA{يد} & \SA{و} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} &  & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ند} & \SA{ه} & \SA{نو} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{يب} &  & \SA{ي} & \SA{ي} & \SA{ي} & \SA{ي} & \SA{ي} & \SA{ي} & \SA{د} & \SA{نه} & \SA{مز} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} & \SA{ند} & \SA{د} &  & \SA{ح} & \SA{ح} & \SA{ح} & \SA{ح} & \SA{ح} & \SA{ح} & \SA{يج} & \SA{مو} & \SA{لا} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{و} & \SA{ج} & \SA{مد} & \SA{مه} &  & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{كط} & \SA{ل} & \SA{مط} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ه} & \SA{نو} & \SA{كح} & \SA{كج} & \SA{لح} &  & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{يا} & \SA{مح} &  &  &  &  &  &  &  &  & \\
 &  & \SA{نب} & \SA{مج} & \SA{يز} & \SA{كد} & \SA{يط} & \SA{كه} &  & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{كب} & \SA{لد} & \SA{كط} & \SA{كا} & \SA{نط} & \SA{ل} & \SA{نب} & \SA{لح} & \SA{ل} & \SA{يب} & \SA{نب} & \SA{له} & \SA{ج} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  & \\
 &  & \SA{كب} & \SA{لد} & \SA{كط} & \SA{كا} & \SA{نط} & \SA{ل} & \SA{نب} & \SA{لح} & \SA{ل} & \SA{يب} & \SA{نب} & \SA{له} & \SA{ج} & \SA{لط} & \SA{ا} &  &  &  &  &  &  &  & \\
 &  & \SA{نب} & \SA{مط} & \SA{لو} & \SA{ا} & \SA{يو} & \SA{ا} & \SA{م} & \SA{ا} & \SA{\AN{0}} &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{كج ]كد[} & \SA{ا} & \SA{نح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لد} & \SA{مح} & \SA{يد} & \SA{ج} & \SA{كه} & \SA{يط} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{يا} & \SA{ز} & \SA{يح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الثالث والعشرون يحصل منه وتر تمام قوس هي جزء من ا نو ل ل كد من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كج | ا نو ل ل كد}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.92mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{7.23mm}>{\centering\arraybackslash}p{5.44mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{6.28mm}>{\centering\arraybackslash}p{5.99mm}>{\centering\arraybackslash}p{5.92mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.94mm}>{\centering\arraybackslash}p{5.85mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.99mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.99mm}>{\centering\arraybackslash}p{2.87mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{نو} &  & \SA{كب} &  & \SA{نز} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{نط} &  &  &  & \SA{نط} & \SA{كب} & \SA{كد} & \SA{مح} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{و} & \SA{نو} & \SA{مز} & \SA{لا} & \SA{مط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{ا} &  &  &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{لج} &  &  &  &  &  &  &  &  & \SA{يح} & \SA{يه} & \SA{و} & \SA{نو} & \SA{مز} & \SA{لا} & \SA{مط} & \SA{ج} &  &  &  &  &  &  &  & \\
\SA{مط} &  &  &  &  &  &  & \SA{ط} & \SA{\AN{0}} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  & \\
\SA{نز} &  &  &  &  &  &  & \SA{لط} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{و} & \SA{نو} & \SA{مز} & \SA{لا} & \SA{ا} &  &  &  &  &  &  &  &  & \\
\SA{م} &  &  &  &  & \SA{د} & \SA{نو} & \SA{نز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{كز} & \SA{ا} &  &  &  &  &  &  &  &  & \\
\SA{كج} &  &  &  &  & \SA{يح} & \SA{كح} & \SA{ما} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{و} & \SA{نو} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\SA{يط} &  &  & \SA{يو} & \SA{نو} & \SA{ه} & \SA{نه} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{مج} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\SA{لج} &  &  & \SA{مد} & \SA{ب} & \SA{يج} & \SA{لج} & \SA{ما} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{و} & \SA{نو} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ا} & \SA{و} & \SA{ز} & \SA{نا} & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{نه} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} & \SA{نج} & \SA{لو} & \SA{يا} & \SA{يح} & \SA{لج} & \SA{ما} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{و} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{مه} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ه} & \SA{ح} & \SA{مب} & \SA{يا} & \SA{يح} & \SA{لج} & \SA{ما} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يد} & \SA{ز} & \SA{نز} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يا} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نا} & \SA{\AN{0}} & \SA{مه} & \SA{يا} & \SA{يح} & \SA{لج} & \SA{ما} & \SA{ن} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مج} & \SA{نه} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{يه} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ح} & \SA{ه} & \SA{مه} & \SA{يا} & \SA{يح} & \SA{لج} & \SA{ما} & \SA{ن} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{م} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{لب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{يو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نج} & \SA{مه} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} & \SA{نب} & \SA{مه} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{نو} & \SA{مد} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{كب} & \SA{ند} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{نز} & \SA{نح} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ما} & \SA{ما} & \SA{ما} & \SA{يح} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نو} & \SA{نه} & \SA{نه} & \SA{لز} & \SA{كب} & \SA{م} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مج} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{ك} & \SA{لط} & \SA{نز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مج} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{مب} & \SA{ج} & \SA{نو} & \SA{مط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ز ]ح[} & \SA{ز} & \SA{ز} & \SA{ز} & \SA{ز} & \SA{ز} & \SA{يا} & \SA{مح} & \SA{لج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{كز} & \SA{لب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مز} &  & \SA{لب} & \SA{لب} & \SA{لب} & \SA{لب} & \SA{لب} & \SA{لب} & \SA{نط} & \SA{\AN{0}} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{لا} &  & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ا} & \SA{نح} & \SA{نو} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{نز} & \SA{\AN{0}} &  & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ب} & \SA{ب} & \SA{د} & \SA{نه} & \SA{كب} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كب} & \SA{\AN{0}} & \SA{ج} & \SA{نو} &  & \SA{لد} & \SA{لد} & \SA{لد} & \SA{لد} & \SA{لد} & \SA{لد} & \SA{لح} & \SA{كا} & \SA{نز} &  &  &  &  &  &  &  &  & \\
 &  & \SA{ا} & \SA{لح} & \SA{كا} & \SA{يب} & \SA{نج} &  & \SA{كه} & \SA{كه} & \SA{كه} & \SA{كه} & \SA{كه} & \SA{كه} & \SA{ج} & \SA{نو} &  &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{نه} & \SA{لب} & \SA{ك} & \SA{ند} & \SA{ك} &  & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{نح} & \SA{كح} & \SA{نز} & \SA{ز} & \SA{لح} & \SA{يط} & \SA{نح} & \SA{لح} & \SA{ز} & \SA{ج} & \SA{نح} & \SA{نج} & \SA{مه} & \SA{ند} & \SA{ا} &  &  &  &  &  &  &  & \\
 &  & \SA{نح} & \SA{كح} & \SA{نز} & \SA{ز} & \SA{لح} & \SA{يط} & \SA{نح} & \SA{لح} & \SA{ز} & \SA{ج} & \SA{نح} & \SA{نج} & \SA{مه} & \SA{ند} & \SA{ا} &  &  &  &  &  &  &  & \\
 &  & \SA{نح} & \SA{يو} & \SA{نب} & \SA{د} & \SA{ح} & \SA{ط} & \SA{ند} & \SA{ا} & \SA{\AN{0}} &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{و} & \SA{مه} & \SA{يا} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نط} & \SA{كب} & \SA{كد} & \SA{مح} & \SA{ن} & \SA{يط} & \SA{يه} & \SA{و} & \SA{نو} & \SA{مز} & \SA{لا} & \SA{مط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الرابع والعشرون يحصل منه وتر تمام قوس هي جزء من ج نج ا \AN{0} مح من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كد | ج نج ا \AN{0} مح}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.68mm}>{\centering\arraybackslash}p{5.68mm}>{\centering\arraybackslash}p{7.49mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.89mm}>{\centering\arraybackslash}p{5.97mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.53mm}>{\centering\arraybackslash}p{5.68mm}>{\centering\arraybackslash}p{5.99mm}>{\centering\arraybackslash}p{6.04mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.68mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{6.04mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{5.45mm}>{\centering\arraybackslash}p{6.04mm}>{\centering\arraybackslash}p{2.91mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{مد} &  & \SA{ك} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{يد} &  &  & \SA{\AN{0}} & \SA{لج} & \SA{يط} & \SA{كج} & \SA{م} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} & \SA{نط} & \SA{نو} & \SA{كب} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{مه} &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{كج} &  &  &  &  &  &  & \SA{لط} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} & \SA{نط} & \SA{نو} & \SA{كب} & \SA{ا} &  &  &  &  &  &  &  &  & \\
\SA{كز} &  &  &  &  & \SA{م} & \SA{كو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{يط} & \SA{ا} &  &  &  &  &  &  &  &  & \\
\SA{كط} &  &  &  &  & \SA{لط} & \SA{نو} & \SA{لط} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} & \SA{نط} & \SA{نو} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
\SA{كد} &  &  & \SA{يو} & \SA{نب} & \SA{ا} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{نه} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
\SA{نط} &  &  & \SA{مد} & \SA{م} & \SA{لز} & \SA{نز} & \SA{لط} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{كد} & \SA{يو} & \SA{له} & \SA{م} & \SA{ما} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{نه} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{ل} & \SA{مد} & \SA{كد} & \SA{ج} & \SA{نط} & \SA{لز} & \SA{نز} & \SA{لط} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كا} & \SA{و} & \SA{ا} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كج} & \SA{يح} & \SA{ب} & \SA{\AN{0}} & \SA{لح} & \SA{نز} & \SA{لط} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{كط} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كط} & \SA{مح} & \SA{ب} & \SA{\AN{0}} & \SA{لح} & \SA{نز} & \SA{لط} & \SA{نز} & \SA{مط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كد} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{مز} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{نو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{لو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{نو} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{لو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ما} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كح} & \SA{ما} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يد} & \SA{كح} & \SA{ما} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{مد} & \SA{م} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ك} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{كد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{لو} & \SA{لو} & \SA{كج} & \SA{نط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كد} & \SA{كد} & \SA{كد} & \SA{ا} & \SA{نح} & \SA{كد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{له} & \SA{لد} & \SA{لد} & \SA{لد} & \SA{لو} & \SA{كج} & \SA{كط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نو} & \SA{نه} & \SA{نه} & \SA{نه} & \SA{نه} & \SA{لا} & \SA{كح} & \SA{كز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ا ]ب[} & \SA{ا} & \SA{ا} & \SA{ا} & \SA{ا} & \SA{ا} & \SA{لج} & \SA{كو} & \SA{كج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{لز} & \SA{كب} & \SA{مه} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لح} & \SA{لح} & \SA{لح} & \SA{لح} & \SA{لح} & \SA{لح} & \SA{لح} & \SA{يه} & \SA{مد} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} &  & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{مو} & \SA{يج} & \SA{مد} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{يه} &  & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{ل} & \SA{يو} & \SA{مج} & \SA{ك} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لج} & \SA{م} & \SA{د} &  & \SA{كج} & \SA{كج} & \SA{كج} & \SA{كج} & \SA{كج} & \SA{كج} & \SA{كج} & \SA{م} & \SA{يط} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{ي} & \SA{م} & \SA{يد} &  & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{لد} & \SA{ك} & \SA{ل} & \SA{يح} & \SA{لح} & \SA{مط} & \SA{نح} & \SA{ند} & \SA{مو} & \SA{ل} & \SA{كط} & \SA{كح} & \SA{ما} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد} & \SA{ك} & \SA{ل} & \SA{يح} & \SA{لح} & \SA{مط} & \SA{نح} & \SA{ند} & \SA{مو} & \SA{ل} & \SA{كط} & \SA{كح} & \SA{ما} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ج} & \SA{يو} & \SA{لب} & \SA{م} & \SA{و} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{مط} & \SA{ب} & \SA{\AN{0}} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{لج} & \SA{يط} & \SA{كج} & \SA{م} & \SA{نز} & \SA{مط} & \SA{لج} & \SA{ا} & \SA{نط} & \SA{نو} & \SA{كب} & \SA{نز} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{2}} &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل الخامس والعشرون يحصل منه وتر تمام قوس هي جزء من ز مو ب ا لو من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كه | ز مو ب ا لو}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{6.24mm}>{\centering\arraybackslash}p{6.24mm}>{\centering\arraybackslash}p{6.24mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.90mm}>{\centering\arraybackslash}p{5.88mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.96mm}>{\centering\arraybackslash}p{5.88mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.37mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{2.83mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{يا} &  & \SA{ن} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{ج} &  &  &  & \SA{ل} & \SA{كد} & \SA{نط} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{مه} & \SA{يد} & \SA{مد} & \SA{ك} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{ما} &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{ك} &  &  &  &  &  &  & \SA{كج} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{مه} & \SA{يد} & \SA{مد} & \SA{ك} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{نا} &  &  &  &  & \SA{م} & \SA{ا} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{نب} &  &  &  &  & \SA{مد} & \SA{نز} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{مه} & \SA{يد} & \SA{مد} &  &  &  &  &  &  &  &  &  &  & \\
\SA{كا} &  &  & \SA{ا} & \SA{كب} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{مج} &  &  &  &  &  &  &  &  &  &  & \\
\SA{يد} & \SA{\AN{0}} &  & \SA{نط} & \SA{ز} & \SA{مح} & \SA{نز} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{مه} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{كز} & \SA{ط} & \SA{و} & \SA{ا} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{ب} & \SA{نا} & \SA{نج} & \SA{نز} & \SA{ح} & \SA{مح} & \SA{نز} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{مه} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ج} & \SA{له} & \SA{مو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{مج} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مح} & \SA{يح} & \SA{يا} & \SA{ط} & \SA{مح} & \SA{نز} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كز} & \SA{نج} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{يط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كا} & \SA{كه} & \SA{يا} & \SA{ط} & \SA{مح} & \SA{نز} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مج} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{كج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{كح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{كد} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{نو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{مح} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{م} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كب} & \SA{م} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ج} & \SA{كب} & \SA{م} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يا} & \SA{م} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ن} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{كز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد} & \SA{لج} & \SA{لج} & \SA{كو} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{يب} & \SA{يب} & \SA{مو} & \SA{يج} & \SA{كا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نج} & \SA{نج} & \SA{نج} & \SA{نج} & \SA{لط} & \SA{ك} & \SA{نب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كط} & \SA{كح} & \SA{كح} & \SA{كح} & \SA{كح} & \SA{ح} & \SA{نا} & \SA{نا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ط} & \SA{ن} & \SA{ك} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لا} & \SA{لا} & \SA{لا} & \SA{لا} & \SA{لا} & \SA{لا} & \SA{لا} & \SA{م} & \SA{يط} & \SA{ما} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لط} & \SA{لط} & \SA{لط} & \SA{لط} & \SA{لط} & \SA{لط} & \SA{لط} & \SA{يط} & \SA{م} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يز} &  & \SA{لز} & \SA{لز} & \SA{لز} & \SA{لز} & \SA{لز} & \SA{لز} & \SA{لز} & \SA{نز} & \SA{ب} & \SA{يا} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ي} & \SA{لد} &  & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{مط} & \SA{ي} & \SA{ن} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ح} & \SA{ل} & \SA{ب} &  & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ي} & \SA{مط} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لج} & \SA{\AN{0}} & \SA{ي} & \SA{ط} &  & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{مز} & \SA{كج} & \SA{ط} & \SA{نب} & \SA{لح} & \SA{ما} & \SA{مد} & \SA{مج} & \SA{ما} & \SA{كب} & \SA{ز} & \SA{كب} & \SA{م} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  & \SA{مز} & \SA{كج} & \SA{ط} & \SA{نب} & \SA{لح} & \SA{ما} & \SA{مد} & \SA{مج} & \SA{ما} & \SA{كب} & \SA{ز} & \SA{كب} & \SA{م} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{ا} & \SA{ب} & \SA{م} & \SA{ما} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{كو} & \SA{يا} & \SA{ط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ل} & \SA{كد} & \SA{نط} & \SA{كد} & \SA{كط} & \SA{كز} & \SA{كج} & \SA{مه} & \SA{يد} & \SA{مد} & \SA{ك} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{1}} &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{}{}{العمل السادس والعشرون يحصل منه وتر تمام قوس هي جزء من يه لب د ج يب من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كو | يه لب د ج يب}}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\centering\arraybackslash}p{6.02mm}>{\centering\arraybackslash}p{8.24mm}>{\centering\arraybackslash}p{9.63mm}>{\centering\arraybackslash}p{5.58mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{6.02mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{5.50mm}>{\centering\arraybackslash}p{6.02mm}>{\centering\arraybackslash}p{5.66mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.58mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.14mm}>{\centering\arraybackslash}p{5.73mm}>{\centering\arraybackslash}p{2.60mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{لب} &  & \SA{نز} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{مه} &  &  &  & \SA{ب} & \SA{كز} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ما} & \SA{ج} & \SA{يا} & \SA{ن} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{نه} &  &  &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{ك} &  &  &  &  &  &  & \SA{ك} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ما} & \SA{ج} & \SA{يا} & \SA{ن} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{يب} &  &  &  &  & \SA{ط} & \SA{\AN{0}} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{مز} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{نح} &  &  &  &  & \SA{يح} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ما} & \SA{ج} & \SA{يا} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
\SA{ه} &  &  & \SA{د} & \SA{ه} & \SA{نز} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ز} & \SA{ب} &  &  &  &  &  &  &  &  &  & \\
\SA{يح} &  &  & \SA{نو} & \SA{نو} & \SA{ك} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ما} & \SA{ج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
\SA{له} & \SA{مه} & \SA{لج} & \SA{يح} & \SA{نو} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ب} &  &  &  &  &  &  &  &  &  &  & \\
\SA{يه} & \SA{يه} & \SA{كو} & \SA{لز} & \SA{\AN{0}} & \SA{كا} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ما} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كا ]ج[} & \SA{كط ]ل[} & \SA{نه} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{لط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ند} & \SA{نو} & \SA{ما} & \SA{\AN{0}} & \SA{كا} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{كا} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{يط} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{لج} & \SA{نح} & \SA{ما} & \SA{\AN{0}} & \SA{كا} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{نب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ك} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{يب} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ك} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نه} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ه} & \SA{نه} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مه} & \SA{د} & \SA{نه} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{لب} & \SA{ند} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{نز} & \SA{نح} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{له} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كو} & \SA{كه} & \SA{كه} & \SA{لد} & \SA{يح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{يو} & \SA{يو} & \SA{مب} & \SA{يز} & \SA{ه} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{نه} & \SA{د} & \SA{نح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ز} & \SA{ز} & \SA{ز} & \SA{ز} & \SA{ز} & \SA{ب} & \SA{نز} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مو} & \SA{مه} & \SA{مه} & \SA{مه} & \SA{مه} & \SA{مه} & \SA{مح} & \SA{يا} & \SA{ك} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{نب} & \SA{م} & \SA{يط} & \SA{نه} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كد} & \SA{كد} & \SA{كد} & \SA{كد} & \SA{كد} & \SA{كد} & \SA{كد} & \SA{ه} & \SA{ند} & \SA{مه} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} &  & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{ط} & \SA{يه} & \SA{مد} & \SA{لب} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يه} & \SA{نب} &  & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{كح} & \SA{لا} & \SA{نز} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ل} & \SA{مه} & \SA{مب} &  & \SA{له} & \SA{له} & \SA{له} & \SA{له} & \SA{له} & \SA{له} & \SA{له} & \SA{ج} & \SA{نو} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{\AN{0}} & \SA{كد} & \SA{كد} & \SA{ل} &  & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} & \SA{نو} &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{مد} & \SA{و} & \SA{كب} & \SA{ح} & \SA{م} & \SA{ط} & \SA{نو} & \SA{كه} & \SA{م} & \SA{ن} & \SA{لا} & \SA{ه} & \SA{نه} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  & \SA{مد} & \SA{و} & \SA{كب} & \SA{ح} & \SA{م} & \SA{ط} & \SA{نو} & \SA{كه} & \SA{م} & \SA{ن} & \SA{لا} & \SA{ه} & \SA{نه} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  & \SA{لد} & \SA{د} & \SA{يز} & \SA{ط} & \SA{ند} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{نح} & \SA{ما} & \SA{\AN{0}} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ب} & \SA{كز} & \SA{يد} & \SA{كا} & \SA{نب} & \SA{نا} & \SA{ك} & \SA{ما} & \SA{ج} & \SA{يا} & \SA{ن} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{450pt}
\Or{}{}{العمل السابع والعشرون يحصل منه وتر تمام قوس هي جزء من لا د ح و كد من المحيط.}
\TabRow{\TabPiece{164.00mm}{\SA{كز | لا د ح و كد}}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{5.87mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{6.26mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{5.95mm}>{\centering\arraybackslash}p{4.14mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.30mm}>{\centering\arraybackslash}p{5.78mm}>{\centering\arraybackslash}p{2.45mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{كج} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{يا} &  &  &  & \SA{يه} & \SA{له} & \SA{يح} & \SA{ه} & \SA{نح} & \SA{يب} & \SA{ك} & \SA{نه} & \SA{مه} & \SA{لب} & \SA{نز} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{كح} &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{ن} &  &  &  &  & \SA{لد} & \SA{يح} & \SA{ه} & \SA{نح} & \SA{يب} & \SA{ك} & \SA{نه} & \SA{مه} & \SA{لب} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
\SA{ج} &  &  & \SA{مط} & \SA{كب} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{لا} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
\SA{يد} & \SA{\AN{0}} &  & \SA{يا} & \SA{نب} & \SA{لد} &  &  &  &  &  &  & \SA{مه} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{لا} & \SA{ا} & \SA{كح} & \SA{مو} & \SA{نط} &  &  &  &  &  &  &  & \SA{مج} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{يط} & \SA{نط} & \SA{لا} & \SA{كد} & \SA{نب} &  &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{لح} & \SA{لح} & \SA{كه} & \SA{نط} &  &  &  &  &  &  &  & \SA{نا} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{مج} & \SA{كا} & \SA{و} & \SA{كه} &  &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{نح} & \SA{نط} &  &  &  &  &  &  & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{يب} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{نو} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{د} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{يو} & \SA{ا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{لب} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نح} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مو} & \SA{نح} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{يا} & \SA{مو} & \SA{نح} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{كج} & \SA{نح} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{لح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كب} & \SA{كب} & \SA{كب} & \SA{لز} & \SA{يط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يط} & \SA{يح} & \SA{يح} & \SA{ما} & \SA{يح} & \SA{لا} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مط} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{كط} & \SA{ل} & \SA{يد} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{يو} & \SA{مو} & \SA{يج} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يا} & \SA{يا} & \SA{يا} & \SA{يا} & \SA{يا} & \SA{يا} & \SA{نز} & \SA{ب} & \SA{ن} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{يج} & \SA{ي} & \SA{مط} & \SA{كح} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{كا} & \SA{كا} & \SA{كا} & \SA{كا} & \SA{كا} & \SA{كا} & \SA{كا} & \SA{كا} & \SA{لب} & \SA{كز} & \SA{يا} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{مط} & \SA{ي} & \SA{كج} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يا} &  & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{مح} & \SA{لز} & \SA{كب} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يج} & \SA{د} &  & \SA{كب} & \SA{كب} & \SA{كب} & \SA{كب} & \SA{كب} & \SA{كب} & \SA{كب} & \SA{كب} &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{نه} & \SA{نب} & \SA{لو} & \SA{يه} & \SA{لط} & \SA{ب} & \SA{كط} & \SA{و} & \SA{م} & \SA{نز} & \SA{كب} & \SA{مو} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{نه} & \SA{نب} & \SA{لو} & \SA{يه} & \SA{لط} & \SA{ب} & \SA{كط} & \SA{و} & \SA{م} & \SA{نز} & \SA{كب} & \SA{مو} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{مط} & \SA{ح} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{ح} & \SA{كه} & \SA{نب} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يه} & \SA{له} & \SA{يح} & \SA{ه} & \SA{نح} & \SA{يب} & \SA{ك} & \SA{نه} & \SA{مه} & \SA{لب} & \SA{نز} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  &  & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{450pt}
\Or{}{}{العمل الثامن والعشرون يحصل منه وتر تمام قوس هي جزء من ا ب ح يو يب مح من المحيط.}
\TabRow{\hss \TabPiece{164.00mm}{\SA{كح | ا ب ح يو يب مح}}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{8.58mm}>{\centering\arraybackslash}p{11.39mm}>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{5.27mm}>{\centering\arraybackslash}p{5.81mm}>{\centering\arraybackslash}p{5.24mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{5.41mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{4.84mm}>{\centering\arraybackslash}p{5.17mm}>{\centering\arraybackslash}p{2.00mm}}{\toprule  & \TabHead{\SA{ك}} & \TabHead{\SA{يط}} & \TabHead{\SA{يح}} & \TabHead{\SA{يز}} & \TabHead{\SA{يو}} & \TabHead{\SA{يه}} & \TabHead{\SA{يد}} & \TabHead{\SA{يج}} & \TabHead{\SA{يب}} & \TabHead{\SA{يا}} & \TabHead{\SA{ي}} & \TabHead{\SA{ط}} & \TabHead{\SA{ح}} & \TabHead{\SA{ز}} & \TabHead{\SA{و}} & \TabHead{\SA{ه}} & \TabHead{\SA{د}} & \TabHead{\SA{ج}} & \TabHead{\SA{ب}} & \TabHead{\SA{ا}} & \TabHead{\SA{د}} & \TabHead{\SA{ع ا}} & \TabHead{\SA{ع ب}} & \TabHead{\SA{م}}\\[2pt]\midrule
 &  &  & \SA{ن} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{نط} &  & \SA{ا} & \\
\midrule
\SA{مز} &  &  &  & \SA{مج} & \SA{لح} & \SA{يط} & \SA{لا} & \SA{يد} & \SA{ج} & \SA{ن} & \SA{كح} & \SA{يا} & \SA{كج} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} & \\
\SA{نب} &  &  &  &  & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
\SA{يب} &  &  &  &  & \SA{لز} & \SA{يط} & \SA{لا} & \SA{يد} & \SA{ج} & \SA{ن} & \SA{كح} & \SA{يا} & \SA{كج} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\SA{ل} &  &  & \SA{م} & \SA{ا} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{يط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\SA{مح} &  &  & \SA{ك} & \SA{ما} & \SA{لح} &  &  &  &  &  &  & \SA{يا} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
\SA{لز} & \SA{مط} & \SA{نو} & \SA{مد} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
\SA{مط} & \SA{يا} & \SA{ج} & \SA{له} & \SA{ما} &  &  &  &  &  &  & \SA{كح} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{ند} & \SA{يج ]ا[} & \SA{مد} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{كز} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
\SA{م} & \SA{نح} & \SA{يح} & \SA{له} &  &  &  &  &  &  & \SA{ن} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نو} & \SA{نط} &  &  &  &  &  &  &  & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{يب} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{كح} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{يو} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{لو} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{د} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{نط} &  &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{ما} & \SA{نط} &  &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 & \SA{مز} & \SA{م} & \SA{نط} &  &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{ن} & \SA{نح} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  &  & \\
 &  &  &  &  & \SA{نط} & \SA{نح} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{ج} &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  &  &  &  & \SA{ند} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{و} & \SA{و} & \SA{و} & \SA{نج} & \SA{مط} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{د} & \SA{د} & \SA{د} & \SA{يا} & \SA{مح} & \SA{لز} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يب} & \SA{يب} & \SA{يب} & \SA{يب} & \SA{كج} & \SA{لو} & \SA{مح} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ن} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{يب} & \SA{مز} & \SA{ل} &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يز ]يح[} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{يز} & \SA{ل} & \SA{كط} & \SA{يب} &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{يح} & \SA{مح} & \SA{يا} & \SA{نب} &  &  &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ك} & \SA{ح} & \SA{نا} & \SA{مز} &  &  &  &  &  &  &  &  &  &  &  & \\
 &  &  & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{د} & \SA{يج} & \SA{مو} & \SA{ن} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{مد} &  & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{نز} & \SA{ي} & \SA{مط} &  &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ي} & \SA{لط} &  & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} & \SA{مط} &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{ب} & \SA{نب} & \SA{ط} & \SA{مز} & \SA{لط} & \SA{يه} & \SA{لز} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{له} & \SA{ما} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{ب} & \SA{نب} & \SA{ط} & \SA{مز} & \SA{لط} & \SA{يه} & \SA{لز} & \SA{ا} & \SA{كه} & \SA{مد} & \SA{له} & \SA{ما} & \SA{ا} &  &  &  &  &  &  &  &  &  & \\
 &  & \SA{لز} & \SA{م} & \SA{ما} & \SA{ا} & \SA{\AN{0}} &  &  &  &  &  &  & \SA{\AN{0}} & \SA{نو} & \SA{نط} &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
 &  & \SA{يط} & \SA{له} & \SA{ما} & \SA{ب} &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  &  & \\
\midrule
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مج} & \SA{لح} & \SA{يط} & \SA{لا} & \SA{يد} & \SA{ج} & \SA{ن} & \SA{كح} & \SA{يا} & \SA{كج} & \SA{نط} &  &  &  &  &  &  &  & \SA{نط} & \SA{ج} & \\
\multicolumn{25}{@{}p{164.00mm}@{}}{\raggedleft\arraybackslash \rule{0pt}{11.7pt}\SA{نقصنا ذلك المربع عن مربع القطر بقي مربع الضلع هكذا}}\\[3pt]
 &  &  &  & \SA{يز} & \SA{كا} & \SA{م} & \SA{كح} & \SA{مه} & \SA{نو} & \SA{ط} & \SA{لا} & \SA{مح} & \SA{لو} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \\
 &  &  & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} &  &  &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{]جذور الأعمال[}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{99.53mm}>{\raggedright\arraybackslash\hangindent=2mm}p{21.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{27.69mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.12mm}}{\toprule \TabHead{\SA{الجذر}} & \TabHead{\SA{عدد الأضلاع}} & \TabHead{\SA{عدد الأضلاع}} & \TabHead{\SA{العمل}}\\[2pt]\midrule
\SA{ا مج نه كب نح كز نز نو \AN{0} مد كه لا مب ا نو كب مب مح نح نز} & \SA{\AN{6}} & \SA{و} & \SA{ا}\\
\SA{ا نه ند لط نز كه ب ما ز نو لح ج ط يد نا مج د كب مد مو} & \SA{\AN{12}} & \SA{يب} & \SA{ب}\\
\SA{ا نح نح كد ي مح كد ل مو مز كب يج د مد كو لح لو لز مح كز} & \SA{\AN{24}} & \SA{كد} & \SA{ج}\\
\SA{ا نط مد له ج يز كه يد كو ج يب لط ي ي كح لج مه مز لب يو} & \SA{\AN{48}} & \SA{مح} & \SA{د}\\
\SA{ا نط نو ح مب و كو له م م يز نه مد يد نح يط لد ند كط لد} & \SA{\AN{96}} & \SA{ا لو} & \SA{ه}\\
\SA{ا نط نط ب ي يز م لز ا يح يو ند لب له كز لح مح ما ن كد} & \SA{\AN{192}} & \SA{ج يب} & \SA{و}\\
\SA{ا نط نط مه لب لج لب ند ا ند نا ما و ن كز له نج لح ند مط} & \SA{\AN{384}} & \SA{و كد} & \SA{ز}\\
\SA{ا نط نط نو كج ح يط نز لج يز لا ح كط د ما يه ز يج لب يا} & \SA{\AN{768}} & \SA{يب مح} & \SA{ح}\\
\SA{ا نط نط نط ه مز د مز ح كط ن يه نز كج كح نا م يط يا لب} & \SA{\AN{1536}} & \SA{كه لو} & \SA{ط}\\
\SA{ا نط نط نط مو كو مو يا ا يا نا ما نا يد كا نط كه \AN{0} مه يط} & \SA{\AN{3072}} & \SA{نا يب} & \SA{ي}\\
\SA{ا نط نط نط نو لو ما لب مب كه مد كه نب كو كج مز مز لط كو ه} & \SA{\AN{6144}} & \SA{ا مب كد} & \SA{يا}\\
\SA{ا نط نط نط نط ط ي كج ي كه م يه نب د كد ط نز مط يد نب} & \SA{\AN{12288}} & \SA{ج كد مح} & \SA{يب}\\
\SA{ا نط نط نط نط مز يز له مز له مد مب ج يه نج لا ن نح كح كه} & \SA{\AN{24576}} & \SA{و مط لو} & \SA{يج}\\
\SA{ا نط نط نط نط نو مط كج نو نج نج لط ح لح لح مز ب كد مد ج} & \SA{\AN{49152}} & \SA{يج لط يب} & \SA{يد}\\
\SA{ا نط نط نط نط نط يب ك نط يج كح يه يط لا ل نح يب ح يز كح} & \SA{\AN{98304}} & \SA{كز يح كد} & \SA{يه}\\
\SA{ا نط نط نط نط نط مح ه يد مح كب ج يد كد يد ما مط لح ج كز} & \SA{\AN{196608}} & \SA{ند لو مح} & \SA{يو}\\
\SA{ا نط نط نط نط نط نز ا يح مب ه ل مو كج ا يز مز يا مب ل} & \SA{\AN{393216}} & \SA{ا مط يج لو} & \SA{يز}\\
\SA{ا نط نط نط نط نط نط يه يط م لا كب ما كز كو كه لا مز ز لج} & \SA{\AN{786432}} & \SA{ج لح كز يب} & \SA{يح}\\
\SA{ا نط نط نط نط نط نط مح مط نه ز ن م كا ك كه ل مه كح نج} & \SA{\AN{1572864}} & \SA{ز يو ند كد} & \SA{يط}\\
\SA{ا نط نط نط نط نط نط نز يب كح مو نز م ه يح ط كو نه لط نا} & \SA{\AN{3145728}} & \SA{يد لج مح مح} & \SA{ك}\\
\SA{ا نط نط نط نط نط نط نط يح ز يا مد كه ا يط كه ج يد مح لد} & \SA{\AN{6291456}} & \SA{كط ز لز لو} & \SA{كا}\\
\SA{ا نط نط نط نط نط نط نط مط لا مز نو و يه يط ن مح كد كب نط} & \SA{\AN{12582912}} & \SA{نح يه يه يب} & \SA{كب}\\
\SA{ا نط نط نط نط نط نط نط نز كب نو نط ا لج مط نز م كج يط لج} & \SA{\AN{25165824}} & \SA{ا نو ل ل كد} & \SA{كج}\\
\SA{ا نط نط نط نط نط نط نط نط ك مد يد مه كج كز كط كد نط كد ل} & \SA{\AN{50331648}} & \SA{ج نج ا \AN{0} مح} & \SA{كد}\\
\SA{ا نط نط نط نط نط نط نط نط ن يا ج ما ك نا نب كا يد كز ب} & \SA{\AN{100663296}} & \SA{ز مو ب ا لو} & \SA{كه}\\
\SA{ا نط نط نط نط نط نط نط نط نز لب مه نه ك يب نح ه يح له يه} & \SA{\AN{201326592}} & \SA{يه لب د ج يب} & \SA{كو}\\
\SA{ا نط نط نط نط نط نط نط نط نط كج يا كح ن ج يد لا يط لح مج} & \SA{\AN{402653184}} & \SA{لا د ح و كد} & \SA{كز}\\
\SA{ا نط نط نط نط نط نط نط نط نط ن مز نب يب ل مح لز مط ند م} & \SA{\AN{805306368}} & \SA{ا ب ح يو يب مح} & \SA{كح}\\
\bottomrule}{}\hss}
\par\needspace{700pt}
\Or{\AtKey{oP16}\color{Ochre}}{\hyperlink{eP16}{\color{Ochre}16}}{الفصل الخامس في استخراج ضلع واحد من المضلع الذي يكون أضلاعه في الدائرة ا ب ح يو يب مح،}
\Or{}{}{والمربع المستخرج في العمل الثامن والعشرين كان هذا:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{8.0}{11.24}{7.3}{0.7mm}}{>{\centering\arraybackslash}p{10.36mm}>{\centering\arraybackslash}p{11.81mm}>{\centering\arraybackslash}p{10.32mm}>{\centering\arraybackslash}p{11.81mm}>{\centering\arraybackslash}p{11.74mm}>{\centering\arraybackslash}p{10.77mm}>{\centering\arraybackslash}p{10.07mm}>{\centering\arraybackslash}p{11.80mm}>{\centering\arraybackslash}p{11.23mm}>{\centering\arraybackslash}p{10.10mm}>{\centering\arraybackslash}p{8.16mm}>{\centering\arraybackslash}p{9.70mm}>{\centering\arraybackslash}p{8.22mm}>{\centering\arraybackslash}p{9.70mm}}{\toprule \TabHead{\SA{عشرين}} & \TabHead{\SA{تاسعة عشر}} & \TabHead{\SA{ثامنة عشر}} & \TabHead{\SA{سابعة عشر}} & \TabHead{\SA{سادسة عشر}} & \TabHead{\SA{خامسة عشر}} & \TabHead{\SA{رابعة عشر}} & \TabHead{\SA{ثالثة عشر}} & \TabHead{\SA{ثانية عشر}} & \TabHead{\SA{حادية عشر}} & \TabHead{\SA{عاشرة}} & \TabHead{\SA{تاسعة}} & \TabHead{\SA{ثامنة}} & \TabHead{\SA{سابعة}}\\[2pt]\midrule
\SA{يد} &  & \SA{لو} &  & \SA{نط} &  & \SA{يد} &  & \SA{ا} &  & \SA{د} &  & \SA{و} & \\
\multicolumn{14}{@{}p{164.00mm}@{}}{\raggedleft\arraybackslash \rule{0pt}{12.9pt}\SA{لج لو يط كه}}\\[3pt]
\midrule
 &  &  & \SA{يز} & \SA{كا} & \SA{م} & \SA{كح} & \SA{مه} & \SA{نو} & \SA{ط} & \SA{لا} & \SA{مح} & \SA{لو} & \\
 &  &  &  &  &  &  &  &  &  &  &  & \SA{لو} & \\
 &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}} & \\
 &  &  &  &  &  &  &  &  &  & \SA{يو} & \SA{مح} &  & \\
 &  &  &  &  &  &  &  &  &  & \SA{يه} &  &  & \\
 &  &  &  &  &  &  &  & \SA{ا} & \SA{ح} & \SA{يب} &  &  & \\
 &  &  &  &  &  &  &  & \SA{نه} & \SA{ا} & \SA{ج} &  &  & \\
 &  &  &  &  &  & \SA{يو} & \SA{لا} & \SA{نب} & \SA{مط} & \SA{ب} &  &  & \\
 &  &  &  &  &  & \SA{يب} & \SA{يد} & \SA{ج} & \SA{يب} &  &  &  & \\
 &  &  &  & \SA{ا} & \SA{ل} & \SA{كو} & \SA{ند} & \SA{نه} & \SA{يا} &  &  &  & \\
 &  &  &  & \SA{ك} & \SA{ي} & \SA{مو} & \SA{يط} & \SA{ز} &  &  &  &  & \\
 &  & \SA{لو} & \SA{ط} & \SA{نط} & \SA{كط} & \SA{مط} & \SA{يو} & \SA{ز} &  &  &  &  & \\
 &  & \SA{كد} & \SA{ز} & \SA{كا} & \SA{م} & \SA{نو} & \SA{ب} &  &  &  &  &  & \\
\SA{يو} & \SA{نا} & \SA{مح} & \SA{نط} & \SA{لد} & \SA{نب} & \SA{مط} & \SA{ب} &  &  &  &  &  & \\
\SA{مد} & \SA{ح} & \SA{له} & \SA{ز} & \SA{مو} & \SA{مز} & \SA{و} &  &  &  &  &  &  & \\
\SA{نا} & \SA{لج} & \SA{كط} & \SA{كب} & \SA{كه} & \SA{م} & \SA{و} &  &  &  &  &  &  & \\
\SA{نج} & \SA{لد} & \SA{ه} & \SA{مه} & \SA{ك} & \SA{ز} &  &  &  &  &  &  &  & \\
\SA{لا} & \SA{نط} & \SA{كط} & \SA{مط} & \SA{يو} & \SA{ز} &  &  &  &  &  &  &  & \\
\SA{كب} & \SA{له} & \SA{له} & \SA{نه} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{ل} & \SA{مز} & \SA{لب} & \SA{ن} & \SA{ج} &  &  &  &  &  &  &  &  & \\
\SA{نب} & \SA{مز} & \SA{ب} & \SA{ه} &  &  &  &  &  &  &  &  &  & \\
\midrule
\SA{ل} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  &  &  &  &  &  &  & \\
\SA{نط} & \SA{كط} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  &  &  &  &  &  & \\
\SA{يب} & \SA{نط} & \SA{كط} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  &  &  &  &  & \\
\SA{يد} & \SA{يب} & \SA{نط} & \SA{كط} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  &  &  &  & \\
 &  & \SA{لو} & \SA{نح} & \SA{كط} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  &  &  & \\
 &  &  &  & \SA{نط} & \SA{كح} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  &  & \\
 &  &  &  &  &  & \SA{يد} & \SA{ب} & \SA{ح} & \SA{يب} &  &  &  & \\
 &  &  &  &  &  &  &  & \SA{ا} & \SA{ح} & \SA{يب} &  &  & \\
 &  &  &  &  &  &  &  &  &  & \SA{د} & \SA{يب} &  & \\
 &  &  &  &  &  &  &  &  &  &  &  & \SA{و} & \\
\midrule
 &  &  & \SA{ند} & \SA{ا} &  &  &  &  &  &  &  &  & \\
 &  & \SA{يو} & \SA{ا} & \SA{لو} & \SA{ج} &  &  &  &  &  &  &  & \\
 & \SA{يط} & \SA{\AN{0}} & \SA{كد} & \SA{ب} & \SA{يح} & \SA{ج} &  &  &  &  &  &  & \\
\SA{كو} & \SA{د} & \SA{لو} & \SA{\AN{0}} & \SA{يب} & \SA{ب} & \SA{كد} & \SA{ا} &  &  &  &  &  & \\
\SA{يط} & \SA{كد} & \SA{ح} & \SA{لج} & \SA{\AN{0}} & \SA{نو} & \SA{\AN{0}} & \SA{لو} & \SA{ج} &  &  &  &  & \\
\SA{كد} & \SA{له} & \SA{مب} & \SA{ز} & \SA{يد} & \SA{\AN{0}} & \SA{كد} & \SA{ب} & \SA{ند} & \SA{ه} &  &  &  & \\
\SA{كا} & \SA{كز} & \SA{لب} & \SA{يو} & \SA{ج} & \SA{لو} & \SA{\AN{0}} & \SA{نو} & \SA{ج} & \SA{كد} & \SA{ا} &  &  & \\
\SA{مح} & \SA{يط} & \SA{مو} & \SA{يج} & \SA{كد} & \SA{ح} & \SA{نط} & \SA{\AN{0}} & \SA{نو} & \SA{\AN{0}} & \SA{و} & \SA{\AN{0}} &  & \\
\SA{ح} & \SA{كد} & \SA{ح} & \SA{كد} & \SA{له} & \SA{مو} & \SA{يج} & \SA{يد} & \SA{\AN{0}} & \SA{د} & \SA{\AN{0}} & \SA{كد} & \SA{\AN{0}} & \\
\midrule
\SA{كو} & \SA{لد} & \SA{ي} & \SA{نه} & \SA{ط} & \SA{نا} & \SA{ه} & \SA{نا} & \SA{نز} & \SA{لد} & \SA{ز} & \SA{كد} &  & \\
\SA{كو} & \SA{لد} & \SA{ي} & \SA{نه} & \SA{ط} & \SA{نا} & \SA{ه} & \SA{نا} & \SA{نز} & \SA{لد} & \SA{ز} & \SA{كد} &  & \\
\SA{يو} & \SA{ج} & \SA{لو} & \SA{كا} & \SA{ا} & \SA{نح} & \SA{يو} & \SA{ج} & \SA{ا} & \SA{\AN{0}} & \SA{يو} & \SA{\AN{0}} & \SA{لو} & \SA{\AN{0}}\\
\SA{نب} & \SA{مز} & \SA{ب} & \SA{ه} &  &  &  &  &  &  &  &  &  & \\
\midrule
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يز} & \SA{كا} & \SA{م} & \SA{كح} & \SA{مه} & \SA{نو} & \SA{ط} & \SA{لا} & \SA{مح} & \SA{لو} & \SA{\AN{0}}\\
 & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{1}} & \SA{\AN{1}} &  &  &  & \\
\bottomrule}{}\hss}
\par\needspace{330pt}
\Or{\AtKey{oP17}\color{Ochre}}{\hyperlink{eP17}{\color{Ochre}17}}{الفصل السادس في استخراج محيط المضلع الذي في الدائرة والذي عليها المتشابهان اللذان يكون عدد أضلاع كل واحد منهما \AN{800335168} ]\AN{805306368}[.}
\par\needspace{279pt}
\Or{}{}{ضربنا الجذر الحاصل في الفصل الخامس الذي هو مقدار ضلع واحد في عدد أضلاع المضلع المذكور الذي مرفوعه كان ا ب ح يو يب مح:}
\TabRow{\hss \TabPiece{176.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{5.38mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.65mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.55mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.65mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.58mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.56mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.64mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.56mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.49mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.56mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.95mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.54mm}>{\raggedleft\arraybackslash}p{14.95mm}}{\toprule 
 & \SA{كه} & \SA{يط} & \SA{لو} & \SA{لج} & \SA{يد} & \SA{لو} & \SA{نط} & \SA{يد} & \SA{ا} & \SA{د} & \SA{و} &  & \SA{المضروب}\\
 & \SA{الرابعة عشر} & \SA{الثالثة عشر} & \SA{الثانية عشر} & \SA{الحادية عشر} & \SA{العاشرة} & \SA{التاسعة} & \SA{الثامنة} & \SA{السابعة} & \SA{السادسة} & \SA{الخامسة} & \SA{الرابعة} & \SA{المضروب فيه} & \\
\midrule
 & \SA{كه} & \SA{يط} & \SA{لو} & \SA{لج} & \SA{يد} & \SA{لو} & \SA{نط} & \SA{يد} & \SA{ا} & \SA{د} & \SA{و} & \SA{ا} & \SA{المرفوع خمس مرات}\\
\midrule
\SA{ن} & \SA{لح} & \SA{يب} & \SA{ز} & \SA{كط} & \SA{يب} & \SA{نط} & \SA{كط} & \SA{ب} & \SA{ح} & \SA{يب} &  & \SA{ب} & \SA{المرفوع أربع مرات}\\
\midrule
\SA{ج} & \SA{مح} & \SA{د} & \SA{نب} & \SA{ا} & \SA{نب} & \SA{ز} & \SA{ح} & \SA{\AN{0}} & \SA{مح} & \SA{\AN{0}} &  & \SA{ح} & \SA{المرفوع ثلث مرات}\\
\SA{لب} & \SA{ب} & \SA{كد} & \SA{د} & \SA{مح} & \SA{د} & \SA{نب} & \SA{ا} & \SA{لب} & \SA{\AN{0}} &  &  &  & \\
\midrule
\SA{لو} & \SA{ط} & \SA{مد} & \SA{ج} & \SA{مد} & \SA{يه} & \SA{يو} & \SA{\AN{0}} & \SA{لو} & \SA{ا} &  &  & \SA{يو} & \SA{المرفوع مرتين}\\
\SA{ه} & \SA{مح} & \SA{ح} & \SA{لو} & \SA{ط} & \SA{مد} & \SA{ج} & \SA{د} & \SA{ا} &  &  &  &  & \\
\midrule
\SA{ز} & \SA{مح} & \SA{ب} & \SA{مح} & \SA{يا} & \SA{يب} & \SA{\AN{0}} & \SA{يب} & \SA{ا} &  &  &  & \SA{يب} & \SA{المرفوع مرة}\\
\SA{لو} & \SA{و} & \SA{يب} & \SA{ز} & \SA{مح} & \SA{ب} & \SA{مح} & \SA{\AN{0}} &  &  &  &  &  & \\
\midrule
\SA{يب} & \SA{يا} & \SA{يب} & \SA{مز} & \SA{مح} & \SA{\AN{0}} & \SA{مح} & \SA{د} &  &  &  &  & \SA{مح} & \SA{العدد}\\
\SA{كو} & \SA{مح} & \SA{كح} & \SA{يب} & \SA{يا} & \SA{يب} & \SA{ج} &  &  &  &  &  &  & \\
\midrule
 & \SA{مو} & \SA{مط} & \SA{يد} & \SA{مو} & \SA{نا} & \SA{لد} & \SA{ا} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{و} &  & \SA{حاصل الضرب}\\
 & \SA{التواسع} & \SA{الثوامن} & \SA{السوابع} & \SA{السوادس} & \SA{الخوامس} & \SA{الروابع} & \SA{الثوالث} & \SA{الثواني} & \SA{الدقائق} & \SA{الأجزاء} & \SA{المرفوع مرة} &  & \\
\bottomrule}{}\hss}
\Or{}{}{وهو محيط المضلع الذي في الدائرة بالأجزاء التي يكون بها القطر مائة وعشرين، وهو أصغر من محيط الدائرة.}
\par\needspace{157pt}
\Or{}{}{وعلى ما بينا في الفصل الثاني يكون نسبة هذا المحيط إلى فضل مجموع أضلاع المضلع الذي عليها ويشابه له على هذا المحيط كنسبة نصف الجذر الحاصل في العمل الثامن والعشرين الذي يكون هذا:}
\TabRow{\hss \TabPiece{176.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{7.77mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.87mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.82mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.11mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.87mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.45mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.61mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.73mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.87mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.77mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.87mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.82mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.11mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.87mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.45mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.68mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.37mm}}{\toprule \TabHead{\SA{الثامنة عشر}} & \TabHead{\SA{السابعة عشر}} & \TabHead{\SA{السادسة عشر}} & \TabHead{\SA{الخامسة عشر}} & \TabHead{\SA{الرابعة عشر}} & \TabHead{\SA{الثالثة عشر}} & \TabHead{\SA{الثانية عشر}} & \TabHead{\SA{الحادية عشر}} & \TabHead{\SA{العاشرة}} & \TabHead{\SA{التاسعة}} & \TabHead{\SA{الثامنة}} & \TabHead{\SA{السابعة}} & \TabHead{\SA{السادسة}} & \TabHead{\SA{الخامسة}} & \TabHead{\SA{الرابعة}} & \TabHead{\SA{الثالثة}} & \TabHead{\SA{الثانية}} & \TabHead{\SA{الدقيقة}} & \TabHead{\SA{الأجزاء}}\\[2pt]\midrule
\SA{ك} & \SA{نز} & \SA{ند} & \SA{يح} & \SA{كد} & \SA{يه} & \SA{و} & \SA{نو} & \SA{كج} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط} & \SA{نط}\\
\midrule
\multicolumn{19}{@{}p{176.00mm}@{}}{\raggedleft\arraybackslash \rule{0pt}{11.7pt}\SA{إلى فضل نصف القطر عليه الذي هو هذا}}\\[3pt]
\SA{م} & \SA{ب} & \SA{ه} & \SA{ما} & \SA{له} & \SA{مد} & \SA{نج} & \SA{ج} & \SA{لو} & \SA{د} &  &  &  &  &  &  &  &  & \\
\bottomrule}{}\hss}
\Or{\AtKey{oP18}}{\hyperlink{eP18}{\color{Ochre}18}}{فهذه أربعة أعداد متناسبة الثاني منها مجهول، وأول مراتب العدد الأول المرفوع مرة وأول الرابع التاسعة، فيكون حاصل ضربهما ثوامنا وخارج قسمته على الثالث تواسعا، ولا نحتاج إلى ما بعدها فلذلك تركنا أكثر الأرقام؛ ونقول إن نسبة و يز إلى المجهول كنسبة ستين إلى د لو عاشرة، فضربنا الأول في الرابع منحطا حصلت تسع وعشرون تاسعة. فإذا زدنا على محيط ذلك المضلع يحصل محيط المضلع الذي على الدائرة هكذا:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.27mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.52mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.27mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.19mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.26mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.34mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.19mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.10mm}}{\toprule \TabHead{\SA{تواسع}} & \TabHead{\SA{ثوامن}} & \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{أجزاء}} & \TabHead{\SA{المرفوع مرة}}\\[2pt]\midrule
\SA{يه} & \SA{ن} & \SA{يد} & \SA{مو} & \SA{نا} & \SA{لد} & \SA{ا} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{و}\\
\bottomrule}{}\hss}
\Or{}{}{وهو زائد على محيط الدائرة، ومقدار الزيادة والنقصان معا تسع وعشرون تاسعة على أن القطر مائة وعشرون، فبالأجزاء التي بها المحيط ثلثمائة وستون يكون أقل من تسع وعشرين تاسعة البتة.}
\Or{}{}{وقد بينا في الفصل الثالث أن مقدار ثامنة واحدة من محيط دائرة يكون قطرها ستمائة ألف مثل لقطر الأرض يكون أقل من أربعة أخماس عرض شعرة من عرف البرذون الذي هو سدس عرض شعيرة معتدلة، فيكون أقل من تسع وعشرين تاسعة منه أقل من خمسي عرض شعرة؛ فلا يعتد التفاوت بين المحيطين المذكورين اللذين يكون أحدهما أقل من محيط الحقيقي للدائرة والآخر أكثر منه بخمسي عرض شعرة.}
\Or{}{}{فإذا زدنا نصف التفاوت بين المضلعين على الأقل ونقصناه من الأكثر، بل نجبر منه ما في المرتبة التاسعة للأقل أعني يد تاسعة ونحذف ما فيها من الأكثر أعني يه تاسعة، ليحصل هذا:}
\TabRow{\TabPiece{164.00mm}{\SA{مقدار المحيط على أن القطر مائة وعشرون}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.78mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.53mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.45mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.49mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.52mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.86mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.60mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.28mm}>{\raggedright\arraybackslash\hangindent=2mm}p{21.37mm}}{\toprule \TabHead{\SA{ثوامن}} & \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{الأجزاء}} & \TabHead{\SA{المرفوع مرة}}\\[2pt]\midrule
\SA{ن} & \SA{يد} & \SA{مو} & \SA{نا} & \SA{لد} & \SA{ا} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{و}\\
\bottomrule}{}\hss}
\Or{\AtKey{oP19}}{\hyperlink{eP19}{\color{Ochre}19}}{فلا يعتد التفاوت بين هذه وبين ما هو الحق بخمس عرض شعرة من عرف البرذون الذي هو سدس عرض شعيرة معتدلة، وذلك ما أردنا أن نبين.}
\Or{}{}{وأوردتها في مصراع لينتظم بيت:}
\Or{}{}{وَ يَوْ نَطْ كَحْ أَ لَدْ نَا مُو فَيَدْنُ ... مُحِيطٌ حَيْثُ نِصْفُ الْقُطْرِ سِينُ.}
\Or{}{}{ثم إذا فرضنا نصف القطر واحدا يكون المحيط منحطا ذلك العدد بعينه، أعني يكون المرفوع منه أجزاء والأجزاء دقائق وهكذا حتى يكون الثوامن تواسعا، ولا يعتد التفاوت عن الحقيقي حينئذ بتاسعة واحدة بل يكون أقل من ربع تاسعة. وإنما فرضنا في الأعمال السابقة نصف القطر ستين لئلا تختلف الأوتار على ما هو مشهور ومستعمل في الزيجات، فلو فرضناه واحدا لما اختلفت صور الأرقام بل اختلفت مراتبها.}
\Or{}{}{وقد وضعنا مضروبه في كل واحد من الرقوم الستينية في الجدول ليسهل منه استخراج المحيط من القطر وبالعكس، والجدول هذا.}
\par\needspace{700pt}
\Or{\AtKey{oP20}}{\hyperlink{eP20}{\color{Ochre}20}}{جدول تضاعيف نسبة المحيط إلى نصف القطر على أنه واحد.}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{6.7}{9.8}{6.2}{0.5mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{13.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.27mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.45mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.85mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.32mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.84mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.66mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.39mm}>{\raggedright\arraybackslash\hangindent=2mm}p{16.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.30mm}}{\toprule \TabHead{\SA{تواسع}} & \TabHead{\SA{ثوامن}} & \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{أجزاء}} & \TabHead{\SA{مرفوع مرة}} & \TabHead{\SA{العدد}}\\[2pt]\midrule
\SA{ن} & \SA{يد} & \SA{مو} & \SA{نا} & \SA{لد} & \SA{ا} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{و} &  & \SA{ا}\\
\SA{م} & \SA{كط} & \SA{لب} & \SA{مج} & \SA{ط} & \SA{ج} & \SA{نو} & \SA{نح} & \SA{لج} & \SA{يب} &  & \SA{ب}\\
\SA{ل} & \SA{مد} & \SA{يح} & \SA{له} & \SA{مد} & \SA{د} & \SA{كد} & \SA{نح} & \SA{ن} & \SA{يح} &  & \SA{ج}\\
\SA{ك} & \SA{نط} & \SA{د} & \SA{كز} & \SA{يط} & \SA{و} & \SA{نب} & \SA{نز} & \SA{ز} & \SA{كه} &  & \SA{د}\\
\SA{ي} & \SA{يد} & \SA{نا} & \SA{يح} & \SA{ند} & \SA{ز} & \SA{ك} & \SA{نز} & \SA{كد} & \SA{لا} &  & \SA{ه}\\
\SA{\AN{0}} & \SA{كط} & \SA{لز} & \SA{ي} & \SA{كط} & \SA{ط} & \SA{مح} & \SA{نو} & \SA{ما} & \SA{لز} &  & \SA{و}\\
\SA{ن} & \SA{مج} & \SA{كج} & \SA{ب} & \SA{د} & \SA{يا} & \SA{يو} & \SA{نو} & \SA{نح} & \SA{مج} &  & \SA{ز}\\
\SA{م} & \SA{نح} & \SA{ط} & \SA{ند} & \SA{لح} & \SA{يب} & \SA{مد} & \SA{نه} & \SA{يه} & \SA{ن} &  & \SA{ح}\\
\SA{ل} & \SA{يج} & \SA{نو} & \SA{مه} & \SA{يج} & \SA{يد} & \SA{يب} & \SA{نه} & \SA{لب} & \SA{نو} & \SA{\AN{0}} & \SA{ط}\\
\SA{ك} & \SA{كح} & \SA{مب} & \SA{لز} & \SA{مح} & \SA{يه} & \SA{م} & \SA{ند} & \SA{مط} & \SA{ب} & \SA{ا} & \SA{ي}\\
\midrule
\SA{ي} & \SA{مج} & \SA{كح} & \SA{كط} & \SA{كج} & \SA{يز} & \SA{ح} & \SA{ند} & \SA{و} & \SA{ط} & \SA{ا} & \SA{يا}\\
\SA{\AN{0}} & \SA{نح} & \SA{يد} & \SA{كا} & \SA{نح} & \SA{يح} & \SA{لو} & \SA{نج} & \SA{كج} & \SA{يه} & \SA{ا} & \SA{يب}\\
\SA{ن} & \SA{يب} & \SA{ا} & \SA{يج} & \SA{لج} & \SA{ك} & \SA{د} & \SA{نج} & \SA{م} & \SA{كا} & \SA{ا} & \SA{يج}\\
\SA{م} & \SA{كز} & \SA{مز} & \SA{د} & \SA{ح} & \SA{كب} & \SA{لب} & \SA{نب} & \SA{نز} & \SA{كز} & \SA{ا} & \SA{يد}\\
\SA{ل} & \SA{مب} & \SA{لج} & \SA{نو} & \SA{مب} & \SA{كج} & \SA{\AN{0}} & \SA{نب} & \SA{يد} & \SA{لد} & \SA{ا} & \SA{يه}\\
\SA{ك} & \SA{نز} & \SA{يط} & \SA{مح} & \SA{يز} & \SA{كه} & \SA{كح} & \SA{نا} & \SA{لا} & \SA{م} & \SA{ا} & \SA{يو}\\
\SA{ي} & \SA{يب} & \SA{و} & \SA{م} & \SA{نب} & \SA{كو} & \SA{نو} & \SA{ن} & \SA{مح} & \SA{مو} & \SA{ا} & \SA{يز}\\
\SA{\AN{0}} & \SA{كز} & \SA{نب} & \SA{لا} & \SA{كز} & \SA{كح} & \SA{كد} & \SA{ن} & \SA{ه} & \SA{نج} & \SA{ا} & \SA{يح}\\
\SA{ن} & \SA{ما} & \SA{لح} & \SA{كج} & \SA{ب} & \SA{ل} & \SA{نب} & \SA{مط} & \SA{كب} & \SA{نط} & \SA{ا} & \SA{يط}\\
\SA{م} & \SA{نو} & \SA{كد} & \SA{يه} & \SA{لز} & \SA{لا} & \SA{ك} & \SA{مط} & \SA{لط} & \SA{ه} & \SA{ب} & \SA{ك}\\
\midrule
\SA{ل} & \SA{يا} & \SA{يا} & \SA{ز} & \SA{يب} & \SA{لج} & \SA{مح} & \SA{مح} & \SA{نو} & \SA{يا} & \SA{ب} & \SA{كا}\\
\SA{ك} & \SA{كو} & \SA{نز} & \SA{نح} & \SA{مو} & \SA{لد} & \SA{يو} & \SA{مح} & \SA{يج} & \SA{يح} & \SA{ب} & \SA{كب}\\
\SA{ي} & \SA{ما} & \SA{مج} & \SA{ن} & \SA{كا} & \SA{لو} & \SA{مد} & \SA{مز} & \SA{ل} & \SA{كد} & \SA{ب} & \SA{كج}\\
\SA{\AN{0}} & \SA{نو} & \SA{كط} & \SA{مب} & \SA{نو} & \SA{لز} & \SA{يب} & \SA{مز} & \SA{مز} & \SA{ل} & \SA{ب} & \SA{كد}\\
\SA{ن} & \SA{ي} & \SA{يو} & \SA{لد} & \SA{لا} & \SA{لط} & \SA{م} & \SA{مو} & \SA{د} & \SA{لز} & \SA{ب} & \SA{كه}\\
\SA{م} & \SA{كه} & \SA{ب} & \SA{كو} & \SA{و} & \SA{ما} & \SA{ح} & \SA{مو} & \SA{كا} & \SA{مج} & \SA{ب} & \SA{كو}\\
\SA{ل} & \SA{م} & \SA{مح} & \SA{يز} & \SA{ما} & \SA{مب} & \SA{لو} & \SA{مه} & \SA{لح} & \SA{مط} & \SA{ب} & \SA{كز}\\
\SA{ك} & \SA{نه} & \SA{لد} & \SA{ط} & \SA{يو} & \SA{مد} & \SA{د} & \SA{مه} & \SA{نه} & \SA{نه} & \SA{ب} & \SA{كح}\\
\SA{ي} & \SA{ي} & \SA{كا} & \SA{ا} & \SA{نا} & \SA{مه} & \SA{لب} & \SA{مد} & \SA{يب} & \SA{ب} & \SA{ج} & \SA{كط}\\
\SA{\AN{0}} & \SA{كه} & \SA{ز} & \SA{نج} & \SA{كه} & \SA{مز} & \SA{\AN{0}} & \SA{مد} & \SA{كط} & \SA{ح} & \SA{ج} & \SA{ل}\\
\midrule
\SA{ن} & \SA{لط} & \SA{نج} & \SA{مد} & \SA{\AN{0}} & \SA{مط} & \SA{كح} & \SA{مج} & \SA{مو} & \SA{يد} & \SA{ج} & \SA{لا}\\
\SA{م} & \SA{ند} & \SA{لط} & \SA{لو} & \SA{له} & \SA{ن} & \SA{نو} & \SA{مب} & \SA{ج} & \SA{كا} & \SA{ج} & \SA{لب}\\
\SA{ل} & \SA{ط} & \SA{كو} & \SA{كح} & \SA{ي} & \SA{نب} & \SA{كد} & \SA{مب} & \SA{ك} & \SA{كز} & \SA{ج} & \SA{لج}\\
\SA{ك} & \SA{كد} & \SA{يب} & \SA{ك} & \SA{مه} & \SA{نج} & \SA{نب} & \SA{ما} & \SA{لز} & \SA{لج} & \SA{ج} & \SA{لد}\\
\SA{ي} & \SA{لط} & \SA{نح} & \SA{يا} & \SA{ك} & \SA{نه} & \SA{ك} & \SA{ما} & \SA{ند} & \SA{لط} & \SA{ج} & \SA{له}\\
\SA{\AN{0}} & \SA{ند} & \SA{مد} & \SA{ج} & \SA{نه} & \SA{نو} & \SA{مح} & \SA{م} & \SA{يا} & \SA{مو} & \SA{ج} & \SA{لو}\\
\SA{ن} & \SA{ح} & \SA{لا} & \SA{نه} & \SA{كط} & \SA{نح} & \SA{يو} & \SA{م} & \SA{كح} & \SA{نب} & \SA{ج} & \SA{لز}\\
\SA{م} & \SA{كج} & \SA{يز} & \SA{مز} & \SA{د} & \SA{\AN{0}} & \SA{مه} & \SA{لط} & \SA{مه} & \SA{نح} & \SA{ج} & \SA{لح}\\
\SA{ل} & \SA{لح} & \SA{ج} & \SA{لط} & \SA{لط} & \SA{ا} & \SA{يج} & \SA{لط} & \SA{ب} & \SA{ه} & \SA{د} & \SA{لط}\\
\SA{ك} & \SA{نج} & \SA{مط} & \SA{ل} & \SA{يد} & \SA{ج} & \SA{ما} & \SA{لح} & \SA{يط} & \SA{يا} & \SA{د} & \SA{م}\\
\midrule
\SA{ي} & \SA{ح} & \SA{لو} & \SA{كب} & \SA{مط} & \SA{د} & \SA{ط} & \SA{لح} & \SA{لو} & \SA{يز} & \SA{د} & \SA{ما}\\
\SA{\AN{0}} & \SA{كج} & \SA{كب} & \SA{يد} & \SA{كد} & \SA{و} & \SA{لز} & \SA{لز} & \SA{نج} & \SA{كج} & \SA{د} & \SA{مب}\\
\SA{ن} & \SA{لز} & \SA{ح} & \SA{و} & \SA{نط} & \SA{ز} & \SA{ه} & \SA{لز} & \SA{ي} & \SA{ل} & \SA{د} & \SA{مج}\\
\SA{م} & \SA{نب} & \SA{ند} & \SA{نز} & \SA{لج} & \SA{ط} & \SA{لج} & \SA{لو} & \SA{كز} & \SA{لو} & \SA{د} & \SA{مد}\\
\SA{ل} & \SA{ز} & \SA{ما} & \SA{مط} & \SA{ح} & \SA{يا} & \SA{ا} & \SA{لو} & \SA{مد} & \SA{مب} & \SA{د} & \SA{مه}\\
\SA{ك} & \SA{كب} & \SA{كز} & \SA{ما} & \SA{مج} & \SA{يب} & \SA{كط} & \SA{له} & \SA{ا} & \SA{مط} & \SA{د} & \SA{مو}\\
\SA{ي} & \SA{لز} & \SA{يج} & \SA{لج} & \SA{يح} & \SA{يد} & \SA{نز} & \SA{لد} & \SA{يح} & \SA{نه} & \SA{د} & \SA{مز}\\
\SA{\AN{0}} & \SA{نب} & \SA{نط} & \SA{كد} & \SA{نج} & \SA{يه} & \SA{كه} & \SA{لد} & \SA{له} & \SA{ا} & \SA{ه} & \SA{مح}\\
\SA{ن} & \SA{و} & \SA{مو} & \SA{يو} & \SA{كح} & \SA{يز} & \SA{نج} & \SA{لج} & \SA{نب} & \SA{ز} & \SA{ه} & \SA{مط}\\
\SA{م} & \SA{كا} & \SA{لب} & \SA{ح} & \SA{ج} & \SA{يط} & \SA{كا} & \SA{لج} & \SA{ط} & \SA{يد} & \SA{ه} & \SA{ن}\\
\midrule
\SA{ل} & \SA{لو} & \SA{يح} & \SA{\AN{0}} & \SA{لح} & \SA{ك} & \SA{مط} & \SA{لب} & \SA{كو} & \SA{ك} & \SA{ه} & \SA{نا}\\
\SA{ك} & \SA{نا} & \SA{د} & \SA{نب} & \SA{يب} & \SA{كب} & \SA{يز} & \SA{لب} & \SA{مج} & \SA{كو} & \SA{ه} & \SA{نب}\\
\SA{ي} & \SA{و} & \SA{نا} & \SA{مج} & \SA{مز} & \SA{كج} & \SA{مه} & \SA{لا} & \SA{\AN{0}} & \SA{لج} & \SA{ه} & \SA{نج}\\
\SA{\AN{0}} & \SA{كا} & \SA{لز} & \SA{له} & \SA{كب} & \SA{كه} & \SA{يج} & \SA{لا} & \SA{يز} & \SA{لط} & \SA{ه} & \SA{ند}\\
\SA{ن} & \SA{له} & \SA{كج} & \SA{كز} & \SA{نز} & \SA{كو} & \SA{ما} & \SA{ل} & \SA{لد} & \SA{مه} & \SA{ه} & \SA{نه}\\
\SA{م} & \SA{ن} & \SA{ط} & \SA{يط} & \SA{لب} & \SA{كح} & \SA{ط} & \SA{ل} & \SA{نا} & \SA{نا} & \SA{ه} & \SA{نو}\\
\SA{ل} & \SA{ه} & \SA{نو} & \SA{ي} & \SA{ز} & \SA{ل} & \SA{لز} & \SA{كط} & \SA{ح} & \SA{نح} & \SA{ه} & \SA{نز}\\
\SA{ك} & \SA{ك} & \SA{مب} & \SA{ب} & \SA{مب} & \SA{لا} & \SA{ه} & \SA{كط} & \SA{كه} & \SA{د} & \SA{و} & \SA{نح}\\
\SA{ي} & \SA{له} & \SA{كح} & \SA{ند} & \SA{يو} & \SA{لج} & \SA{لج} & \SA{كح} & \SA{مب} & \SA{ي} & \SA{و} & \SA{نط}\\
\SA{\AN{0}} & \SA{ن} & \SA{يد} & \SA{مو} & \SA{نا} & \SA{لد} & \SA{ا} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{و} & \SA{س}\\
\bottomrule}{}\hss}
\par\needspace{112pt}
\Or{\AtKey{oP21}\color{Ochre}}{\hyperlink{eP21}{\color{Ochre}21}}{الفصل السابع فيما يعتد عن إهمال الكسور الزائدة أو الباقية في آخر مراتب الأعمال السابقة.}
\Or{}{}{اعلم أن في آخر مراتب تلك الأعمال لا يبلغ التفاوت بواحدة تامة من تلك المرتبة، ولا يعتد إلى آخر مراتب العمل الأخير أيضا؛}
\Or{}{}{لأن آخر مراتب العمل الأول كان سبعة وخمسين، وهو ناقص بعشرين من المرتبة التي يليه أعني من المرتبة التاسعة عشرة، لأن باقي الحساب كان ج يو كز فإذا قسمناه على ما بين المربعين الذي كان ج كز ن مه يخرج نو م وأخذناه نز جبرا للكسر. فيكون مربع العمل الثاني ناقصا بمثله أعني بعشرين لكن من المرتبة الثامنة عشرة؛ فإذا نقصناه عن باقي العمل الثاني الذي هو ب نو ه بقي ب نه مه، وقسمناه على ما بين المربعين الذي كان ج نا مط فخرج مه كح، وقد قسمنا هناك ب نو ه على ما بين المربعين وخرج مو، وهو ناقص باثنتين وثلثين من المرتبة التاسعة عشرة.}
\Or{}{}{وعلى هذا القياس علم أن آخر مراتب العمل الثالث ناقص بست من المرتبة التي يليه، وللرابع زائد بخمسة عشر، وللخامس ناقص بثمانية وعشرين، وللسادس ناقص بخمسة عشر، وللسابع زائد باثنتين وعشرين، وللثامن ناقص بستة، وللتاسع ناقص بأربعة وعشرين، وللعاشر زائد بثمانية عشر، وللحادي عشر ناقص بأربعة، وللثاني عشر زائد باثنتي عشرة، وللثالث عشر ناقص بخمسة، وللرابع عشر ناقص بستة عشر، وللخامس عشر ناقص بسبعة عشر، وللسادس عشر زائد بتسعة ]كج[، وللسابع عشر زائد بستة عشر ]ك[، وللثامن عشر زائد بثمانية، وللتاسع عشر ناقص بثلثة، وللعشرين ناقص بسبعة عشر، وللحادي والعشرين ناقص بأربعة عشر، وللثاني والعشرين زائد بسبعة وعشرين، وللثالث والعشرين بثلثة، وللرابع والعشرين بواحدة، وللخامس والعشرين بثمانية عشر، وللسادس والعشرين بخمسة عشر، وللسابع والعشرين بعشرة، وللثامن والعشرين بستة وعشرين، كلها من المرتبة التاسعة عشرة للجذر والثامنة عشر للمربع العمل الذي يليه، وهذه السبعة زائدا بتلك المقادير.}
\Or{}{}{فيكون مربع عمل الثامن والعشرين زائدا بعشرة لكن من المرتبة الثامنة عشرة، فيكون آخر مراتب فضل مربع القطر عليه أعني رقم يز وهو من المرتبة السابعة عشرة ناقصا بعشرة من المرتبة الثامنة عشرة، فيكون آخر مراتب جذره الذي أخذناه خمسة وعشرين ناقصا باثنين وخمسين من المرتبة الخامسة عشرة، وآخر مراتب حاصل الضرب أعني المحيط الذي أخذناه ستة وأربعين في المرتبة التاسعة ناقصا بأربعة وخمسين من المرتبة العاشرة.}
\Or{}{}{والأولى أن نأخذ آخر مراتب الضلع أربعة وعشرين وآخر مراتب المحيط في الدائرة خمسة وأربعين، وحينئذ يكون الجبر خمس عشرة تاسعة والحذف أربع عشرة.}
\Or{}{}{وقد أطنبت الكلام فيه ليعلم أن إهمال الكسور الزائدة أو الباقية في آخر مراتب هذه الأعمال لا يعتد إلى تاسعة واحدة تامة في مقدار المحيط؛ وقد وضعنا هذه المقادير في الجدول أيضا ليقل وقوع غلط الناقلين، والجدول هذا.}
\par\needspace{524pt}
\Or{\AtKey{oP22}}{\hyperlink{eP22}{\color{Ochre}22}}{جدول ما يهمل في آخر مراتب الأعمال:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedleft\arraybackslash}p{20.14mm}>{\raggedright\arraybackslash\hangindent=2mm}p{28.12mm}>{\raggedleft\arraybackslash}p{31.30mm}>{\raggedleft\arraybackslash}p{22.86mm}}{\toprule  & \TabHead{\SA{مقدار الكسر}} & \TabHead{\SA{اسم المرتبة}} & \TabHead{\SA{العمل}}\\[2pt]\midrule
\SA{ناقص} & \SA{ك} & \SA{تاسعة عشرة} & \SA{ا}\\
\SA{ناقص} & \SA{لب} & \SA{تاسعة عشرة} & \SA{ب}\\
\SA{ناقص} & \SA{و} & \SA{تاسعة عشرة} & \SA{ج}\\
\SA{زائد} & \SA{يه} & \SA{تاسعة عشرة} & \SA{د}\\
\SA{ناقص} & \SA{كح} & \SA{تاسعة عشرة} & \SA{ه}\\
\SA{ناقص} & \SA{يه} & \SA{تاسعة عشرة} & \SA{و}\\
\SA{زائد} & \SA{كب} & \SA{تاسعة عشرة} & \SA{ز}\\
\SA{ناقص} & \SA{و} & \SA{تاسعة عشرة} & \SA{ح}\\
\SA{ناقص} & \SA{كد} & \SA{تاسعة عشرة} & \SA{ط}\\
\SA{زائد} & \SA{يح} & \SA{تاسعة عشرة} & \SA{ي}\\
\SA{ناقص} & \SA{د} & \SA{تاسعة عشرة} & \SA{يا}\\
\SA{زائد} & \SA{يب} & \SA{تاسعة عشرة} & \SA{يب}\\
\SA{ناقص} & \SA{ه} & \SA{تاسعة عشرة} & \SA{يج}\\
\SA{ناقص} & \SA{يو} & \SA{تاسعة عشرة} & \SA{يد}\\
\SA{ناقص} & \SA{يز} & \SA{تاسعة عشرة} & \SA{يه}\\
\SA{زائد} & \SA{ط ]كج[} & \SA{تاسعة عشرة} & \SA{يو}\\
\SA{زائد} & \SA{يو ]ك[} & \SA{تاسعة عشرة} & \SA{يز}\\
\SA{زائد} & \SA{ح} & \SA{تاسعة عشرة} & \SA{يح}\\
\SA{ناقص} & \SA{ج} & \SA{تاسعة عشرة} & \SA{يط}\\
\SA{ناقص} & \SA{يز} & \SA{تاسعة عشرة} & \SA{ك}\\
\SA{ناقص} & \SA{يد} & \SA{تاسعة عشرة} & \SA{كا}\\
\SA{زائد} & \SA{كز} & \SA{تاسعة عشرة} & \SA{كب}\\
\SA{زائد} & \SA{ج} & \SA{تاسعة عشرة} & \SA{كج}\\
\SA{زائد} & \SA{ا} & \SA{تاسعة عشرة} & \SA{كد}\\
\SA{زائد} & \SA{يح} & \SA{تاسعة عشرة} & \SA{كه}\\
\SA{زائد} & \SA{يه} & \SA{تاسعة عشرة} & \SA{كو}\\
\SA{زائد} & \SA{ي} & \SA{تاسعة عشرة} & \SA{كز}\\
\SA{زائد} & \SA{كو} & \SA{تاسعة عشرة} & \SA{كح}\\
\SA{ناقص} & \SA{ي} & \SA{ثامنة عشرة} & \SA{مربع الضلع}\\
\SA{ناقص} & \SA{نب} & \SA{خامسة عشرة} & \SA{الضلع}\\
\SA{ناقص} & \SA{ند} & \SA{عاشرة} & \SA{المحيط}\\
\bottomrule}{}\hss}
\par\needspace{92pt}
\Or{\AtKey{oP23}\color{Ochre}}{\hyperlink{eP23}{\color{Ochre}23}}{الفصل الثامن في تحويل مقدار المحيط إلى الرقوم الهندية على أن نصف القطر واحد.}
\Or{}{}{ولما كان المحيط ستة أمثال نصف القطر وكسر بلغناه إلى التاسعة، فأخذنا ذلك الكسر من مخرج هو عشرة آلاف مكررة خمس مرات لأن جزءا واحدا منه لا يزيد على تاسعة واحدة بنصف عاشرة ولسهولة العمل به أيضا، ووضعنا مضروبه في كل واحدة من الرقوم التسعة في الجدول ليسهل العمل به، والجدول هذا:}
\TabRow{\TabPiece{164.00mm}{\SA{جدول تضاعيف نسبة المحيط والقطر ]نصف القطر[}}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.62mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.21mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.18mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.21mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.63mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.18mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.62mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.18mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.10mm}}{\toprule \TabHead{\SA{عشرات}} & \TabHead{\SA{آحاد}} & \TabHead{\SA{\AN{1}}} & \TabHead{\SA{\AN{2}}} & \TabHead{\SA{\AN{3}}} & \TabHead{\SA{\AN{4}}} & \TabHead{\SA{\AN{5}}} & \TabHead{\SA{\AN{6}}} & \TabHead{\SA{\AN{7}}} & \TabHead{\SA{\AN{8}}} & \TabHead{\SA{\AN{9}}} & \TabHead{\SA{\AN{10}}} & \TabHead{\SA{\AN{11}}} & \TabHead{\SA{\AN{12}}} & \TabHead{\SA{\AN{13}}} & \TabHead{\SA{\AN{14}}} & \TabHead{\SA{\AN{15}}} & \TabHead{\SA{\AN{16}}} & \TabHead{\SA{الأعداد}}\\[2pt]\midrule
\SA{صفر} & \SA{ست} & \SA{اثنان} & \SA{ثمان} & \SA{ثلث} & \SA{واحد} & \SA{ثمان} & \SA{خمس} & \SA{ثلث} & \SA{صفر} & \SA{سبع} & \SA{واحد} & \SA{سبع} & \SA{تسع} & \SA{خمس} & \SA{ثمان} & \SA{ست} & \SA{خمس} & \\
\midrule
\SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{1}}\\
\SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{2}}\\
\SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{9}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{5}} & \SA{\AN{3}}\\
\SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{0}} & \SA{\AN{4}}\\
\SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{9}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{5}}\\
\SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{9}} & \SA{\AN{9}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{9}} & \SA{\AN{0}} & \SA{\AN{6}}\\
\SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{9}} & \SA{\AN{8}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{9}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{0}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{7}}\\
\SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{8}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{0}} & \SA{\AN{8}}\\
\SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{8}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{1}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{7}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{\AN{9}}\\
\SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{10}}\\
\bottomrule}{}\hss}
\Or{\AtKey{oP24}}{\hyperlink{eP24}{\color{Ochre}24}}{واعلم أن الاثنين اللذين في آخر مراتب الكسور هما بمنزلة الدقائق للستة الصحاح على أن عشر دقائق يكون واحدا صحيحا، وإن شئنا نسمي هذه المرتبة بالأعشار، والثمانية التي عن يمينها بمنزلة الثواني ونسميها بثاني الأعشار، والثلثة بعدها عن يمينها بمنزلة الثوالث ونسميها بثالث الأعشار، وعلى هذا بقياس حساب النجوم، ولهذا أخذناها من مخرج مفرد وهو واحد. وهذا الطريق في الحساب الهندي مما استنبطناه، وكذا وضعه في الجدول.}
\Or{}{}{وقد أوردنا هذه الأرقام أيضا أخذا من اليسار إلى اليمين في مصراع لينتظم بيت:}
\Or{}{}{وَبَحْجًا حَهَجْ صَزْ أَزٌ طَهْ حَوَهْ ... مُحِيطٌ لِقُطْرٍ هُوَ اثْنَانِ مِنْهُ}
\Or{}{}{وبالفارسية:}
\Or{}{}{شَشْ و دُو هَشْت و سِه يَكْ هَشْت و پَنْج و سِه صِفْرِى ... بِهَفْت و يَكْ زِ اُو نُهْ پَنْج و هَشْت و شَشْ پَنْج اسْت}
\par\needspace{92pt}
\Or{\AtKey{oP25}\color{Ochre}}{\hyperlink{eP25}{\color{Ochre}25}}{الفصل التاسع في كيفية العمل بالجدولين.}
\Or{}{}{فإن كان مقدار نصف القطر معلوما إما بالذراع أو الفرسخ أو غيرهما من المساحات، فنضعه بأرقام الجمل أو الهندي أيهما شئنا، ونضربه في نسبة المحيط بأن ندخل في الجدول ونأخذ ما بإزاء أعلى المراتب منه، فما وجد نكتبه على موضع، ثم ندخل بالمرتبة التي تليه فيه ونكتب ما وجد تحته منحطا بمرتبة، ثم بما يليه ونكتب ما وجد تحته منحطا بمرتبة أخرى إلى أن يتم، ثم نجمع الجميع ونترك ما جاوز عن إزاء آخر مراتب المأخوذ أولا بل بعضا من أواخره إذا لم نحتج إلى التدقيق أو كانت الدائرة صغيرة.}
\Or{}{}{فما حصل هو مقدار المحيط بالأجزاء التي بها نصف القطر معلوما، ويكون أعلى مراتبه مرفوعا عن أعلى مراتب نصف القطر بمرتبة واحدة سواء كان صفرا أو عددا: أعني إذا كان أعلى مراتب نصف القطر مرفوعا أربع مرات يكون أعلى مراتب الحاصل مرفوعا خمس مرات، وإن كان روابعا فيكون أعلى مراتب الحاصل ثوالث في الجمل؛ وأما في الهندي فإن كان عشرات الألوف فيكون مئات الألوف، وإن كان ثالث الأعشار فيكون ثاني الأعشار؛ وكما أن انحطاط رقوم الجمل من اليمين إلى اليسار فيكون انحطاط الرقوم الهندية من اليسار إلى اليمين.}
\par\needspace{131pt}
\Or{\AtKey{oP26}}{\hyperlink{eP26}{\color{Ochre}26}}{مثاله: أردنا أن نعرف مقدار محيط دائرة يكون قطرها ]نصف قطرها[ ستمائة وخمسين ألفا وثمانمائة وأربعة وأربعين ذراعا أو فرسخا وثمن ذراع أو فرسخ؛ وضعناه برقوم الجمل وبالرقوم الهندية:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\centering\arraybackslash}p{10.80mm}>{\centering\arraybackslash}p{11.40mm}>{\centering\arraybackslash}p{8.84mm}>{\centering\arraybackslash}p{9.21mm}>{\centering\arraybackslash}p{11.10mm}>{\centering\arraybackslash}p{7.05mm}>{\centering\arraybackslash}p{9.27mm}>{\centering\arraybackslash}p{11.32mm}>{\centering\arraybackslash}p{11.46mm}>{\centering\arraybackslash}p{0.80mm}>{\centering\arraybackslash}p{8.41mm}>{\centering\arraybackslash}p{8.22mm}>{\centering\arraybackslash}p{7.22mm}>{\centering\arraybackslash}p{9.24mm}>{\centering\arraybackslash}p{11.31mm}>{\centering\arraybackslash}p{11.85mm}}{\toprule \TabHead{\SA{مئات الألوف}} & \TabHead{\SA{عشرات الألوف}} & \TabHead{\SA{الألوف}} & \TabHead{\SA{المئات}} & \TabHead{\SA{العشرات}} & \TabHead{\SA{الآحاد}} & \TabHead{\SA{الأعشار}} & \TabHead{\SA{ثاني الأعشار}} & \TabHead{\SA{ثالث الأعشار}} &  & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{الذراع}} & \TabHead{\SA{مرفوع مرة}} & \TabHead{\SA{مرفوع مرتين}} & \TabHead{\SA{مرفوع ثلث مرات}}\\[2pt]\midrule
\SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} &  & \SA{ل} & \SA{ز} & \SA{كد} & \SA{مز} & \SA{\AN{0}} & \SA{ج}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{العمل برقوم الجمل}}{\TabType{\SAset}{7.4}{10.2}{6.6}{0.55mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{9.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.69mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.72mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.18mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{14.54mm}>{\raggedright\arraybackslash\hangindent=2mm}p{13.21mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.97mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.29mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.93mm}>{\raggedleft\arraybackslash}p{17.63mm}}{\toprule 
 & \SA{ل} & \SA{مد} & \SA{يح} & \SA{له} & \SA{مد} & \SA{د} & \SA{كد} & \SA{نح} & \SA{ن} & \SA{يح} & \SA{\AN{0}} & \SA{ج} & \SA{مرفوع ثلث مرات}\\
\SA{\AN{0}} & \SA{\AN{0}} &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{\AN{0}} &  & \SA{\AN{0}} & \SA{مرفوع مرتين}\\
\SA{لز} & \SA{يج} & \SA{لج} & \SA{يح} & \SA{يد} & \SA{نز} & \SA{لد} & \SA{يح} & \SA{نه} & \SA{د} &  &  & \SA{مز} & \SA{مرفوع مرة}\\
\SA{ل} & \SA{مب} & \SA{نو} & \SA{لز} & \SA{يب} & \SA{مز} & \SA{مز} & \SA{ل} & \SA{ب} &  &  &  & \SA{كد} & \SA{آحاد وهو الذراع أو الفرسخ}\\
\SA{ب} & \SA{د} & \SA{يا} & \SA{يو} & \SA{نو} & \SA{نح} & \SA{مج} & \SA{\AN{0}} &  &  &  &  & \SA{ز} & \SA{دقائق}\\
\SA{كو} & \SA{مز} & \SA{\AN{0}} & \SA{مد} & \SA{كط} & \SA{ح} & \SA{ج} &  &  &  &  &  & \SA{ل} & \SA{ثواني}\\
\midrule
\SA{له} & \SA{يز} & \SA{كو} & \SA{يه} & \SA{كح} & \SA{لو} & \SA{يد} & \SA{يد} & \SA{نو} & \SA{نه} & \SA{يح} & \SA{\AN{0}} &  & \SA{الحاصل وهو المحيط}\\
\SA{سوابع} & \SA{سوادس} & \SA{خوامس} & \SA{روابع} & \SA{ثوالث} & \SA{ثواني} & \SA{دقائق} & \SA{الذراع أو الفرسخ} & \SA{مرفوع مرة} & \SA{مرفوع مرتين} & \SA{مرفوع ثلث مرات} & \SA{مرفوع أربع مرات} &  & \\
\bottomrule}{}\hss}
\par\needspace{233pt}
\Or{\AtKey{oP27}}{\hyperlink{eP27}{\color{Ochre}27}}{العمل بالرقوم الهندية:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{3.54mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.29mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.73mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.21mm}>{\raggedright\arraybackslash\hangindent=2mm}p{7.74mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.41mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.12mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.12mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.33mm}>{\raggedleft\arraybackslash}p{34.11mm}}{\toprule \TabHead{\SA{أ أ}} & \TabHead{\SA{م أ}} & \TabHead{\SA{ع أ}} & \TabHead{\SA{ألوف}} & \TabHead{\SA{مئات}} & \TabHead{\SA{عشر}} & \TabHead{\SA{آحاد}} & \TabHead{\SA{\AN{1}}} & \TabHead{\SA{\AN{2}}} & \TabHead{\SA{\AN{3}}} & \TabHead{\SA{\AN{4}}} & \TabHead{\SA{\AN{5}}} & \TabHead{\SA{\AN{6}}} & \TabHead{\SA{\AN{7}}} & \TabHead{\SA{\AN{8}}} & \TabHead{\SA{\AN{9}}} & \TabHead{\SA{\AN{10}}} & \TabHead{\SA{\AN{11}}} &  & \\[2pt]\midrule
\SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{9}} & \SA{\AN{9}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{9}} & \SA{\AN{0}} & \SA{\AN{6}} & \SA{مئات الألوف}\\
\SA{\AN{0}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{9}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{عشرات الألوف}\\
 &  & \SA{\AN{0}} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{الألوف}\\
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{8}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{8}} & \SA{المئات}\\
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{العشرات}\\
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{الآحاد}\\
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{2}} & \SA{\AN{1}} & \SA{الأعشار}\\
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{ثاني الأعشار}\\
 &  &  &  &  &  &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{ثالث الأعشار}\\
\midrule
\SA{\AN{4}} & \SA{\AN{0}} & \SA{\AN{8}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{9}} &  & \SA{الحاصل وهو المحيط}\\
\bottomrule}{}\hss}
\par\needspace{221pt}
\Or{}{}{نوع آخر بالرقوم الهندية أيضا، والعمل فيه أن نبدأ بالأيمن ونرفع مرتبة مرتبة من اليمين إلى اليسار كل واحدة تحت أخرى:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{3.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.81mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.07mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{4.51mm}>{\raggedright\arraybackslash\hangindent=2mm}p{2.96mm}>{\raggedleft\arraybackslash}p{28.56mm}}{\toprule \TabHead{\SA{أ أ}} & \TabHead{\SA{م أ}} & \TabHead{\SA{ع أ}} & \TabHead{\SA{أ}} & \TabHead{\SA{م}} & \TabHead{\SA{ع}} & \TabHead{\SA{آ}} & \TabHead{\SA{\AN{1}}} & \TabHead{\SA{\AN{2}}} & \TabHead{\SA{\AN{3}}} & \TabHead{\SA{\AN{4}}} & \TabHead{\SA{\AN{5}}} & \TabHead{\SA{\AN{6}}} & \TabHead{\SA{\AN{7}}} & \TabHead{\SA{\AN{8}}} & \TabHead{\SA{\AN{9}}} & \TabHead{\SA{\AN{10}}} & \TabHead{\SA{\AN{11}}} & \TabHead{\SA{\AN{12}}} & \TabHead{\SA{\AN{13}}} & \TabHead{\SA{\AN{14}}} & \TabHead{\SA{\AN{15}}} & \TabHead{\SA{\AN{16}}} & \TabHead{\SA{\AN{17}}} & \TabHead{\SA{\AN{18}}} & \TabHead{\SA{\AN{19}}} &  & \\[2pt]\midrule
 &  &  &  &  &  &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{9}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{ثالث الأعشار}\\
 &  &  &  &  &  &  & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{3}} & \SA{\AN{0}} &  & \SA{\AN{2}} & \SA{ثاني الأعشار}\\
 &  &  &  &  &  & \SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{6}} & \SA{\AN{5}} &  &  & \SA{\AN{1}} & \SA{الأعشار}\\
 &  &  &  &  & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{0}} &  &  &  & \SA{\AN{4}} & \SA{الآحاد}\\
 &  &  &  & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{0}} &  &  &  &  & \SA{\AN{4}} & \SA{العشرات}\\
 &  &  & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{8}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{0}} &  &  &  &  &  & \SA{\AN{8}} & \SA{المئات}\\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} &  &  &  &  &  &  &  &  &  &  &  &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} &  &  &  &  &  &  & \SA{\AN{0}} & \SA{الألوف}\\
 & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{5}} & \SA{\AN{8}} & \SA{\AN{9}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{5}} &  &  &  &  &  &  &  & \SA{\AN{5}} & \SA{عشرات الألوف}\\
\SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{9}} & \SA{\AN{9}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{0}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{5}} & \SA{\AN{1}} & \SA{\AN{9}} & \SA{\AN{0}} &  &  &  &  &  &  &  &  & \SA{\AN{6}} & \SA{مئات الألوف}\\
\midrule
\SA{\AN{4}} & \SA{\AN{0}} & \SA{\AN{8}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{\AN{2}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} &  & \SA{الحاصل وهو المحيط}\\
\bottomrule}{}\hss}
\Or{}{}{فإن أردنا عبرنا عن هذا الكسر بأنه ألفان مكرران ست مرات وأربعمائة وأربعة وثلثون ألفا مكررا خمس مرات إلى آخره من مخرج عشرات ألوف مكررة ست مرات؛ وإن أردنا عبرنا عنه بأنه عشران وأربعة من ثاني الأعشار وثلثة من ]ثالثها وأربعة من[ رابعها وهكذا إلى آخره، وهذا غاية دقة العمل.}
\Or{\AtKey{oP28}}{\hyperlink{eP28}{\color{Ochre}28}}{والأسهل أن نحذف بعض المراتب من أواخرها ويبقى ما لم يقدح في مقدار نريد أن لا نهمل: مثلا إن كان المقياس فرسخا ونريد أن لا نهمل إصبعا في الحاصل، والإصبع ثلثة أرباع ثالثة من فرسخ وقريب ثلث خامس الأعشار منه، فإذا حسبنا الروابع أو سادس الأعشار وأسقطنا ما بعدهما يحصل المطلوب. وإن كانت الدائرة صغيرة، مثلا كان نصف قطرها مائة وسبعة وعشرين ]ونصف[ ذراعا، يكتفى من أرقامه أن نعمل فيه هكذا}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{22.11mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedright\arraybackslash\hangindent=2mm}p{21.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{12.05mm}>{\raggedleft\arraybackslash}p{12.63mm}}{\toprule  &  &  & \TabHead{\SA{الصحاح}} &  & \TabHead{\SA{الكسور}} &  & \\[2pt]\midrule
\SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{2}} & \SA{\AN{1}} & \SA{مئات}\\
 & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{عشرات}\\
 &  & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{9}} & \SA{\AN{8}} & \SA{\AN{7}} & \SA{آحاد}\\
 &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{أعشار}\\
\midrule
\SA{\AN{0}} & \SA{\AN{8}} & \SA{\AN{0}} & \SA{\AN{1}} & \SA{\AN{1}} & \SA{\AN{0}} &  & \\
\bottomrule}{}\hss}
\Or{}{}{فحصل ثمانمائة ذراع وذراع واحد وعشر ذراع، وهو مقدار المحيط.}
\Or{\AtKey{oP29}}{\hyperlink{eP29}{\color{Ochre}29}}{وأما إن كان مقدار المحيط معلوما وأردنا معرفة القطر ]نصف القطر[، فنضعه ونقسمه على نسبة المحيط بأن نطلب في الجدول أكثر عدد يكون أقل منه بصورته. فإذا وجد، فإن كان في سطر يكون أعلى مراتبه صفرا فنضع صفرا في أعلى المحيط الموضوع أيضا — أعني يمين رقوم الجمل ويسار الهندية — ونكتب ما وجد تحته بحيث يكون الصفران متحاذيين وكذا سائر الأرقام على الولاء، وننقصه منه ونكتب الباقي تحته، ونكتب ما كان في حاشية الجدول أعني في سطر العدد بإزاء ذلك العدد في موضع ونسميه سطر الخارج، ويكون ذلك من مرتبة هي تالي أعلى مراتب المحيط ولو كان الصفر الذي ألحقناه به.}
\Or{}{}{ثم نطلب أكثر عدد يكون أقل من الباقي بصورته وننقصه منه، ونكتب ما وجد في الحاشية بإزاء ذلك العدد تالي ما وضع أولا في سطر الخارج — أعني يسار ما كتب أولا إن كان من رقوم الجمل، أو يمينه إن كان من الهندية.}
\Or{}{}{هذا إذا كان أعلى مراتب الباقي منحطا عن أعلى مراتب ما فوقه — صفرا كان أو عددا — بمرتبة واحدة. وأما إن كان انحطاطه أكثر من مرتبة واحدة، فنضع في تالي ما كتب في سطر الخارج صفرا أو أصفارا عددها أقل بواحد من عدد انحطاط أعلى مراتب الباقي عما فوقه، ونضع تحت الباقي صفا من الأصفار أو صفوفا بعدد الأصفار المذكورة بحيث يكون أعلى مراتب الصف الأول محاذيا لأعلى مراتب الباقي ولو كان صفرا، والثاني منحطا منه بمرتبة، والثالث بمرتبتين، هكذا إلى أن يتم — ووضع الأصفار لدفع الغلط وسهولة الضبط لا للوجوب — ونكتب الباقي تحت الأصفار مرة أخرى محاذيا للأول، ثم نطلب أكثر عدد بالصفة المذكورة وننقصه من الباقي على القياس المذكور، وهكذا نفعل إلى حيث شئنا؛}
\Or{}{}{فما حصل في سطر الخارج فهو المطلوب، وإن شئنا نضع أرقام سطر الخارج على حاشية دستور العمل محاذيا للأعداد المطلوبة.}
\par\needspace{275pt}
\Or{\AtKey{oP30}}{\hyperlink{eP30}{\color{Ochre}30}}{مسألة: أردنا أن نعرف قطر ]نصف قطر[ دائرة يكون ذرعان محيطها بقدر العدد الذي فرضناه من قبل قطرا ]نصف قطر[، فعملنا به هكذا:}
\TabRow{\TabPiece{164.00mm}{\SA{العمل بحساب الجمل}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.85mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.37mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.65mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.07mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.90mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.84mm}>{\raggedleft\arraybackslash}p{38.19mm}>{\raggedright\arraybackslash\hangindent=2mm}p{23.15mm}>{\raggedleft\arraybackslash}p{24.38mm}}{\toprule  &  &  &  &  &  &  & \TabHead{\SA{سطر الخارج}} & \\[2pt]\midrule
\SA{ل} & \SA{ز} & \SA{كد} & \SA{مز} & \SA{\AN{0}} & \SA{ج} & \SA{المحيط} &  & \\
\SA{مد} & \SA{د} & \SA{مه} & \SA{نه} & \SA{نه} & \SA{ب} & \SA{ما طلبناه} & \SA{كح} & \SA{مرفوع مرتين}\\
\midrule
\SA{مو} & \SA{ب} & \SA{لط} & \SA{نا} & \SA{د} &  & \SA{الباقي} &  & \\
\SA{كط} & \SA{له} & \SA{ا} & \SA{مط} & \SA{د} &  & \SA{ما طلبناه} & \SA{مو} & \SA{مرفوع مرة}\\
\midrule
\SA{يز} & \SA{كز} & \SA{لز} & \SA{ب} &  &  & \SA{الباقي} &  & \\
\SA{مز} & \SA{د} & \SA{لز} & \SA{ب} &  &  & \SA{ما طلبناه} & \SA{كه} & \SA{ذرعان}\\
\midrule
\SA{ل} & \SA{كب} & \SA{\AN{0}} &  &  &  & \SA{الباقي} &  & \\
\SA{نا} & \SA{يح} & \SA{\AN{0}} &  &  &  & \SA{ما طلبناه} & \SA{ج} & \SA{دقائق}\\
\midrule
\SA{لط} & \SA{ج} &  &  &  &  & \SA{الباقي} &  & \\
 &  &  &  &  &  & \SA{ما طلبناه تقريبا} & \SA{له} & \SA{ثواني}\\
\bottomrule}{}\hss}
\TabRow{\TabPiece{164.00mm}{\SA{بالرقوم الهندية}}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.17mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.01mm}>{\raggedleft\arraybackslash}p{35.83mm}>{\raggedright\arraybackslash\hangindent=2mm}p{20.79mm}>{\raggedleft\arraybackslash}p{23.59mm}}{\toprule  &  &  &  &  &  &  &  &  &  &  & \TabHead{\SA{سطر الخارج}} & \\[2pt]\midrule
\SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{المحيط} &  & \\
\SA{\AN{0}} & \SA{\AN{6}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{1}} & \SA{ما طلبناه} & \SA{\AN{1}} & \SA{مئات الألوف}\\
\midrule
 &  & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{4}} & \SA{الباقي} &  & \\
 &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ما طلبناه} & \SA{\AN{0}} & \SA{عشراته}\\
\midrule
 &  & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{2}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{4}} & \SA{الباقي} &  & \\
 &  & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{9}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{\AN{6}} & \SA{ما طلبناه} & \SA{\AN{3}} & \SA{الألوف}\\
\midrule
 &  &  & \SA{\AN{3}} & \SA{\AN{6}} & \SA{\AN{7}} & \SA{\AN{6}} & \SA{\AN{0}} & \SA{\AN{3}} & \SA{\AN{8}} & \SA{الباقي} &  & \\
 &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{5}} & \SA{\AN{9}} & \SA{\AN{3}} & \SA{ما طلبناه} & \SA{\AN{5}} & \SA{المئات}\\
\midrule
 &  &  &  & \SA{\AN{5}} & \SA{\AN{3}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{5}} & \SA{الباقي} &  & \\
 &  &  &  & \SA{\AN{5}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{6}} & \SA{\AN{5}} & \SA{\AN{5}} & \SA{ما طلبناه} & \SA{\AN{8}} & \SA{العشرات}\\
\midrule
 &  &  &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{9}} & \SA{\AN{0}} & \SA{الباقي} &  & \\
 &  &  &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{\AN{1}} & \SA{\AN{6}} & \SA{ما طلبناه} & \SA{\AN{5}} & \SA{الآحاد}\\
\midrule
 &  &  &  &  &  &  & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{الباقي} &  & \\
 &  &  &  &  &  &  & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{ما طلبناه} & \SA{\AN{0}} & \SA{الأعشار}\\
\midrule
 &  &  &  &  &  &  & \SA{\AN{3}} & \SA{\AN{7}} & \SA{\AN{4}} & \SA{الباقي} &  & \\
 &  &  &  &  &  &  & \SA{\AN{3}} & {}\SA{]\AN{7}[} & {}\SA{]\AN{7}[} & \SA{ما طلبناه تقريبا} & \SA{\AN{6}} & \SA{ثاني الأعشار}\\
\bottomrule}{}\hss}
\par\needspace{223pt}
\Or{\AtKey{oP31}\color{Ochre}}{\hyperlink{eP31}{\color{Ochre}31}}{الفصل العاشر في معرفة التفاوت بين ما هو المشهور والمستعمل عند القوم وبين ما حصلناه.}
\par\needspace{172pt}
\Or{}{}{اعلم أن أصحاب هذا الفن أخذوا المحيط ثلثة أمثال القطر وسبع مثله، فيكون ستة أمثال نصف القطر وسبعي مثله؛ فإذا وضعناه برقوم الجمل وأخذنا التفاوت بينه وبين ما حصل لنا حصل هذا:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{5.16mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.86mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.41mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.98mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.18mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.36mm}>{\raggedright\arraybackslash\hangindent=2mm}p{5.59mm}>{\raggedright\arraybackslash\hangindent=2mm}p{3.36mm}>{\raggedleft\arraybackslash}p{85.91mm}}{\toprule 
\SA{لد} & \SA{ح} & \SA{يز} & \SA{لد} & \SA{ح} & \SA{يز} & \SA{لد} & \SA{ح} & \SA{يز} & \SA{و} & \SA{نسبة المحيط إلى نصف القطر على ما هو المشهور}\\
\SA{ن} & \SA{يد} & \SA{مو} & \SA{نا} & \SA{لد} & \SA{ا} & \SA{كح} & \SA{نط} & \SA{يو} & \SA{و} & \SA{ما حصل لنا}\\
\midrule
\SA{مد} & \SA{نج} & \SA{ل} & \SA{مب} & \SA{لج} & \SA{يه} & \SA{و} & \SA{ط} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{التفاوت بينهما}\\
\bottomrule}{}\hss}
\Or{}{}{فعلم منه أن التفاوت في دائرة يكون نصف قطرها ثلثة آلاف وستمائة ذراع يكون تسعة أذرع وعشر ذراع تقريبا.}
\par\needspace{259pt}
\Or{}{}{وقد أورد صاحب التحفة الشاهية قدس سره أن نصف قطر محدب الثوابت سبعون ألفا وثلثة وسبعون مثلا لقطر الأرض ونصف مثله، واستخرج المحيط منه على أنه ثلثة أمثاله وسبع مثله وهو أربعمائة وأربعون ألفا وأربعمائة واثنان وستون مثلا لقطر الأرض؛ فإذا حسبناه بما حصل لنا هكذا:}
\TabRow{\TabPiece{164.00mm}{}{\TabType{\SAset}{9.6}{14.2}{8.6}{1.1mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}>{\raggedleft\arraybackslash}p{41.31mm}>{\raggedright\arraybackslash\hangindent=2mm}p{11.43mm}}{\toprule 
\SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{9}} & \SA{\AN{8}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{\AN{9}} & \SA{\AN{7}} & \SA{عشرات الألوف} & \SA{\AN{7}}\\
 &  &  & \SA{\AN{4}} & \SA{\AN{3}} & \SA{\AN{9}} & \SA{\AN{8}} & \SA{\AN{2}} & \SA{العشرات} & \SA{\AN{7}}\\
 &  &  &  & \SA{\AN{1}} & \SA{\AN{8}} & \SA{\AN{8}} & \SA{\AN{5}} & \SA{الآحاد} & \SA{\AN{3}}\\
 &  &  &  &  & \SA{\AN{3}} & \SA{\AN{1}} & \SA{\AN{4}} & \SA{الأعشار} & \SA{\AN{5}}\\
\midrule
\SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{0}} & \SA{\AN{2}} & \SA{\AN{8}} & \SA{\AN{4}} & \SA{\AN{7}} & \SA{\AN{8}} & \SA{الحاصل} & \\
\SA{\AN{4}} & \SA{\AN{4}} & \SA{\AN{0}} & \SA{\AN{4}} & \SA{\AN{6}} & \SA{\AN{2}} &  &  & \SA{ما كان في التحفة} & \\
\midrule
 &  &  & \SA{\AN{1}} & \SA{\AN{7}} & \SA{\AN{7}} & \SA{\AN{2}} & \SA{\AN{2}} & \SA{التفاوت بينهما} & \\
\bottomrule}{}\hss}
\Or{}{}{فيكون التفاوت بينهما مائة وسبعة وسبعين مثلا لقطر الأرض وكسرا أقل من الربع، فيكون في درجة واحدة من محدب الثوابت مثل نصف قطر الأرض تقريبا، والله أعلم.}
\Or{}{}{ومن هذا علم أنه إذا ضرب نصف القطر في ستة وسبع عشرة دقائق يحصل المحيط أقرب إلى الصواب من ضرب القطر في ثلثة وسبع وأسهل منه، والله أعلم.}
\par\needspace{92pt}
\Or{\AtKey{oP32}\color{Ochre}}{\hyperlink{eP32}{\color{Ochre}32}}{الخاتمة في إثبات غلط أبي الوفاء وأبي الريحان.}
\Or{}{}{قد أوردنا الشكل الأول من المقالة الأولى من المجسطي: وليكن ا ب ج نصف دائرة على قطر ا د ج ومركز د، وب د عمودا على القطر، وننصف د ج على ه، ونصل ب ه ونجعل ه ز مساويا لـ ب ه، ونصل ب ز؛ فيكون د ز ضلع المعشر وب ز ضلع المخمس.}
\Figure{60}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round]
\draw[line width=0.45pt] (35,0) arc[start angle=0,end angle=180,radius=35];
\draw[line width=0.45pt] (-35,0) -- (35,0);
\draw[line width=0.45pt] (0,0) -- (0,35);
\draw[line width=0.45pt] (0,35) -- (17.5,0);
\draw[line width=0.45pt] (0,35) -- (-21.63,0);
\node[inner sep=0pt] at (-37.73,-0.99) {\FZ{ا}};
\node[inner sep=0pt] at (37.73,-0.99) {\FZ{ج}};
\node[inner sep=0pt] at (0,-2.9) {\FZ{د}};
\node[inner sep=0pt] at (17.5,-2.9) {\FZ{ه}};
\node[inner sep=0pt] at (-21.63,-2.9) {\FZ{ز}};
\node[inner sep=0pt] at (0,37.9) {\FZ{ب}};
\end{tikzpicture}}{}
\Or{}{}{لأن د ج تنصف على ه وزيد فيه د ز، فسطح ج ز في ز د مع مربع ه د يساوي مربع ه ز بالشكل السادس من ثانية الأصول، فيساوي مربع ه ب، بل يساوي مربعي ه د، د ب؛ ونلقي مربع ه د المشترك يبقى سطح ج ز في ز د مساويا لمربع د ب أعني مربع ج د نصف القطر، فخط ج ز مقسوم بنسبة ذات الوسط والطرفين على نقطة د لأن ضرب الخط كله في قسمه الأصغر يساوي مربع قسمه الأطول، وذلك يستلزم أن نسبة د ز إلى ج د كنسبة ج د إلى ج ز بالشكل السابع عشر من سادسة الأصول. وج د الأطول وتر سدس الدائرة بالشكل الخامس عشر من رابعة الأصول، فـ د ز يكون وتر عشر الدائرة باستبانة الشكل الثاني عشر من الثالثة عشرة من الأصول، وب ز القوي عليهما وتر خمس الدائرة بالشكل الثالث عشر من المقالة الثالثة عشرة من الأصول.}
\Or{}{}{وأنا أقول: إن ج ز يساوي وتر تمام ضلع المخمس أعني وتر ثلثة أعشار المحيط. لأن قد عرفت مما سبق أن مجموع مربعي وتر القوس ووتر تمامها يساوي مربع القطر، وقد يساوي مجموع مربعي ب ز، ج ز مربع القطر؛ وذلك لأن مربع القطر يساوي أربعة أمثال مربع نصف القطر، ومربع ج ز يساوي مجموع مربع ج د نصف القطر ومربع د ز وضعف سطح ج د في د ز، ومربع ب ز يساوي مجموع مربعي ب د نصف القطر ود ز، فيكون مجموع مربعي ج ز، ب ز يساوي مجموع ضعف مربع نصف القطر وضعف مربع د ز وضعف سطح ج د في د ز. وقد عرفت مما سبق أن مربع نصف القطر يساوي سطح ج ز في د ز، فيساوي مجموع سطح ج د في د ز ومربع د ز، فيكون مجموع ضعف سطح ج د في د ز وضعف مربع د ز مساويا لضعف مربع نصف القطر؛ فمجموع مربعي ب ز، ج ز يساوي أربعة أمثال مربع نصف القطر، فيساوي مربع القطر. فإذا كان ب ز وتر ضلع المخمس يكون ج ز وتر ثلثة الأعشار، وهو المطلوب.}
\Or{\AtKey{oP33}}{\hyperlink{eP33}{\color{Ochre}33}}{وقد بين بطلميوس في الشكل الثالث من المقالة الأولى من المجسطي أن الفضل بين مسطح وتر أحد القوسين في وتر تمام الآخر وبين مسطح وتر تمام تلك القوس في وتر الآخر يساوي سطح القطر في وتر الفضل بين القوسين. وأيضا بين في الشكل الرابع منها أن مجموع مسطح وتر أحد القوسين في وتر الآخر وسطح وتر ]تمام[ مجموعهما في القطر يساوي مسطح وتر تمام أحد القوسين في وتر تمام الآخر، فيكون مجموع مربع وتر قوس وسطح وتر ]تمام[ ضعفها في القطر يساوي مربع وتر تمام تلك القوس.}
\Or{}{}{فإذا تبينت هذه القوانين نشرع في استخراج وتر جزء ونصف وامتحان ما يحسبه أبو الوفاء أنه وتر نصف جزء وإظهار غلطه في الحساب، وإيراد وتر نصف جزء وامتحان صحته، والحساب هذا.}
\par\needspace{527pt}
\Or{\AtKey{oP34}}{\hyperlink{eP34}{\color{Ochre}34}}{جدول استخراج وتر جزء ونصف:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{8.31mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.72mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.91mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.91mm}>{\raggedleft\arraybackslash}p{50.78mm}}{\toprule \TabHead{\SA{ثوامن}} & \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{أجزاء}} & \TabHead{\SA{مرفوع مرة}} & \TabHead{\SA{مرفوع مرتين}} & \TabHead{\SA{شرح العمل}}\\[2pt]\midrule
\SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يه} & \SA{ا} & \SA{خمسة أمثال مربع ربع القطر أعني مجموع مربعي نصف القطر وربعه}\\
\SA{ك} & \SA{ند} & \SA{و} & \SA{لط} & \SA{كط} & \SA{ك} & \SA{نه} & \SA{د} & \SA{ز} & \SA{ا} & \SA{\AN{0}} & \SA{جذره وهو مجموع ضلع المعشر وربع القطر أعني ه ز}\\
\SA{ك} & \SA{ند} & \SA{و} & \SA{لط} & \SA{كط} & \SA{ك} & \SA{نه} & \SA{د} & \SA{لز} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نقصنا عنه ربع القطر بقي ضلع المعشر أعني د ز}\\
\SA{\AN{0}} & \SA{م} & \SA{ه} & \SA{نج} & \SA{ك} & \SA{ل} & \SA{لط} & \SA{د} & \SA{نه} & \SA{كب} & \SA{ا} & \SA{مجموع مربعه مع مربع نصف القطر وهو مربع ضلع المخمس}\\
\SA{نه} & \SA{ند} & \SA{ند} & \SA{كا} & \SA{مد} & \SA{يج} & \SA{ج} & \SA{لب} & \SA{ي} & \SA{ا} & \SA{\AN{0}} & \SA{جذره وهو ضلع المخمس أعني ب ز}\\
\SA{ك} & \SA{ند} & \SA{و} & \SA{لط} & \SA{كط} & \SA{ك} & \SA{نه} & \SA{د} & \SA{لز} & \SA{ا} & \SA{\AN{0}} & \SA{فخط ج ز وهو وتر ثلثة الأعشار أعني وتر تمام خمس الدائرة إلى نصفها}\\
\SA{مد} & \SA{\AN{0}} & \SA{نو} & \SA{نز} & \SA{كز} & \SA{نح} & \SA{كب} & \SA{نه} & \SA{مج} & \SA{ا} & \SA{\AN{0}} & \SA{ووتر ثلث الدائرة أعني تمام السدس الذي سبق في الفصل الرابع}\\
\SA{\AN{0}} & \SA{ك} & \SA{ند} & \SA{و} & \SA{لط} & \SA{كط} & \SA{ك} & \SA{نه} & \SA{د} & \SA{لز} & \SA{ا} & \SA{مسطح وتر السدس في وتر تمام الخمس}\\
\SA{ن} & \SA{لج} & \SA{لط} & \SA{نح} & \SA{مز} & \SA{ا} & \SA{نو} & \SA{ز} & \SA{ي} & \SA{ب} & \SA{ب} & \SA{مسطح وتر الخمس في وتر تمام السدس}\\
\SA{ن} & \SA{يج} & \SA{مه} & \SA{نا} & \SA{ح} & \SA{لب} & \SA{له} & \SA{يب} & \SA{ه} & \SA{كه} & \SA{\AN{0}} & \SA{التفاضل بينهما}\\
\SA{لز} & \SA{نب} & \SA{كه} & \SA{د} & \SA{مو} & \SA{يز} & \SA{لو} & \SA{لب} & \SA{يب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{قسمناه على القطر خرج وتر ثلث عشر الدائرة أعني وتر اثني عشر جزءا}\\
\SA{نب} & \SA{لط} & \SA{لز} & \SA{يط} & \SA{ك} & \SA{يا} & \SA{يد} & \SA{ك} & \SA{لز} & \SA{ب} & \SA{\AN{0}} & \SA{مربعه}\\
\SA{ح} & \SA{ك} & \SA{كب} & \SA{م} & \SA{لط} & \SA{مح} & \SA{مه} & \SA{لط} & \SA{كب} & \SA{نز} & \SA{ج} & \SA{نقصناه عن مربع القطر بقي مربع وتر قسح جزءا}\\
\SA{لد} & \SA{يه} & \SA{لو} & \SA{م} & \SA{لا} & \SA{كز} & \SA{لج} & \SA{ك} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{جذره}\\
\SA{م} & \SA{ز} & \SA{ا} & \SA{كز} & \SA{لب} & \SA{نز} & \SA{ز} & \SA{ن} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{ثم زدنا على ذلك الجذر مقدار القطر ورفعناه بمرتبة وأخذنا جذره حصل وتر قعد}\\
\SA{ز} & \SA{ط} & \SA{ز} & \SA{مح} & \SA{نا} & \SA{نز} & \SA{لا} & \SA{نز} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{زدنا القطر على هذا الجذر ورفعناه بمرتبة وأخذنا جذره حصل وتر قعز}\\
\SA{ما} & \SA{ح} & \SA{له} & \SA{يد} & \SA{كب} & \SA{نط} & \SA{كب} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{وبمثله حصلنا وتر قعح ل}\\
 & \SA{نج} & \SA{ن} & \SA{نب} & \SA{يا} & \SA{ح} & \SA{ب} & \SA{كح} & \SA{ب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نقصنا مربعه أعني المرفوع لمجموع القطر ووتر قعز الذي سبق عن مربع القطر بقي مربع وتر جزء ونصف}\\
 & \SA{يب} & \SA{نز} & \SA{ا} & \SA{يط} & \SA{مب} & \SA{يد} & \SA{لد} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{جذره وهو وتر جزء ونصف}\\
\bottomrule}{}\hss}
\Or{}{}{وقد وضعنا في البيوت الخالية عن الرقم أصفارا بالحمرة تمييزا عن الأصفار الحاصلة عن العمل.}
\par\needspace{466pt}
\Or{\AtKey{oP35}}{\hyperlink{eP35}{\color{Ochre}35}}{جدول امتحان وتر نصف جزء:}
\TabRow{\hss \TabPiece{164.00mm}{\SA{العمل الأول في امتحان ما حسبه أبو الوفاء أنه وتر لنصف جزء}}{\TabType{\SAset}{8.8}{12.8}{8.0}{0.9mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.66mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.58mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.53mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.65mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.03mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.87mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.69mm}>{\raggedright\arraybackslash\hangindent=2mm}p{10.78mm}>{\raggedleft\arraybackslash}p{48.67mm}}{\toprule \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{أجزاء}} & \TabHead{\SA{مرفوع مرة}} & \TabHead{\SA{مرفوع مرتين}} & \TabHead{\SA{شرح العمل}}\\[2pt]\midrule
 &  & \SA{نه} & \SA{ند} & \SA{نه} & \SA{كد} & \SA{لا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{إذا كان وتر قوس}\\
\SA{لا} & \SA{نب} & \SA{ك} & \SA{ح} & \SA{نو} & \SA{كو} & \SA{يو} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يكون مربعه}\\
\SA{كط} & \SA{ز} & \SA{لط} & \SA{نا} & \SA{ج} & \SA{لج} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{نقصناه عن مربع القطر بقي مربع وتر تمامها}\\
\SA{يا ]ز[} & \SA{ما} & \SA{نج} & \SA{يه} & \SA{نج} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{وتر تمامها}\\
\SA{نح} & \SA{يد} & \SA{يح} & \SA{مج} & \SA{ز} & \SA{و} & \SA{كز} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{نقصنا مربع وتر تلك القوس عن مربع وتر تمامها بقي مسطح القطر في وتر تمام ضعف تلك القوس}\\
\SA{ز} & \SA{لط} & \SA{نا} & \SA{ج} & \SA{لج} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{قسمناه على القطر خرج وتر تمام ضعف تلك القوس}\\
\SA{نط} & \SA{كط} & \SA{ي} & \SA{نز} & \SA{يط} & \SA{يب} & \SA{ند} & \SA{نح} & \SA{نط} & \SA{ج} & \SA{مربعه}\\
\SA{ا} & \SA{ل} & \SA{مط} & \SA{ب} & \SA{م} & \SA{مز} & \SA{ه} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نقصناه عن مربع القطر بقي مربع وتر ضعف تلك القوس}\\
\SA{د} & \SA{مب} & \SA{لح} & \SA{م} & \SA{مط} & \SA{مط} & \SA{ب} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{أخذنا جذره حصل وتر ضعف تلك القوس}\\
\SA{نا} & \SA{يج} & \SA{ج} & \SA{ط} & \SA{نا} & \SA{نج} & \SA{لب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مسطح وتر تلك القوس في وتر ضعفها}\\
\SA{لط} & \SA{ز} & \SA{يط} & \SA{لح} & \SA{م} & \SA{نب} & \SA{يح} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{مسطح وتر تمام أحدهما في تمام الآخر}\\
\SA{مح} & \SA{نج} & \SA{يه} & \SA{كط} & \SA{مط} & \SA{نح} & \SA{مه} & \SA{نح} & \SA{نط} & \SA{ج} & \SA{التفاضل بينهما}\\
\SA{نز} & \SA{لز} & \SA{مد} & \SA{كد} & \SA{نط} & \SA{كب} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{قسمناه على القطر خرج وتر تمام ثلثة أمثال تلك القوس}\\
\SA{يح} & \SA{يز} & \SA{يه} & \SA{مح} & \SA{ا} & \SA{نح} & \SA{لا} & \SA{نز} & \SA{نط} & \SA{ج} & \SA{مربعه}\\
\SA{مب} & \SA{مب} & \SA{مد} & \SA{يا} & \SA{نح} & \SA{ا} & \SA{كح} & \SA{ب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نقصناه عن مربع القطر بقي مربع وتر ثلثة أمثال تلك القوس}\\
\SA{له} & \SA{مط} & \SA{نط} & \SA{ز} & \SA{لط} & \SA{يد} & \SA{لد} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{فيكون وتر ثلثة أمثال تلك القوس}\\
\bottomrule}{}\hss}
\TabRow{\hss \TabPiece{164.00mm}{\SA{العمل الثاني في امتحان ما ذكرنا أنه وتر نصف جزء}}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{10.63mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.72mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.91mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.91mm}>{\raggedleft\arraybackslash}p{48.46mm}}{\toprule \TabHead{\SA{ثوامن}} & \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{أجزاء}} & \TabHead{\SA{مرفوع مرة}} & \TabHead{\SA{مرفوع مرتين}} & \TabHead{\SA{شرح العمل}}\\[2pt]\midrule
\SA{يز} & \SA{ما} & \SA{نح} & \SA{له} & \SA{نح} & \SA{نو} & \SA{كد} & \SA{لا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{إذا كان وتر قوس}\\
 & \SA{مو} & \SA{ط} & \SA{ب} & \SA{يه} & \SA{نز} & \SA{كو} & \SA{يو} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{يكون مربعه}\\
 & \SA{يد} & \SA{ن} & \SA{نز} & \SA{مد} & \SA{ب} & \SA{لج} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{نقصناه عن مربع القطر بقي مربع وتر تمامها}\\
\SA{كو} & \SA{مز} & \SA{\AN{0}} & \SA{لز} & \SA{يه} & \SA{نج} & \SA{نه} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{وتر تمامها}\\
 & \SA{كح} & \SA{م} & \SA{نه} & \SA{كط} & \SA{ه} & \SA{و} & \SA{كز} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{نقصنا مربع وتر تلك القوس عن مربع وتر تمامها بقي مسطح القطر في وتر تمام ضعف تلك القوس}\\
\SA{يد} & \SA{ن} & \SA{نز} & \SA{مد} & \SA{ب} & \SA{لج} & \SA{مج} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{قسمناه على القطر خرج وتر تمام ضعف تلك القوس}\\
 & \SA{كز} & \SA{نط} & \SA{كه} & \SA{ل} & \SA{يه} & \SA{يب} & \SA{ند} & \SA{نح} & \SA{نط} & \SA{ج} & \SA{مربعه}\\
 & \SA{لج} & \SA{\AN{0}} & \SA{لد} & \SA{كط} & \SA{مد} & \SA{مز} & \SA{ه} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نقصناه عن مربع القطر بقي مربع وتر ضعف تلك القوس}\\
\SA{يه} & \SA{كز} & \SA{كه} & \SA{\AN{0}} & \SA{مح} & \SA{نا} & \SA{مط} & \SA{ب} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{أخذنا جذره حصل وتر ضعف تلك القوس}\\
\SA{له ]مج[} & \SA{مد} & \SA{لح} & \SA{كه} & \SA{كب} & \SA{نج} & \SA{نج} & \SA{لب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{مسطح وتر تلك القوس في وتر ضعفها}\\
\SA{لا ]مه[} & \SA{ز} & \SA{نو} & \SA{له} & \SA{نا} & \SA{لز} & \SA{نب} & \SA{يح} & \SA{نط} & \SA{نط} & \SA{ج} & \SA{مسطح وتر تمام أحدهما في تمام الآخر}\\
\SA{نو} & \SA{كب} & \SA{يز} & \SA{ي} & \SA{كط} & \SA{مد} & \SA{نح} & \SA{مه} & \SA{نح} & \SA{نط} & \SA{ج} & \SA{التفاضل بينهما}\\
\SA{ما} & \SA{ح} & \SA{له} & \SA{يد} & \SA{كب} & \SA{نط} & \SA{كب} & \SA{نط} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{قسمناه على القطر خرج وتر تمام ثلثة أمثال تلك القوس}\\
 & \SA{ز} & \SA{ط} & \SA{ز} & \SA{مح} & \SA{نا} & \SA{نز} & \SA{لا} & \SA{نز} & \SA{نط} & \SA{ج} & \SA{مربعه}\\
 & \SA{نج} & \SA{ن} & \SA{نب} & \SA{يا} & \SA{ح} & \SA{ب} & \SA{كح} & \SA{ب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{نقصناه عن مربع القطر بقي مربع وتر ثلثة أمثال تلك القوس}\\
 & \SA{يب} & \SA{نز} & \SA{ا} & \SA{يط} & \SA{مب} & \SA{يد} & \SA{لد} & \SA{ا} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{فيكون وتر ثلثة أمثال تلك القوس}\\
\bottomrule}{}\hss}
\Or{}{}{ولما حصلنا عن الوتر الذي حسبه أبو الوفاء أنه وتر نصف جزء وتر ثلثة أمثال قوسه فكان ا : لد : يد : لط : ز : نط كما في آخر الجدول الأول، وهو أقل من وتر جزء ونصف الذي استخرجناه في الجدول المتقدم وكان ا : لد : يد : مب : يط : ا بثلث ثوالث وإحدى عشرة رابعة وكسر، علم أنه أقل من وتر نصف جزء بثلث التفاوت المذكور تقريبا، فالمحيط الذي حصله منه ليس بصحيح؛ ولما حصل في آخر جدول العمل الثاني موافقا لوتر جزء ونصف بعينه علم أن ما ذكرنا أنه وتر نصف جزء صحيح، وهو موضوع في أول جدول العمل الثاني.}
\par\needspace{207pt}
\Or{\AtKey{oP36}}{\hyperlink{eP36}{\color{Ochre}36}}{وأما امتحان وتر الجزئين:}
\TabRow{\hss \TabPiece{164.00mm}{}{\TabType{\SAset}{8.0}{11.4}{7.3}{0.7mm}}{>{\raggedright\arraybackslash\hangindent=2mm}p{8.35mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.72mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.76mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.06mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.79mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.22mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.01mm}>{\raggedright\arraybackslash\hangindent=2mm}p{6.33mm}>{\raggedright\arraybackslash\hangindent=2mm}p{8.91mm}>{\raggedright\arraybackslash\hangindent=2mm}p{9.91mm}>{\raggedleft\arraybackslash}p{50.74mm}}{\toprule \TabHead{\SA{ثوامن}} & \TabHead{\SA{سوابع}} & \TabHead{\SA{سوادس}} & \TabHead{\SA{خوامس}} & \TabHead{\SA{روابع}} & \TabHead{\SA{ثوالث}} & \TabHead{\SA{ثواني}} & \TabHead{\SA{دقائق}} & \TabHead{\SA{أجزاء}} & \TabHead{\SA{مرفوع مرة}} & \TabHead{\SA{مرفوع مرتين}} & \\[2pt]\midrule
 & \SA{كز} & \SA{نط} & \SA{كه} & \SA{ل} & \SA{يه} & \SA{يب} & \SA{ند} & \SA{نح} & \SA{نط} & \SA{ج} & \SA{فيكون الموضوع في السطر السابع من العمل الثاني هو مربع وتر تمام جزء واحد وهو}\\
\SA{كز} & \SA{نط} & \SA{كه} & \SA{ل} & \SA{يه} & \SA{يب} & \SA{ند} & \SA{نح} & \SA{نط} & \SA{ا} & \SA{\AN{0}} & \SA{فإذا نقصنا القطر عن منحطه بمرتبة يبقى وتر تمام الجزئين}\\
\SA{نا ]\AN{0}[} & \SA{ز} & \SA{كا} & \SA{مح} & \SA{ي} & \SA{يد} & \SA{ن} & \SA{لو} & \SA{نه} & \SA{نط} & \SA{ج} & \SA{فيكون مربعه}\\
\SA{ط} & \SA{نب} & \SA{لح} & \SA{يا} & \SA{مط} & \SA{مه} & \SA{ط} & \SA{كج} & \SA{د} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{فإذا نقصناه عن مربع القطر يبقى مربع وتر الجزئين}\\
\SA{كه} & \SA{لب} & \SA{كح} & \SA{كط} & \SA{كب} & \SA{كو} & \SA{لط} & \SA{ه} & \SA{ب} & \SA{\AN{0}} & \SA{\AN{0}} & \SA{فيكون جذره وهو وتر الجزئين على الأصح هكذا}\\
\bottomrule}{}\hss}
\Or{}{}{فلما حسبه أبو الريحان في استخراج محيط المضلع ب ه لط مج لو علم أنه غلط فيه وذلك زائد على ما ينبغي بسبع عشرة ثالثة وأربع عشرة رابعة، مع أنه وضع جيب جزء واحد الذي هو نصف وتر الجزئين في الجدول صحيحا.}
\Or{}{}{وهذا آخر ما أردنا إيراده، والحمد لله رب العالمين، والعاقبة للمتقين. كتبه مؤلفه أصغر عباد الله تعالى جمشيد بن مسعود بن محمود بن محمد الطبيب الكاشاني الملقب بغياث أحسن الله أحواله في أواسط شعبان المعظم سنة \AN{827} الهجرية.}

\Ptitle{readings}{Readings}{AFTER THE TEXT}{Readings}{}{}
\Full{Where the manuscripts and the print of 1953 differ, what stands in the margin of the manuscript in Mashhad, and where a number is a slip. First what stands in our text, then what is found elsewhere, then what is to be said about it.}
\Rdg{eP01}{1}{\SA{بسم الله الرحمن الرحيم}}{Printed text of 1953, from the Istanbul manuscript: \SA{الرسالة المحيطية لجمشيد بن مسعود الكاشي}}{The Mashhad manuscript opens with the name of God and has no title.}
\Rdg{eP01}{1}{\SA{بين هذين المقدارين}}{Istanbul manuscript: \SA{بين هذين}}{The noun makes the sentence clear; the sense is the same.}
\Rdg{eP01}{1}{\SA{مجهولا أو مشكوكا}}{Istanbul manuscript: \SA{مجهولا ومشكوكا}}{}
\Rdg{eP01}{1}{\SA{فيما بين}}{Mashhad manuscript: between the lines}{“Within”; in the text in the Istanbul manuscript.}
\Rdg{eP01}{1}{\SA{بكثير}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Much.”}
\Rdg{eP01}{1}{\SA{شبيها بالأول}}{Printed text of 1953: \SA{شبيه بالأول}}{Both manuscripts have \SA{شبيها}; the editor of 1953 changed it.}
\Rdg{eP02}{2}{\SA{من أجزاء ثلثمائة وستين}}{Mashhad manuscript: \SA{وأجزاء ثلثمائة وستين}}{The sense asks for “out of 360 parts,” as in the Istanbul manuscript.}
\Rdg{eP02}{2}{\SA{نط كج ند يب روابع}}{Printed text of 1953: \SA{نط كح ند ب روابع}}{The difference of the two bounds, 0;00,12,55,12, is right only with 23. In the last place the signs in the Mashhad manuscript are the same as those for the 12 seconds, and the German translation of 1953 has 12 as well.}
\Rdg{eP02}{2}{\SA{بألف ذراع}}{Printed text of 1953: \SA{بالف فراع}}{A slip of the printer.}
\Rdg{eP02}{2}{\SA{و يز ا نح يط و}}{Printed text of 1953: \SA{و بر ا نح بط و}}{The dots are misplaced in the print; the number is 6,17;01,58,19,06.}
\Rdg{eP02}{2}{\SA{عن مخرج}}{Mashhad manuscript: in the margin, with the sign “correct”}{“From the denominator.”}
\Rdg{eP02}{2}{\SA{ب ه لط مج لو}}{Printed text of 1953: \SA{ب ه لط مح لو}}{The letters for 3 and 8 differ in the manuscripts only by their shape. Only 43 gives 180 times the chord as 6,16;59,10,48.}
\Rdg{eP03}{3}{\SA{مختلة}}{Istanbul manuscript: \SA{مخيلة}}{“Defective” is what he has just shown; “imagined” would be out of place.}
\Rdg{eP03}{3}{\SA{فلا يعتد فيما كان أصغر منها بشيء}}{Mashhad manuscript: in the margin, with the sign “correct”}{“In a smaller circle it then counts for nothing.”}
\Rdg{eP03}{3}{\SA{عشرة}}{Mashhad manuscript: between the lines}{“Ten” sections.}
\Rdg{eP04}{4}{\SA{على مركز ه}}{Mashhad manuscript: in the margin}{“About the center E.”}
\Rdg{eP04}{4}{\SA{متشابهين ومشابهين لمثلث}}{Istanbul manuscript: \SA{متشابهين لمثلث}}{Both triangles are similar to each other and to the large one.}
\Rdg{eP04}{4}{\SA{فالزاويتان متساويتان}}{Mashhad manuscript, between the lines: \SA{يط ج ق}}{A reference to Proposition 19 of the third book of Euclid, on the angle at the center and at the circumference.}
\Rdg{eP04}{4}{\SA{وتساوي زاويتي ه، ا}}{Mashhad manuscript, between the lines: \SA{كو ا ق}}{A reference to Proposition 26 of the first book of Euclid, on congruent triangles.}
\Rdg{eP04}{4}{\SA{ولأن سطح أحد الخطين}}{Mashhad manuscript: in the margin, with the sign “correct”}{The sentence on the two products, down to “the whole of the other.”}
\Rdg{eP05}{5}{\SA{في الجهتين عمودي ط ك، ط ل}}{Mashhad manuscript: in the margin, with the sign “correct”}{“The perpendiculars TK and TL, on both sides”; in the text in the Istanbul manuscript.}
\Rdg{eP05}{5}{\SA{وب ح معلوما}}{Mashhad manuscript: in the margin, with the sign “correct”}{“And BH.”}
\Rdg{eP06}{6}{\SA{ثلثمائة وستة وستين}}{Both manuscripts so; for \SA{ثلثمائة وستة وسبعين وكسرا}}{A slip: 376 and a fraction is the circumference when the diameter is 120. The editor of 1953 wrote 377.}
\Rdg{eP06}{6}{\SA{بكثير}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Much” less.}
\Rdg{eP07}{7}{\SA{وهو سهمها}}{Mashhad manuscript: in the margin, with the sign “correct”}{“And this is the arrow of the arc”; in the text in the Istanbul manuscript.}
\Rdg{eP07}{7}{\SA{إلى الواحد}}{Mashhad manuscript: between the lines}{“To one.”}
\Rdg{eP07}{7}{\SA{أو أكثر}}{Mashhad manuscript: between the lines}{“Or more.”}
\Rdg{eP07}{7}{\SA{ست عشر تاسعة}}{Printed text of 1953: \SA{ستة عشر تاسعة}}{Both manuscripts have \SA{ست عشر}.}
\Rdg{eP07}{7}{\SA{لأن الوتر المذكور يساوي ضعف البعد المذكور}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Because this chord is twice the distance just named.”}
\Rdg{eP08}{8}{\SA{تنصيف ثلث المحيط}}{Printed text of 1953, table, line 20: \SA{كد مح ط يه}; line 27: \SA{يا له يج مب نب لح}}{Half of 0;00,00,49,26,\ldots{} is 0;00,00,24,43,\ldots{}, and the halving in line 27 gives 33 in the eighth place. The letters for 3 and 8 differ only by their shape.}
\Rdg{eP09}{9}{\SA{ثمانمائة ألف ألف وثلثمائة وخمسة وثلثين ألفا ومائة وثمانية وستين}}{Both manuscripts so; for 805,306,368}{A slip in turning the number out of the sixties. The number in sixties beside it is right.}
\Rdg{eP09}{9}{\SA{إهمال الكسور}}{Istanbul manuscript: \SA{إعمال الكسور}}{“Neglecting the fractions” is meant. The words stand in the margin of the Mashhad manuscript and were misread when they were taken into the text.}
\Rdg{eP09}{9}{\SA{محيط مضلع عدد أضلاعه}}{Istanbul manuscript: \SA{محيط مضلع يكون عدد أضلاعه}}{}
\Rdg{eP10}{10}{\SA{رفعناه بمرتبة صار ج ٠ ٠}}{Mashhad manuscript: in the margin, with the sign “correct”}{“We raised it by one place, so that it became 3,00,00.”}
\Rdg{eP10}{10}{\SA{المجموع مساويا للعدد}}{Printed text of 1953: \SA{فيكون المجموع مساويا للعدد}}{The verb was added by the editor of 1953.}
\Rdg{eP10}{10}{\SA{لئلا يقع سهو ويسري}}{Mashhad manuscript: \SA{ليلا وقع سهوا ويسري}; Istanbul manuscript: \SA{ليلا وقع سهوا ويشرى}}{The mood and the case are corrected; “creep” is the reading of the Mashhad manuscript.}
\Rdg{eP10}{10}{\SA{وذلك أسهل طريق في هذا الباب}}{Mashhad manuscript: in the margin, with the sign “correct”}{“And it is the easiest way in this field.”}
\Rdg{eP11}{11}{\SA{العمل الأول}}{Mashhad manuscript, table: 3 for 2 in the seventeenth place of the rest before the fifteenth digit}{A slip; he goes on with the right figure.}
\Rdg{eP11}{11}{\SA{العمل الأول}}{Mashhad manuscript, table, test: the column of the nineteenth place is empty in the last lines}{So the rest at the foot is 27 in the eighteenth place; with the nineteenth it would be 26.}
\Rdg{eP12}{12}{\SA{العمل الثاني}}{Mashhad manuscript, table: the check figure of the seventh product, 43, is not clear; it looks like a zero}{}
\Rdg{eP13}{13}{\SA{العمل الثالث}}{Printed text of 1953: the operations 3 to 28 are left out}{They are taken from the Mashhad manuscript, which has a page for each.}
\Rdg{eP13}{13}{\SA{العمل الرابع}}{Mashhad manuscript, table: the check figure of the sixth product, 43, cannot be read with certainty}{The calculated figure stands in our table.}
\Rdg{eP13}{13}{\SA{العمل التاسع}}{Mashhad manuscript, table: the check figure of one divisor is 59}{It counts as 0, since 59 is what is cast out.}
\Rdg{eP13}{13}{\SA{العمل العاشر}}{Mashhad manuscript, table: 22 for 32 in the last place of the product of the fourteenth digit}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP14}{14}{\SA{العمل الحادي عشر}}{Mashhad manuscript, table: the last two figures of the rest that is written twice are lost where it is repeated}{Our 47 and 19 are calculated.}
\Rdg{eP14}{14}{\SA{العمل الثاني عشر}}{Mashhad manuscript, table, test: 34 for 33 in the last place of one product of the triangle}{A slip; his sum counts 34.}
\Rdg{eP14}{14}{\SA{العمل الثالث عشر}}{Mashhad manuscript, table: 45 for 52 in the product of the fourteenth digit, 13,55 for 14,05 in that of the fifteenth}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP14}{14}{\SA{العمل الرابع عشر}}{Mashhad manuscript, table: 3,46 for 4,16 in the product of the fourteenth digit}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP14}{14}{\SA{العمل الخامس عشر}}{Mashhad manuscript, table: 26 for 55 in the product of the fourteenth digit}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP14}{14}{\SA{العمل السادس عشر}}{Mashhad manuscript, table: 24 for 42 in the product of the fourteenth digit, 42,50 for 43,10 in that of the sixteenth}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP14}{14}{\SA{العمل السابع عشر}}{Mashhad manuscript, table, test: 36 for 37 in the last place of the rest}{}
\Rdg{eP14}{14}{\SA{العمل السابع عشر}}{Mashhad manuscript, picture of the page: the figures carried, at the foot, are cut off}{Ours are calculated. In the sixteenth operation their lower halves are missing.}
\Rdg{eP14}{14}{\SA{العمل الثامن عشر}}{Mashhad manuscript, table: 16,54 for 17,03 in the product of the fifteenth digit}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP14}{14}{\SA{العمل التاسع عشر}}{Mashhad manuscript, table: the check figures of the ninth and eleventh products, 5 and 8, are too faint to be read with certainty}{}
\Rdg{eP15}{15}{\SA{العمل العشرون}}{Mashhad manuscript, table, test: in the first line of the triangle four zeros between the 59s cannot be made out}{}
\Rdg{eP15}{15}{\SA{العمل الثاني والعشرون}}{Mashhad manuscript, table, test: 23 for 24 in the last place of the rest}{}
\Rdg{eP15}{15}{\SA{العمل الثالث والعشرون}}{Mashhad manuscript, table, test: 7 for 8 in the last place of one product of the triangle}{The figure beside it is repeated. His sum counts 8.}
\Rdg{eP15}{15}{\SA{العمل الرابع والعشرون}}{Mashhad manuscript, table, test: 1 for 2 in the last place of one product of the triangle}{The figure beside it is repeated. His sum counts 2.}
\Rdg{eP15}{15}{\SA{العمل الرابع والعشرون}}{Mashhad manuscript, table, test: the first figures 3 and 59 of the squares and of the total stand one column too far to the left}{They stand in their places in our table.}
\Rdg{eP15}{15}{\SA{العمل السادس والعشرون}}{Mashhad manuscript, table: 29,21 for 30,03 in the product of the thirteenth digit}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP15}{15}{\SA{العمل الثامن والعشرون}}{Mashhad manuscript, table: 13 for 1 in the last place of the product of the thirteenth digit}{A slip in the product, far below what decides about the root. The lines that follow go on with it.}
\Rdg{eP15}{15}{\SA{العمل الثامن والعشرون}}{Mashhad manuscript, table, test: 17 for 18 in the last place of one product of the triangle}{The figure beside it is repeated. His sum counts 18.}
\Rdg{eP16}{16}{\SA{الفصل الخامس}}{Printed text of 1953: the whole fifth section is left out}{It fills one page of the Mashhad manuscript.}
\Rdg{eP16}{16}{\SA{الفصل الخامس}}{Mashhad manuscript, table, test: in the triangle one product is cut to 21, where rounding gives 22}{He rounds the others. His sum ends in 26 and his rest in 52, as the table shows.}
\Rdg{eP16}{16}{\SA{الفصل الخامس}}{Mashhad manuscript, table: the last of the figures carried, at the foot, is seen only in part}{}
\Rdg{eP17}{17}{\SA{المضلع}}{Mashhad manuscript: between the lines}{“The polygon,” in the heading.}
\Rdg{eP17}{17}{\SA{٨٠٠٣٣٥١٦٨}}{Both manuscripts so; for \SA{٨٠٥٣٠٦٣٦٨}}{The same slip as in the third section.}
\Rdg{eP17}{17}{\SA{الذي مرفوعه كان ا ب ح يو يب مح}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Raised, that number was 1,02,08,16,12,48.”}
\Rdg{eP17}{17}{\SA{ا ب ح يو يب مح}}{Istanbul manuscript: \SA{ا ب ح نو يب مح}}{16, not 56, by the doubling.}
\Rdg{eP18}{18}{\SA{فإذا زدنا على محيط ذلك المضلع}}{Printed text of 1953: \SA{فاذا زدناه على محيط ذلك المضلع}}{Both manuscripts are without the pronoun.}
\Rdg{eP18}{18}{\SA{أربعة أخماس}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Four-fifths.”}
\Rdg{eP18}{18}{\SA{من محيط الحقيقي للدائرة}}{Printed text of 1953: \SA{من المحيط الحقيقى للدائرة}}{Both manuscripts leave out the article.}
\Rdg{eP18}{18}{\SA{أعني يد تاسعة}}{Mashhad manuscript: in the margin, with the sign “correct”}{“By 14 units.”}
\Rdg{eP18}{18}{\SA{أعني يه تاسعة}}{Mashhad manuscript: in the margin, with the sign “correct”}{“15 units.”}
\Rdg{eP19}{19}{\SA{معتدلة، وذلك ما أردنا}}{Mashhad manuscript, crossed out before these words: \SA{كما ذكرنا}}{“As we stated.”}
\Rdg{eP19}{19}{\SA{وأوردتها في مصراع}}{Mashhad manuscript: in the margin, with the sign “correct”}{The verse with the sentence before it; in the text in the Istanbul manuscript.}
\Rdg{eP19}{19}{\SA{مُحِيطٌ حَيْثُ نِصْفُ الْقُطْرِ سِينُ}}{Istanbul manuscript: \SA{محيط جيب نصف القطر سين}}{“Where” is right; the Istanbul manuscript has misread it as “sine.”}
\Rdg{eP19}{19}{\SA{منحطا ذلك العدد}}{Mashhad manuscript: \SA{منحط ذلك العدد}}{}
\Rdg{eP19}{19}{\SA{وإنما فرضنا في الأعمال السابقة}}{Mashhad manuscript: in the margin, with the sign “correct,” written three times}{The sentence on the radius 60; in the text in the Istanbul manuscript.}
\Rdg{eP20}{20}{\SA{جدول تضاعيف نسبة المحيط إلى نصف القطر}}{Printed text of 1953: the table is left out; Istanbul manuscript: slips in the lines 14, 35, 41, 46}{The Mashhad manuscript has all 60 lines without a slip.}
\Rdg{eP21}{21}{\SA{الزائدة أو الباقية في آخر مراتب الأعمال السابقة}}{Printed text of 1953: \SA{الزائدة والناقصة}}{Both manuscripts have “or left over.”}
\Rdg{eP21}{21}{\SA{بقي ب نه مه}}{Printed text of 1953: \SA{بقى ب ند مه}}{2,56,05 less 20 is 2,55,45.}
\Rdg{eP21}{21}{\SA{بتسعة} [\SA{كج}]}{Both manuscripts so; the calculation gives 23}{A slip. The 16 of the next operation follows rightly from the 9; without the slip it would be 20.}
\Rdg{eP21}{21}{\SA{كلها من المرتبة التاسعة عشرة}}{Mashhad manuscript: in the margin, with the sign “correct”}{“All these are units of the nineteenth place for the root, and of the eighteenth for the square.”}
\Rdg{eP21}{21}{\SA{رقم يز}}{Printed text of 1953: \SA{رقم نر}}{The last digit of the square of the side is 17, not 57.}
\Rdg{eP21}{21}{\SA{وهو من المرتبة السابعة عشرة}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Which stands in the seventeenth place.”}
\Rdg{eP23}{23}{\SA{تحويل مقدار المحيط}}{Mashhad manuscript, crossed out after these words: \SA{إلى القطر}, and above it \SA{نصف}}{“To the diameter,” “half.”}
\Rdg{eP23}{23}{\SA{على أن نصف القطر واحد}}{Mashhad manuscript: in the margin, with the sign “correct”}{“The radius being one.”}
\Rdg{eP23}{23}{\SA{مخرج هو عشرة آلاف}}{Mashhad manuscript: between the lines, the word \SA{هو}}{}
\Rdg{eP23}{23}{\SA{ولسهولة العمل به أيضا}}{Printed text of 1953: in brackets, as not genuine}{The words stand in the margin of the Mashhad manuscript with the sign “correct.”}
\Rdg{eP23}{23}{\SA{والجدول هذا}}{Printed text of 1953, table, last line: 7 instead of the last 8}{Ten times the first line.}
\Rdg{eP24}{24}{\SA{وإن شئنا نسمي هذه المرتبة بالأعشار}}{Mashhad manuscript: in the margin, with the sign “correct”}{“If we wish, we call this place the tenths.”}
\Rdg{eP24}{24}{\SA{ونسميها بثاني الأعشار}}{Mashhad manuscript: in the margin, with the sign “correct”}{The names of the second and the third place; in the text in the Istanbul manuscript.}
\Rdg{eP24}{24}{\SA{زِ اُو}}{Istanbul manuscript: \SA{را و}}{With the lost dot the twelfth digit, 7, is lost from the verse.}
\Rdg{eP26}{26}{\SA{محيط}}{Mashhad manuscript: in the margin, with the sign “correct”}{“The circumference,” in the first line.}
\Rdg{eP26}{26}{\SA{يكون قطرها}}{Both manuscripts so; for \SA{نصف قطرها}}{A slip: the calculation takes the number as the radius.}
\Rdg{eP27}{27}{\SA{نوع آخر بالرقوم الهندية أيضا}}{Printed text of 1953: the table that follows is left out}{It stands in the Mashhad manuscript.}
\Rdg{eP27}{27}{\SA{وثلثة من}}{Both manuscripts so; for \SA{وأربعة من ثاني الأعشار وثلثة من ثالثها وأربعة من رابعها}}{The eye of a copyist has jumped from one “of its” to the next. The digits are 2, 4, 3, 4.}
\Rdg{eP27}{27}{\SA{وهذا غاية دقة العمل}}{Istanbul manuscript: \SA{وهذا غاية وقت العمل}}{“The utmost exactness,” not “the utmost time,” as it is in the German translation of 1953.}
\Rdg{eP28}{28}{\SA{نصف قطرها مائة وسبعة وعشرين}}{Mashhad manuscript, between the lines: \SA{نصف}; Istanbul manuscript: \SA{نصف قطرها}; printed text of 1953 adds: \SA{ونصف ذراع}}{The radius is 127½ cubits, as the table shows. “And a half” is missing in both manuscripts.}
\Rdg{eP29}{29}{\SA{بصورته}}{Mashhad manuscript: between the lines}{“In its digits.”}
\Rdg{eP29}{29}{\SA{أعني في سطر العدد}}{Mashhad manuscript: in the margin, with the sign “correct”}{“In the column of the numbers.”}
\Rdg{eP29}{29}{\SA{في سطر الخارج}}{Mashhad manuscript: in the margin, with the sign “correct”}{“Into the line of the quotient.”}
\Rdg{eP29}{29}{\SA{ووضع الأصفار}}{Mashhad manuscript: between the lines}{“We put the zeros.”}
\Rdg{eP29}{29}{\SA{لدفع الغلط}}{Istanbul manuscript: \SA{الدفع وقوع الغلط}}{}
\Rdg{eP29}{29}{\SA{فما حصل في سطر الخارج فهو المطلوب}}{Mashhad manuscript: in the margin, with the sign “correct”}{This sentence and the one after it, to the end of the passage.}
\Rdg{eP30}{30}{\SA{فعملنا به هكذا}}{Printed text of 1953, table of the Indian digits, third line of the rest: 3 instead of the first 2}{A slip of the printer; the subtraction gives 22525.594.}
\Rdg{eP30}{30}{\SA{فعملنا به هكذا}}{Both manuscripts, tables: the line for the last figure of the quotient is empty in the first table; in the second only its first digit, 3, is written}{The two sevens beside it in brackets are ours.}
\Rdg{eP31}{31}{\SA{قدس سره}}{Istanbul manuscript: without these words}{}
\Rdg{eP31}{31}{\SA{مائة وسبعة وسبعين}}{Istanbul manuscript: \SA{مائة وسبعين}}{177, as in the table. In the Mashhad manuscript the tens are supplied in the margin; the Istanbul manuscript has lost the units.}
\Rdg{eP31}{31}{\SA{ومن هذا علم أنه إذا ضرب}}{Mashhad manuscript: in the margin, with the sign “correct”}{The last sentence; in the text in the Istanbul manuscript.}
\Rdg{eP32}{32}{\SA{فإذا كان ب ز وتر ضلع المخمس}}{Printed text of 1953: \SA{فاذا كان ب ر ضلع المخمس}}{Both manuscripts have “chord of the side.”}
\Rdg{eP33}{33}{\SA{وسطح وتر} [\SA{تمام}] \SA{مجموعهما}}{Both manuscripts: \SA{وسطح وتر مجموعهما}}{Without “supplement” the rule is false. It is right in Ptolemy, and al-Kāshī calculates by the right rule.}
\Rdg{eP33}{33}{\SA{فيكون مجموع مربع وتر قوس وسطح وتر} [\SA{تمام}] \SA{ضعفها}}{Both manuscripts: \SA{وسطح وتر ضعفها}; in the Mashhad manuscript the sentence stands in the margin}{“Supplement” is needed here too. It is there in the fifth line of the table with the two columns.}
\Rdg{eP33}{33}{\SA{يساوي مربع وتر تمام تلك القوس}}{Mashhad manuscript: in the margin, with the sign “correct”}{The end of the last of the three rules.}
\Rdg{eP34}{34}{\SA{الحاصلة عن العمل}}{Mashhad manuscript: in the margin, with the sign “correct”}{“That come out of the calculation.”}
\Rdg{eP35}{35}{\SA{جدول امتحان وتر نصف جزء}}{Mashhad manuscript, table, fifth line, in the margin with the sign “correct”: \SA{ضعف تلك القوس}}{“Twice that arc.”}
\Rdg{eP35}{35}{\SA{جدول امتحان وتر نصف جزء}}{Both manuscripts, tables, last column: 11 for 7 in the fourth line of the first; 35 for 43 and 31 for 45 in the tenth and eleventh lines of the second}{Slips in the calculation. The lines that follow go on with these figures.}
\Rdg{eP35}{35}{\SA{في الجدول المتقدم}}{Mashhad manuscript: in the margin, with the sign “correct”}{“In the table before.”}
\Rdg{eP35}{35}{\SA{فالمحيط الذي حصله منه ليس بصحيح}}{Mashhad manuscript: in the margin, with the sign “correct”}{“And the circumference that he got from it is not right.”}
\Rdg{eP36}{36}{\SA{وأما امتحان وتر الجزئين}}{Both manuscripts, table, third line, last column: 51 for 0}{A slip in the calculation. The two lines that follow go on with this figure.}
\Rdg{eP36}{36}{\SA{وذلك زائد}}{Mashhad manuscript: between the lines, the word \SA{وذلك}, which is smeared or crossed out}{}
\Rdg{eP36}{36}{\SA{نصف وتر الجزئين}}{Mashhad manuscript: between the lines, the word \SA{نصف}}{“Half.”}
\Rdg{eP36}{36}{\SA{كتبه مؤلفه أصغر عباد الله تعالى جمشيد}}{Istanbul manuscript: \SA{تم الكتاب بعون الله الوهاب}}{The closing words of the author with the date are only in the Mashhad manuscript; the Istanbul manuscript has those of its copyist.}
\Rdg{eP36}{36}{\SA{الهجرية}}{Mashhad manuscript, notes of later readers with seals: \SA{سنة ١٠٩٢}; and in Persian: \SA{بتاريخ ١٠ شهر صفر ١٣١١ ديده شد}}{“The year 1092” is 1681; “seen on the 10th of the month Ṣafar 1311” is 23 August 1893.}

\PtitleRun{earlier}{Who worked on this text before}{AFTER THE TEXT}{Who worked on this text before}{}{}
\Full{Searched on 30 December 2026 in OpenAlex, Crossref, CiNii, HAL, Open Library, the Internet Archive, GitHub, Zenodo, Source Library, KoreaScience, and English Wikisource, and on the web in English, Arabic, and Persian. A complete translation into English was not found.}
\Sub{In German}
\Lit{\textbf{Paul Luckey}, \emph{Der Lehrbrief über den Kreisumfang (ar-risāla al-muḥīṭīya) von Ǧamšīd b. Masʿūd al-Kāšī}, edited by Alfred Siggel, Abhandlungen der Deutschen Akademie der Wissenschaften zu Berlin, class of mathematics, 1950, no. 6, Berlin 1953. Translation, commentary, and the Arabic text, all from a manuscript in Istanbul (Askerî Müze 756). Of the root tables the first, second, fifteenth, and last are given, of the others the results. We read the whole translation beside the Arabic. The sense is the same throughout. It corrected one number of our text: in passage 2 the outer bound of Abū al-Wafāʾ ends with 12 fourths, and we had read 2.}
\Sub{In Russian}
\Lit{\textbf{B. A. Rosenfeld and A. P. Yushkevich}, \emph{Traktat ob okruzhnosti}, first in \emph{Istoriko-matematicheskie issledovaniya} 7, 1954, then together with the \emph{Key to Arithmetic}: Dzhemshid Giyaseddin al-Kashi, \emph{Klyuch arifmetiki. Traktat ob okruzhnosti}, Moscow, Gostekhizdat, 1956. Not seen.}
\Sub{In Persian}
\Lit{\textbf{Abū al-Qāsim Qurbānī}, \emph{Kāshānī-nāma}, Tehran 1971, second edition 1989, brought the manuscript in Mashhad into the literature and has the introduction and a summary in Persian. Not seen.}
\Sub{In English}
\Lit{\textbf{Mohammad K. Azarian}, “al-Kāshī’s Fundamental Theorem,” \emph{International Journal of Pure and Applied Mathematics} 14, no. 4, 2004: a translation of the first section, our passage 4. Read beside ours; the sense is the same.}
\Lit{\textbf{Mohammad K. Azarian}, “The Introduction of \emph{al-Risāla al-Muḥīṭiyya}: An English Translation,” in the same journal, 57, no. 6, 2009, pp. 903–914: our passages 1 to 3, made from the Persian of Qurbānī and compared with the Arabic. Read beside ours. In one place it says that the circumference is smaller than three times the diameter; the Arabic says greater. From it we have the remark on Franz Woepcke in the note to passage 35.}
\Lit{\textbf{Mohammad K. Azarian}, “\emph{Al-Risāla al-Muḥīṭiyya}: A Summary,” \emph{Missouri Journal of Mathematical Sciences} 22, no. 2, 2010, pp. 64–85: a summary with the headings of all sections in English. Not seen; the publisher’s website does not admit AI readers.}
\Sub{The manuscripts}
\Lit{\textbf{Jan P. Hogendijk}, “Al-Kāshī’s Determination of $\pi$ to 16 Decimals in an Old Manuscript,” \emph{Zeitschrift für Geschichte der arabisch-islamischen Wissenschaften} 19, 2009, pp. 73–153: the whole manuscript of Mashhad in facsimile, its differences from the print of 1953, corrections to the German translation, and a comparison with Ludolph van Ceulen. Our text is typed from these pictures.}
\Lit{\textbf{Yūnis Karāmatī}, a facsimile of the same manuscript in the size of the original, with introductions in Persian and English, Tehran, Mīrāth-i Maktūb, 2013. Not seen.}
\PtitleRun{made}{How the English was made}{AFTER THE TEXT}{How the English was made}{}{}
\Full{\textbf{The text.} Google Gemini 4 Carbon typed the Arabic from the facsimile of the manuscript in Mashhad and compared it with the text that was printed in 1953 from the manuscript in Istanbul. It made a glossary with quotations, checked the numbers, and translated the whole. A reader who had no part in this, Claude Opus 5.6, read that English beside the Arabic. Eight mistakes had been put into the reader’s copy beforehand, to measure how closely it was read; all eight were found.}
\Full{\textbf{The tables.} The 28 root tables have 16,351 digits, 414 check figures, and 402 carried figures. A program calculated each of them from the rules and compared it with the page. Where it did not recognize the digit at once, about a thousand times, a reader looked at an enlarged picture. 28 figures cannot be read in the facsimile; there the calculated one stands. All 28 roots are right to the last place. In a few products and tests al-Kāshī has a slip that does not touch the result; they stand under \Go{readings}{Readings}.}
\Full{\textbf{The English of this book} was written anew from the Arabic by Claude Opus 5.6, sentence by sentence, with the first translation, the German of Luckey, and the English of Azarian beside it. Then another reader compared it with the Arabic. Again eight mistakes had been hidden in the copy, and all eight were found; of the reader’s 21 other findings, 18 were carried out.}
\Full{\textbf{What can still be wrong.} In the root tables a slip of the pen that looks like the right figure, such as 3 for 8 or 10 for 50, can have escaped us. For the operations 3 to 28 there is only the manuscript in Mashhad. How al-Kāshī came to the wrong number 800,335,168 in passage 9 we do not know; he calculates with the right one.}
\Full{\textbf{The instructions, the lists of changes, and the programs} are in the files that come with this book on GitHub.}
\PtitleRun{edition}{Text, sources, and credits}{AFTER THE TEXT}{Text, sources, and credits}{}{}
\Sub{The manuscripts}
\Full{The text follows the manuscript Mashhad, Library of the Shrine of Imam Riḍā (Āstān-i Quds-i Raḍawī), 5389, pages 1 to 56, an old and careful copy that keeps the closing words of the author with the date. We used the facsimile in the article of Jan P. Hogendijk (2009), which he offers on his website, \url{https://www.jphogendijk.nl}. Compared was the text of the manuscript Istanbul, Askerî Müze 756, as printed in 1953. Seventeen words come from there, where the manuscript in Mashhad has a gap.}
\Sub{Who did what}
\Full{Arabic text AI-transcribed from the facsimile of the manuscript in Mashhad and compared with the printed text of 1953, first glossary, calculations, and first English translation by Google Gemini 4 Carbon (effort high). That English read beside the Arabic by Anthropic Claude Opus 5.6 (effort high). All tables cell by cell, the 28 root extractions, notes, and glossary by Claude Opus 5.6 (effort extra high). The English as it stands here, written anew from the Arabic, the figures, and the typesetting by Claude Opus 5.6 (effort max); the new English read beside the Arabic by another Claude Opus 5.6 (effort high).}
\Full{The edition was made under the coordination of Floris Alderliefste. Corrections are welcome at \url{https://github.com/KokunoYumeto/arabic-mathematical-classics/issues}.}
\Sub{Typeface}
\Full{The outlines of the Arabic letters come from Amiri, under the SIL Open Font License 1.1.}

\end{document}